\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[letterpaper,top=1.02in,bottom=1.02in,left=1.03in,right=1.03in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,xcolor}
\usepackage{hyperref}
\definecolor{links}{rgb}{.08,.16,.33}
\hypersetup{colorlinks,linkcolor=links,citecolor=links,urlcolor=links,
pdftitle={A phase transition for hard spheres in four dimensions},
pdfauthor={LLM Output produced by Matthew Jenssen and Marcus Michelen.},
bookmarksdepth=2}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.2ex \@plus -1ex \@minus -.2ex}{1.6ex \@plus .2ex}%
  {\centering\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.6ex \@plus -.5ex \@minus -.2ex}{1ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\def\@seccntformat#1{\csname the#1\endcsname.\enspace}
\def\ps@paper{%
 \def\@oddhead{\hfil{\small\itshape\rightmark}\hfil\llap{\small\thepage}}%
 \def\@evenhead{\rlap{\small\thepage}\hfil{\small\itshape
    A phase transition for hard spheres in four dimensions}\hfil}%
 \let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\sectionmark##1{\markboth{}{\thesection.\enspace ##1}}%
 \let\subsectionmark\@gobble}
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{.8em}
    {\large\@author\par}
    \vspace{.4em}
    {\normalsize\@date\par}
  \end{center}}
\makeatother

\title{A phase transition for hard spheres\\[3pt] in four dimensions}
\author{LLM Output produced by Matthew Jenssen\thanks{%
  Jenssen was supported by a UK Research and Innovation Future Leaders
  Fellowship \mbox{MR/W007320/2}. Jenssen received access to ChatGPT Pro
  through OpenAI's academic researcher support program.}\enspace
  and Marcus Michelen.\thanks{%
  Michelen was supported in part by NSF CAREER Award \mbox{DMS-2643929}
  and NSF grant \mbox{DMS-2618808}. Michelen received access to ChatGPT
  Pro through OpenAI's academic researcher support program.}}
\date{December 16, 2026}

\begin{document}
\maketitle
\setlength{\skip\footins}{15pt plus 3pt minus 2pt}
\begin{abstract}
We prove crystallization for unit hard spheres in four dimensions at all
sufficiently large activities $z$. The Gibbs measure we construct and
its intensity have exactly the periods of a dilate of $D_4$. The lattice
spacing is $2+2/\log z+o(1/\log z)$ as $z\to\infty$. The root mean
square distance from a site to the nearest center is of order $1/\log z$.
Averaging over translates preserves orientational order.
\end{abstract}

\section{Introduction}\label{sec:press}

Can the spheres outside a box influence the position of a sphere
near its center, however large the box? In four dimensions the answer
is yes at all sufficiently large activities.

A packing is a set $X\subset\R^4$ of centers of unit balls with
disjoint interiors. Under a Gibbs measure at activity $z$, conditional
on the centers outside a bounded Borel set $U$, the centers in $U$
form a Poisson process of intensity $z$ conditioned to form a packing
with the exterior centers.

A vector $u$ is a \emph{period} of a Gibbs measure $\nu$ if $X$ and
$X+u$ have the same law under $\nu$. It is a period of the
\emph{intensity} if $U$ and $U+u$ have the same expected number of
centers for every bounded Borel set $U$. Write
\[
 \Lambda=\sqrt2 D_4=\left\{\sqrt2 x:x\in\Z^4,\ \sum_i x_i\in2\Z\right\}.
\]
The minimum distance in $\Lambda$ is two and its covolume is eight.

\begin{theorem}[$D_4$ crystallization]\label{thm:target}
For every sufficiently large activity $z$ there is a Gibbs measure
$\nu_z$ for unit hard spheres in $\R^4$ with the following properties.
Both $\nu_z$ and its intensity have period group $a(z)\Lambda$, where
\[
                 a(z)=1+\frac{1+o(1)}{\log z}
                     \qquad(z\to\infty).
\]
The measure $\nu_z$ is ergodic under translations by $a(z)\Lambda$.
For some constants $0<c<C<\infty$ independent of $z$, every site
$v\in a(z)\Lambda$ satisfies
\begin{equation}\label{eq:site}
  \frac{c}{(\log z)^2}\le
    \mathbb E_{\nu_z}\operatorname{dist}(v,X)^2
                         \le\frac{C}{(\log z)^2}.
\end{equation}
\end{theorem}

Thus the probability of finding a center within any fixed positive
distance of a given site tends to one as $z\to\infty$. Ergodicity
means that every event invariant modulo null sets under the lattice
translations has probability zero or one. Distinct translates of
$\nu_z$ are therefore mutually singular. They are parametrized by
$\R^4/a(z)\Lambda$.

One can detect the crystal by moving a ball of radius $1/4$ and
recording the probability that it contains a center. This function
of the ball's location has precisely the periods $a(z)\Lambda$.
Individual spheres are free to fluctuate.
At finite activity any bounded region $U$ has probability at least
$e^{-z|U|}$ of containing no centers, even given its exterior.
For a discussion of crystallization in terms of correlation functions
see Blanc and Lewin~\cite[Section 3.1]{BlancLewin}.

At small activity there is a unique Gibbs measure. The elementary
argument in Section~\ref{sec:dlr} gives uniqueness for $z<1/(8\pi^2)$.
For stronger bounds on the uniqueness
region see G\"obel, Jenssen, Michelen, Pappik, Perkins and
Schiller~\cite{spectral}.

Averaging $\nu_z$ over a fundamental domain of $a(z)\Lambda$
removes the choice of origin. The resulting law $\bar\nu_z$
still depends on the orientation of the lattice. Its diffraction
measure has Bragg peaks at all nonzero reciprocal lattice
vectors of length at most $c\log z$ for some fixed $c>0$
(Corollary~\ref{cor:peaks}).
\begin{corollary}\label{cor:rotations}
For all sufficiently large activities there are uncountably many
mutually singular Gibbs measures on packings in $\R^4$ that are
invariant and ergodic for the action of the full translation group.
\end{corollary}

The phase transition here is the loss of uniqueness of the Gibbs
measure. In Section~\ref{sec:dlr} we also prove that, at large $z$,
the pressure is nondifferentiable at zero in a field that favors
one orientation. Our argument leaves open whether the pressure is differentiable in $z$.
\subsection{Background}
Alder and Wainwright~\cite{AW} found numerical evidence for a phase
transition in a gas of hard spheres. In dimension four, van Meel,
Frenkel and Charbonneau~\cite{vM} studied freezing into the $D_4$
crystal.

Even on a lattice one has to sum over defects. See Jauslin and
Lebowitz~\cite{JL} and He and Jauslin~\cite{HJ} for high-fugacity
expansions on periodic graphs. In the continuum each particle
can also move a little. The effect of these displacements depends
on the dimension. In the plane every Gibbs measure for hard disks
is translation invariant by a theorem of Richthammer~\cite{Rich}.
For orientational order in a two-dimensional crystal with isolated
vacancies see Heydenreich, Merkl and Rolles~\cite{HMR}.

The closest antecedents are the drafts on hard disks~\cite{H2},
parallel rhombic dodecahedra~\cite{RD} and hard spheres in dimensions
eight and twenty-four~\cite{H24,H8}. We follow the argument for
dimension twenty-four in separating a change in the list of neighbors
from a change in their positions. The comparison for dimension four
is proved here. Section~\ref{sec:geom} gives two ways to
obtain the geometric estimate, one from the computer-assisted
local inequalities of Jaswal~\cite{Jas} and the other from
those of Li~\cite{Li}. Section~\ref{sec:regular} states the two
functional inequalities we use, the KLS bound~\cite{KLS} and
a logarithmic Sobolev inequality~\cite{LSI}.
Appendix~\ref{sec:adaptive} derives the special case of the latter
needed here from the KLS bound.

\subsection{An outline of the proof}
The local inequalities of Jaswal~\cite{Jas} and Li~\cite{Li} imply
that a packing of density close to that of $\Lambda$ resembles a
copy of $\Lambda$ near a typical center. The difficulty is to
relate the copies seen at distant centers. Divide a box of side $n$
in half, fill each half with an arbitrary translate and rotation of
$\Lambda$, and delete the points within distance two of the dividing
hyperplane. Only $O(n^3)$ points are lost. The density tends to that
of $\Lambda$ regardless of the relative positions and orientations
of the two lattices.

We instead estimate the probability of order relative to a
\emph{single} lattice throughout a large torus. Put $t=\log z$,
$T_{a,n}=\R^4/(an\Lambda)$ and $N=n^4$. Let $\pi_{a,n}$ be the
hard-sphere measure on $T_{a,n}$ at activity $e^t$, using torus
distances. For the translate $\theta+a\Lambda$ consider the average
\[
 D_{a,n}(X,\theta)=\frac1N\sum_{v\in\Lambda/n\Lambda}
           \min\{1,16\operatorname{dist}(\theta+av,X)^2\}.
\]
We take the summand to be one if $X$ is empty. Denote by
$\mathcal A_{a,n}(b)$ the event that $D_{a,n}(X,0)\le b$.
Thus the translate in this event is fixed in advance.

\begin{theorem}[Order at a fixed dilation]\label{thm:finite}
There are constants $C_0,C_1>0$ with the following property.
Put $b(t)=C_0/t^2$. For each sufficiently large $t$ one can choose
$a=1+(1+o(1))/t$ so that for every integer $n\ge C_1t^2$,
\begin{equation}\label{eq:probmass}
   \pi_{a,n}\big(\mathcal A_{a,n}(b(t))\big)
                   \ge \exp\big(-C_1(1+t)n^3\big).
\end{equation}
\end{theorem}

What matters for the Gibbs property is that the negative logarithm
of the probability is $o(n^4)$ for each fixed $t$. A lower bound of
$\exp(-n^{7/2})$ would suffice. A bound of $\exp(-e^{-t}n^4)$
would leave a positive cost per unit volume. To see why, condition
on the event in Theorem~\ref{thm:finite} and consider a bounded local
function. If resampling in a fixed box changed its expectation by a
constant, the same would hold for order $n^4$ well-separated lattice
translates of the box. Under the original law the resamplings are
independent given the exterior of the boxes, so such a bias costs
an exponential factor in $n^4$. This gives the Gibbs property in
the limit.
We shall first obtain a cost $o(n^4)$ at a single dilation
and a slightly smaller tolerance. Tiling a large torus by
smaller parallelepipeds then gives the surface bound
\eqref{eq:probmass}.

\subsection{The comparison of partition functions}
Write $Z_{a,n}$ for the partition function on $T_{a,n}$ and $P(t)$ for
the limiting pressure in units of volume eight. Thus
$\log Z_{a,n}=(P(t)+o(1))a^4n^4$. We compare the full integral
$Z_{a,n}$ with its restriction to $\mathcal A_{a,n}(b(t))$.

A first approximation would put one point close to each site of
$a\Lambda$. For a fixed number of particles this approach goes back
to the free volume calculation of Salsburg and Wood~\cite{SW}.
It misses configurations with a small positive density of vacancies.
Even if the resulting error in the log partition function per unit
volume tends to zero as $t\to\infty$, it can persist at fixed $t$.

We integrate over the contents of a region surrounded by a sufficiently
regular part of the packing. The integral contributes an interaction
among the remaining points. We repeat this at successively larger
scales, using the two procedures of \cite{RD,H24}. The \emph{physical}
procedure allows the number of points in the region to change.
The \emph{auxiliary} procedure fixes the graph of neighbors and
integrates over the displacements of its vertices. For the treatment
of varying orientations, the introduction to \cite{H24} also credits
the unpublished draft \emph{Hard spheres with one attractive well}.

We first estimate the mass of configurations that are regular after
the last integration. To recover the order in the original packing,
we bound how many points the physical procedure replaces and how
far the auxiliary procedure moves the points it retains.

At stage $j$ write $H_j+f_j(s)$ for the log integral per vertex
of the regular packing at dilation $a=1+s/t$.
Here $H_j$ is the constant part of the log weight.
Choose $s_j$ near one to maximize
\[
          p^{(j)}(s)=\frac{H_j+f_j(s)}{(1+s/t)^4}.
\]
Write $p_j=p^{(j)}(s_j)$ and $a_j=1+s_j/t$. We show that
$p_j\le P(t)\le p_j+o_j(1)$ at fixed $t$ and that the maximizers
converge. The lower bound on the ordered integral holds at every
nearby dilation. We can therefore work throughout with the same
$a=\lim_j a_j$.

The choice of $s_j$ also enters the comparison in a single
region. In a regular packing, increasing the length of one bond
by $u/t$ contributes $a_j^3u/(6t)$ to the first variation of the
volume in our units. There are twelve unoriented bonds per vertex,
and each length changes at rate $2/t$ with respect to $s$.
By symmetry all bonds contribute equally. Since
$(p^{(j)})'(s_j)=0$, the coefficient of $u$ in the first
variation of the log integral is
\[
         \frac{f_j'(s_j)}{24}=\frac{p_j a_j^3}{6t}.
\]
This equals $p_j$ times the volume coefficient. We need the same
cancellation in regions with missing neighbors and at an interface
where the positions on one side have already been fixed.
An error proportional to the area of the interface would be too large.

To see the size of the error we can afford, consider a region of
radius $r$ surrounded by an annulus in which the contact graph is
that of $\Lambda$. We will replace its contents if a certain test
on the annulus succeeds. Write $Z_1$ for the integral over the old
contents with the probability of replacement included, and $Z_0$ for
the integral over the regular configurations we use to refill the
region. The main estimate, \eqref{eq:single}, is that
\[
                      Z_1\le e^{-cm}Z_0
\]
at the \emph{given} exterior. The scales in Section~\ref{sec:passes}
satisfy $\log r=o(m)$ and $m\le Cr^{1/200}$.
The first bound lets us sum over polynomially many choices of a
nearby region. The second shows why even an error of order $r$
in the logarithm would be too large.

How can one compare these two integrals without paying for the
boundary? Take a second sample, this time from a regular packing
on a torus. Exchange the insides of the two samples, interpolating
across the annulus. One of the resulting configurations is regular
with the original exterior. The other contains the old interior
in a regular torus, where we can use the volume estimate without
a boundary term. We have to control the change in the \emph{sum}
of the two entropies in making this exchange. The point of
Section~\ref{sec:exchange} is that it suffices to control a small
number of averages of the displacements in the annulus. We can
therefore include the required estimates on these averages in the
test for replacement and bound the cost of failing the test.

The geometry enters twice. We first cut the packing along regular
tetrahedra, using the decomposition of Li~\cite{Li}, a weighted
count and the cell calculation of \cite{H8}.
We then need a quantitative estimate on what it costs to move
points near such a cut. In dimension four a large displacement
gradient in a ball of radius $L$ yields a saving of order $L^4$.
This is the reason for the choice of the first scale in
Section~\ref{sec:passes}.

The replacement estimates depend on the interactions produced by
earlier replacements. At physical stage $j$ we start
with the interactions from stages $i<j$. We hold these fixed and
run the auxiliary procedure on the graph up to a level $h(j)$.
Each auxiliary replacement uses only the interactions already
available at its scale. The resulting regular integral determines
the dilation $a_j$ and the pressure $p_j$ used in the comparison
at stage $j$. Only then do we form the next physical interaction.

Section~\ref{sec:closing} gives the two inductions and proves the
upper bound on the pressure. The order of the limits matters.
At fixed $t$ and $j$ the boundary cost disappears on division by
the volume and passage to the infinite-volume limit. The remaining
error per unit volume tends to zero as $j\to\infty$ with $t$ still
fixed. In Section~\ref{sec:finish} we use the same order of limits
for the restricted integral at the single dilation $\lim_j a_j$.

\clearpage
\begingroup
\pdfbookmark[1]{Contents}{contents}
\makeatletter
\renewcommand*\l@section[2]{\vskip.08em\@dottedtocline{1}{0em}{1.90em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup

\subsection*{Guide to the proof}
Section~\ref{sec:dlr} deduces crystallization from the finite-volume
bound in Theorem~\ref{thm:finite}. Three comparisons give that bound.

\paragraph{Volume.}
Proposition~\ref{prop:bulk} retains the volume of the regular cells
when the packing is cut along an interface. Lemma~\ref{lem:volume}
isolates the linear term in the bond lengths. Its coefficient cancels
the corresponding term in the free energy by \eqref{eq:cal}.

\paragraph{One replacement.}
The displacement bounds of Proposition~\ref{prop:reg} allow us to
exchange the interiors of two samples. Proposition~\ref{prop:swap} thus reduces the
comparison at a prescribed exterior to one on a torus. Proposition~\ref{prop:variational} bounds
the resulting free energy. Section~\ref{sec:cost} sums over the defects,
and Proposition~\ref{prop:upper} gives the bound \eqref{eq:single}
uniformly in the exterior and the scale.

\paragraph{Successive replacements.}
Lemma~\ref{lem:oldpositions} gives the conditional law before one
replacement pass. Lemmas~\ref{lem:joint} and~\ref{lem:weighted}
control observations made at different stages, and
Lemma~\ref{lem:exterior} identifies the exterior measure common to both integrals.
Section~\ref{sec:finish} uses \eqref{eq:undo} to recover the original
packing and bound the change in $D_{a,n}$.

\bigskip
\begingroup
\small
\noindent\textit{Declaration of AI use.} We used ChatGPT to develop
the argument, write and revise the manuscript, and generate code
for the computational checks.
\par\smallskip
\noindent\textit{Sources.} We adapt the two integrations of
\cite{RD,H24}, the cell and orientation arguments of
\cite{H2,H8} and the geometric estimates of \cite{Jas,Li}.
The six drafts are available under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\par\endgroup
\clearpage

\section{From order on a torus to Gibbs measures}\label{sec:dlr}

We first deduce Theorem~\ref{thm:target} from Theorem~\ref{thm:finite}.
Throughout the paper $|U|$ denotes Lebesgue volume and $V(U)=|U|/8$.
With free boundary conditions the partition function is
\[
 Z_U(t)=\sum_{m\ge0}\frac{e^{tm}}{m!}
       \int_{U^m}\prod_{i<k}\mathbf1_{\{|x_i-x_k|\ge2\}}\,
                    dx_1\cdots dx_m .
\]
For an exterior configuration impose also the exclusions from its
points. On a torus use the periodic distance. Dividing by the
corresponding partition function gives the finite-volume law.
Let $P(t)$ be the limit of $\log Z_U(t)/V(U)$ along expanding cubes.
Thus ordinary pressure per unit Lebesgue volume is $P(t)/8$.
The limit exists for free, periodic or arbitrary admissible exterior
conditions and for expanding parallelepipeds of bounded shape. Indeed
subdivide into fixed cubes, dropping all inter-cube exclusions for an
upper bound and leaving a strip of width two at each face for a lower
bound. The difference in the log bounds costs at most $e^t$ times the
ordinary volume of strips and remainder, by the ideal gas bound.
First exhaust space, then increase the small cube side.

We use the basis $\sqrt2(e_1-e_2,e_2-e_3,e_3-e_4,e_3+e_4)$ of
$\Lambda$, with the vectors understood as columns. A law on a torus
will also denote the law of its periodic extension. Write $\Gamma_Q$
for resampling the points in a cube $Q$ conditionally on the exterior.

The implication from a negligible entropy cost to the Gibbs property
is closely related to the variational principle for point processes
\cite{Der}. Here the translate is prescribed. The following local
argument preserves that choice.

\begin{proof}[Proof of Theorem~\ref{thm:target}]
Fix $t$ and use the same $a$ from Theorem~\ref{thm:finite}
for every $n$. Write $\pi=\pi_{a,n}$ and
$A=\mathcal A_{a,n}(b(t))$. The conditioned law
$\gamma_n=\pi(\cdot\mid A)$ is invariant under $a\Lambda$.
Pass to a subsequence converging weakly in the vague topology
to a law $\nu_z$ on packings. Indeed separation gives a
deterministic bound on the number of centers on each compact
set. A diagonal argument gives vague precompactness and the
separation condition is closed. The translations by $a\Lambda$
are continuous, so $\nu_z$ inherits this invariance.

Fix a cube $Q$ with boundary almost surely empty under $\nu_z$ and
a continuous local function $f$ with $|f|\le1$. Put $g=f-\Gamma_Q f$.
Choose a fixed box containing the support of $f$ and the
distance-two neighborhood of $Q$. By greedy selection it has
$m\ge c_{Q,f}n^4$ disjoint translates by $a\Lambda$ on the
torus. Given the configuration outside the corresponding copies
of $Q$, the translates $g_1,\ldots,g_m$ of $g$ are independent
under $\pi$, have conditional mean zero and lie in $[-2,2]$.
The conditional form of Hoeffding's estimate~\cite{Hoeffding} gives,
for any real $s$,
\[
 \exp\big(sm\gamma_n(g)\big)
 \le \gamma_n\left(\exp\left(s\sum_i g_i\right)\right)
 \le \frac{\cosh(2s)^m}{\pi(A)}
 \le \frac{e^{2ms^2}}{\pi(A)} .
\]
Here the first inequality uses invariance and Jensen's inequality,
and the second follows by dropping $\mathbf 1_A$ in the numerator
and bounding the exponential by its chord on $[-2,2]$ in each
conditional integral. Taking $s=\gamma_n(g)/4$ gives
$|\gamma_n(g)|^2\le 8\log(1/\pi(A))/m=O_{Q,f}((1+t)/n)$
by \eqref{eq:probmass}.

For large $n$ resampling on this
fixed window agrees, on the support of $f$, with Euclidean resampling
in the periodic extension. At configurations avoiding $\partial Q$ the
resampling integral is continuous by dominated convergence. Indeed only
finitely many exterior points matter, the spheres of contact for a new
point are Lebesgue null, and the empty configuration contributes one to
the denominator. Thus $\Gamma_Q f$ is bounded and continuous
$\nu_z$-almost everywhere. Weak convergence gives
$\nu_z\Gamma_Q=\nu_z$.

The continuous local functions determine the law, for
instance by the Laplace functionals of continuous tests of
compact support. Choose an increasing exhaustion by cubes
with almost surely empty boundaries. Such cubes exist by
Fubini and local finiteness. For a bounded Borel set $U$
inside any one such cube $Q$, consistency gives
$\Gamma_Q\Gamma_U=\Gamma_Q$ by factoring the finite
configuration density over $U$ and $Q\setminus U$ and
integrating in that order. Consequently
$\nu_z\Gamma_U=\nu_z\Gamma_Q\Gamma_U=\nu_z$. The kernel
leaves the exterior of $U$ fixed, so the equality tested
also with any bounded exterior multiplier is the required
conditional law.

By lattice invariance,
\[
 \gamma_n\big(\min\{1,16\operatorname{dist}(0,X)^2\}\big)
  =\gamma_n(D_{a,n}(X,0))\le b(t).
\]
The function $f_0$ on the left is bounded, local and continuous.
Thus $\nu_z(f_0)\le b(t)$.

We can choose $\nu_z$ ergodic under $a\Lambda$ with this
same bound. Indeed the set of all $a\Lambda$-invariant Gibbs
measures at this activity is compact and convex. To see
closedness take a weak limit and choose the exhausting cubes
with null boundaries for the limit. The same continuity and
consistency argument gives the Gibbs property. Minimize the
integral of $f_0$ over this set. On the compact face of
minimizers successively minimize the integrals of a countable
determining family of continuous functions, taking the new
face at each step. Such a family exists by compact metrizability
of the space of packings. The nested faces intersect in one
measure, extreme among the invariant Gibbs measures. Use
$\nu_z$ for this choice.

If an invariant event had probability strictly between zero
and one, conditioning on it and its complement would give two
distinct invariant Gibbs measures. Indeed, for any bounded
$U$ approximate the event indicator in $L^1(\nu_z)$ by local functions
and translate each function by a lattice vector so that its
support misses $U$. The error is unchanged. The indicator
therefore has an exterior version and can multiply the
resampling identity for $U$. This contradicts extremality.

The same bound on $f_0$ at each lattice translate gives
\[
 \nu_z\{X\cap B(v,\varepsilon)=\varnothing\}
 \le \frac{b(t)}{\min\{1,16\varepsilon^2\}}
 \qquad(\varepsilon>0),
\]
where the balls are open and $v\in a\Lambda$.
Take $a(z)=a$ at $t=\log z$.

To remove the truncation, set $D=\operatorname{dist}(0,X)$,
with value $+\infty$ for an empty packing. For $R$ larger than
a fixed $R_0$ place at least $c R^4$ balls of radius $1/4$
in $B(0,R)$ with centers in $4\Z^4$ at distance at least
three from its boundary. Leaving each empty or putting a single
center in it gives admissible fillings for every exterior. Thus
\[
  \nu_z(D\ge R)\le (1+z|B(0,1/4)|)^{-c R^4}
                      \le e^{-c't R^4}.
\]
The truncated estimate bounds $\mathbb E\min(D^2,R_0^2)$ by
$C b(t)$, and integrating this tail against $2R\,dR$ adds
$O(e^{-c''t})$.

For the reverse bound let $R=1/t$, $r=R/2$ and
$p=\nu_z(D<r)$. With probability at least $1-24(1-p)$
there is a center within $r$ of each of the $24$ nearest
sites $ab$ to the origin, $b=\sqrt2(\pm e_i\pm e_j)$,
$i<j$. This event is determined outside $B(0,R)$, since
$2a-r>2+R$ for large $t$. On this event there can be no
other center $y$ with $2-r\le |y|\le 2+R$. Indeed one can
choose $b$ with $b\cdot y\ge\sqrt2|y|$, since the sum of
the two largest absolute coordinates dominates the norm in
four dimensions. Then
\[
 |y-ab|^2\le |y|^2+4a^2-2\sqrt2 a|y|
          \le 8-4\sqrt2+o(1)<(2-r)^2,
\]
contradicting separation from the center near $ab$.

On the same event, if an exterior center is closer than $2-r$
to the origin, $B(0,r)$ is inaccessible. Otherwise all of $B(0,R)$
is available and can contain at most one point. In either case
the conditional probability of $D<r$ is at most
$z|B(0,r)|/(1+z|B(0,R)|)\le 1/16$. Hence
$p\le 24(1-p)+1/16$ and
$\mathbb E D^2\ge r^2(1-p)\ge 3/(320t^2)$.
Lattice invariance now gives \eqref{eq:site}.

It remains to show that the intensity has no further periods.
This will also identify all the periods of $\nu_z$, since each
period of the law is a period of its intensity. Fix $z$ large
enough that $b(t)<1/2$ and $a\sqrt2<3/2$. A ball of radius
$1/4$ contains at most one center, so its expected count is its
probability of being occupied. At the origin this exceeds $1/2$.

Suppose this occupancy probability, as a function of the center of
the ball, has a period $u\notin a\Lambda$.
Subtracting a nearest lattice vector gives a period $w$ with
$0<|w|\le a\sqrt2$, since $D_4$ has covering radius one.
Indeed, round each coordinate to the nearest integer. The sum of
squared errors is at most $4m^2\le1$, where $m$ is the largest
absolute error. If the sum of the integers is odd, change the
rounding at a coordinate of error $m$. The new squared distance
is at most $4m^2+1-2m\le1$. The point $e_1$ has distance one
from $D_4$.

Take the first positive multiple $kw$ of length at least $1/2$.
Then $1/2\le |kw|<3/2$. The balls $B(0,1/4)$ and $B(kw,1/4)$
are disjoint and their union has diameter less than two. They
contain at most one center in total, yet by periodicity each has
expected count greater than $1/2$.

Translations in different classes modulo $a\Lambda$ give
different laws by the period assertion. All are ergodic under
$a\Lambda$.
For any two ergodic invariant laws $\mu,\mu'$ for the same
group, $d\mu/d(\mu+\mu')$ is invariant modulo null sets under
each group element. It is therefore constant almost surely
for each law. Different constants imply singularity and a
common constant implies equality. This proves the assertion
about translates.
\end{proof}

We record the elementary finite volume observation used at
the end of the proof.

\begin{lemma}[A surface bound by tiling]\label{lem:surface}
Fix $1\le a\le2$, $t\ge1$ and $0<d<1/4$. Suppose
\[
     \lim_{n\to\infty}\frac1{n^4}
       \log\frac1{\pi_{a,n}(\mathcal A_{a,n}(d))}=0 .
\]
Then $\pi_{a,n}(\mathcal A_{a,n}(4d))\ge e^{-C(1+t)n^3}$
for all $n\ge C/d$, with an absolute constant.
\end{lemma}
\begin{proof}
Fix $n$ and tile $T_{a,kn}$ by $m=k^4$ translates by
$an\Lambda$ of a half-open fundamental parallelepiped $F$
of $an\Lambda$ in the chosen basis.
Let $U$ be the part of $F$ at distance greater than two
from its boundary. Restrict a packing to each copy of $U$
and periodize it with periods $an\Lambda$. This gives
$m$ packings on $T_{a,n}$, since the strips separate the
copies. Each cell contains $n^4$ lattice sites of $a\Lambda$.
Only the $O(n^3)$ sites within three of a cell boundary can
have increased loss. Thus on $\mathcal A_{a,kn}(d)$ the mean
of the $m$ new losses is at most $d+C/n\le2d$. At least half
the cells have loss at most $4d$.

Put $p=\pi_{a,n}(\mathcal A_{a,n}(4d))$. The unnormalized
integral on $U$ for a cell satisfying this test is at most
$p Z_{a,n}$ by taking the strip empty. The unrestricted one
is $Z_U$. Cover the strip by at most $Cn^3$ cubes of side
$1/2$ and partition it into their disjoint parts. Dropping
interactions between parts and with $U$ bounds its factor by
$S=(1+e^t/16)^{Cn^3}$, since each part holds at most one
center. In particular $Z_{a,n}\le S Z_U$. On the large
torus $Z_{a,kn}\ge Z_U^m$ by leaving all strips empty.
For the event integral sum over the at most $2^m$ choices
of good cells and drop all cross interactions. The factorials
separate by the multinomial formula. Hence
\[
      \pi_{a,kn}(\mathcal A_{a,kn}(d))
                 \le 2^m S^{2m} p^{m/2}.
\]
Take $m$-th roots and let $k\to\infty$ at fixed $n$.
The left side tends to one by hypothesis. This gives
$p\ge 1/(4S^4)$, as claimed.
\end{proof}

\subsection{Orientational order}
Following \cite{H2}, we compare the sixth moments of bond
projections in two directions. For the roots of $D_4$ these moments
differ, so the sixth moment detects orientational order.

\begin{proof}[Proof of Corollary~\ref{cor:rotations}]
Let $\bar\nu_z$ be the law obtained by translating a sample from
$\nu_z$ by a point chosen uniformly in a fundamental domain of
$a(z)\Lambda$. This is a translation-invariant Gibbs measure. It is ergodic
under the full translation group. In fact, for an event $A$
invariant modulo $\bar\nu_z$-null sets under translations put
$f(x)=\nu_z\{X:X+x\in A\}$. For almost every $x$ the event in
braces is invariant modulo $\nu_z$-null sets under the countable
group $a\Lambda$. Hence $f(x)\in\{0,1\}$ almost everywhere.
For every $y$, $f(x+y)=f(x)$ for almost every $x$. Integrating
$|f(x+y)-f(x)|$ in both variables on the period torus shows
that $f$ is constant almost everywhere, and hence
$\bar\nu_z(A)$ is zero or one.

As $z\to\infty$ the law $\nu_z$ converges locally to the point
mass at $\Lambda$. Indeed, for each $v\in\Lambda$ we have
$a(z)v\to v$ and $\operatorname{dist}(a(z)v,X)\to0$ in probability
by Theorem~\ref{thm:target}. Hence every subsequential limit contains
all of $\Lambda$ almost surely. The covering radius $\sqrt2<2$
excludes any further point. It follows that $\bar\nu_z$ converges
to the law of a uniformly translated copy of $\Lambda$.

Take $\eta$ nonnegative, radial and continuous with compact support
and integral one. Fix a smooth function $0\le\chi\le1$ supported
in $(1,5/2)$ and equal to one near two. For $v$ a unit vector put
\[
 B_v(X)=\sum_{x\in X}\eta(x)\sum_{y\in X\setminus\{x\}}\chi(|y-x|)
                   \left(v\cdot\frac{y-x}{|y-x|}\right)^6 .
\]
This is a bounded continuous local function. For $p=e_1$ and
$q=(e_1+e_2)/\sqrt2$, the sums over the 24 neighbors in $\Lambda$
are respectively $12/8=3/2$ and $2+16/64=9/4$. Hence
\[
             \bar\nu_z(B_q-B_p)\longrightarrow
             \frac18\left(\frac94-\frac32\right)=\frac3{32}.
\]
Here the factor $1/8$ is the intensity of the translated lattice.
Since $\eta$ is radial, rotating $\bar\nu_z$ along a continuous path
from the identity to a rotation taking $p$ to $q$ gives an interval
of values of the expectation of $B_q$. Every rotated law
is again ergodic under translations. Distinct values therefore
give mutually singular laws by the preceding argument.
\end{proof}

The same observable detects a singularity in the pressure as a
function of an external field $h$. We give a finite packing the
additional weight
\[
  \exp\left(h\sum_{\{x,y\}\subset X}j(y-x)\right),\qquad
 j(b)=\chi(|b|)
    \left[\left(p\cdot\frac b{|b|}\right)^6
          -\left(q\cdot\frac b{|b|}\right)^6\right].
\]
In this formula $p,q$ and $\chi$ are as above.
The pressure $P_{\rm or}(t,h)$ in site units exists by the
tiling argument above. Boundary pairs
cost at most $C|h|$ times surface area by separation, and
a strip can be priced at activity $e^{t+C|h|}$. The pressure
is convex in $h$ and even by reflection interchanging $p,q$.
In fact, for any $t$,
\[
 \partial_h^+P_{\rm or}(t,0)
     =\max_{\nu\ {\rm stationary\ Gibbs\ at}\ e^t}
                   4\nu(B_p-B_q).
\]
For the lower bound fix such a law and condition on the exterior
of a cube of side $m$. Uniformly in the exterior the log partition
function at field $h$ differs from the free one by $O_{t,h}(m^3)$,
by leaving a strip empty for the lower bound and dropping the
exterior exclusions for the upper bound. Include the field on
all pairs meeting the cube. Apply Jensen's inequality to the
partition function ratio at fields $h>0$ and zero, average over
the exterior, and divide by $hm^4/8$. The pair sum per site has
limiting expectation $4\nu(B_p-B_q)$ by stationarity, with
factor $8/2$ and a boundary error of order the area.
For the reverse inequality choose $h_l\downarrow0$ and
periodic cubes growing so both pressure errors at $0,h_l$
are below $h_l^2$. Convexity bounds the quotient by the
finite-volume derivative at $h_l$ plus $2h_l$. This derivative
is the expectation of $4(B_p-B_q)$ in the stationary lifted
law. A limit along a subsequence is stationary and satisfies
the zero-field Gibbs equations by the resampling argument in
this section. Indeed the resampling densities in a fixed cube change
by a factor $1+O(h_l)$ uniformly by bounded occupancy. This proves
the formula. Under uniqueness the derivative is zero by reflection.
For large $t$ the reflected measure from Corollary~\ref{cor:rotations}
gives
\[
 \partial_h^+P_{\rm or}(t,0)=-\partial_h^-P_{\rm or}(t,0)
                       \ge 3/8-o(1).
\]
Corollary~\ref{cor:stationary} gives the matching upper bound
and an error of order $1/t$. The field $h$ couples to the
orientations of nearby pairs. The argument leaves open
whether the pressure is differentiable in $z$.

\subsection{Bragg peaks}
The period assertion has a consequence for an individual
packing. Set $\Gamma=a(z)\Lambda$, $V=8a(z)^4$ and let
$\Gamma^*=\{k:k\cdot v\in\Z\text{ for all }v\in\Gamma\}$.
For $Q_n=[-n,n]^4$ put
\[
        A_n(k,X)=\frac{1}{|Q_n|}
             \sum_{x\in X\cap Q_n} e^{-2\pi i k\cdot x}.
\]

\begin{corollary}\label{cor:peaks}
For $\nu_z$-almost every packing, simultaneously for
$k\in\Gamma^*$, the limit of $A_n(k,X)$ is a constant
$A(k)$ independent of the packing. With $t=\log z$,
\begin{equation}\label{eq:peaks}
  1-C(1+|k|^2)t^{-2}\le V\,\operatorname{Re} A(k)
                   \le V|A(k)|\le1+Ct^{-2}.
\end{equation}
Under $\bar\nu_z$ the limiting amplitudes have the same
moduli. In particular the diffraction measure of $\bar\nu_z$
has an atom of mass at least $1/(4V^2)$ at every
$k\in\Gamma^*$ with $|k|\le ct$, for some fixed $c>0$
and all sufficiently large $t$.
\end{corollary}
\begin{proof}
Take a Voronoi cell $F$ of $\Gamma$ at zero, assigning
ties by a translation invariant ordering of the lattice.
It has volume $V$ and lies in the ball of radius
$a\sqrt2<3/2$. Put
\[
       f_k(X)=\sum_{x\in X\cap F}e^{-2\pi i k\cdot x}.
\]
This function is bounded uniformly by separation. For
$D_n=Q_n\cap\Gamma$ and $k\in\Gamma^*$,
\[
       A_n(k,X)=\frac1{|Q_n|}\sum_{v\in D_n}f_k(X-v)
                                             +O(n^{-1}).
\]
Indeed the character is unchanged on shifting by $v$, and
only cells within a bounded distance of the boundary matter
in the error. Also $\#D_n/|Q_n|\to 1/V$.

For clarity, the pointwise ergodic argument here needs only
cubes. The lattice averages of a bounded function converge
to its integral for constants and for differences
$g(X)-g(X-v)$ with $g$ bounded, by cancellation at the
boundary. Their linear span is dense in $L^2(\nu_z)$,
since a function orthogonal to it is invariant and has
mean zero. For a remainder $h$, the probability that some
average of $|h|$ exceeds $\lambda$ is at most
$C\nu_z(|h|)/\lambda$. Indeed, first restrict to $n\le m$
and count the offending translates with centers in $D_N$.
Choose disjoint witnessing cubes in decreasing order of
radius. Their triples cover the offending centers, and
$\#D_{3n}\le C\#D_n$. Thus the count is at most
$C\lambda^{-1}\sum_{v\in D_{N+m}}|h(X-v)|$. Integrate,
divide by $\#D_N$ and let $N$, then $m$, tend to infinity.
Approximation now gives almost sure convergence for $f_k$,
simultaneously on the countable dual lattice. In particular
$V A(k)=\nu_z(f_k)$.

Write $D=\operatorname{dist}(0,X)$. On $D<1/4$ the nearest
point is in $F$ and is its only point by separation. Hence
$\operatorname{Re} f_k\ge1-2\pi^2|k|^2D^2$ there.
The complementary probability is $O(t^{-2})$ by
\eqref{eq:site}. This proves \eqref{eq:peaks}.
Translation by $y$ multiplies the limit by
$e^{-2\pi i k\cdot y}$, again by the boundary estimate.

We recall the diffraction identity of
Lenz~\cite[Theorem 5(a)]{Lenz} in this setting to specify
the normalization. With expectation taken under $\bar\nu_z$,
define the autocorrelation by
\[
  \gamma(f)=\mathbb E\sum_{x\in X\cap[0,1)^4}\sum_{y\in X} f(x-y).
\]
Separation gives a translation bounded measure. By stationarity
the expected pair measure in $(x,x-y)$ is $dx\,d\gamma(x-y)$.
Thus for a Schwartz function $\varphi$, writing
$F(u)=\sum_x\varphi(u-x)$ and
$\widetilde\varphi(u)=\overline{\varphi(-u)}$, we have
\[
 \mathbb E F(u)\overline{F(v)}
     =(\gamma*\varphi*\widetilde\varphi)(u-v).
\]
In particular the Fourier transform $\widehat\gamma$
is positive on squared moduli of Schwartz functions and so
is a positive measure. Indeed for nonnegative smooth $g$
of compact support, multiply $\sqrt{g+\epsilon}$ by a
smooth compactly supported cutoff equal to one on the
support of $g$ and let $\epsilon$ tend to zero in the
square. This measure is called the diffraction measure.

Choose $\varphi$ smooth of compact support with
$\widehat\varphi(k)=1$. In $A_n$ replacing the counting
measure by $F(u)\,du$ changes the result by $O_\varphi(n^{-1})$
by separation at the boundary. Thus for
$W_n=|Q_n|^{-1}\widehat{\mathbf1_{Q_n}}$ the second moment
formula gives
\[
  |A(k)|^2
   =\lim_n \mathbb E |A_n(k,X)|^2
   =\lim_n \int |W_n(k-\xi)|^2 |\widehat\varphi(\xi)|^2
                         \,d\widehat\gamma(\xi)
   =\widehat\gamma(\{k\}).
\]
Indeed $|W_n|\le1$ and $W_n$ tends to zero off the origin.
The dominating measure has finite mass $\mathbb E|F(0)|^2$.
Choose $c$ small in \eqref{eq:peaks}.
\end{proof}

\subsection{Uniqueness at small activity}
At every finite activity one obtains a Gibbs measure by the same
compactness and resampling argument without conditioning.
For small activity we use the continuum Dobrushin argument of
Houdebert and Zass~\cite{HZ}. Split space into half-open cubes
of side $h<1$ so each contains at
most one center. The conditional nonempty probability is at most
$zh^4$. Two one-cube kernels share the empty atom of mass at least
$1-zh^4$ and their total variation distance in probability convention
is at most $zh^4$. Only cubes at distance at most two can matter,
whose total volume is at most $|B_{2+4h}|$. Hence $z|B_2|<1$
suffices by the Dobrushin criterion, taking $h$ small. Equivalently
one can couple random single-cube updates in a finite volume with
two exteriors. Start the two chains at the respective finite-volume Gibbs
laws. Use the same uniformly sampled cube at each update.
Use identical samples when its neighbor lists agree and a
common uniform variable for the nonempty decision otherwise.
The marginals are unchanged. If $d_i(k)$ is the disagreement
probability at cube $i$ after $k$ updates in a region of $m$
cubes, the union bound gives
\[
 d_i(k+1)\le(1-1/m)d_i(k)+m^{-1}\sum_{j\sim i}zh^4d_j(k),
\]
with exterior entries one. Take limsups in $k$, move the
diagonal term to the left and iterate to the graph distance
from the boundary. The result at fixed $i$ is bounded by the
corresponding power of $z|B_{2+4h}|<1$. Summing over a fixed
finite set and enlarging the volume proves uniqueness by conditioning on the exterior, without any continuity requirement on the coupling.
\section{Volume at a prescribed boundary}\label{sec:geom}

Consider a finite region of a packing with a layer of points close
to $\Lambda$ along its boundary. We shall need to measure the volume
occupied by this region even if the packing on the other side of the
boundary is changed. We do this by assigning the volume of each regular
cell to its vertices and keeping a positive part of the local packing
deficit near each irregular point. The resulting inequality is
\eqref{eq:mean} below.

The reduction to a weighted sum over the neighbors of each sphere
has a three-dimensional antecedent in Marchal's work on the
Kepler conjecture~\cite{Marchal}. For its use in dimension four see
\cite{Li} and the account in \cite[Section 1.4]{Jas}. Jaswal credits
Washburn~\cite{Wash} with the initial choice of a larger weight and
the organization of the count. We give two choices of the
local inequalities. Either pair suffices for all subsequent
arguments. The numerical weights in a pair must be used
together.

Let $X$ be a packing and write
\[
       S=\{\sqrt2(\pm e_i\pm e_j):1\le i<j\le4\}
\]
for the $24$ shortest nonzero vectors of $\Lambda$.
Put $a_*=\sqrt2$, $b_*=2a_*$. In the first choice take
\[
 A_4=\frac{1179}{100},\qquad \kappa=\frac{A_4-8}{24}
      =\frac{379}{2400}.
\]
For $u\ge0$ let $G=(1-u/0.64)_+^2$ and put
\[
 w(2+u)=\big[G(1-0.53u-0.157u^2)
             -u\big(0.0054+0.013G^3+0.13(u-0.34)^2\big)\big]_+ .
\]
This is the weight $K_1$ of \cite[(1.1)]{Jas}. It is Lipschitz,
equals one at two and vanishes from $s_*\in(2.572729,2.572730)$
onwards by \cite[Lemma 2.1]{Jas}. The second choice,
from \cite{Li}, is
\[
   A_4=12,\qquad \kappa=\frac16,\qquad
   w(d)=\left(\frac{(b_*-d)_+}{b_*-2}\right)^3\quad (d\ge2).
\]
In both cases $A_4-24\kappa=8$, and we put
\[
 d_x=24-\sum_{y\in X\setminus\{x\}} w(|x-y|).
\]
We need a bound on this count and a volume inequality
for a single cell. For the first choice these are
\cite[Theorems 1.4 and 2.4]{Jas}, with quantitative
stability given by \cite[Corollary 7.1]{Jas}. For the
second they are \cite[Propositions 2.1 and 5.1]{Li}.
Both proofs are computer-assisted. For the finite checks
see \cite[Section 8]{Jas}, the programs and data in
\cite{JasData}, and \cite[Sections 10--12]{Li} for the
second choice. Appendix~\ref{app:scalar} gives another
verification of the integral bound in \cite[(2.5)]{Jas}.
We give the partition argument of
\cite[Proposition 3.1]{Li} below, since we need the
volume inequality on just one side of a cut.

\subsection{The neighbors of a point with small deficit}
Write $h_x$ for the sum of the 24 shortest radial excesses over 2,
used only when at least 24 neighbors exist.
\begin{lemma}[Stability of the contact star]\label{lem:star}
We have $d_x\ge0$. There exist $c,h_0,C>0$ such that $d_x<c$
implies that $x$ has exactly
24 neighbors in $B_{2+h_0}(x)$, and
\[
 h_x+\min_{Q,\pi}\max_{b\in S}|y_{\pi(b)}-x-Qb|\le C d_x,
\]
where the minimum runs over orthogonal matrices and labelings of these
neighbors. For any fixed $R>40$ separated from lattice shell radii, call $x$
full when there is a matching of $\Lambda\cap B_R(0)$ onto
$X\cap B_R(x)$ moving each site by at most $\delta$ after an isometry
taking 0 to $x$. Otherwise call $x$ deficient. For small $\delta>0$,
\[
 \mathbf1_{\{x\ {\rm deficient}\}}\delta
       \le C_R\sum_{y\in X\cap B_{C_R}(x)}d_y .
\]
For some fixed $h>0$, every star satisfies
$\sum_{y:\,2\le|x-y|\le 2+h}(|x-y|-2)\le C d_x$.
\end{lemma}

\begin{proof}
Nonnegativity follows from the respective count inequalities.
For the first choice the local assertion of \cite[Corollary 7.1]{Jas}
gives, for small $d_x$, exactly 24 neighbors within distance
$s_*$ and
\[
        \sum_{b\in S}|y_b-x-Qb|^2\le 16d_x^2 .
\]
Indeed a rotation by $\pi/4$ in each of the coordinate planes
$12$ and $34$ carries the unit vectors and half-sign vectors
used there to $S/2$. This gives the asserted bound on the
fit and $h_x\le4\sqrt{24}\,d_x$.

We give a common argument for the fit, including a way
to deduce the count for the first weight from just the
inequality in \cite[Proposition 2.1]{Li}. Denote the
two weights by $w_J,w_L$ in the order above. For
$0\le u\le0.64$ put
\[
 a_0=25/16,\quad d_0=(1+\sqrt2)/2,\quad q=1-a_0u,\quad
 c_0=a_0-d_0>0 .
\]
Since $3d_0-2a_0<1/2$,
\[
 w_L(2+u)=(q+c_0u)^3
  =q^2(1-(3d_0-2a_0)u)+3q c_0^2u^2+c_0^3u^3 .
\]
Here $q^2=G$. Comparing with the formula for $w_J$ gives
\[
 w_L(2+u)\ \ge\ w_J(2+u)+
               (u/200)\,{\bf1}_{\{w_J(2+u)>0\}}
                       \qquad(u\ge0).
\]
Indeed the subtraction in $w_J$ includes $0.0054u$,
and the comparison is automatic where $w_J$ vanishes.
In particular the sum of all excesses on its positive
support is at most $200d_x$ for the first weight. On
that support $1-w_J(2+u)\le5u$ by $1-G\le2a_0u$ and
the displayed formula for $w_J$. Thus if $d_x<10^{-3}$,
the number of these neighbors lies between $24-d_x$
and $24-d_x+1000d_x<25$, so equals 24. This alternative
to the first count uses no equality assertion for the
second count. The cell inequality is still taken with
the constants of the chosen weight.

Put $x=0$. In either case, as $d_x\to0$, there are
24 points converging, up to isometry, to $S$. For the first
weight this follows from the preceding excess bound and
uniqueness of the kissing configuration
\cite[Theorem 5.3]{dLL}. For the second take subsequential
limits in the closed ball of radius $b_*$, using separation
and vanishing of the weight at the boundary. The equality
case of \cite[Proposition 2.1]{Li} identifies the positive
support in the limit. There can be additional points at
radius $b_*$ in the limit. Let $y_b=b+v_b$ be the 24 closest points in least-squares
axes, with an optimal matching, and put
$\eta^2=\sum_b|v_b|^2$. We claim that $\eta\le C h_x$.

We use the infinitesimal rigidity of this spherical code
\cite[Proposition 3.3]{CJKT}. Write $Tv$ for the vector with radial entries
$R_b=b\cdot v_b/2$ and edge entries
$E_{bc}=(b-c)\cdot(v_b-v_c)/2$ on the unordered pairs at
distance two. We verify that $\ker T$ consists of rotations.
Take a field $u\in\ker T$.

Suppress the common scale $\sqrt2$ and write $u_{ij}(s,t)$
for the velocity at $s e_i+t e_j$, $s,t\in\{-1,1\}$. Set
$A_{ij}(s,t)=s(u_{ij})_i=-t(u_{ij})_j$. For distinct
$i,j,k$ and either sign $r$ the edge equations read
\[
 A_{ij}(s,t)+A_{ik}(s,r)+r(u_{ij}(s,t))_k+
                                   t(u_{ik}(s,r))_j=0 .
\]
Average in $t,r$. For fixed $i,s$ the three averages
$\mathbb E_t A_{ij}(s,t)$ sum to zero in pairs, so all
vanish. Interchanging $i,j$ gives the other zero average.
Thus $A_{ij}(s,t)=a_{ij}st$ with $a_{ij}=-a_{ji}$.
Subtract the corresponding rotation. The remaining equation
implies $(u_{ij})_k$ is odd in $t$, and by interchange
also in $s$. Write it as $c_{ijk}st$. The tensor is
symmetric in the first two indices and antisymmetric in
the last two, hence zero by cycling three times. This proves the kernel assertion.

Optimality of the fit gives $v\perp\ker T$ by differentiation
along rotations, so $\eta\le C\|Tv\|_2$. For
$\Delta_b=|b+v_b|-2$ we have
\[
 -|v_b|^2/4\le R_b=\Delta_b+(\Delta_b^2-|v_b|^2)/4\le\Delta_b,
 \qquad E_{bc}\ge -|v_b-v_c|^2/4 .
\]
Each root has eight neighbors with sum $4b$, whence
$\sum E_{bc}=4\sum R_b$. Since
$\sum_{\{b,c\}}|v_b-v_c|^2\le16\eta^2$, summing the entries
and adding twice their negative parts gives
\[
             \|Tv\|_1\le 5h_x+9\eta^2 .
\]
Absorb the quadratic term for small $\eta$. This proves the claim.

For any other point $y$ in the ball choose a root $b$
with $b\cdot y\ge\sqrt2|y|$. Indeed the sum of the two
largest absolute coordinates is at least $|y|$. Since
$|y-b|\ge2-\eta$, squaring gives $|y|\ge b_*-C\eta$.
There are boundedly many such points, with total weight
$O(\eta^3)$ for the second choice and zero for the first. The strictly negative right derivative
of $w$ at two now gives
\[
          d_x\ge c_1 h_x-C\eta^3\ge (c_1/2)h_x
\]
for small $d_x$. Hence the required linear estimate also
holds for the cubic weight. For either choice fix $h_0>0$
small and then decrease $c$ so the inner shell consists
of just the 24 matched sites. For $d_x\ge c$ the excess
sum in this fixed shell is bounded by separation, proving
the last assertion.

For the matching of adjacent stars we use the observation in
\cite[proof of Corollary 1.3]{Jas}. A step $b$ and the eight steps
$c$ with $c\cdot b=2$ generate $\Lambda$. After dividing by $\sqrt2$
and putting $b/\sqrt2=e_1+e_2$, differences among the eight yield
$e_1-e_2,e_3-e_4,e_3+e_4$, and a difference with $b/\sqrt2$
gives $e_2-e_3$. In a patch with all deficits $\le\eta$, the star at
$x+b$ in fitted coordinates has the common steps $-b,c-b$
to accuracy $O(\eta)$. The scalar products of the matched reference
vectors are exact for small $\eta$ by discreteness. They determine an
orthogonal map taking a generating set into $\Lambda$, hence onto it
by covolume. Thus after relabeling the two frames are $O(\eta)$ apart.
Follow fixed contact paths to all sites in a ball of radius $R+5$,
using sufficiently many extra layers. The cumulative error is $O_R(\eta)$,
and two endpoints with the same ideal label coincide by separation.
The covering radius of $\Lambda$ is $\sqrt2$, so no extra center
fits in the required region. The shell margin gives the claimed
bijection for $\eta$ a sufficiently small multiple of $\delta$.
\end{proof}

\subsection{The regular cells}
In units of $D_4$ the deepest holes are the integer points of odd
parity and the translates of $(1/2,1/2,1/2,1/2)$ by $\Z^4$.
One way to verify the full Delaunay description is to intersect the
half-spaces $|x_i|+|x_j|\le1$ at zero. In a fixed sign orthant the
region lies in the convex hull of the signed coordinate vertices and
the cube $[-1/2,1/2]^4$. Indeed if the largest absolute entry is
$A>1/2$, subtract weight $2A-1$ on that coordinate vertex and
renormalize. All listed vertices are at distance one from $D_4$,
by rounding and parity, and thus belong to its Voronoi cell.
The nearest eight sites at each are four antipodal orthogonal
pairs about the hole (at a half-integer hole use the parity class
of signs). Restoring $\sqrt2$, the Delaunay cells are regular
four-dimensional cross polytopes with edges 2 and radius $\sqrt2$.
There are three per site, since each has volume $v=2^4(\sqrt2)^4/4!=8/3$.
Each has 8 vertices and 24 edges. The numbers incident to one vertex
and to one edge are respectively 24 and 6, by translation and signed
permutation symmetry. The corresponding fractions of solid angle
are $1/24$ and $1/6$.

A regular cell is a convex hull of the eight matched particles
in a sufficiently accurate fixed-radius lattice chart, with the
chart extending well past the cell. Overlaps use the same cells since a common star fixes the relative lattice map up to an error
$O(\delta)$ as in Lemma~\ref{lem:star}, and separation identifies
the labels. The tetrahedral facets persist under small perturbations
because the inequalities at the other vertices are strict, and
the known facets already give a closed boundary. Coning them to the
vertex average gives an affine interpolation on each simplex.
On a fixed chart this differs from a rigid motion by a function
of Lipschitz constant $O(\delta)$, by the finite list of shapes.
Consequently the cells have disjoint interiors, cover the inner
chart and contain no other centers. These properties are local,
so no choice of common axes around a defect is involved.

For an edge $e$ of a regular cell $C$ let $\ell_e$ be its length and put
$s_C=\sum_{e\subset C}(\ell_e-2)$, summing just the 24 edges.
For legal cells one has
\begin{equation}\label{eq:cross}
 |C|-v=\tfrac29 s_C+O(s_C^2),\qquad
 \min_{\text{rigid fits}}\max_i |x_i-\bar x_i|\le C_0s_C .
\end{equation}
Here $\bar x_i$ are the fitted vertices. To see the rigidity, write
a velocity at $\pm\sqrt2 e_i$ as $b_i\pm h_i$. Equating all
first variations of edge length to zero and taking the four
coefficients in the two signs shows that the $i$ and $j$ components of
$b_i-b_j$ vanish for every $i\ne j$. Thus all $b_i$ agree. It
also gives $h_{ii}+h_{jj}=0$ and $h_{ij}+h_{ji}=0$,
where $h_i$ is column $i$. This matrix is skew.
Orthogonal projection off the rigid motions, or Taylor expansion
at a least-squares fit, now bounds displacement by a constant times the
maximum absolute length error, absorbing a quadratic term.
The volume gradient is radial at each vertex, with common coefficient,
as is the gradient of total edge length. Dilation gives their ratio
$4v/(24\cdot2)=2/9$. This argument is the four-dimensional version
of the cell calculation in \cite[Section 2]{H8}.

\subsection{An explicit stress formula for a single cell}
\label{sec:cellstress}
For later use one can make the affine perturbation of
\eqref{eq:cross} explicit. For a matrix $A$ near the identity
set
\[
 T_A=(\det A)(A^{\mathsf T}A)^{-1},\qquad
 c_b(A)=|Ab|\left(\frac{b^{\mathsf T}T_A b}{16}
                          -\frac{\operatorname{tr}T_A}{24}\right).
\]
The coefficient is even in $b$ and positive near the identity.
At $A=aI$ it is exactly $a^3/6$. For a cell with the recorded
labels of a reference cross polytope, near a rigid image of
the affine placement by $A$, we have
\begin{equation}\label{eq:cellstress}
 \frac{|C|}{8}=\frac{\det A}{3}
 +\frac16\sum_{e\subset C}c_{b_e}(A)(\ell_e-|Ab_e|)
 +O\left(\sum_{e\subset C}(\ell_e-|Ab_e|)^2\right).
\end{equation}
Here $b_e$ is either orientation of the material step on edge $e$.
The formula does not require any hard inequalities.

To prove it let $\mathcal S$ contain one vector of each
pair $\{b,-b\}$ in $S$. Direct summation over signs gives,
for symmetric $T$,
\[
 \sum_{b\in\mathcal S}bb^{\mathsf T}=12I,\qquad
 \sum_{b\in\mathcal S}(b^{\mathsf T}Tb)bb^{\mathsf T}
             =8(\operatorname{tr}(T)I+2T).
\]
Indeed the fourth moment for four equal indices is 24,
for two distinct pairs it is 8, and otherwise it is zero.
It follows that
\[
 \sum_{b\in\mathcal S}\frac{c_b(A)}{|Ab|}bb^{\mathsf T}=T_A,
 \qquad
 \sum_{b\in\mathcal S} c_b(A)\,\partial_H|Ab|
             =\operatorname{tr}((A T_A)^{\mathsf T}H)
             =\partial_H\det A.
\]
Every reference cell has two edges in each unoriented
direction. In its orthogonal axes the twelve directions are
distinct and all are minimal lattice steps. Thus the linear
term of \eqref{eq:cellstress} is correct for any affine
variation of the vertices.

For general vertex positions $x_{\pm i}$ in the same local
combinatorial type, the exact identity
\[
 |C|=\frac1{24}\left|\det\big(x_{+1}-x_{-1},\ldots,
                                      x_{+4}-x_{-4}\big)\right|
\]
follows by coning the sixteen tetrahedra to a common interior
point and expanding the determinant. The signs are those of
the undeformed cell by continuity. Decompose a velocity into
its odd and even parts on opposite vertices. The odd velocity
is a linear variation since four representatives form a basis
relative to the center. For the even part the determinant
does not change, and each pair of opposite edge variations
cancels in the linear term. This proves the full differential
identity.

Finally the linearized edge constraints at $A$ have exactly
the rigid kernel. Multiplying the velocities by $A^{\mathsf T}$
reduces their zero equations to those at the identity, and
$A^{-\mathsf T}WA^{-1}$ is skew for skew $W$. The smallest
positive singular value is uniformly bounded below near $I$.
A least-squares rigid fit thus controls the residual by
$C\max_e|\ell_e-|Ab_e||$ as in \eqref{eq:cross}. Taylor's
formula gives the stated remainder. In particular the same
coefficients work on the three different classes of deepest
holes, including the two half-integer classes.

\subsection{A cut along regular tetrahedra}
We recall the analytic partition behind the use of
\cite[Proposition 3.1]{Li}. For a finite packing a label $S'$
is a nonempty subset admitting a common equidistant point at
distance $<a_*$. Its circumcenter $c$ in the affine span has
radius $r<a_*$. For two sites in this label the centered vectors
have scalar product at most $r^2-2<0$. A dependence with
both signs is impossible, since it would express a vector as
two positive combinations with negative mutual scalar product.
A one-sign dependence cannot omit a vector by testing against
that vector. The affine representation of $c$ therefore has
all coefficients positive, the sites are affinely independent,
and another site cannot have distance $\le r$ from $c$ by the
same scalar product test.

Let $T_{S'}$ be the sphere of common points at distance $a_*$
from the label, possibly empty. Write $Y_{S'}$ for its closed
subset of points at least $a_*$ from every site of the packing.
The sector consists of all positive combinations of the label
with an optional endpoint in $Y_{S'}$, coefficients summing to
one, including the relative interior of the labeled simplex
even if $Y_{S'}$ is empty. The full cell uses $T_{S'}$ instead.
Starting at a point within $a_*$ of the packing, use its set of
nearest sites. If the point differs from their circumcenter,
move along the ray away from it to the first new tie below
$a_*$ or until reaching distance $a_*$. In the tie case repeat.
The number of nearest sites increases strictly at each tie
and is at most five. Reverse the segments using strict
positivity of the successive circumcenters. This gives a
representation whose label contains all original nearest sites.

For uniqueness, write $x=\sum_i\lambda_i x_i+\theta z$.
Use $R=a_*$ if $\theta>0$, and $(z,R)=(c,r)$ otherwise.
For every empty open ball $B_b(y)$ with $b\le a_*$,
\[
 R^2-|x-z|^2-(b^2-|x-y|^2)=
 \sum_i\lambda_i(|x_i-y|^2-b^2)
             +\theta(2-b^2+|y-z|^2)\ge0 .
\]
In particular the representation lies in the open $a_*$ neighborhood.
Otherwise take $y=x$ and $b=a_*$. This forces $R=a_*$ and $x=z$,
which is impossible since
$(x_i-z)\cdot(c-z)=|c-z|^2>0$ and $\sum_i\lambda_i>0$.
Two representations give equality in both comparisons. For
two zero endpoint coefficients strict centering identifies the
labels. A positive coefficient forces the other endpoint to
agree and have positive coefficient as well. In that case
the vectors based at the common endpoint have pairwise
nonpositive scalar products. Splitting the difference of
the two representations into positive and negative parts
shows both vector sums are zero. No nonempty positive
combination from a single label can vanish, by projection
towards its circumcenter from $z$. Thus all coefficients
agree. This proof also applies locally in a periodic lift,
since all relevant sites for a point of a sector and its
endpoint tests lie at a bounded distance from that point.

For a polyhedral region $U$, write $\omega_U(z)$ for the limiting
volume fraction in a small ball about $z$. We use regions that can
have several components, with interfaces contained in a finite
union of regular tetrahedral facets and their subfaces. At a cut
the packing is required on $U$ and in a fixed collar outside it.
All exterior data farther away can be discarded. Let
$m_e$ be the midpoint of any unordered pair at distance $<b_*$.
\begin{lemma}[Volume on one side of a cut]\label{lem:angular}
For such cuts, and on periodic boxes,
\begin{equation}\label{eq:angle}
 |U|\ \ge\ |\{z\in U:\operatorname{dist}(z,X)\ge a_*\}|
       + A_4\sum_x\omega_U(x)
       -2\kappa\sum_e w(\ell_e)\omega_U(m_e).
\end{equation}
There is no term proportional to the area of the interface.
\end{lemma}
\begin{proof}
Every face on the interface is a simplex of circumradius $<a_*$
(the unperturbed tetrahedron has radius $\sqrt{3/2}$).
Its relative interior is precisely the zero-endpoint part
of the corresponding sector in \cite[Section 3]{Li}.
For a sector with label $S'$ the points of positive endpoint
coefficient have the form
\[
       \sum_{x\in S'}\lambda_x x+\theta z,\qquad
       \lambda_x>0,\quad \theta>0,\quad
       \theta+\sum\lambda_x=1,\quad z\in Y_{S'}.
\]
Fixing $z$, this connected piece misses the entire interface
by uniqueness of the sector representation. Thus it lies on
one side. Restricting to $U$ just restricts the set of endpoints.
This restriction is Borel by testing one fixed set of positive
coefficients. If $|S'|=5$, the open simplex itself lies on one
side. Other zero-endpoint pieces have four-volume zero.

For each resulting piece $K$ with label $S'$ we claim that
\[
 |K|-A_4\sum_{p\in S'}\omega_K(p)
   +2\kappa\sum_{\{p,q\}\subset S'} w(|q-p|)
                     \omega_K((p+q)/2)\ge0 .
\]
Here $\omega$ is still the limit of volume fractions. This limit
exists even for a Borel selection of endpoints. For any base point
in the labeled simplex, homothety towards it preserves the piece
for every positive factor at most one, so the rescaled intersections
increase to the direction cone. For labels of size at most four,
off the base, the endpoint is the radial projection from the
affine span in its normal space, rescaled to the endpoint sphere
centered at $c$, so this projection is measurable.

It suffices to prove the inequality for the full cell
$K_{\rm all}$ using every endpoint. Indeed, for a Borel set
of allowed endpoints, let $\theta$ be its fraction of the
rotation invariant probability on $T_{S'}$. For the volume
of $K_{\rm all}$, and for its intersection with any ball
centered on the base simplex, restriction to these endpoints
multiplies the volume by $\theta$. Average the restriction
indicator over the orthogonal group fixing the affine span
pointwise. The group preserves each test region and sends
each fixed endpoint to the uniform law on $T_{S'}$, also
for two endpoints. The null base can be ignored. Thus
the same multiplier applies to the limiting angle fractions,
as in \cite[Proposition 4.1]{Li}. For five sites no
restriction is needed except taking or omitting the whole
simplex.

For the cubic weight the required full-cell inequality is
exactly \cite[Proposition 5.1]{Li}, with midpoint coefficient
$2\kappa=1/3$. For the first choice a one-site cell has
volume $2\pi^2>A_4$. For two to five sites subdivide the
simplex by taking the circumcenters of all its faces,
including singletons. Each lies in the relative interior
of its face. Cone to each endpoint for labels of size at
most four. These simplices are the flags
of \cite[Section 2.3]{Jas}. With $\Xi,\Omega,\Theta$ the flag volume,
initial solid angle fraction and perpendicular angle fraction at the
first edge, \cite[(2.2) and Theorem 2.4]{Jas} gives
\[
 \sum_{\rm orders}\left(\Xi-A_4\Omega+
               \kappa w(|x_1-x_0|)\Theta\right)\ge0 .
\]
The argument of $w$ here is the full edge length $\ell$.
In the half-distance notation of \cite[Section 2.3]{Jas}
the same weight is evaluated at $h=\ell/2$, giving $K_1(2h)$.
By \cite[Lemma 2.3]{Jas} we integrate these densities with
area on $S^2$ for a pair and length on $S^1$ for three sites.
For four sites sum over the two endpoints and for five use
the subdivision itself. The same measure is used for every
order of the label.

An incident flag
containing a site starts at that site. A flag whose closure
contains the relative interior point $m_e$ must have $e$
as its first pair, since the circumcenter of a face uses
all its vertices positively. In the perpendicular bisector
of $e$, the face of that flag opposite its first site is
exactly the face used to measure $\Theta$ in
\cite[Lemma 2.3]{Jas}. Swapping the first two sites preserves
that face. Near $m_e$ the two flags give the two signs of the
edge coordinate times the cone in the bisector. The fraction
of directions in that product is the spherical fraction of the
perpendicular cone, by orthogonal invariance. These identities
hold for the swept sets too, by integrating the normal directions,
which are uniquely determined off the base. Thus the two
\emph{ordered} terms $\kappa w(\ell_e)\Theta$ sum after subdivision to
$2\kappa w(\ell_e)\omega_{K_{\rm all}}(m_e)$ for the full
cell, as required.

In fact, the incident angle sums are exact both at a
site $x$ and at a midpoint $m_e$. To see this, a point
of the open neighborhood in the closure of a sector has
strict label contained in the label of that sector. Pass
to a subsequence of the coefficients and endpoints and
discard zero coefficients. At least one site coefficient
remains since an endpoint is outside the open neighborhood.
The remaining sites still form a label, with the same
endpoint allowed if it is used. Uniqueness proves the
claim. Each site and each such midpoint is in the open
neighborhood and has strict label the singleton or pair
respectively. Local finiteness now shows that their
restricted angles sum to $\omega_U(x)$ or $\omega_U(m_e)$.
Summation proves the assertion. In a torus the same calculation
uses the periodic lift and counts each incidence once per period.
\end{proof}

\subsection{Retaining the exact volume outside the defects}
This is the step where a bound on the global density alone would fail.
Use the full-site test of Lemma~\ref{lem:star}. Let $D$ be the
set of deficient centers, and $D_p=\operatorname{dist}(p,D)$, infinite
if $D$ is empty. The Euclidean distance here is taken in the original
packing, with periodic lifts where appropriate. A regular chart of any
fixed size about a center is available if $D_p$ is larger than a sufficiently
large fixed constant and $\delta$ is small. To see this, propagate
the overlapping full lists a fixed number of steps, as in the proof
of Lemma~\ref{lem:star}. The covering radius then excludes extra particles.

We give both versions of the estimate. In the first, $X$ is periodic.
In the second keep a legal interior bounded by a surface of regular
tetrahedra in a thick defect-free collar. Continue its exterior by a
complete complex of reference cross polytopes, on a torus, matching
the original interpolation in a neighborhood of the cut. In this exterior
the deformations need only be small on fixed charts, with coherent
orientation, and need not obey the contact inequalities. The continued cells
are assumed to tile the exterior once. This last condition also follows by
degree if the continuation is an orientation-preserving local homeomorphism
agreeing with the cut and with an affine map outside a larger band.
Count the actual interior sites and continued sites once, including boundary
sites once. The exterior is free of deficiencies by convention. Distances
to $D$ need only be used in the legal region, and the collar will be wider
than all the constants in the proof.

\begin{proposition}[Exact bulk volume with a local reserve]\label{prop:bulk}
There are constants $k_1>k>0$ and weights $\theta_C\in[0,1]$ on
regular cells, zero unless the entire fixed stencil is available, and one
at distances $>k_1$ from $D$ and throughout the continued exterior.
For small enough $\delta$ one has
\begin{equation}\label{eq:bulk}
 V-N \ \ge\ \sum_C\theta_C\frac{|C|-v}{8}
   +c\left(\delta\,\#D+V_{\rm void}+
     \sum_{2\le\ell_e\le 2+h} r_e(\ell_e-2)\right).
\end{equation}
Here $V=V(T)$ for the torus, $N$ is the total count, $V_{\rm void}$
is the volume in site units in the legal interior at distance $>4$
from every site, and the last sum is over legal bonds. The $r_e$
equal one in a fixed neighborhood of $D$ and vanish in the exterior.
They can be chosen so that $r_e+\theta_C=1+O(\epsilon)$ on every
incident regular edge and cell, for any prescribed $\epsilon>0$.
The lower coefficients of the local terms can be kept independent of
$\epsilon$. In the absence of deficiencies all regular cells have weight one.
\end{proposition}

\begin{proof}
A retained regular cell $C$ has associated corner quantities at $p\in C$
\[
 A_{Cp}=A_4\omega_C(p)-
    \kappa\sum_{\substack{e\ni p\\e\subset C\\ \ell_e<b_*}}
                        w(\ell_e)\omega_C(m_e)-\tfrac13 .
\]
Take all unordered pairs of vertices here. The constant
$1/3=v/8$ is the ordinary volume per corner of a reference
cell. At the undeformed cell $A_{Cp}=0$ since $A_4/24-\kappa=1/3$.
On a legal regular cell $|A_{Cp}|\le C_1s_C$. Indeed the
diagonals have length $b_*+O(s_C)$ by \eqref{eq:cross}, so
their weights vanish for the first choice and are $O(s_C^3)$
for the second. On the edges use Lipschitz continuity of $w$.
The angle fractions at vertices and edge midpoints vary by
$O(s_C)$, since each facet normal changes by $O(s_C)$ and
the change in directions is contained in finitely many
spherical strips of this width.

Consider any selection of complete cells sufficiently far from $D$, with
the entire continued exterior and a legal buffer included if there is a cut.
Apply Lemma~\ref{lem:angular} to the complement. To spell out
the incidence accounting, a pair of length $<b_*$ has its open
segment in the zero-endpoint part of its own sector. It cannot
cross a regular tetrahedral facet except by lying along an edge
of it, by uniqueness of labels on relative interiors. Thus if its
midpoint belongs to a closed selected cell, the endpoints are vertices
of that cell. The only other possibility, a segment entering or
leaving across a subface, is excluded by the same argument.
There are no other particles in a selected legal cell.
In a continuation these incidence tests are needed only
along the boundary of the selection. The selected buffer
there is wider than $2b_*$, so all the segments in the
test belong to the legal packing. In particular in a
complete regular legal star
\begin{equation}\label{eq:ast}
  \sum_{C\ni p} A_{Cp}=A_4-\kappa\sum_{e\ni p}w(\ell_e)-8
                    =\kappa d_p .
\end{equation}
The same argument applies to each star that touches the cut on its
legal side. For centers strictly in the continued exterior we assign
no deficit and no corner term. More precisely, one may include in
the sums below just those legal centers with at least one unselected
incident region, padding by zero via \eqref{eq:ast} on complete
legal stars. Boundary angles in the complement are one minus the
selected angles, and the artificial site mass assigned to the
complement at $p$ is $8-\#\{C\ {\rm selected}:p\in C\}/3$.
It vanishes in a complete selected star. A pair of positive weight
with a nonzero complementary midpoint fraction has both endpoints
on the complementary side or its boundary. These observations give
\[
 8(V-N)-\sum_{C\ {\rm selected}}(|C|-v)
 \ \ge\ 8V_{\rm void}+\sum_p\left(\kappa d_p-
               \sum_{C\ni p,\ {\rm selected}}A_{Cp}\right).
\]
The void is disjoint from selected legal cells by the covering bound.
Ordinary (unscaled) units are used throughout this display.

First prescribe a weight for each legal site
$r_p=\exp[-\lambda(D_p-k)_+]$, with $r_p=0$ at infinite distance.
Truncate this to $\bar r_p=0$ at $D_p>k_1$ and keep $\bar r_p=r_p$
otherwise. Set $\theta_C=1-\max_{p\in C}\bar r_p$ on complete regular
cells and zero on incomplete ones, using $\bar r=0$ throughout the
continuation. Choose $k$ large enough that every site of positive
$1-\bar r_p$ has a complete regular star with the required margin.
Choose a uniform threshold in $[0,1]$ and select cells with weight
above that threshold. Averaging the last display replaces the corner
sum by the same sum with coefficients $\theta_C$.
On subtracting $(1-\bar r_p)$ times \eqref{eq:ast}, the net term
at $p$ becomes
\[
 \kappa\bar r_p d_p + \sum_{C\ni p}(1-\bar r_p-\theta_C)A_{Cp}.
\]
Where the complete star is unavailable the second term is zero
and no subtraction is needed.

Here are bounds on the second sum. Away from the truncation, the
variation on a cell is at most $C\lambda r_p$ for $\lambda\le1$.
Summing costs at most $C\lambda\sum_{D_p\le k_1}r_p d_p$, by
bounded incidence, the last bound in Lemma~\ref{lem:star}, and
comparability of $r$ on a cell. At distance within a cell diameter
of $k_1$ the whole variation costs at most
\[
 C\delta\,\#D(1+k_1)^4 e^{-\lambda(k_1-k)} .
\]
Indeed each such cell has $s_C=O(\delta)$ and separation bounds
the number per lifted deficiency. Choose $k$ also large enough
for the second assertion of Lemma~\ref{lem:star}. Then
$\sum_p\bar r_p d_p\ge c\delta\#D$ by bounded multiplicity.
Choose $\lambda$ small and then $k_1$ sufficiently large to absorb
both errors, retaining a fixed fraction for the edge estimate
with $r_e=\max_{p\in e}\bar r_p$. The same choices make the
claimed variation as small as desired. In a cut problem this argument
uses only the legal region out to $k_1$ plus a fixed buffer.
\end{proof}

\subsection{The coefficient of dilation}
Let $\psi(s)=\min(s^2,|s|)$. Use a placement $Y$ with the same
labels, lifts and periods, holding fixed a collar of $D$ containing
all stencils with $\theta_C\ne1$. The placement is assumed
$O(\delta)$ close to a rigid motion on each cell with the recorded
sign. Set $a=1+O(1/t)$, $s_e=t(\ell_e(Y)-2a)$, and let $E_f$
be the edges with a moving endpoint, $E_p$ the other regular edges.
Here the fixed collar is of constant width, so its number of
sites is $O(\#D)$, and $t\delta$ is large.
\begin{lemma}[Volume at a fixed dilation]\label{lem:volume}
For any such placement,
\begin{align}
 t(V-Na^4)\ \ge\ & c t(\delta\#D+V_{\rm void})
   +\frac{a^3}{6}\sum_{e\in E_f}s_e
   +c\sum_{e\in E_p}\psi(s_e) \notag\\
 &\hspace{1cm}-C\delta\sum_{e\in E_f}\psi(s_e)-C\#D .
 \label{eq:mean}
\end{align}
Only the geometric pins in the collar are fixed in this statement.
\end{lemma}
\begin{proof}
A change of the weighted sum of signed volumes under
the motion is a sum of face fluxes. Each affected face has the
same oriented interpolation with opposite boundary signs on its
two sides and both weights equal one. All exposed faces stay fixed.
The identity holds along linear interpolation even through degeneracy,
by polynomiality. Expand each final cell about a dilated rigid fit,
using the absolute length version of \eqref{eq:cross}. After division
by 8 and multiplication by $t$ the linear coefficient is $a^3/36$
per incidence, with error bounded by $C t^{-1}\sum_{e\subset C}s_e^2$.
This is at most $C'\delta\sum_{e\subset C}\psi(s_e)$.
Each free bond has six incidences. For a pinned bond, the retained
legal gap in \eqref{eq:bulk} and the weighted linear coefficient
give a total coefficient bounded below by a positive constant,
using the small variation and $\ell_e(Y)=\ell_e(X)$.
An incomplete incidence has full gap reserve. Replacing
$t(\ell_e-2)$ by $s_e$ costs $O(1)$ per pinned edge.
There are $O(\#D)$ missing or partially weighted site masses by
separation, costing $O(\#D)$ since $t(a^4-1)=O(1)$.
For instance the constant term left by replacing $v$ by
$a^4v$ in the selected volumes is
\[
 t(a^4-1)\left(\tfrac13\sum_C\theta_C-N\right).
\]
It has the stated size, since each site contributes $1/24$
per incident cell in the first summand and has $24$
incidences off the fixed collar. This proves \eqref{eq:mean}.
\end{proof}

In particular there is no surface term at the cut, even if the
continuation violates the hard core. We use the full coefficient
$a^3/6$ in Section~\ref{sec:master}.

\section{Rigidity of the contact graph}\label{sec:linear}

The scalar projections of the displacements along the bonds of
$\Lambda$ control the full increments in $\ell^2$. We give the
proof since we shall also need its local version in the presence
of pinned vertices.

\subsection{Control by the normal components}
For a minimal step $b$ put $D_bu(x)=u_{x+b}-u_x$ and
$B_bu(x)=(b/2)\cdot D_bu(x)$. In an orthonormal material frame
put $A u(x)=\sum_{b\in S}D_bu(x)\otimes b/24$.
Here $\sum_S b b^{\mathsf T}=24I$. On any fixed finite
set of steps, each scalar component of
\[
 D_hD_k u,\qquad D_hu-(Au)h,\qquad \operatorname{sym}Au
\]
is a fixed finite linear combination of nearby $B_bu$.
Indeed take a finite connected collection of cross polytopes
joined across facets and covering all desired vertices and the star.
By the rigidity in \eqref{eq:cross}, a field annihilating all the rows
is infinitesimally rigid on each polytope. Two such fields agreeing
on four affinely independent points coincide, since a skew matrix
vanishing on a hyperplane is zero. This proves the claim by the
row-space criterion.

For fields supported in complete charts with a fixed buffer of
zero sites, or on a torus, one has
\begin{equation}\label{eq:korn}
    \sum_{x,b}|D_bu(x)|^2\le C\sum_{x,b}|B_bu(x)|^2 .
\end{equation}
This also works for flat orthogonal changes of material frame on
overlaps. In fact the local formulas control the deviations from $Au$
and its symmetric part. For $A_i=\sum b_iD_b/24$, use
$\sum b_i=0$ and express the four sites of each parallelogram
in one reading. Then
\begin{align*}
 \sum_{x,i,j}(A_i u_j)(A_j u_i)
 &=\frac1{24^2}\sum_{x,b,c}
            (c\cdot u_{x+b})(b\cdot u_{x+c})\\
 &=\frac1{24^2}\sum_{x,b,c}
            (b\cdot u_{x+b})(c\cdot u_{x+c})
   =\sum_x(\operatorname{tr}Au)^2 .
\end{align*}
The change of indices in the second line is the involution
$(x,b,c)\mapsto(x+b+c,-c,-b)$. The zero buffer supplies the
whole parallelogram whenever either product is nonzero.
Changing its reading preserves both contractions. Thus
$2\|\operatorname{sym}Au\|_2^2=\|Au\|_2^2+\|\operatorname{tr}Au\|_2^2$,
which proves \eqref{eq:korn}.
On an embedded complex with zero pins the scalar Sobolev bound
$\|u\|_4\le C\|Du\|_2$ follows after extending the piecewise
affine interpolant by zero in Euclidean space. For an ambient torus
of side comparable to $n$ the right side includes $Cn^{-1}\|u\|_2$.
The equivalence of discrete and interpolated norms follows by
finite-dimensionality on each subdivided cell. In the pinned case
apply the mean-zero torus inequality first after subtracting the
integral average. Evaluation on a simplex with a zero vertex
bounds the subtracted constant by $C\|Du\|_2$. This gives the same
bound for each point value independently of $n$.

For precision we specify the collar used when such a pinned
simplex is required. Take a base consisting of the deficiencies
and their neighborhood of a sufficiently large fixed radius
in the graph of full lists. Enlarge this base by three layers
in the graph of \emph{minimal} bonds. Pin the resulting set.
A pin incident to a free vertex has distance exactly three
from the base in this latter graph. Its predecessor on a
shortest path has its whole short star pinned. Four independent
steps and the predecessor give a pinned simplex within bounded
distance. All these vertices have complete charts by the
choice of the base. The extra three layers ensure that the
distance to this simplex is independent of the full-list
radius. The collar is determined by the graph and still has
$O(\#D)$ sites. For the empty free coordinate set take the
centered integral over zero dimensions and use the comparison
bounds directly, with the fixed site costs only.

The subgroup generated by $\{b\in S:b\cdot v\ne0\}$ equals $\Lambda$
for every nonzero $v$. Choose one such $b$. Every $c$ with
$b\cdot c=2$ is either present or is $b+(c-b)$ with the two
summands present. Now use the generating set in the proof of Lemma~\ref{lem:star}.
For the signed permutation group, the stabilizer of
$\sqrt2(e_1+e_2)$ fixes just the line through that vector and
fixes no nonzero skew matrix under conjugation. Indeed flip the
last two signs separately, then interchange coordinates 1 and 2.
These properties pass to the full lattice group by transitivity.
In particular scalar stresses and vector offsets in equivariant
periodic laws have the radial symmetry used in \cite[Sections
16 and 18]{H24}. The full group includes reflections, so no
handedness variable is available here.

\subsection{A local perturbation at an interior contact}
\label{sec:coreexpose}
Here is the elementary exposure used on the full graph,
away from the pins. Assign to each step $ij$ a positive
slack $S_{ij}$. Give it path length $\min(1,S_{ij})$.
For a specified bond from $i$ to $j=i+b$, put
$s_0=S_{ij}$ and $o=(i+j)/2$. Change the displacement
at $i$ by $s_0b/4$, at $j$ by its negative and at the
other sites $x$ by $s_0$ times the metric projection
of $x-o$ onto the closed ball of radius four. This closes
the specified slack. On other bonds the normal change
is nonnegative. Between two ordinary sites use monotonicity
of projection. On a step from $i$ to $i+b'$ with $b'\ne b$
the unscaled difference is $b'-3b/4$ since the projection
is inactive there, and $(b'/2)\cdot(b'-3b/4)\ge 5/4$.
At $j$ use the opposite step. Multiply this field by
\[
     \big(1-\operatorname{dist}_{\rm path}(x,\{i,j\})/(8s_0)\big)_+ .
\]
The extra difference on an edge is at most half its
slack. A simple path of $m$ steps with total length
$<\eta m$ has at least $m/2$ short edges of length
$<2\eta$. Extract a disjoint matching of size at least
$m/4$ up to rounding. Thus whenever the joint small-
slack estimate \eqref{eq:tiny} holds, the probability
of any such path from one site is $\le C e^{-cm}$
for small fixed $\eta$, by the at most $48^m$ choices of
path and subset. Bounding $s_0$ first and then taking
a fixed sufficiently large ball localizes the perturbation
there with any required high probability.

\section{Displacements and contact weights}\label{sec:bridge}

We first compare two placements of the same graph. The estimate
\eqref{eq:affine} will be used when the lengths of the bonds are
known but the rotations of the individual cells are not. At the end
of the section we describe how to separate the hard constraint on
a bond into two nonnegative weights.

\subsection{Numberings and boundary conditions}
We interpolate on the cells of Section~\ref{sec:geom}, as in
\cite[Sections 6--8]{H24}. The extra vertex is the
mean of eight sites. Tetrahedral faces have no extra vertex. In
particular the interpolation is equivariant, has a finite stencil,
reproduces affine fields, has finitely many nondegenerate reference
shapes and retains every site. In the following, a full list has
fixed radius $R_*$ chosen away from the shells. We use graph distance
in the lists when constructing the fixed collar and nearest bonds
when interpolating. For any fixed $M$, centers at Euclidean distance
less than $M$ from a deficiency are contained in a bounded list collar.
Indeed from a full center take steps toward the target with projection
at least $\sqrt2-O(\delta)$, by Lemma~\ref{lem:star}, stopping at
a deficiency or within one list radius. This proves the assertion
for every realization. The same argument in the outward normal
direction works next to a flat free boundary.

The following conventions will be used throughout.
\begin{enumerate}
\item Relative numberings on all common stars are in the point group
$P=\operatorname{Aut}\Lambda$. The finite permutations not realized
by a symmetry have a positive minimum fit error. After fixing the
numbering, the orientation is part of the data. Under a change
$U\in P$ its determinant sign changes by $\det U$. Only the
relative determinant on an overlap is used. Thus improper elements
of $P$ cause no extra choices along a fixed tree of readings.
\item To change positions with fixed lifts, pin a sufficiently thick
neighborhood of every deficiency, and take whole cells covering
large fixed balls about the other vertices. Paired faces cancel in
the distributional derivative of the image multiplicity, as well
as in the derivative of the total signed volume. Every exposed
face is fixed. If all new list fits have the original relative
signs, all simplex Jacobians remain positive in the original
orientations. Multiplicity therefore agrees with its original
value almost everywhere, also on tori where the integral fixes
the possible additive constant. A large fixed patch about a free
site covers its entire list neighborhood by the small chart
error. An alien vertex in this patch would give positive-volume
overlap of simplices, or would be an exterior pinned particle
inside the old complex. The latter is impossible because the
vertex covering bound is $\sqrt2+O(\delta)<2$. This proof
also allows the continued initial embedding to have distances
$\ge 2-O(L/t)$ when the final one passes the exact distance
checks. Here $L$ below is a thermal cutoff. It follows that the
only hard tests needed on free coordinates are on minimal edges,
together with the local list fits. No repulsion from an unlisted
particle was dropped.
\item In a ball or an annulus of width larger than a fixed constant
one can join two sites $x,y$ in at most $C(1+|x-y|)$ steps.
Push the endpoints a bounded distance from the boundary, using
the projection bound above. Join them by a segment, replacing
the part crossing the enlarged inner ball by the shorter arc of
a great circle. The length increases by a factor of at most
$\pi/2$. Round at unit intervals and join successive sites by
bounded words in the basis. The initial inset can be chosen
larger than all the rounding and word errors. Thus overlapping
charts continue with the same relative sign. On the full part,
continuation around a contractible path has trivial monodromy,
by subdividing the contraction into patches contained in single
lists. In particular annuli in four dimensions are simply connected.
\item When we erase a set of points we use a sphere in material
coordinates to specify the region of integration, as in
\cite[Section 6]{H24}.
In our normalization every squared lattice length is a multiple
of four, so a half-integer radius misses all sites. For the
volume calculation, however, take the union of whole cells
on the exterior side, deciding by their reference centers in the
buffer. This interfaces only on faces and differs from a round
cut within a fixed number of layers. In the comparison with an
artificial exterior there is a proportional-width band of
unchanged legal cells between the two calculations and the change
to an affine map. No volume error is paid for this freedom in
placing the cut. Equation~\eqref{eq:mean} concerns the total
continued torus, whose count and volume are independent of the cut.
\end{enumerate}

For a nonscalar affine reference $A=I+O(1/t)$ on a complete
material torus take a placement $Y$ with the same affine
periods, the same simplex orientations and $O(\delta)$
local fitting errors as on the retained charts. In
particular $Y(x)-Ax$ is periodic. Put
$\sigma_e=t(|D_b Y|-|Ab|)$ and
$E=\sum_e\psi(\sigma_e)$. For each direction, counted with one
orientation, one has
\begin{equation}\label{eq:affine}
 0\le\sum_{e\parallel b}\sigma_e\le C\delta E,\qquad
 \sum_e\min(H^2,t^2|D_bY-Ab|^2)\le C H E\quad(H\ge1).
\end{equation}
For the first inequality the supporting plane to the length
telescopes. Apply \eqref{eq:cellstress} to each cell.
Since $|\sigma_e|\le Ct\delta$, multiplying the remainder
by $t$ costs at most $C\delta\sum_{e\subset C}\psi(\sigma_e)$.
Each incidence supplies $c_b(A)/6$ and there are six
incidences. The total volume is unchanged by the motion
at fixed periods. Consequently
\[
 0\le\sum_{b\in\mathcal S} c_b(A)\sum_{e\parallel b}\sigma_e
       \le C\delta E .
\]
The uniform positive lower bound for $c_b(A)$ gives the
upper estimate in each direction. The distance of each simplex gradient to $O(4)A$ is bounded
by $C\max_{e\subset C}|\sigma_e|/t$.

For the second estimate set $Z(x)=Ax$ and
$u(Z(x))=t(Y(x)-Z(x))$. More generally take two placements
with the same fixed boundary and period data, agreeing in
sign on each simplex. It suffices that the realized complex
of $Z$ have multiplicity one almost everywhere on its image.
Define $u$ on its open simplices and extend by zero outside.
On paired faces the traces agree, and on exposed faces the
trace vanishes. Integration by parts on each simplex gives
the weak gradient with no face measure. This argument uses
the paired material faces and requires no inverse on lower
dimensional intersections. In particular
\[
 F=I+Du/t=DY(DZ)^{-1}
\]
on each open simplex, and $F=I$ outside the image.

On an oriented face with unit normal $n$, the flux
$(\operatorname{cof} F)n$ is determined by the three
tangential derivatives of the map $y\mapsto y+u(y)/t$.
Indeed its scalar product with a test vector is the
determinant with that vector and the three tangential
images of an oriented orthonormal frame. Thus the interior
fluxes cancel, and on an exposed face the flux equals $n$.
Equivalently the extension satisfies the Piola identity
$\operatorname{div}(\operatorname{cof}F)=0$ row by row.
Consequently
\[
            \Delta u=\operatorname{div}\big(t(F-\operatorname{cof}F)\big)
\]
in distributions, also for periodic lifts.

The cofactor fixes proper rotations and is Lipschitz on
the bounded set of matrices in use. In the affine case
$\operatorname{dist}(F,SO(4))\le
C\operatorname{dist}(DY,O(4)A)$ by the signs. In the general
case choose nearest scaled rotations $aQ_Y,aQ_Z$ on each
simplex. Then $Q_YQ_Z^{\mathsf T}\in SO(4)$, and
\[
 |F-Q_YQ_Z^{\mathsf T}|
 \le C\big(|DY-aQ_Y|+|DZ-aQ_Z|\big)
\]
by the uniform inverse bound for $DZ$. The volume factors
of $Z$ are bounded above and below. Hence the integral of
$\psi$ of the right-hand tensor is bounded by $CE$ in the
affine case, or by $C(E_a(Y)+E_a(Z))$ for
$E_a(Y)=\int\psi(t\operatorname{dist}(DY,aO(4)))$.
Split this tensor into $T_0,T_1$ at norm one. By Fourier
transformation $Du$ is a sum of second-order Riesz transforms
of their entries, up to sign. The field has compact support in
the whole-space case and the gradient has zero mean on a
torus. The
second-order Riesz transforms are bounded on $L^2$ and
of weak type $(1,1)$ \cite[Chapter II]{Stein}. For the first
part integrate the full square. For the second integrate
the distribution bound $C\|T_1\|_1/s$ up to $H$ with
weight $2s$. Thus
\[
 \int \min(H^2,|Du|^2)\le
       C\|T_0\|_2^2+CH\|T_1\|_1,\qquad H\ge1 .
\]

Here are details of the periodic estimate, following the
cutoff argument of \cite[Section 7]{H24}. It is useful that
the constant does not depend on the period lattice or its
scale. Set the zero Fourier coefficient of the second-order
Riesz multiplier to zero. On a fixed torus first take a
mean-zero trigonometric polynomial $g$. Extend periodically
and let $\beta_R(x)=\beta(x/R)$, where $\beta$ is smooth,
compactly supported and identically one on the unit cube.
Write $T$ for the Euclidean multiplier, $T_{\rm per}$ for
the periodic one. We have
\[
 R^{-4}\|T(\beta_Rg)-\beta_R T_{\rm per}g\|_{L^2(\R^4)}^2
                  \longrightarrow0.
\]
Indeed for a frequency $k\ne0$ the left side on that mode
is the integral of $|m(k+\xi/R)-m(k)|^2|\widehat\beta(\xi)|^2$,
with $m$ the bounded multiplier symbol, continuous at $k$.
Sum the finitely many estimates. On the cube of side $R$,
apply the Euclidean weak $(1,1)$ bound to the first term at
half the level and Chebyshev to the difference. Divide by
$R^4$ and use spatial averaging of periodic functions.
The right side is at most $C$ times the mean of $|g|$
divided by the level. Subtracting the mean costs at most a
factor two. Approximation in $L^2$ now gives the estimate
for every bounded tensor on each torus, with the same $C$.
This suffices for the split above. The periodic zero mode
of $Du$ is zero because the two period maps agree.

Summing along the fixed subdivision gives \eqref{eq:affine}.
In this passage an increment is the gradient applied to its
bond on an incident simplex of volume bounded below. The
number of charges to a simplex is bounded. Summing with
weights $2^{-j}$ at $H=2^j\le Ct$ costs only $O(\log t)$
for the unclipped $\psi$ norm.

We record the estimate we need for nonconstant rotations. In
Section~\ref{sec:gauge} we construct a comparison placement before
choosing any marked contacts. This gives a frame at each site.
Rounding the fitted rotations $Q_i^*$ on prescribed annuli to
$Q_i$ with $t|Q_i-Q_i^*|\le C\sqrt{\xi m_i/r_i^4}$ costs
at most
$C\Xi$, where $\Xi=\sum_i\xi m_i$. Thus with $Q_v$ the polar
frame at a star, $Q_e$ its geodesic midpoint across an edge,
$q_e=t(Q_e^{\mathsf T}D_bY-ab)$ and
$E'=1+\Xi+t\delta\#D+\sum_e\psi(s_e)$, one obtains for $H\ge1$
\begin{align}
 \sum_{e=vw}(\chi_H(q_e)+\chi_H(t(Q_v-Q_w)))&\le C H E',
          &\chi_H(x)&=\min(H^2,|x|^2), \label{eq:gauge}\\
 \sum_{e=vw}|Q_v-Q_w|^2&\le C\delta E'/t,&
                \sum_e\psi(q_e)&\le C\log(2t)E'. \notag
\end{align}
In fact two neighboring simplex rotations agree on three
tangent directions to within the two local errors, and the last
direction is determined with the same accuracy by the sign and
the minors. Bounded chains transfer this to the fitted star
frames. Apply the preceding two-map bound and use $H=Ct\delta$
for the frame sum. This construction never chooses a frame
by looking at which contacts will be marked later.

\subsection{Regular integral and stress}
Write
\[
 L=(\log t)^{1/40},\qquad\delta=t^{-1}\exp(2L^3),\qquad
 \varepsilon=t^{-1/4}.
\]
Thus $t\delta$ dominates every fixed power of $L$, while
$\delta$ times any such power tends to zero. To distinguish
the regular and complementary parts of a contact, use the
following functions from \cite[Section 2]{RD} and
\cite[Section 9]{H24}. Let $\phi$ be
the normalized cumulative integral of the smooth bump
$\exp(-1/x-1/(1-x))$ on $(0,1)$, continued by zero and one.
Let $u(x)=v(x)/(v(x)+v(1-x))$, with $v(x)=\exp(-1/x)$ at
positive $x$ and zero otherwise. The convex even function $b_0$
vanishes on $[-1/2,1/2]$, equals infinity off $(-1,1)$, and has
$b_0''(x)=u(4x-2)(1-x)^{-102}$ for $1/2<x<1$, with zero
initial slope. At each contact $e=ij$ in a common reading put
\begin{align*}
 Q_e&=Q_i\exp(\tfrac12\log(Q_i^{\mathsf T}Q_j)),&
 z_e&=t(Q_e^{\mathsf T}D_bX-b),\quad g_e=(b/2)\cdot z_e,\\
 C_L(z)&=\frac1{|P|}\sum_{U\in P}\sum_{k=1}^4
                         b_0((Uz)_k/L),&
 \varpi_e&=\exp(-C_L(z_e))\phi(g_e/\varepsilon).
\end{align*}
We use the matrix logarithm near the identity with $\log I=0$.
The two frames lie
in the same component and are close on each edge being split.
For all contacts with a free endpoint the exact split is
\[
 \mathbf1_{\{|D_b X|\ge2\}}=\varpi_e+
            \mathbf1_{\{|D_b X|\ge2\}}(1-\varpi_e).
\]
The first term implies legality by projection. The second
occupies both endpoints and requires either $|z_e|>L/2$ or
$g_e<\varepsilon$. Edges with both endpoints pinned can be
left unsplit. On changing physical coordinates by $O$ and material
reading by $U$, the frames become $OQ_iU^{-1}$ and $z_e$ becomes
$Uz_e$. Thus the choices are independent of the reading, and
also of the orientation of the bond, by evenness.

For the centered integral of Section~\ref{sec:regular}
the reference scalar allowance is $2$, and there
is one lower wall per edge incident to a free site. Auxiliary cap
rows occur in complete orthonormal frames. The degree and row
norms are bounded, and the lower rows control the gradient by
\eqref{eq:korn}. Under a small change of frame, control is retained
along the interpolation with an added diagonal stabilization of
size $C\sum_{e\ni v}|Q_i-Q_j|^2$ per site. This follows by bounding
the squared row errors by the corresponding diagonal form. At
the physical endpoint without stabilization, express $u_v$ in
physical axes as $Q_vu_v$ and interpolate on the realized complex.
Freezing a chart frame bounds the symmetric interpolated gradient
by the local contact rows plus $O(\delta)$ times the increments.
Ordinary Korn after extending by zero, or periodic Korn, absorbs
the latter term. This gives both endpoint estimates needed for
the rotation path.

We state here the estimate on changes of the regular integral which
explains our choice of weights. In Section~\ref{sec:regular} we
center the displacements by minimizing the log integral over linear
tilts. Write $F$ for this minimum. If the scalar allowances $c_e$,
cap arguments and arguments of the remaining smooth interactions
are changed by $h,k,l$ respectively, the tangent estimate we need is
\begin{equation}\label{eq:tangent}
 F+\nabla F\cdot(h,k,l)-F_{\rm new}
 \ \ge\ c\sum_e\psi(h_e)
  +\sum_e(\lambda_e-\lambda_0/2)(c_e+h_e-C_0)_+
  -C\omega(|k|^2+|l|^2).
\end{equation}
Here $\lambda_e=\partial_{c_e}F\ge\lambda_0>0$ and $\omega$
is the weak derivative bound. The second term permits a marked
edge to have a large opening. For small changes the squared
transport response and the absolute quadratic error are bounded
by $C(|h|^2+e^{-cL}|k|^2+\omega|l|^2)$.

\subsection{A bound for block averages}
The block size in an annulus of radius $r$ is $l\asymp r/N_r$.
In dimension four the dual Sobolev norm is $\ell^{4/3}$.
For a block average with coefficients $O(l^{-4})$ on $O(l^4)$
sites its square is $O(l^{-2})$. Therefore the regular contribution
to the sum of the squared block averages repeated at each site
and divided by $r^2$ is $O(N_r^2)$. A floating translation can
be fixed on a remote set of comparable volume with an independent
Gaussian of variance $r^{-2}$, giving the same estimate.
Let $D$ be the remote set, $|D|\asymp r^4$, in a torus
with $N\asymp r^4$ sites. Write
\[
 u_i=x_i+Z-\langle x\rangle_D,\qquad \sum_i x_i=0 .
\]
The ordinary translation coordinate scales by $\sqrt N$ in each
of the four orthonormal constant directions. The shear has determinant
one. Since $Z=\langle u\rangle_D$, the penalty $r^2|Z|^2/2$
contributes the factor $N^2(2\pi/r^2)^2$ to the integral off
translations. Centering $u$ is equivalent to centering both $x$ and
$Z$, so $Z$ is still an independent centered Gaussian under the
optimal tilt. For a test $f$ on the torus set
$g_i=f_i-{\bf1}_{D}(i)\sum_j f_j/|D|$. Since the torus
has $O(r^4)$ sites,
\[
       \|g\|_{4/3}\le C\|f\|_{4/3},\qquad
       r^{-1}\left|\sum_i f_i\right|\le C\|f\|_{4/3}.
\]
The $g$ pairing with $x$ and the constant-mode pairing
with $Z$ are independent and centered. The zero total
of $g$ allows the mean-zero Sobolev estimate in the
first pairing. This gives the required dual estimate
even without imposing a deterministic translation pin.
For a nonconstant prescribed frame the argument is in
the common physical axes, where the increments annihilate
translations. An extra source on the mean mode is zero at
the centering optimum.

The kernel representing displacements after removing an infinitesimal
rigid motion in Section~\ref{sec:gauge} is bounded by $C(1+|x-y|)^{-3}$
in four dimensions. Its squared row sums are bounded by
$C\sum_{m\ge1}m^3m^{-6}<\infty$, and the sum of its absolute values
over a row or column is $O(r)$. Averaging on blocks bounds the
squared column norm by $Cl^{-2}$ by splitting at $l$.
Consequently for $E_D$ the sum of $\psi$ of the radial increments
on a thickened annulus and $B_D$ the skew part of the least-squares
gradient, the bounds on centered displacements $v$ specialize to
\[
 \|v\|_\infty\le C(\sqrt{E_D}+E_D+r|B_D|),\qquad
 r^{-2}\|\Pi_l v\|_2^2\le C(E_D+r^{-2}l^{-2}E_D^2+r^4|B_D|^2).
\]
Here $\Pi_l$ repeats each block average. The two terms in $E_D$
come from the small increments in $\ell^2$ and the large ones in
$\ell^1$, respectively. In particular there is no logarithmic
loss at this dimension.

For the dyadic error $\mathcal B_\nu=\sum_{b} b^\nu N_b$,
where $N_b$ counts side-$b$ cubes near structural defects,
include the top box and any free boundary. The change to the
pressure and the squared norm error in its derivative are bounded
in the mass argument by $C_\nu L^{C_\nu}\mathcal B_\nu$.
The near-defect layer at distance $b$ costs $C(b/r)^4N_b$
per round. We shall use range $2r$ for the averages and
take $b$ of order $r(L+\log(2r))^{D_1}$, clamped at the
box size. The factor $(1+\log r)^2$ needed in the summation
still fits in $C_\nu L^{C_\nu}b^\nu$ together with $(b/r)^4$.
\section{The graph determined by a packing}\label{sec:packet}
A local modification of a packing must have an unambiguous inverse
description, even when it changes the number of points. We show how
to recognize the boundary of a region from either side of the
modification, and bound the number of graphs consistent with prescribed
defects. We use the construction of \cite[Section 6]{H24}.
Here $\mathcal B_r$ denotes the closed Euclidean ball and
$\mathcal A_{r,R}$ the corresponding closed annulus, or their
lattice sites when specifying a list. Use physical balls for
empty-space tests and material balls for reading the graph.

\subsection{Continuation and the size of an image}
A full site $x$ has a bijection $j_x$ on $\Lambda\cap B_{R_*}$
as in the definition of the list test. Fix $R_*>40$ sufficiently
large, then fix the tolerance $\delta$ sufficiently small.
For $y=j_x(b)$, $|b|<R_*/2$, the rule
$j_y(c)=j_x(b+c)$ for $c\in S$ fixes the neighboring reading
whenever $y$ is full. The distances $2+O(\delta)$ select the
whole short star, and its possible permutations have already
been identified. Separation gives consistency on common longer
steps. Two paths of a bounded number of steps with the same
developed sum end at the same site and with the same reading,
since the two endpoints differ by $O(\delta)$ with a fixed
constant, and then the two orientations differ by $O(\delta)$.
All fixed radii used for such comparisons are chosen before
the tolerance. This does not assume path independence around
a hole of unbounded size.

Assume all sites in a sufficiently wide fixed neighborhood of
a connected open set are full. The points of this set within
four of the configuration form a relatively closed set.
They also form an open set, since a fixed developed patch
gives distance at most $\sqrt2+O(\delta)$ there. Indeed the
fixed-patch interpolation has gradient $Q+O(\delta)$ and its
image contains a smaller ball by degree. If $y=\sum_i\lambda_i v_i$
is a convex combination of the vertices of a reference cell with
circumcenter $c$, then
$\sum_i\lambda_i|v_i-y|^2=2-|y-c|^2$.
Some vertex is thus within $\sqrt2$ of $y$, and interpolation
changes this distance by $O(\delta)$ on the fixed patch. Thus either
there is no such point, or the local inverses give charts
on the entire set with transitions in $\Lambda\rtimes P$,
$P=\operatorname{Aut}\Lambda$. Each small overlap can be
compared in one larger fixed patch. On a simply connected
set subdivide a homotopy into small squares. Their transition
products are identities, so a choice of germ gives a unique
inverse development on the set. Its lattice preimage consists
precisely of the particles there.

For use on large domains, let $Y$ be an interpolation or
inverse development on a ball, cube or annulus, with gradient
within $\epsilon$ of one component of $O(4)$. For annuli we
assume the outer radius is at least $1+c$ times the inner
radius, with $c>0$ fixed, and allow the constant to depend
on $c$. Then
\begin{equation}\label{eq:metric}
 \big||Y(x)-Y(y)|-|x-y|\big|\le C\epsilon|x-y|.
\end{equation}
On a ball, cube or fixed ratio annulus apply \cite[Theorem 3.1]{FJM}
after rescaling and, if necessary, reflecting the image. These are
bounded Lipschitz domains of fixed shape. The resulting $L^2$ bound
on the gradient and Poincar\'e's inequality give an isometry with
root mean square error at most $C\epsilon$ times the diameter.
On overlapping interior balls of
radius comparable to $l$, whose intersection contains a
ball of radius $cl$, their fitted isometries differ by
$C\epsilon l$ on either ball by affine norm equivalence.
Near a boundary choose a fixed finite cover at unit scale by
bi-Lipschitz coordinate boxes, retaining smaller boxes for
the cover. Connect two points of distance $h$ in a common
smaller box to a point of depth $ch$ within $Ch$ of both,
using straight segments in the coordinates. On each segment
the dyadic portion of fractions $[2^{-k-1},2^{-k}]$ from the
initial point is covered by a bounded chain of overlapping
interior balls at scale $2^{-k}h$. Start with the same ball
at the deep point. The error at either endpoint sums to
$C\epsilon h$. This gives \eqref{eq:metric} locally and,
by starting the chains at fixed positive depth and comparing
with the whole-domain fit, also a uniform approximation by
that fit. For a wide annulus use bands of ratio four at
successive doubled scales. Points of comparable radii, within
a factor of two, lie in a common band. Otherwise summing the
affine discrepancies from the smaller radius $u$ to the
larger $w$ costs $C\epsilon(w+u\log(w/u))\le C'\epsilon w$.
Thus the constant in \eqref{eq:metric} stays bounded as the
ratio of the radii tends to infinity.

In a numbered annulus test the steps and all common ports
at distances below $R_*/2$, including the extra vertices
needed for interpolation at the boundary. Rounding a slightly
inset point supplies a site within six in the annulus, hence
all vertices of a cell containing that point can be read.
The bounded-detour paths of Section~\ref{sec:bridge} ensure
a consistent sign. By \eqref{eq:metric} the interpolation is
injective for small $\delta$. Its open image is both open
and relatively closed in the corresponding component of the
complement of its boundary. Invariance of domain and separation
by the two spheres show that the annulus fills the region
between nested spheres. A ball fills its interior. At a
fixed distance inside these images every particle is a chart
vertex by covering and exclusion.

\subsection{What a change of coordinates preserves}
Here is a precise version of the fixed-graph rule used below.
Use short lifts for every listed step. On a torus fix the
period translations of the old edge lifts, allowing the vertex
displacements themselves to be Euclidean vectors. Changing
a representative of a vertex changes all its incident lifts
by the corresponding coboundary. Around a cut the common
collar is part of the fixed data.

\begin{lemma}[Preservation of the contact graph]\label{lem:move}
Start with a packing in a convex box or on a large torus.
Use the geometric pins of Section~\ref{sec:linear}. Suppose
every originally full list, including every such pinned list,
passes the signed fit on its prescribed neighbors in a new
placement. Test length at least two on all listed minimal
bonds meeting a moving site. These tests suffice for legality
and preservation of the lists, the full and deficient statuses
and the pins. The particles stay in the box or on the prescribed
side of a fixed cut, as applicable. The assertion also applies
when the old minimum distance is $2-\eta$ for fixed small $\eta$
and the old pairs not subject to the new length tests already
satisfy the hard bound.
\end{lemma}
\begin{proof}
Fix $M$ much larger than $R_*$ and use a base collar in
Section~\ref{sec:linear} wide enough for charts of radius
$100M$ about every moving site. This choice also covers the
fixed stencils for \eqref{eq:mean}. The Euclidean distance
criterion for those stencils is sufficient because an encountered
deficiency at bounded physical distance can be reached in a
bounded number of list steps, possibly after encountering
another deficiency first. The path toward the target stops
as soon as this happens. Before this stop the squared distance
to a target at distance $d>R_*$ decreases by at least
$2d(\sqrt2-O(\delta))-4-O(\delta)$ per step.

Take all whole cells meeting the material $M$-balls about
moving sites and use each only once. Intersecting old images
come from a common larger chart. Indeed their central sites
are at distance at most $3M$ in the old placement. The larger
chart covers both balls and has covering bound
$\sqrt2+C_M\delta<2-\eta$. Hence every old particle there
is a chart vertex, and comparison of the lists identifies
the two subdivisions. Every face with an unpinned vertex is
internal, and the entire boundary of the selected union is
fixed. Where there is a cut use the construction on either
side separately by increasing the fixed collar.

Transport of signed fits along prescribed common lists shows
that every fixed patch in the new placement has a fit with
error $C_M\delta$ and the old orientation. This uses only
the prescribed coincidences, before any conclusion about
unlisted particles. In particular every simplex retains its
sign. If $n_i$ counts open simplex images with multiplicity in
placement $i$, integration of a divergence shows that
$D(n_1-n_0)=0$ as a distribution. Interior face integrals
cancel, and all other face integrals agree. In a box the
difference vanishes outside the complex. On a torus its
integral is zero by the signed-volume argument of
\eqref{eq:mean}, applied with all selected weights one.
Thus $n_1=n_0\le1$ almost everywhere, and taking closures
shows equality of the closed unions.

The new patch about a free vertex covers the physical
$(R_*+3)$-ball there with simplices of its own chart. A vertex
of the complex in this ball which is absent from the chart
would have an incident simplex meeting the chart in positive
volume and distinct from all simplices supplying that cover.
A vertex outside the complex is pinned and lay outside the
old closed union by the covering bound and old separation.
Both possibilities are excluded. The shell margins in the
prescribed chart now determine all lists involving a moving
particle, including the ones read in the opposite direction.
Nonminimal steps cannot violate exclusion. All other pairs
are fixed. In particular no deficiency has acquired or lost
a neighbor, and the resulting graph gives back the pin rule.
The old union lies in the required convex box or on the
prescribed side at the cut, which proves the last geometric
assertions.
\end{proof}

For intermediate uses of this proof with enlarged tolerances,
only the absence of unlisted particles and the identifications
are asserted. To infer exact statuses take the original threshold
in the final tests. The constants in the argument are fixed
before $\delta$ tends to zero.

\subsection{Selection of the regions}
At scale $r$ use $h=2\mathcal K r$ and $R=10^5\mathcal K r$
for large integers $\mathcal K,r$. On tori require all
individual searches to fit in one lift. Call a deficiency or
occupied site a physical trigger. Occupation includes the
vertices used to determine a mark. A physical candidate is
a numbered full chart on $\mathcal A_{r,R}$ containing no
trigger there and admitting no such extension to $\mathcal B_R$.
The extension test tries prescribed paths from the annulus
and stops at failures, including conflicting answers. No
search starting at a disconnected particle of the core is
required. In the fixed-graph procedure use a complete
$\mathcal B_R$, with the occupied sites as triggers, at least
one in its core and none in its annulus. These geometric tests
are made before eligibility masks.

For the physical center $z$ take the mean position in
$1.4r\le|v|\le1.5r$. The material mean there is zero. Subtract
half the average squared pair distance in that shell from
the average squared distance to $Y(v)$. By \eqref{eq:metric}
this gives
\[
          \big||Y(v)-z|-|v|\big|\le C\delta |v|
                         \qquad(r\le |v|\le R).
\]
The fit on the first band puts $z$ inside the inner sphere
by degree. Thus the physical band from $1.05r$ to $.96R$
is covered with buffers and is clear. A physical candidate
must have a trigger within the image of its sphere of radius
$2r$, hence within $1.05r$ of $z$. Otherwise the physical
ball of radius $10r$ has one inverse development by the
preceding continuation argument. Starting on the overlap at
$2r$ and using \eqref{eq:metric}, its preimages supply the
missing labels with all their lists, contrary to the test.
This is the same nonempty core property as on the fixed graph.

Two centers cannot have distance in $(2.1r,.94R]$ by a near
trigger of one and the clear band of the other. Distance
$\le2.1r$ therefore defines an equivalence relation, and the
inner trigger sets then coincide. We call this set a packet.
The converse used in the cost calculation is as follows.
If a trigger $x$ in the interior has no triggers at distances
in $[r/100,10R]$, either the annulus of radii $r/10,5R$
is vacant or there is such a packet containing $x$. In fact
a nonempty annulus develops inversely on
$r/50<|y-x|<9R$ by simple connectivity. Round one image
point at radius $r/20$ to a lattice point $c$ within $\sqrt2$.
The developed inner sphere at that radius lies within $r/8$
of $c$, and the outer sphere at $4R$ encloses $c$ with margin
$3R$. For the latter assertion use the rigid fit between
$R$ and $4R$ and the telescoping estimate at the inner point.
Thus $c+\mathcal A_{r,R}$ has an inverse branch with buffers.
Its inner region contains $x$ by separation. A clear extension
would have to label $x$ by covering, which is impossible.
On the fixed graph in a complete neighborhood simply use
the ball centered at the isolated trigger.

Choose one reference site with label of radius in $[20r,21r]$.
It belongs to every candidate of its class at a label of
radius in $[15r,26r]$. This coincidence also forces class
membership by the distance gap. Trying these labels and their
readings, and checking the candidates, thus finds the class.
Use a prescribed anchor at label radius in $(.099R,.101R)$
for each reading. All comparisons use paths of length $O(R)$
by the path bound. On the common physical band from $10r$
to $.8R$ about the first center, the relative developments
are constant affine changes in $\Lambda\rtimes P$, so the
origin labels are in one common coordinate system.
An identical origin gives the same frame up to $P$ by
continuation over the material annulus. Choose one of the
$|P|$ common readings uniformly, then the lexicographically
first origin. A translation does not change this ordering.

For integer $h$ use as surface $Y(\partial\mathcal B_{h+H+1/2})$
with fixed large integer $H$. Keep the labels at radii at
least $h$ and erase the other particles inside this surface.
The new interior has the labels of radius $<h$. The surface
is determined by the retained labels, misses the lattice by
the squared-length shells, and meets no other particles by
covering. Inside points lie in the convex hull of its defining
vertices. Take a fixed collar through $h+3H$ for the local
tests, wider than the fixed stencil and the motion argument
of Section~\ref{sec:bridge}. Retain the additional trace
needed by older interactions separately. Join complexes in
the common collar using entire cells. Every incident local
test at the join is imposed on the combined configuration.

\subsection{Reverse dependence}
A reverse address is an output site in a clear full ball of
radius $R/2$. Two such addresses conflict when either belongs
to the other's ball of radius $R/4$. Actual distinct edits
give nonconflicting addresses since the new center particle
moves by $O(\delta h)$ from the former center, by comparing
both to the same shell from $2h$ to $3h$. Nonconflicting
addresses are farther apart than $.24R$ by coverage. In
particular all their traces through $10\mathcal K r$ are
disjoint. Let $d_f$ be distance in nearest steps through
full vertices, infinite between different components. Join
addresses at $d_f$-distance at most $C_0R$, for a sufficiently
large constant $C_0$. This graph has degree $O(R^4)$ by
packing, bounded independently of $R$ on a nonconflicting
family. We distinguish $d_f$ from $d_{\rm list}$, distance
using all listed edges, including at deficiencies. A bound
on the length of a search in full steps gives the same
upper bound in $d_{\rm list}$. We shall use the latter
distance to enlarge sets, without assuming the converse
comparison.

For any subset of restorations check the individual inner
contents and collars first. Each change is within
$5\mathcal K r$ of its own address by the same common-shell
estimate, which still applies even if the half balls overlap.
Unchanged triggers are outside $.48R$ and other new triggers
are farther than $.24R-5\mathcal K r$ from it. A candidate
anchor lies at distance between $.09R$ and $.11R$ from
some inner trigger and must therefore be retained. This
applies to every intermediate restoration as well.

Here is the path comparison for a search starting at that
anchor. Stop a path at its first failed list. At a visit to
a restored interior with retained endpoints, the last retained
site before entry and the first after exit are in the common
collar, up to a bounded step. In the output they belong to the
full half ball. If the visit has length $d\ge1$, the chord
between the two positions has length at most $Cd$. By
\eqref{eq:metric} their output labels are at distance at most
$C'd$ too. Join these labels in the output by a path of length
$O(d)$ in the half ball, using the inset path construction.
This works for short visits as well as for long ones. A terminal
visit needs only the path to the collar and the $O(R)$ steps
from it to the address. The same bound holds for a first
different answer to a terminal list query. Thus visiting
several changed interiors costs $O(R)$ in total on a search
of length $O(R)$. A failed search need never be continued
past its first different answer. Competitors are tried
directly from the candidate under test, so the number tried
does not multiply the radius.

It follows that the answer at an anchor, including its
competitor list, can be influenced only by addresses within
$C'R$ output steps. For the numerical decisions below include
their whole local determining regions in $C'$. In particular
the physical experiment uses the truncated queries in the
proof of Lemma~\ref{lem:joint}. No query at an occupied
vertex follows a mark back to its root. Take $C_0>2C'$
large enough also for the searches from affected anchors.
Thus at any anchor the possible influences belong to
at most one component of the address graph. To treat a
rejection, distribute its logarithm equally over the
numbered anchors of its class, with value zero at every
other anchor. In the input give zero also to accepted
classes. Subtracting the output values now gives a sum
over components. Only boundedly many classes per address
change by class separation in either realization.

On a fixed graph no rerouting is needed. Use the following
precise convention for the determining neighborhoods. Develop
all possible readings and competitors by full steps, taking
the entire search even for a reading that fails a flag or a
numerical test. Stop each branch at a missing port or
deficiency, including the terminal list. Allow the fixed
stencils at the visited sites. A stencil step in a complete
buffer costs a bounded number of full steps. For the numerical
rules require those buffers, so failure of continuation there
makes the rule ineligible. This convention includes the
search for the prohibition flags in Section~\ref{sec:passes}.
In particular a search cannot pass through a deficient vertex
to read a flag in a different component.

Even if an occupied set was constructed by enlargement in
$d_{\rm list}$, its flag is read where the search arrives.
For a difference of flags due to an erasure, the entire
changed object lies inside the corresponding cut. A connected
set leaving the cut would have to meet the clear band, since
listed steps have bounded physical length. Thus a first
different answer still connects the requesting anchor to the
corresponding address by $O(R)$ full steps. An unchanged
object produces no such query to its root. On a physical test
the local auxiliary calculation stays in a complete buffered
part of the annulus and all its paths there can likewise be
read in full steps. These are the only uses of a path back
to an address in the component argument.

Order the searches by breadth-first discovery and transport
the initial ordering along
the discovery tree. A later visit compares to its first
reading in $P$. This allows nontrivial holonomy and fixes
the ranks used to encode linked searches.
\subsection{Graph entropy bound}\label{sec:graphcount}
We give the counting argument now so that we can later sum over
positions of irregular points without paying for every site of a
regular region. Give small fixed bins to $J\ge1$ named particles including
all deficiencies. Use $D$ for their bin centers in this
paragraph. In a free convex box the logarithm of the number
of possible list graphs up to isomorphism fixing those names
is bounded by
\begin{equation}\label{eq:graphcount}
                CJ+C\sum_{l\ {\rm dyadic}}\log(2+l)N_l(D).
\end{equation}
The scales range from one to a constant times one plus the
diameter, and $N_l(D)$ counts ambient cubes of side $l$
within $Cl$ of $D$. The case of no names in a free box
has only the empty graph. Otherwise a particle maximizing
a nonzero linear functional would be full and one of its
nearest steps would strictly increase that functional.
The same bound holds for the interior
of a prescribed annulus of radii $s/2,s$ when all names are
within $.3s$ of a named bin center $z_*$ at distance $\le.04s$
from the chart center. Use the outer scale $C(1+s)$ there.
In the application take $s=3h$, with $h=2\mathcal K r$.
The annulus $[3h/2,3h]$ is retained and lies inside the
clear shell. Each named deficiency or carrier in the old
interior is a trigger and lies within $1.05r$ of the center.
There is at least one such name, since a triggered occupied
vertex belongs to a certificate wholly inside the shell.
Thus any of these bins can supply $z_*$ for large $\mathcal K$.
The graph includes the signs of readings and the full list
structure modulo changes of numbering.

To see this, take large fixed $A_0$, much larger $B_0$, and
a large fixed dyadic $l_0$. Use maximal dyadic cubes $Q$
of sides $l\ge l_0$ with $\operatorname{dist}(Q,D)\ge B_0 l$.
The parent fails the test, so the distance throughout $Q$ is
at most $(2B_0+C)l$. Intersecting $4Q,4Q'$ have comparable
size and bounded overlap. Their doubled cubes cover all
distances greater than $2B_0l_0$. Keep those with $4Q$
meeting the box or the ball of radius $.75s$ about $z_*$.
In a cavity $A_0Q$ lies within the outer surface by the
choice of $B_0$, with the comparison shell $.65s$ to $.8s$
in the prescribed chart. A bounded cavity can be specified
directly. Store the occupied bins and complete local list
data within $20B_0l_0$ of $D$, with a fixed buffer, at cost
$O(J)$ by separation.

Each enlarged cube $A_0Q$ has the empty alternative or an
inverse development $F_Q$ by continuation. For this purpose
extend a packing in a free box by the empty configuration.
A cube straddling the boundary, with no deficiency in its
buffer, satisfies the same dichotomy. In the filled case
coverage by its charts is valid on the whole enlarged cube.
Translate the development so the cube center maps within
$\sqrt2$ of zero.
Store this alternative and the fitted matrix of the chart
to a fixed fine net of mesh $\epsilon_0$, including the sign.
Whenever the quadrupled cubes meet, store the relative
transition on the enlarged overlap. Its translation has
length $O(l)$ and the linear part belongs to $P$. The
possible counts are therefore polynomial in $l$. On cubes
$l\le40l_0$ record a label and bin of a particle within two
of the cube center. At cubes meeting the sphere of radius
$.72s$ about $z_*$ in their fourfold enlargements, store the
transition to the given annulus. There are boundedly many
such cubes since $l$ there is comparable to $s$. The
translation to the annular coordinates has length $O(s)$,
so the cost $O(\log(2+s))$ is charged to the upper levels.
Recording the alternative and the transition \emph{on each
overlap} allows different paths around the set of names to
give different readings. No choice of a global development
is involved. At every scale the cubes in the construction are
among those counted by $N_l(D)$ with a sufficiently large
fixed constant. Each has boundedly many recorded overlaps.

For two configurations with identical records the maps
$(F_Q^{(2)})^{-1}F_Q^{(1)}$ exist on each filled $2Q$ and
move points by at most $\eta l$ with any specified small
fixed $\eta$. Indeed the developments differ there by at
most $2\sqrt2+C(\epsilon_0+\delta)l$ using the uniform
isometry estimate, and $4Q$ leaves an image buffer of order
$l$. Choose $l_0$ large and $\epsilon_0,\delta$ small.
Write $T_Q$ for the comparison map. If $x\in 2Q$ and
$T_Qx\in 2Q'$, then $T_Qx\in 3Q\cap 2Q'$ and $l'\asymp l$.
In particular $x,T_Qx$ belong to both enlarged domains and
$4Q,4Q'$ meet. Their recorded transition $g$ is the same
in the two configurations. Thus
\[
 F_{Q'}^{(2)}(T_Qx)=g F_Q^{(2)}(T_Qx)
        =g F_Q^{(1)}(x)=F_{Q'}^{(1)}(x).
\]
This proves the inverse property for any cube chosen on
the return. The same calculation when $x\in 2Q\cap 2Q'$
proves independence of the initial choice. These identities
hold also for the bounded queries at $x$ since they fit
in the extra buffer. Lattice points correspond to particles,
and the chart gives the entire list with its reading. At
the bottom scales the stored matching point replaces the additive
constant by $C$ times the bin diameter. After fixing $l_0$
choose the mesh, bin diameter and tolerance small enough
that movement there is $<1/10$. In the band of distances
$3B_0l_0$ to $10B_0l_0$ every required cube has $l\le40l_0$.
The map agrees with bin identification there since the
images of a particle by the two rules have distance less
than two. Use bin identification up to distance $5B_0l_0$
and use the chart maps beyond it, in both directions.
Any crossing stays in this band since $l\le C\,\operatorname{dist}
(\,\cdot\,,D)/B_0$ on $2Q$. Hence these two identifications
are mutual inverses, also for lists straddling the join.

For a cavity use the stored annular transition on a band of
width $c_{B_0}s$ about the comparison sphere. A cube containing
the nearest sphere point has side at least $c'_{B_0}s$, so
its double and quadruple suffice on this band. The transition
gives the same identity as above with $F_{Q'}$ replaced
by the prescribed annular inverse, since both points are
in the common shell. Thus the comparison on the band
preserves the exterior numbering.

To glue in the other direction we also need to bound the
motion of a label \emph{starting outside} the band.
Round five points of the comparison sphere forming a
regular simplex to particles within bounded distance.
Their common annular labels form a simplex of least altitude
$\ge cs$, by \eqref{eq:metric}. Their displacements are at
most $C\eta s$. The two annular fits, evaluated on these
labels, therefore differ by at most $C(\eta+\delta)s$.
By affine interpolation this bound holds throughout the
annulus, and the same estimate holds for the actual
displacement by the uniform fit bound. Choose $\eta,\delta$
small relative to $c_{B_0}$ and then $s$ large. Every crossing
of the comparison sphere is inside the band, including a
bounded list buffer, also in the reverse direction.
Thus one may use the prescribed labels outside the sphere
and the cube comparison inside. They agree on the remaining
prescribed inner labels by continuation from the band,
since their nearest-step annular paths transport the same
readings. This identifies all required lists, including
queries extending into the prescribed exterior, and proves
\eqref{eq:graphcount}.

\section{Integrating over the interior of a region}\label{sec:passes}

Suppose first that a single region is surrounded by a regular annulus.
We erase its contents and draw a new configuration from a reference
measure with the same exterior. The new density has to remember the
integral over the old contents. If the regions were fixed and the
integrals independent, the correction would simply be a product of
ratios of partition functions. Here even the choice of the regions
depends on the configuration being integrated out.

We give the change of measure, following \cite[Sections 6 and 9]{H24},
in \eqref{eq:inv}. We then expand the logarithm of the correction.
The single-region terms change the regular interaction. Each remaining
term can be represented by a random mark. The vertices used to compute
a mark are treated as defects at the next scale. This representation
is useful for two reasons. It preserves the total mass exactly, and
it gives the conditional probability \eqref{eq:undo} that an observed
region has been changed. The estimate on which it depends is
\eqref{eq:single}, proved in Section~\ref{sec:closing}.

\subsection{Choice of scales}

Use superscripts $a$ and $p$ for auxiliary and physical, respectively.
In each sequence take
\[
 r_i=r_0 B^i,\qquad R_i=C_R r_i,\qquad m_i=m_0\tau^i,\qquad
 C_R=10^5\mathcal K.
\]
The physical procedure changes the number of particles. The auxiliary
one keeps fixed the graph, including the lifts and the geometric pins.
Take
\begin{align*}
 r_0^a&=\lceil L^{N_0}\rceil,\qquad N_0=10^4,\qquad
 m_0^a=L^{7/2},\quad m_0^p=e^{L^3}=\sqrt{t\delta},\\
 h(i)&=i+\min\{l:m_l^a\ge\zeta m_0^p\},\qquad
 r_0^p=C_*R_{h(0)}^a .
\end{align*}
Here $\mathcal K,C_*$ are fixed large integers and $\zeta>0$ is
fixed and small. We specify the order of the choices at the end of
Section~\ref{sec:closing}. The scale hierarchy
uses $1<\tau<1.1$, $B$ a large integer and $\alpha=\log_B\tau<.005$.
We have $\zeta m_i^p\le m_{h(i)}^a<\tau\zeta m_i^p$ for large $t$.
In particular $R_0^p\asymp L^{N_0}(m_0^p/L^{7/2})^{1/\alpha}$.
The three comparisons behind this choice are
\begin{equation}\label{eq:scaleseparation}
 \log t=o(m_0^p),\qquad m_0^p=o(t\delta),\qquad
             \log(t\delta)=o(m_0^a).
\end{equation}
The first pays for powers of $t$ in the physical procedure,
the second lets one deficiency pay for a physical mark, and
the third will allow us to keep the displacement scale $1/t$
when undoing the auxiliary changes.
In either sequence, for fixed $C,c>0$ we have
\begin{align}
 \sum_{i\ge l}R_i^C e^{-c m_i}&\le C'e^{-c m_l/2},
   & \sum_{i\ge0}\frac{\log(2R_i)+R_i^\nu}{m_{(i-1)_+}}
      &\le C_\nu R_0^\nu/m_0=o(1),\label{eq:clock}\\
 m&\le C r^{.005},&
 (N_r^4\log^3(2r)+L N_r^2)/m&=o(1),\label{eq:blocks}\\
  L N_r^{-2}\log^C(2r)&=o(1),&
 N_r&=\lceil L^{.65}r^\eta\rceil .\notag
\end{align}
Use $r$ within fixed factors of $r_i$, $m=m_i$,
$0<\eta<\min(.01/N_0,\alpha/100)$ and
$0<\nu<\min(1/N_0,\alpha/4)$. Indeed $\log R_i=o(m_i)$
uniformly. For the first sum absorb the polynomial into part
of the exponential and use $\tau^k\ge1+k(\tau-1)$. For the
second use $B^\nu<\tau$. On the physical sequence any fixed
power of $L$ can multiply the second estimate. At the first
auxiliary radius $4(.65+.01)=2.64$ and $1+2(.65+.01)=2.32$
are both below $7/2$. The ratio thereafter decreases geometrically
up to logarithms. The last smallness uses $.65>1/2$ and
$r^{-\eta}\log^C(2r)=O_C(1)$. Physical radii inherit the bounds
by comparison with their partners. The other necessary inequalities
are
\begin{equation}\label{eq:resource}
     \log R_0^a=o(L),\qquad m_0^a=o(L^4),\qquad m_0^a=o(\log t).
\end{equation}
The choice $m_0^a=L^{20}$ in \cite{H24} would violate the
second of these inequalities.

\paragraph{Simultaneous choice of the powers.}
Here is a useful way to verify all the small powers with
$\tau$ arbitrarily close to one. The choices below apply after
the fixed multipliers and scale ratios have been chosen.
Put
\[
 x=\min\{N_0^{-1},\alpha\},\quad
 \eta=x/200,\qquad \nu=x/8 .
\]
In particular $4\eta<\alpha$. To absorb a fixed additional
power of $L$ in the physical error one can use $\nu/2$ for
the graph and pressure bounds.

To see uniformity, write the auxiliary radius up to fixed
factors as $L^{N_0}y$, $y=B^i\ge1$, so that
$m=L^{7/2}y^\alpha$. The table bounds each quantity by
$CL^a y^b$ before logarithmic factors.
\[
\begin{array}{l|rr}
\text{quantity}&a&b\\ \hline
 N_r^4/m & -0.88&-0.98\alpha\\
 L N_r^2/m&-1.19&-0.99\alpha\\
 L/N_r^2&-0.30&-2\eta\\
 r^\nu/m&-27/8&-7\alpha/8\\
 m/r^{.04}&7/2-.04 N_0&\alpha-.04\\
 m/r^{.1}&7/2-.1 N_0&\alpha-.1
\end{array}
\]
For example $N_r\le C L^{.655} y^\eta$. Each pair of
strictly negative exponents absorbs every fixed power of
$\log(2+r)$, by retaining half of each exponent for the
logarithm. Shifting the index in $m$ back one step costs
at most the fixed factor $\tau$. The physical quantities
are controlled by the same table at $i=h(j)$. Moreover
$B^{h(0)}\asymp(e^{L^3}/L^{7/2})^{1/\alpha}$ dominates
every fixed power of $L$. Thus even a fixed additional power
of $L$ is harmless on the physical subsequence. These
estimates explain why a layer count $r^{.1}$ and a
displacement threshold $r^{.04}$ can both be used with
the same mass $m$. At the initial auxiliary scale one also
needs $L^{7/2}/L^4=L^{-1/2}$ to pay for large vector
errors. This last test is sensitive to the dimension.

\subsection{A step and its inverse}

Use thermal measure $t^4\,dx$ per free position, with the initial
log activity $t-4\log t$ in the physical procedure and unordered
factor $1/n!$. In the auxiliary procedure the starting
site constant can be carried unchanged. We use ordinary counting
measure for discrete data. In the physical procedure each
deficient site and each occupied vertex is a trigger. In the auxiliary procedure
the initial triggers come from the complementary edges and the
additional ones from active occupations. A certificate is the
connected, predetermined set of all vertices a mark can query,
including failed searches, intermediate paths and terminal lists.
At level $i$ first form the classes of Section~\ref{sec:packet}.
For the fixed graph develop the entire nearest-step chart
of radius $R_i$, stopping at a missing port or a deficiency.
Test for an occupied site in the core and a clear annulus
from $r_i$ to $R_i$. For the physical procedure use the
annular test and the failure of a clear extension, including
all paths used in testing that extension. Whenever a complete
buffer is required, first develop it on the full ports and
then read the flags. For upper bounds on reach and for
enlarging sets on the fixed graph use graph distance with
\emph{all} listed edges, which only shortens paths.
A ball of radius $q$ has at most $C(1+q)^4$ vertices, since
in a witnessing placement each step has bounded length.
No comparison of paths around a large hole is required.

Use separate flags for occupation and prohibition. The first
is the union of the sets currently occupied. The second says
whether a site is covered by any current prohibition. A query
of either flag is answered at the site, without tracing it
back to its source. Test a prohibition on the whole determining
neighborhood of a proposed move, including the searches, the
numerical tests and the draw. Only the union flags enter these
decisions. In particular there is no choice of which one of
several overlapping marks has priority. The exact sets
on the auxiliary graph are given in \eqref{eq:flags}.

Choose a common reading of each class uniformly and take its
first center in the prescribed order. A reading ruled out
by a wall or a failed mask gives zero acceptance. No other
center is then tried. Freeze the exterior at the cut
$h=2\mathcal K r_i$. The trace through $h+r_i/10$, including
the reading, fixes every exterior datum needed for an earlier
single term crossing this cut. Indeed choose $B$ so the sum
of the ranges of a fixed number of individual queries at each
preceding level is $<r_i/1000$. Each descent to an earlier
query decreases the level strictly. This bound concerns
individual queries. A connected mark can have arbitrary order.

Given the input, perform the decisions independently, using
$s_{A,a}=(1-e^{-\rho m})\chi_{A,a}$, $0\le\chi_{A,a}\le1$,
at class $A$ and reading $a$. Thus the rejection factor is
$d_A=1-|P|^{-1}\sum_a s_{A,a}$, counting every reading even
if several have the same winning address. Here $\rho=\rho_a$ or $\rho_p$. The draws at
accepted cuts are regular fillings with density $G w_0/Z_0^G$.
The ideal weight $w_0$ includes every crossing interaction,
the exact constraints and the site constants. In physical
space the new filling has the ideal labels, retaining the true
exclusion, all earlier regular physical terms, and $G=1$. The physical
experiments enter only in the probability of acceptance.
An auxiliary filling uses regular contacts and the earlier
smooth terms, multiplied by the outer factor $G$ defined
below. At all new sites the earlier obstruction flags are
empty, including the split physical indices. Any chart
condition touching a changed site is tested anew. The weight $w_1$ on the old side sums over
all old contents, including their marks and disconnected pieces.
Every earlier present mark is either entirely erased or agrees
on both sides. To see this, an initial difference in its
determining search must reach a changed datum by a bounded-step
path crossing a clear band. For an interior certificate stop
and forbid it on its first visit to this band. This handles
arbitrarily large orders of earlier marks. Thus both weights
have the same exterior factor and neither misses any interaction
with an interior argument.

Let $H$ denote the output before new marks, and $\mathcal L(H)$
the product of all level-$i$ rejection probabilities computed
on $H$. For any family $I$ of proposed reverse slots the
coefficient is
\begin{equation}\label{eq:inv}
 A(I)=\mathbb E_{\rm readings}\int J_I D_I
 \prod_{v\in I}
 \frac{G_v(Y_v)\,s_v(X)\,w_{1,v}(X_v)}{Z_{0,v}^G}\,dX_v .
\end{equation}
Here $Y_v$ denotes the actual output interior, $s_v$ the numerical
acceptance in the reconstructed input, $J_I$ the indicator of
discrete compatibility including the winners, and $D_I$ the
product of the reconstructed rejections excluding those winners,
divided by $\mathcal L(H)$. Suppressed variables include the
fixed traces. Set $A(\varnothing)=1$. Reading a surviving
prefix of grade $i$ always uses the \emph{current} positions
and the flags still present from births before $i$, including
activations due at $i$.

The output density is the previous density at $H$ times
$\mathcal L(H)\sum_I A(I)$. This follows by partitioning the
old labels between the retained list and the erased sets before
integrating. The multinomial coefficient cancels the old
factorial except for the separate factorials. In the new filling
the anchor and reading give unique labels by continuation,
canceling its interior factorial. The retained trace fixes the
surface, so the only changes are permutations and ordinary
integrations. A zero denominator in \eqref{eq:inv} gives a
zero summand. The estimate below, on the \emph{numerical}
acceptance before division, ensures that these traces carry
no accepted input mass. This explains why computing the
rejection by its numerical formula everywhere is legitimate.
More explicitly, for one specified forward move integrate out
all other attempted moves. Its old integration domain is
contained in its shortened domain. At each trace with $Z_0^G=0$,
\eqref{eq:single} gives zero integrated numerical acceptance
on the latter. The common exterior factor and Fubini give zero
mass, and we take the union over the finite list of possible moves.
This use of \eqref{eq:single} is after proving it without a test
on the normalizer at that level.

Here the product formula for the two densities is first used
under the integral of a nonnegative test function. If a common
exterior factor vanishes we keep that zero inside the integral.
If the new weight itself vanishes the corresponding draw has
density zero. This avoids division by any earlier tag or
boundary weight. The construction uses Borel kernels. For
instance sort retained particles in a fundamental region,
store the discrete graph with lifts and use finite subsets of
countable lists for the marks. Fits use minima over compact
orthogonal groups, and cut membership can be determined by
degree off the surface. All searches, summations and integrations
are then measurable, with arbitrary fixed defaults on unused
parameters. In particular the conditional reverse law at
positive finite output density is proportional to $A(I)$.

\subsubsection*{The conditional law of the erased configuration}

We will use the following identity with a test of the old positions
when passing from the last configuration back to the original one.
Write $\omega$ for the density at the beginning of the
pass, including every earlier term on its surviving
prefix, and $\mathcal L$ for the present rejection product.
Write $G_{\rm old}$ for the input state in this paragraph,
to distinguish it from the multiplier $G_v$ in
\eqref{eq:inv}. The output $H$ precedes the new tag
coins and any new activations. The accepted frames have a
location in $H$, the particle at label zero of each new
chart. This gives an \emph{unordered} slot set $I$. The
reading retained at a slot is its actual numbered chart,
including the frame's choice of axes. Indicators of
rejection and the independent coins at rejected readings
may be integrated out. If an internal random observation
at an accepted reading is wanted, replace $s_v$ below by
its joint measure with that observation, of total mass
$s_v$. In the physical procedure the actual regular draw
does not use which observation won.

For a nonnegative measurable test $f$ of this data,
let $A_f(H,I)$ be the same integral as \eqref{eq:inv}
with $f$ inserted, using the reconstructed $G_{\rm old}$.
For the empty set use $f(H,H,\varnothing)$, interpreting the
last argument as including the empty lists of decorations.

\begin{lemma}[Conditional law of the erased positions]\label{lem:oldpositions}
Let $K$ be the kernel of one pass, before the new marks are sampled.
Assume \eqref{eq:single} at this pass. Then
\begin{equation}\label{eq:forwardtest}
 \int \omega(G_{\rm old})\,(Kf)(G_{\rm old})\,dG_{\rm old}
   =\int \omega(H)\mathcal L(H)
                          \sum_I A_f(H,I)\,dH .
\end{equation}
Both integrals use the original thermal configuration
measure with counting measure on the remaining marks.
\end{lemma}

\begin{proof}
First fix the cuts. They can be ordered by the retained
anchors with deterministic tie breaking. To parameterize
the integral before either set of contents is filled, keep
the retained positions and marks, the anchor particles
and the numbered collars for these cuts. Do not yet ask
that a particular anchor wins. Try every consistent choice,
putting the full choice test in the integrand. This means
in particular that a collar whose continuation to a
specified frame fails contributes zero. The short
translations between representatives in a periodic lift
have determinant one. The surface for membership of
each interior is a function of the retained positions.
Labels retained inside this surface in the convention
of Section~\ref{sec:packet} remain in the retained list.
All the variables of either filling can be integrated in
their actual coordinates. Restrictions depending on the
retained positions are indicators or weights in this
integral. No variable is replaced by a fit to a random
surface.

To see the counting explicitly, with $k$ retained particles
and $n_v$ erased at the indicated anchors the old unordered
factor, after partition of the labels, is
\[
 \frac{1}{(k+\sum_v n_v)!}
   \binom{k+\sum_v n_v}{k,(n_v)_v}
       =\frac1{k!}\prod_v\frac1{n_v!}.
\]
The old filling integrates unordered interior particles,
including separate components, with these last divisors.
For the new filling let $m_v$ be the number of new material
labels at the cut. With the retained axes fixed, continuation
determines the matching to those labels if it exists. Thus
a labeled integral on those $m_v$ variables equals an
unordered integral with the sum over the $m_v!$ possible
assignments and the unique matching indicator. Recombining
with the factor $1/k!$ gives the unordered output measure
with the prescribed choice of anchors and slots summed
in the integrand. On the fixed graph all these variables
already have unique names, so all the factorials are
absent. In both calculations an ordered list of the cuts
accounts for an unordered family exactly once, by the
anchor ordering.

Next check the correspondence of discrete choices. Given
the forward data one can read the reverse slots and
their axes by following the retained germs inward.
Conversely at each reverse slot a numbering of its
trigger-free half ball fixes the nonzero anchor and the
collar. Restore contents with a clear annular chart from
$r$ through the collar, and run the independent full
tests at the anchors in the \emph{combined} restored
state. Require distinct winning classes and the originally
prescribed numberings at those anchors. This is the
discrete part $J_I$ of \eqref{eq:inv}, together with
the admissibility restrictions of the corresponding
cuts. At each class there is exactly one choice of common
axes inducing any given numbering of the winning chart.
Several choices leading to the same physical origin and
different numberings are retained separately. The weight
per specified set of axes is $|P|^{-|I|}$, exactly the
uniform average over the reverse readings. The anchor
identifies the chart even if there is no particle of
the old packing at its material origin.

For the density calculation let $z$ denote the retained
data. On a compatible choice of interiors the common
factor $\omega_{\rm out}$ satisfies
\[
 \omega(G_{\rm old})=\omega_{\rm out}\prod_{v\in I} w_{1,v},
     \qquad
 \omega(H)=\omega_{\rm out}\prod_{v\in I} w_{0,v}.
\]
For this assertion take all earlier short-range factors
whose argument can change into the respective $w$ even
if centered on retained vertices. The centers of changing
earlier rejections or exceptional terms must be near an
obstruction. If that obstruction can influence a changed
variable it is on the inside, since the current annulus
is clear and the earlier ranges fit the buffer. No such
factor occurs there on the new side. In particular an
earlier code which is absent contributes one, with the
fixed activity subtraction included in both $w$'s.
For each present mark rooted in the exterior replay the
search at its birth prefix in both fillings. Start with
the earliest grade. Up to a first difference in a reply the
two searches follow the same paths. A different terminal
list, or an earlier flag read with a different value, would
require reaching the separating band first. This would put
a vertex of the certificate in the clear band. For a mark
rooted in the erased interior run its search only on the old
side, ruling it out at its first visit to the band. Inducting
on the birth grade proves the assertion also for searches
that use earlier flags. The argument bounds the length of an
individual step and permits arbitrarily many steps, including
in a failed search.
An edge with a changing endpoint contributes its
old split weight, including any complementary mark,
and a regular contact on the new side. Dormant
indices cannot meet the move. Earlier walls already
activated have their entire former patches in their
enlarged footprints. Permanent constraints at retained
vertices with changing lists are imposed on each filling.
These checks allow extraction of the common factor
without comparing full past histories.

Finally, with $d_A$ the rejection probabilities and
$\mathcal C(I)$ the accepted classes, the forward weight
apart from the reading factor and test is
\[
 \omega_{\rm out}
 \prod_{A\notin\mathcal C(I)}d_A(G_{\rm old})
 \prod_{v\in I}\frac{w_{1,v}s_v G_v w_{0,v}}{Z_{0,v}^G}.
\]
Use $\mathcal L(H)D_I$ for the rejection product here.
The resulting expression is exactly the integrand on
the right of \eqref{eq:forwardtest} including the
compatibility test. This argument only regroups factors,
using the zero convention for forbidden draws. Tonelli
applies also with the sums over old tags, since all
current terms are nonnegative. Thus the conditional inverse
of the recorded experiment is the kernel with expectations
$\sum_I A_f(H,I)/\sum_I A(H,I)$ where the output density
is positive, the denominator being at least one. Subsequent
independent coins given $H$ do not change this kernel.
\end{proof}

\subsubsection*{Shortening the input test}

To make the component assertion precise, put $A(I)=0$
for a conflicting set of slots. If $I_1,\ldots,I_s$ are
the components on $I$ in the output address graph, then
\begin{equation}\label{eq:factorA}
 A(I)=\prod_{j=1}^s A(I_j),\qquad
                         D_I\le e^{C\rho m |I|}
                         \quad\text{on }J_I=1 .
\end{equation}
Indeed a conflict is internal to a component. Otherwise
fix the proposed old fillings and readings and first check
the separate collar conditions. Different cuts have
disjoint interiors and traces. All pair tests between
changed interiors are automatic. Earlier marks agree
outside the cuts by the first-visit argument in
Lemma~\ref{lem:oldpositions}. The winning conditions
can be tested by restoring just the component of the
corresponding anchor, by Section~\ref{sec:packet}.
Two winners in the same class would be near enough to
give a link. The distributed log differences in that
section give $D_I=\prod_j D_{I_j}$ on the compatible
set, since each anchor sees the same change on restoring
its component alone. The floor and the bound on the
number of affected classes give the inequality. All
remaining factors and the integration variables in
\eqref{eq:inv} separate, including the uniform measures
on readings. This proves \eqref{eq:factorA}, also when
some component admits no restoration. It makes no
assertion about a proper subset of a component.

The slot graph has degree at most $CR^4$. On $J_I=1$
even the shortened annuli through $R/2$ miss all other cuts. The
only estimate we shall need on the old integral at a single
reading is the following one, proved in
Proposition~\ref{prop:upper}.
For $d_*=d_a$ or $d_p$ according to the procedure,
\begin{equation}\label{eq:single}
  Z_1^{\rm acc}:=\int_{\rm shortened}s_v w_1\le
                    e^{-.90d_*m} Z_0^G .
\end{equation}
With this bound we may enlarge to a product of shortened
domains to get $A(I)\le e^{-.895d_*m|I|}$ for
$C\rho<.005d_*$. Here is the precise shortening.
A slot and a reading prescribe the unchanged trace and the
hard local tests in the ideal integral. We distinguish the
trace needed for an interaction from the data held fixed in
an integral. The former fits through $h+r/10$. In the latter
all retained coordinates are parameters. In particular the
physical annulus $3h/2\le |v|\le 3h$ used in
\eqref{eq:graphcount} is prescribed, since $3h<R/2$.
It adds no integration or boundary factor. For $w_1$ require all
old restrictions at the cut, any old marks wholly in the
erased region with the stopping rule, and the old clear
frame through radius $R/2$ with a core trigger. For the
physical case the trigger can lie in a disconnected
component of the old interior. In this shortened integral
it can be checked directly by integrating all the old
contents. For the auxiliary case keep the prescribed full
graph and allow no erasure of a dormant label. Keep
wall and mask restrictions on the needed patches and
the entire numerical acceptance at this one origin in
its own reading, omitting any requirement to win among
competitors. We define this integral at every admissible input
trace, including those for which the ideal integral vanishes.
We may discard a slot by a discrete eligibility test on the trace
alone. In particular we never test $Z_0^G>0$ in the numerator.
It is \eqref{eq:single} that will imply the vanishing of the
numerator when $Z_0^G=0$.

To see why this dominates the corresponding integration
in \eqref{eq:inv}, first consider a family for which
$J_I$ is possible. In a witness the old centers of its
winners are separated by $.94R$. Their retained germs
therefore place the \emph{fixed output} centers at
separations exceeding $.9R$, by their $O(\delta h)$
displacement. This improved separation concerns the
entire family, even when the proposed output slots were
initially only known to be $.24R$ apart. Hence the
shortened tests in that family do not see another erased
interior. This includes the frame mask through $3R/4$,
the local numerical experiment, and the earlier terms
meeting each change. Fixed flags and prescribed frames
can be read on overlapping parts of the unchanged data.
Only the restrictions and numerical factors necessary
for one cut are retained on the right of the domination.
Full eligibility, rawness over the larger ball, conflict
tests, and all comparisons that can use another proposed
interior are paid for by $J_I\le1$ after bounding $D_I$.
The nonnegative integrand then has separate variables
at every shortened test. The product bound follows by
Tonelli and \eqref{eq:single}. For a single forward
acceptance in the zero-denominator argument only the
one-cut containment is needed.

\subsubsection*{Expansion and new marks}

Use the site deletion identity for polymer gases
\cite[(2.42) and (3.3)]{BFP}, as in \cite[Section 5.3]{RD}.
We collect terms in the logarithm
by their exact support, as in \cite[(6.15)]{NR}. Thus
there is only one real coefficient to estimate per connected
set, regardless of its size. Fix the output. On a set $V$
of vertices of its slot graph put
\[
 \Xi_V(z)=\sum_{I\subset V}z^{|I|}A(I).
\]
Restriction to $V$ is only a restriction on the summation.
All the tests for $A(I)$ are made on the original output
with $I$ restored, even those at anchors outside $V$.
For the moment take any complex weights satisfying the
component identity \eqref{eq:factorA}, $A(\varnothing)=1$
and $|A(I)|\le q^{|I|}$. Let $D\le CR^4$ be a fixed upper bound on one plus
the maximum degree. With $N_V[C]$ the closed
neighborhood of $C$ in $V$, one has for $v\in V$
\[
 \Xi_V=\Xi_{V\setminus\{v\}}+
    \sum_{\substack{C\subset V\ {\rm connected}\\v\in C}}
                z^{|C|}A(C)\Xi_{V\setminus N_V[C]} .
\]
Indeed the sum sorts the terms containing $v$ by the
component of $v$. The number of such connected sets of
size $k$ is at most $(4D)^{k-1}$, by recording a rooted
plane spanning tree with neighbor ranks.

For the actual weights take $q=e^{-.895d_*m}$. At $z=1$
each smaller partition function is at most $\Xi_V(1)$.
Thus the conditional probability of a reversal at $v$
satisfies
\begin{equation}\label{eq:undo}
   p_v(V;1)=1-\frac{\Xi_{V\setminus\{v\}}(1)}{\Xi_V(1)}
       \le\frac{q}{1-4Dq}\le2e^{-.89d_*m}.
\end{equation}

\begin{lemma}[Expansion over connected sets]\label{lem:mobius}
For the complex weights above let $r_*=(64Dq)^{-1}>1$.
Each $\Xi_V$ admits a logarithm on $|z|\le r_*$ equal to
zero at zero. For nonempty $C$ put
\[
 c(C)=\sum_{U\subset C}(-1)^{|C|-|U|}\log\Xi_U(1).
\]
Then
\begin{equation}\label{eq:mobius}
  \log\Xi_V(1)=\sum_{\substack{C\subset V\\C\ {\rm connected}}}c(C),
  \qquad |c(C)|\le 2^k k(64Dq)^k,\quad k=|C|.
\end{equation}
\end{lemma}
\begin{proof}
On this disk $\Xi_V/\Xi_{V\setminus\{v\}}$ differs from
one by at most $1/(4D)$. Induct on $|V|$ starting with
$\Xi_\varnothing=1$. In the deletion formula divide by the
nonzero first term. Deleting at most $Dk$ further vertices
from $V\setminus\{v\}$ costs a ratio at most
$(1-1/(4D))^{-Dk}\le2^k$ by induction. The difference is
therefore bounded by
\[
          \sum_{k\ge1}(4D)^{k-1}(2r_*q)^k<1/(4D).
\]
In particular all polynomials are nonzero there and
$|\log\Xi_U|\le |U|/(2D)$ by telescoping.

Define $c_z(C)$ by retaining $z$ in the alternating sum.
If $C$ is disconnected then each logarithm splits over the
components of $C$, so $c_z(C)=0$. Inverting the sum gives
the identity. For a set of size $k$ the Taylor series of
$c_z(C)$ starts in degree at least $k$. Indeed a term in
the formal expansion of $\log\Xi_U$ names a list of nonempty
subsets of $U$. Its contributions cancel unless their
union is $C$, and its degree is their total size. Apply
the maximum modulus principle to $z^{-k}c_z(C)$ to get
the bound.
\end{proof}

Apply the lemma to the actual coefficients. For $k=1$
the whole contribution of a slot is $\log(1+A(\{v\}))$.
For $k\ge2$ distribute $c(C)$ equally over its $k$ roots
and their $|P|$ readings. We specify the list used for this
purpose since the list of available slots can change during
a comparison.

Use a rooted plane tree on $k$ vertices, a rank for each
child and an initial reading, with the search convention of
\cite[Section 9]{H24}. Rank \emph{all} full vertices in each
ball of $C_0R$ full steps by breadth-first discovery, using
the reading transported from the parent. Take a common rank
bound $CR^4$ and the same number $|P|$ of formal readings at
a deficient root. For a connected $C$ with given root and
reading run breadth-first search on the graph induced by
$C$, testing neighbors by increasing rank at each vertex.
The first discovery fixes the parent and the transported
reading used there for the remaining search. Conversely replay a code,
requiring distinct slots and this very tree on their induced
graph. For each $C$, root and reading exactly one code passes.
Give it weight
\[
        \Phi=c(C)/(k|P|).
\]
All other codes have weight zero. In particular only finitely many codes
can have nonzero coefficient at a fixed output before the addition of the positive
tag weights below. By \eqref{eq:clock} and \eqref{eq:mobius},
\[
         |\Phi|\le k^{-1}e^{-.89d_* km},
\]
since $\log(128D)=o(m)$ and $k\le2^k$.

Determine a certificate even for a failed code. Run every
rank search independently of numerical tests and occupancy.
Pad a missing rank by its parent, repeating a deficient root
throughout. Include the ball of radius $CR$ at every occurrence,
all connecting paths and all their terminal lists with fixed
buffers, using just the root and terminal list at a deficient
root. These sets cover the induced graph tests and every
$A(I)$ with $I\subset C$. The restored interiors are inspected
by individual searches and the inner stopping rule, even for
older marks of arbitrary order. No summand in the alternating
sum requires a search about a new root. On the fixed graph
the certificate depends only on the code and reading. The formal
list is the same at every root and, by the plane tree bound,
contains at most $(CR)^{Ck}$ codes of order $k$.

Use $-W_i[v]=\log(1+A_i(\{v\}))$ on a complete, unobstructed
patch. For this definition use a complete developed ball of
radius $C_2R_i$, with $C_2$ large enough for all the individual
searches in a singleton, and ignore older marks. In this
calculation $D_{\{v\}}=1$. Indeed any affected class has
an anchor in the patch and needs a nearby trigger there.
There is none on the output side. On restoration the only
possible triggers there are in the restored core, so any
such class is the winning class, omitted from the rejection
product. For the appearance of an old interior in this
formula we still require that the prescribed center wins.

Define $W_i[v]$ by this formula on complete patches, and by
zero on incomplete patches. For a physical term test legal
distances and the lists locally with the needed buffer. The
patch can be placed in a larger free box, leaving any newly
deficient outer layer beyond all these queries. Thus no
dependence on a global extension is implicit. For auxiliary
terms we construct a smooth extension below. In particular
\eqref{eq:single} is used also on the complete shortened
patch of this singleton. The exceptional correction
$\mathcal E_i=\sum_v(\log(1+A_i(\{v\}))+W_i[v])$, with zero $A_i$ at a
nonslot, is supported near an obstruction
or a wall. In particular $U_i^p=e^{-W_i^p}-1$ is just the
nonnegative singleton coefficient on its regular patch
and is at most $e^{-.85d_p m_i^p}$. For each $k\ge2$ set
\[
  b_{ik}=e^{-.87d_*km_i},\qquad
  T=e^{2 b_{ik}+\Phi}-1,\qquad b_{ik}\le T\le4 b_{ik}.
\]
Subtract $2b_{ik}$ from the log activity for each code at each site.
Put a mark on the full certificate with probability $T/(1+T)$,
independently given the output, including for invalid codes.
Its weight when present is $T$, when absent one. This realizes
$e^\Phi$ exactly. The product density thereby obtained contains
at each earlier grade the rejection product, the regular and
exceptional exponential and the factors of the surviving tags,
read on the surviving prefix. In formulas, if $F_i$ is the
list of surviving ordinary tags of birth $i$, the factor
at this grade apart from the universal site subtraction is
\[
    \mathcal L_i\exp\big(-\sum_v W_i[v]+\mathcal E_i\big)
                 \prod_{\sigma\in F_i}T_{i\sigma}.
\]
Here is the normalization at a fixed output $H$ before the
new tags are drawn. Let $M$ be its number of sites, $V$
the set of slots and $N_{ik}$ the number of formal order
$k$ codes per site, counting every reading and padded rank.
The change in the log site constant is
$\Delta_i=-2\sum_{k\ge2}N_{ik}b_{ik}$. Both this series
and the sum of $T_{i\sigma}$ over all formal codes in
the volume converge by \eqref{eq:clock}. Thus the new tag
set is finite almost surely and
\begin{equation}\label{eq:tagsum}
 e^{M\Delta_i-\sum_v W_i[v]+\mathcal E_i}
       \sum_{F_i\ {\rm finite}}\prod_{\sigma\in F_i}T_{i\sigma}
         =\Xi_V(1).
\end{equation}
Indeed the sum is the product of $1+T_{i\sigma}$ by
monotone convergence. Each $2b_{ik}$ cancels once,
including at invalid codes. The remaining exponent is
the singleton sum plus the sum of $c(C)$ over connected
sets of size at least two. Use \eqref{eq:mobius}. The
identity concerns all tags \emph{at birth}. After another
pass we use the density on the surviving prefix, including
the earlier rejections evaluated at the retained positions.

\subsection{Smoothness of the auxiliary interaction}

We need two derivatives of the interaction produced by the auxiliary
integration. The difficulty is that the width $\varepsilon=t^{-1/4}$
of a contact wall is already very small at the first scale. We use
the construction of \cite[Section 17]{H24} to control the cost of
differentiating a crossing weight.
Numerical tests do not alter discrete orderings, footprints or
lists. A zero numerical weight leaves its slot in place. On a
complete numbered ball let $Q_*$ be the prescribed frame at its
center, not its positional anchor. Require
$t\|Q_v-Q_*\|\le 2r^{-1000}$ through $3R/4$, with full mask
weight up to $r^{-1000}$. Work in relative variables
$t\log(Q_*^{\mathsf T}Q_v)$. Test affine gradients
$Q_*[I+(S+\Omega)/t]$ with $S$ symmetric near $I$ and $\Omega$
skew near zero. Round in a fixed box at mesh $O(r^{-120})$,
including all conjugates by the finite point group. The two
norm tolerances are enlarged by $1/r$ for full weight and
$2/r$ for the end of support. Use the Frobenius norm
and, with $u$ as in Section~\ref{sec:bridge}, the factors
\[
 \mathcal M=\prod_{|v|\le3R/4}
 u\left(\frac{4-r^{2000}t^2\|Q_v-Q_*\|_F^2}{3}\right),
 \qquad
 H_d(W)=u\left(\frac{(d+2/r)^2-\|W\|_F^2}
                   {(d+2/r)^2-(d+1/r)^2}\right).
\]
Use $H_d$ on $S-I$ and $\Omega$ with fixed sufficiently
small tolerances $d$ so the enlarged box still has strictly
positive clearance. This uses squared norms even at zero.
The mesh is fixed in relative axes, and no rounding of a
parameter is differentiated. An accepted candidate rounds
to a fully admitted candidate at every earlier buffered test.
The relative frame difference there costs $O(r^{-1000})$ in
thermal gradient, and the earlier tolerance has a larger
allowance. The effects of rounding a matrix by $\sigma$ on
the centered site and on the block norm divided by the radius
are $O(r\sigma)$ and $O(r^2\sigma)$, respectively, since
there are $O(r^4)$ sites.

We spell out the site, block and window tests of
\cite[Sections 13--14, 17 and 19]{H24}. Use this convention
in both procedures. Let $T$ denote the matrix of the basis
from Section~\ref{sec:dlr}. Fix $0<c_-\le1\le c_+$ with
$c_-|n|_\infty\le|Tn|\le c_+|n|_\infty$, and put
\[
       s=\left\lfloor\frac{\mathcal K r}{10c_+}\right\rfloor.
\]
The round band $c_-s/40\le |v|\le2c_+s$ must be clear.
For the average and site tests use the smaller band
$D_0=\{c_-s/20\le|v|\le1.1c_+s\}$. With $Y_v$ the observed
physical positions and $Y_*$ a retained origin, take
\[
 x_v=t Q_*^{\mathsf T}(Y_v-Y_*)-(tI+S+\Omega)v,\qquad
        w_v=x_v-|D_0|^{-1}\sum_{a\in D_0} x_a .
\]
The count $|D_0|$ here is of lattice sites. In the physical
test replace $Q_*$ by the tested frame and $S+\Omega$ by
$s_i I$, the thermal dilation chosen in \eqref{eq:cal}.
Thus the origin cancels. The sample is the current configuration
on an auxiliary test, and the result of the specified auxiliary
experiment on a physical test.

Use nested cubical annuli in the $n$ coordinates of $v=Tn$,
between radii $s/10$ and $s$. Section~\ref{sec:exchange}
specifies the transition widths and the nesting, with its
radius parameter equal here to $s$. For every inner and
outer cut of its construction allow a window of
$\lfloor s^{.1}\rfloor$ successive integer radii. A cut at
integer $l$ separates layers $\le l$ and $>l$. For each
annulus separately and \emph{every pair} of its allowed
cuts use the specified rectangular partition of mesh
comparable to $s/N_s$. Write $\Pi$ for the operation which
repeats each block average on its block. Require
\[
  |w_v|^2\le s^{.08}\quad(v\in D_0),\qquad
  s^{-2}\|\Pi w\|_2^2\le\epsilon_* m
              \quad\text{for every such partition}.
\]
Additionally each window must have some cut where every
crossing bond has $g_e$ and all
$L\pm(Uz_e)_k$ greater than $s^{-P_0}$ in thermal
units. These are tested on actual positions in their
assigned frames. The number of individual partitions is
polynomial even though the number of simultaneous choices
of one cut in every window can be larger. The latter has
logarithm $O(\log^2(2s))$. All these tests fit a proportional
distance inside the round band, since $\mathcal K$ is taken
large in terms of $c_\pm$.

In the auxiliary case use the smooth step $u$ from
Section~\ref{sec:bridge}, full up to half each upper bound
and zero from the bound, with linear rescaling of the squared
statistic. At a signed margin $a$ use
$u(s^{P_0}a-1)$ separately for every scalar row. A conjunction
of steps is their product and an alternative has weight
one minus the product of the complementary weights. Use the
alternative over cuts within a window, then the product over
windows, then the alternative over masked affine candidates.
Thus positive numerical weight supplies all the data needed
for exchange. Failing to have unit weight at a fully admitted
candidate supplies a failed test with the tightened thresholds
or an outer gate failure. In the physical case use the stated
inequalities directly on a clear observed band.

Write $\beta=e^{-\rho_a m}$. Use the \emph{signed}
clearances $g_e$ and $L\pm(Uz_e)_k$ in thermal length units.
For the gate set
\[
  \sigma=\sup_{\text{free positions}}\min_{e,h} s_{e,h},
\]
where $s_{e,h}$ runs over every row incident to a free
vertex of the cut interior, including internal bonds as
well as crossing bonds. The free positions here are
hypothetical. The gate ignores the actual core. This is a
function only of relative retained coordinates and
frames. The bounded caps and paths to the trace give attainment
when needed. Near positive margins it is Lipschitz in the
supremum norm with constant independent of the number of rows. Indeed use the same filling, and note that a scaled angular derivative
brings a factor $1/t$ on a vector of length $2t+O(L)$.
To smooth $\mathbf1_{\{\sigma>2\beta\}}$, add independent radial
bumps of radius $c\beta$ in the position coordinates $tQ_*^{\mathsf T}Y_v$
of \emph{all} retained trace vertices and in the angular coordinates
$t\log(Q_*^{\mathsf T}Q_v)$ for the prescribed frames other than the
central frame. In the position variables use identical bumps. Equivalently,
if $o$ is used as origin, a difference $x_v=tQ_*^{\mathsf T}(Y_v-Y_o)$
is replaced by
\[
                         x_v+\xi_v-\xi_o .
\]
In particular we also perturb $o$. This describes the same convolution
for every choice of origin and commutes with changes of reading. The
relative perturbations have norm at most $2c\beta$. Choosing $c$ small
allows the preceding Lipschitz estimate to be used without a dependence
on the number of vertices. Differentiate the translated kernels before
passing to relative positions.
This gate is one from $9\beta/4$ and zero below $7\beta/4$.
Also use
\[
               G=\prod_{e\ {\rm crossing}}u(4g_e/\beta-1)
\]
in both the input acceptance and the new integral. Explicitly,
let $D$ be the convolved feasibility test, and for a mesh
point $c=(S,\Omega)$ let $W_c$ be the site, block and
window weight above. On an eligible reading use
\[
 \chi_{A,a}=\mathcal M D\,G_{\rm in}
   \left[1-\prod_c
   \big(1-H_d(S-I)H_d(\Omega) W_c\big)\right].
\]
All angles are prescribed before adding pins. In particular
$G_{\rm in}$ reads the old crossing rows, including their
inner endpoints. The new draw uses $G_{\rm out}$ on the new
rows in its density and normalizer. Neither factor nor any
numerical mask selects the representative of a class.

\paragraph{Positive integration.}
Write $\mathcal P$ locally for any fixed polynomial bound in $R,L,\log(2+t)$.
By \eqref{eq:clock}, $\log \mathcal P=o(m)$ uniformly. Use the estimate
\begin{equation}\label{eq:relative}
 \|D^q f\|\le B^q f(1+|\log f|)^{2q},\qquad q=1,2 ,
\end{equation}
with the right side interpreted as zero at $f=0$.
The following elementary observation keeps the loss polynomial
in the logarithm of a volume.

\begin{lemma}[Derivatives of positive integrals]\label{lem:posint}
Let $0\le f\le1$ be twice continuously differentiable in
the parameters and satisfy \eqref{eq:relative}. A product
of $n$ such factors satisfies the estimate with $B$
replaced by $Cn\max B$. For a fixed positive measure $\mu$
of mass at most $e^H$, $H\ge0$, and the same estimates for
almost all arguments with a common $B$, the integral
$F=\int f\,d\mu$ satisfies \eqref{eq:relative} with
$C(1+H)^2 B$, also when $F>1$.
\end{lemma}
\begin{proof}
For a positive product apply Leibniz' rule and bound
each $|\log f_i|$ by the absolute logarithm of the product.
At a zero the vanishing factor and its first two derivatives
are zero. For the integral the bounds are uniform absolute
majorants at fixed $B$, so differentiation under the integral
is valid and both derivatives vanish if $F=0$. For $F>0$
put $d\nu=f\,d\mu/F$. Under $\nu$ we have
\[
 \nu\{-\log f>H+|\log F|+u\}
 \le \frac{\mu(1)}{F}e^{-H-|\log F|-u}\le e^{-u}
 \qquad(u\ge0).
\]
The moment of order $2q$ of $1+|\log f|$ is therefore
at most $C(1+H+|\log F|)^{2q}$. This proves the claim.
\end{proof}

For a first verification of the hypotheses, $u$, $\phi$
and their complements satisfy \eqref{eq:relative} in their
scalar arguments. At the vanishing end the sizes are
comparable to $e^{-1/x}$ and $x^2 e^{-1/x}$ respectively,
and each differentiation costs at most $C/x^2$ relatively.
For the cap, at normalized distance $x>0$ from the inner
edge, the energy is comparable to $x^4 e^{-1/(4x)}$ with
derivative $O(x^2 e^{-1/(4x)})$ by two integrations of
$b_0''$. At distance $y$ from the outer end it is comparable
to $y^{-100}$ with first and second derivatives bounded by
$Cy^{-101}$ and $Cy^{-102}$. These estimates give
\eqref{eq:relative} for each scalar cap weight and its
complement, including the fixed divisor $|P|$ in the energy.

For a conjunction use the product estimate. For its complement
use
\[
 1-\prod_{i=1}^n f_i=\sum_{i=1}^n(1-f_i)\prod_{j<i} f_j
\]
and apply the integral estimate with counting measure, so that
$H=\log n$. Apply the same two rules to the complements
in an alternative. The nesting depth is bounded, so the
loss remains polynomial. For the feasibility convolution
and its complement keep the indicator or its complement
fixed and differentiate the translated bump kernels. On
a parameter neighborhood use twice the original kernel
boxes as a fixed integration domain and put the kernel
normalizations into the measure. Its log mass is at most
$\mathcal P$. The unnormalized bumps satisfy \eqref{eq:relative}
by the same endpoint estimates.

At fixed physical positions differentiate a frame in coordinates
$Q\exp(H/t)$. Skew symmetry cancels the leading vector $tb$ in
$Dg_e$, giving $|Dg_e|\le CL/t$, $|D^2g_e|\le C/t$ on the
caps. Consequently the narrow tangent wall causes no growing
power of $t$. At a crossing where positional derivatives can
enter, $G>0$ implies $g_e>\beta/4$. Either $\phi$ is already
one or $\varepsilon^{-1}<4/\beta$. The smooth factors thus
satisfy \eqref{eq:relative} with $B=\mathcal P/\beta$. Every uncancelled
physical factor is internal, held fixed in physical coordinates.
The crossing list fits are strict by $L/t=o(\delta)$ and the
fixed paths. In the regular singleton the rejection quotient
equals one, as shown above. On the general output only the
frames vary. In particular, at level $i\le j$ write
$\beta_i=e^{-\rho_a m_i}\ge\beta$. Then
\[
 d_A=\beta_i+(1-\beta_i)|P|^{-1}\sum_a(1-\chi_{A,a}),
 \qquad |\log d_A|\le \rho_a m_i .
\]
Lemma~\ref{lem:posint} gives
$\|D^q\log d_A\|\le \mathcal P\beta_i^{-q}$ for $q=1,2$.
Indeed dividing the bound \eqref{eq:relative} by $d_A$
only leaves powers of $1+\rho_a m_i$, and the square of
the first derivative in the logarithm obeys the same bound
at order two. For the mutual exclusion split write
$1-C\phi=(1-C)+C(1-\phi)$, where $C$ denotes the cap
weight. Its derivatives vanish at the outside endpoints of
the cap. In an inverse integral keep old positions relative
to one retained site fixed in physical axes. Displacing
this common origin translates all old internal positions,
leaving their tests unchanged. No old occupied certificate
crossing the trace can survive. An old factor which might
lose its domain is multiplied by the corresponding raw
weights. At a zero of such a weight its first two derivatives
vanish by \eqref{eq:relative}. The other normalized derivatives
remain bounded on the positive set at fixed level. Hence the
product extends twice continuously differentiably by zero,
as follows by integration on the intervals of positivity
on coordinate lines.

\paragraph{What is held fixed in these differentiations.}
There are two assertions with different domains. For
$A(I)$ at a prescribed output, only the frames vary and
the assertion is needed where the prescribed raw output
weights are positive. For the singleton with no obstruction
on the determining patch, vary also the output positions
in the compatible regular domain. We explain why neither
assertion requires differentiability of any physical
replacement probability with respect to particle positions.

At each retained trace fix one retained site $o$ as origin
of the old integration, using $t(X_x-X_o)$ in \emph{physical}
axes. The label of this site is fixed. Motions of $X_o$ are
then a common translation on the old interior. They are
independent of prescribed frame changes. In particular the
old numerical functions of internal distances, internal
list membership and every measurable physical index that
can be erased are fixed as functions of the integration
variables. For the last statement use the entire determining
patch including unsuccessful searches. While dormant the
index cannot be erased. When active it occupies an enlarged
patch which cannot cross the clear annulus. A retained
physical index is in the common factor, and an absent one
has weight one. The argument also covers a frozen exterior
when the outer parts of the densities have already been
canceled.

The other factors separate as follows.
\begin{itemize}
\item Where a pair test can change with a position parameter,
it is a regular crossing or in the regular collar. In
particular no marked hard contact changes its relative vector
when taking a required position derivative.
The crossing tangent inequality ensures the hard distance.
All fixed-radius stars using both sides are strict on the
nonzero support. Each step there is within $O((L+1)/t)$
of the common frame step by the mask and caps. Enlarging
the bound by any fixed factor for the fixed paths still
gives $o(\delta)$. The motion argument of
Section~\ref{sec:packet} excludes an extra indicator for
a distant pair or for membership of a vertex inside the
surface. For the local singleton use the regular collar
through $3R/4$ for this argument. Thus all remaining
moving crossing restrictions are already carried by
smooth weights.
\item An earlier rejection, exceptional summand or present
tag requiring a nonregular argument can only change on
the inside. An affected obstruction behind the outer
side of the collar would be too far from a changed site
for the earlier individual tests. For a large present tag
the assertion uses the first visit of its entire certificate
to the annulus. Hence the previous derivatives that are
needed for these factors are explicit frame derivatives
at fixed physical positions. Only a regular interaction,
extended to all arguments, can have earlier positional
arguments on both sides. The same reasoning for the new
rejection quotient gives the two cases above, namely an
identical factor one in the regular singleton, and only
frame variations on the general output.
\end{itemize}
These facts permit a fixed measure in the differentiation
of the inverse integral. At an interior argument becoming
inadmissible the vanishing raw factors are retained, as
explained above. We never extend a quotient through a zero
of a canceled exterior weight. The condition on the current
normalizer is dealt with by the gate, separately from the
conditions on the earlier terms.

In all size estimates of the following paragraph first remove
the deterministic site factors on both sides of the auxiliary
quotient. This cancellation is exact for a fixed graph, since
the erased and new label sets coincide, including every
universal subtraction through the preceding level. Thus
$Z_0^G$ here denotes the reduced normalizer and the numerator
has the same reduction. Without this convention its logarithm
could have a term of order $tR^4$, which is too large at the
first auxiliary scale. No such cancellation of the activity
is made in the physical replacement.

On the gate support there is a product box of side $c\beta$
retaining all margins $\ge\beta$ and with $G=1$. Its log volume
has magnitude $O(R^4(1+|\log\beta|))$. The cap exponent there
is at most $C(L/\beta)^{100}$ per row. The rounded wall
also costs at most $C(1+\varepsilon/\beta)$, by integrating
its bump on the middle half of the available interval in
scaled coordinates. This is absorbed in the cap bound. All
these estimates hold in a neighborhood of the gate support
by using margins $3\beta/2$ before placing the product box.
Hence
$|\log Z_0^G|\le \mathcal P\beta^{-100}$, with upper bound also following
from paths to a fixed point. By \eqref{eq:relative} this gives
$|D^q\log Z_0^G|\le \mathcal P\beta^{-201q}$. For a component of $k$
slots the pre-division measure has log mass $O(k\mathcal P)$. Use boxes
of side $CtR$ for old thermal coordinates, fixed majorants for
bounded terms and the summable products of $1+4b_{il}$ over
older code choices. Include the rejection quotient bound in the
majorant. Previously differentiated tags have summable logarithmic
derivative bounds, so their product can be treated as one factor.
Indeed use $4b_{ik}$ in the fixed measure and $T/(4b_{ik})$
in this product for each present tag. The bounds for log
derivatives summed over all possible codes converge by
\eqref{eq:clock}. This avoids imposing a bound on the number
of tags that occur. Individual earlier exceptional summands
are bounded together with their explicit frame derivatives
by $2e^{-.85d_a m_i^a}$, as checked below.
To see explicitly why the derivative cost does not multiply
through the levels, let $F$ be the unnormalized numerator of
$A$ with the $k$ denominators omitted, at fixed readings.
The number of changed old rejection and singleton occurrences
is at most $Ck(1+j)R^4$ up to a fixed range multiplier,
since the number per level is bounded per site and only
$k$ determining regions can change. Their products, the
normalized tag factor and the current rejection quotient have
log derivatives bounded by $k^C \mathcal P\beta^{-q}$ by summation.
Here $e^{-\rho_a m_i}\ge\beta$ for $i\le j$. The remaining
nonconstant factors are at most $k\mathcal P$ raw and numerical
weights. Positive integration thus gives, for $F>0$,
\[
 \|D^qF\|/F\le k^C \mathcal P\beta^{-q}(1+|\log F|)^{2q},\qquad
       |\log F-\log A|\le k\mathcal P\beta^{-100}.
\]
The fixed measure can be taken on a common box for parameters
near the point. A path of $O(R)$ steps to a retained vertex
bounds every old relative thermal coordinate by $CtR$ on
the entire support. Hence the log volume per coordinate
costs only $O(\log(2+tR))$. A discrete change of frame
reading is never differentiated. The quotient rule, including
the second derivative of the exponential of the negative
sum of the log normalizers, therefore costs at most
$\beta^{-402}$ up to the polynomial and logarithmic terms.
With slack, as in \cite[Section 17, component estimate]{H24},
this gives
\[
 \|D^q A\|\le k^C \mathcal P e^{404\rho_a m} A(1+|\log A|)^4 .
\]
Here $A$ temporarily denotes the contribution before
averaging the readings. The product bound
$A\le e^{-.895d_a km}$ holds already with the readings
fixed, since \eqref{eq:single} is a one-reading inequality.
Choose $404\rho_a<.001d_a$. For $u>3$ the function
$e^{-u}(1+u)^4$ is decreasing. Applying this at
$u=-\log A$ and using $\log\mathcal P=o(m)$ bounds both
derivatives by $e^{-.885d_a km}$. This is preserved by
averaging.

To differentiate \eqref{eq:mobius}, fix a unit direction
in the frame variables and denote its first and second
derivatives by primes. For $|\zeta|\le1$ replace each
connected weight $A(C)$ by
\[
    A(C)+\zeta A'(C)+\tfrac12\zeta^2 A''(C)
\]
and extend to disconnected sets by products. This agrees
through order two with the variation of every $A(I)$, since
the graph is fixed and \eqref{eq:factorA} holds throughout.
These complex weights obey the hypothesis of
Lemma~\ref{lem:mobius} with $q=e^{-.884d_a m}$. The logarithms
chosen there are analytic in $\zeta$ by the same telescoping
formula. Thus the resulting $\Phi(\zeta)$ has modulus at most
$e^{-.881d_a km}$ on the unit disk, by \eqref{eq:clock}.
Its first two derivatives at zero are the actual directional
derivatives. Cauchy's estimate and symmetry of the Hessian
give $\|D^q\Phi\|\le e^{-.88d_a km}$ for $q=1,2$.
For the singleton the chain rule for $\log(1+A)$ has the
same bound, also in the compatible position variables.
Indeed on the nonnegative half-line the first two
logarithmic derivatives of $1+A$ with respect to $A$
have absolute value at most one.
Consequently
\[
 \frac{\|D^q T\|}{T}
 \le C\,e^{.87d_a km}
       \big(\|D^q\Phi\|+\mathbf1_{q=2}\|D\Phi\|^2\big)
 \le e^{-.005d_a km},\qquad q=1,2 .
\]
This closes the bound used for the earlier tags.

Finally the regular singleton needs a genuine extension to
independent increments. Here one must separate the numerical
arguments from the larger graph used to choose the representative.
Only use the internal contacts and frames of the material ball
of radius $3R/4$ in the extension. Indeed, in the singleton
on the unobstructed patch the rejection quotient is one.
The full output has no old trigger in the determining region.
The first possible new old-side trigger is in the restored
core. Its old certificates are excluded at their first visit
to the clear annulus, and every interaction with an interior
argument has reach much smaller than the trace width. The
comparison with competitors at larger radii uses the supplied
lists and the core flags, with no numerical data there.
In particular the frame mask need not extend to those larger
radii. For the size bound we retain the shortened test through
$R/2$ with its buffers and the frame mask through $3R/4$.
In anchor coordinates project the edge
array onto the space of gradients. Relative positions are recovered
by tree integration at polynomial cost. The compatible constraints
$l_i\le0$ are affine at each fixed frame, with a common strict
interior point $q^*_e=b_e$ of margin at least one.
Indeed the relative rotations satisfy $t|U_e-I|\le Cr^{-1000}$
on a slightly larger mask, so the lower clearance there
is $2+O(r^{-1000})$ and every cap clearance is at least
$L-3$. Projecting first preserves $q^*$ as the increments
of the identity placement.

Here are details of the extension across simultaneous
equalities, following Hestenes~\cite{Hestenes} and
\cite[Section 17]{H24}. Write $F(q,\theta)$ for the
regular singleton in the interior, with $\theta$ denoting
the scaled frame variables. Its derivatives through order
two have continuous limits on the closure. Indeed in the
integral with the common exterior canceled the same fixed
measure and derivative majorants apply up to the limiting
trace. Each old term reaching the end of its domain has
its vanishing raw factors. The gate keeps the denominator
positive on a neighborhood of its support, and off that
support the term is zero.

For $0<\sigma<1/64$ put
\[
 d_\sigma=\left(\sigma^4+\sum_i(l_i)_+^4\right)^{1/4},
 \qquad q_j=q+2j d_\sigma(q^*-q),\quad j=1,2,3 .
\]
When $d_\sigma<1/16$ all three arguments are strictly
interior since $l_i(q_j,\theta)\le d_\sigma-2j d_\sigma$
by affinity and the unit margin. Use the $C^2$ function
\[
 F_\sigma=u(2-32d_\sigma)
    \big(3F(q_1,\theta)-3F(q_2,\theta)+F(q_3,\theta)\big)
\]
there and zero elsewhere. On this strip the caps bound
$|q|$ by $\mathcal P$. Differentiating $d_\sigma^4$ once
and twice gives bounds $\mathcal P d_\sigma^3$ and
$\mathcal P d_\sigma^2$, respectively. Hence
$|Dq_j|\le\mathcal P$ and $|D^2q_j|\le\mathcal P/d_\sigma$.

We show convergence in $C^2$ on compact sets as
$\sigma\downarrow0$. Only sequences with $d_\sigma\to0$
need checking. At each such evaluation freeze the joint
quadratic Taylor polynomial of $F$ at $(q_1,\theta)$.
The coefficients $3,-3,1$ have moments $1,0,0$ in degrees
zero through two at $1,2,3$. Their combination reproduces
the frozen polynomial at $(q,\theta)$ identically, including
after differentiation. For the residual, Taylor's formula
on the interior segment from $q_1$ to $q_3$ bounds its
derivatives of orders $a=0,1,2$ at the three arguments by
\[
           \mathcal P d_\sigma^{2-a}\omega_2(\mathcal P d_\sigma),
\]
where $\omega_2$ is a modulus of continuity of the joint
Hessian on the closed patch. The factor $1/d_\sigma$ from
$D^2q_j$ thus cancels against the first derivative remainder.
The values and derivatives converge to the interior limits
along every sequence approaching a point of the closed
domain. This proves local uniform convergence through order
two. The limit agrees with $F$ on the interior. Using twice
the Hessian bound in place of its modulus gives at most a
polynomial loss in the $C^2$ norm, including mixed derivatives.

For independent matrix offsets $H_v$, use the polar
factor of $I+H_v/t$ with a smooth cutoff near the orthogonal
group, and cut off independent vectors beyond twice the cap
bound. All costs are polynomial, including changes of frame
on vectors of thermal length $O(t)$. Average over material
readings. Hence the final $C^2$ norm is at most
$e^{-.85 d_a m}$, uniformly.

More explicitly use the central frame $Q_*$ as the frame of
reference, independently of the retained position used as origin. Put
$U_v=\operatorname{polar}(I+H_v/t)$ and let $U_e$ be the geodesic
midpoint of the two endpoint frames. Set $U_*=I$ at the center.
Use the polar operation only where
$\|(I+H_v/t)^{\mathsf T}(I+H_v/t)-I\|<1/2$, with cutoff
zero already from $1/3$. The midpoint and the logarithms
of the frames are needed only in a slightly enlarged frame
mask. Before projection onto gradients use the array
\[
 q_e=U_e(z_e+tb_e)-tb_e .
\]
On compatible arguments this is a gradient, and the
inequalities used above are precisely
\[
 n_e\cdot y_e\ge0,\qquad |(Uy_e)_k|\le L,\qquad
 y_e=U_e^{\mathsf T}(q_e+tb_e)-tb_e,\quad U\in P .
\]
Here $n_e=b_e/2$ is the unit normal of the reference bond and
$P$ is the point group. By the short path bound, the compatible
positions differ from the anchor placement by relative error
$O(L/t)$ on pairs in the buffered ball. Together with the frame
mask this supplies the numerical data for the shortened estimate,
independently of representability in any larger
packing. The cutoff on $z_e$ is one on the closed cap set.
The first and second derivatives of polar projection in
$H_v$ are $O(t^{-1})$ and $O(t^{-2})$, canceling the cost
of the large vector $tb_e$ in first derivatives. Conjugating
relative matrices by a material symmetry and applying the
same symmetry to edge vectors, with a sign on a reversed edge,
commutes with the projection. This justifies averaging the
extension over readings. Even on a marked output the true
increments are at most $Ct$ in thermal units, so explicit
frame differentiation preserves the stated bounds using
the slack between $.88$ and $.85$. Adding the actual
singleton proves the asserted exceptional summand estimate.
These derivative estimates use
\eqref{eq:single} only at the current grade after it has been
proved using the earlier smooth interactions.

\subsection{Temporary walls and simultaneous observations}
A physical test observes a packing after a local auxiliary calculation.
Several such tests can occur in the same integral and observe different
stages of the calculation. We prove \eqref{eq:jointdom}, which allows
us to make all these observations in a single run. A fixed error per
site of the observed region would be too expensive. We follow
\cite[Sections 10 and 19]{H24}.

At the start of the auxiliary calculation split each physical
$1+U_i^p$ into absence and presence. Given the positions,
presence has probability $U_i^p/(1+U_i^p)$. Its patch is
fixed before sampling. A present index blocks moves meeting
this patch until time $b=h(i)+1$. Then it becomes an erasable
occupation enlarged by $C_{\rm prop}R^a_{b-1}$. Use graph distance for this enlargement. On the fixed graph
the initial patch $D_\alpha$ of a physical index $\alpha$
of birth $i$ includes its search buffers, is connected and
has diameter at most $C_p R_{b-1}^a$, since
$r_i^p=C_* R_{h(i)}^a$. Keep the index even if its presence
has weight zero. Write $V_\alpha$ for the enlarged footprint
and $b_\alpha$ for the activation time. On the auxiliary graph
let $P_l^{\rm fix}$ be the set of fixed prohibitions at time $l$.
These sets increase. They include the geometric pins and
any frozen exterior from the start, and an observed band
from its observation time onward. If the boundary convention
omits an index, include its patch from the first time it
could be erased.

Here are the two sets of flags used on a prefix. Let $C$
be the endpoints of its complementary edges, $F_i$ its
surviving ordinary marks of birth $i$ with certificates
$D_\sigma$, and $I$ its surviving physical indices. At
the test of level $l$ use
\begin{equation}\label{eq:flags}
\begin{aligned}
 \mathcal P_l &= P_l^{\rm fix}\ \cup\
                  \bigcup_{\alpha\in I:\ b_\alpha>l} D_\alpha ,
 &\qquad& \text{prohibition},\\
 \mathcal U_l &= C\ \cup\
       \bigcup_{i<l}\ \bigcup_{\sigma\in F_i} D_\sigma
         \ \cup\!\!\!\bigcup_{\alpha\in I:\ b_\alpha\le l} V_\alpha ,
 &&\text{occupation}.
\end{aligned}
\end{equation}
Test $\mathcal P_l$ on the entire determining neighborhood
of a proposed move, taking the fixed search sets of
Lemma~\ref{lem:queries} even when tests stop early. Use $\mathcal U_l$ for the core and
annulus tests. A site can have both flags. A fixed prohibition
alone supplies no trigger. In an inverse integral use the
sets of the reconstructed predecessor wherever that input
is requested. A dormant index meeting the determining
neighborhood would prohibit this predecessor's move, so
it cannot occur among the contents integrated out by a
successful move.

In particular the unobstructed regular rules up
to birth $h(i)-1$ do not depend on physical indices of birth
$\ge i$. Absent ones have weight one and outside data cancel.
This proves consistency of the homogeneous
potentials. More explicitly, keep the code lists and rank bounds
fixed independently of the stopping time. At auxiliary pass $\ell$
a physical index of birth $k$ can be erased only if $h(k)+1\le\ell$.
Its enlarged support then has radius at most
$(C_p+2C_{\rm prop})R_{\ell-1}^a<r_\ell^a/1000$.
Consequently the terms at passes $\ell<h(i)$ on a clear patch are
identical for stops $i$ and $j>i$, by induction on $\ell$.

For clarity let $p^{(j)}(s)=(H_j+f_j(s))/(1+s/t)^4$ on the
fixed interval of Section~\ref{sec:master}. Comparing the two
homogeneous integrands at the same $s$ before the volume limit gives
\[
 \Delta_{ij}:=\|p^{(j)}-p^{(i)}\|_\infty
 \le C\sum_{\ell\ge h(i)}e^{-c m_\ell^a}
       +C\sum_{k\ge i}e^{-c m_k^p}
 \le C'e^{-c'm_{h(i)}^a}.
\]
The first inequality bounds the change of the exponent per site,
including the site constants. Fixed powers of the ranges in the
incidence counts are absorbed by \eqref{eq:clock}. This argument
does not differentiate the physical terms.
If $-\kappa$ bounds the second derivative from above, then
$\kappa|s_i-s_j|^2/2\le p^{(i)}(s_i)-p^{(i)}(s_j)\le2\Delta_{ij}$.
Together with $|p_i-p_j|\le\Delta_{ij}$, this gives
\begin{equation}\label{eq:drift}
 |p_j-p_i|+|s_j-s_i|^2\le Ce^{-c m_{h(i)}^a},\qquad
 (r_i^p)^4|s_j-s_i|^2=o(m_i^p).
\end{equation}

\paragraph{Activation times.}
The state at time $q$ has completed exactly the passes
$0,\ldots,q-1$ and includes activations due at $q$.
For a physical birth $i$ abbreviate $d=h(i)$ in this
paragraph. In an auxiliary run long enough to contain the
index the following conventions apply.
\[
\begin{array}{c|l|l}
  \text{time of test}&\text{index if still present}
                    &\text{effect on a proposed erasure}\\ \hline
 0\le q\le d&\text{initial patch}&
                \text{prohibits a move touching it}\\
 q=d+1&\text{enlarged footprint}&
                \text{first possible erasure}\\
 q>d+1&\text{enlarged footprint}&
                \text{same test if it survives}
\end{array}
\]
In particular, at time $H=h(j)$ all indices supplied
by births $i<j$ have reached activation, since
$H-d=j-i$. For $i=j-1$ there has been no opportunity
to erase the index. Its activation still matters to
the terminal selection and to the observation at $H$.
There is no index of birth $j$ in this run. This
explains why the homogeneous integral through time
$H$ can be used to define the new physical rule before
that rule has produced any new terms.

In the later upper estimate an artificial occupation
inserted at $d+1$ is counted with the births following
pass $d$. It first affects tests at $d+1$. Its diameter
is $O(R_d^a)$ and its assigned mass $2m_d^a$ exceeds
$m_{d+1}^a$ because $\tau<2$. An ordinary mark of
order two or more from pass $d$ has the same timing
and mass at least $1.4m_d^a$. These statements concern
the first test of the enlarged occupation. They do not
discard the effect of the earlier prohibitions. The
comparison of histories below pays for removing those
before using this count.
\begin{lemma}[Which earlier flags can change]\label{lem:prefix}
For $0\le q\le l$ let $\mathcal P_q^{[l]},\mathcal U_q^{[l]}$
be the flags \eqref{eq:flags} at time $q$ computed with the
lists surviving at time $l$. In particular only ordinary
marks of birth $<q$ contribute, and a physical index uses
$D_\alpha$ or $V_\alpha$ according to its status at $q$.
Write $S_l$ for the union of the interiors replaced by
pass $l$ on the fixed graph. Then
\begin{equation}\label{eq:prefix}
 \mathcal P_q^{[l+1]}=P_q^{\rm fix}\cup
                       (\mathcal P_q^{[l]}\setminus S_l),\qquad
 \mathcal U_q^{[l+1]}=\mathcal U_q^{[l]}\setminus S_l
                 \qquad(0\le q\le l).
\end{equation}
In particular the positions and both flags of time $q$ on
any $D\subset P_q^{\rm fix}$ can be read at any later time.
\end{lemma}
\begin{proof}
Every complementary edge, active footprint or ordinary
certificate meeting a replaced interior is wholly in
that interior. Otherwise a path of the object would
meet the clear band. All these objects are erased. A
dormant patch cannot meet the interior at all. Each
object's contribution at any earlier time is a subset
of its present support, since $D_\alpha\subset V_\alpha$.
The new filling has no earlier marks or complementary
edges and the new tosses have birth $l$. This gives
\eqref{eq:prefix} without testing how many objects cover
a given site. Since $P_q^{\rm fix}\subset P_l^{\rm fix}$,
the set $S_l$ misses $D$.

For the new column $q=l+1$, take the occupation in
\eqref{eq:prefix} for $q=l$ and add the newly issued
certificates and the enlarged footprints due at $l+1$.
Take $P_{l+1}^{\rm fix}$ and the still dormant patches
for the prohibitions. Both the newly active and the still
dormant indices are read directly from the original
tosses, since none was erasable through pass $l$.
For instance, upon activation one must recompute the
union of the dormant patches. Subtracting the whole
patch that just became active could remove another
index's prohibition on the overlap.
\end{proof}

\begin{lemma}[Local determination on the auxiliary graph]\label{lem:queries}
Fix the lists, readings, lifts, frames, allowed physical indices
and schedule of fixed prohibitions. An individual move at pass
$l$ uses a neighborhood of radius $C R_l^a$. One coefficient
of order $k$ at that pass is determined on the union of such
neighborhoods about its $k$ occurrences, joined by the paths of
the code. These sets can be specified before seeing the positions
or the flags. Besides positions one need only read the flags
of occupation and prohibition on the required surviving prefixes
and the local edge splits. The radius constant is independent
of $B$ sufficiently large and of the orders of the marks
in the preceding integrals.
\end{lemma}

\begin{proof}
Use the full balls in the construction of a certificate,
including ranks that fail. For an individual move include
all possible competitors, even if a nearer test ends the
search. Their origins are found from a common reference site.
Every comparison, mask, gate and filling uses a bounded
number of successive searches of radius $O(R_l^a)$, with
arbitrarily many alternatives in parallel. The regular
interactions used in the filling come from lower levels.

For a component integral fix the proposed readings. Tests of
compatibility and the changed log rejections use only these
searches about the occurrences by Section~\ref{sec:packet}.
In \eqref{eq:inv} the surviving output must be clear on
each half ball. An old presence from outside that could
change an interior factor would have to enter that ball.
Its weight is therefore never requested. One can test the
flags without finding the root of any presence. The old
objects in the integrated interiors, on the other hand,
are summed afresh. In deciding whether to admit one of
them, examine the determining paths starting inside and
exclude it as soon as the certificate reaches the clear
annulus. If admitted, its entire coefficient is determined
inside the annulus's inner boundary by induction on the pass.
In particular the sum over old orders requires no bound on
their maximum. This applies also to a failed code. A physical
index possibly erased here has its full support of radius
less than $r_l^a/1000$ by the activation rule. At $l=0$
there is no such index. Earlier rejections use the flags
at their own prefix, with the hypothetical interior inserted
there. A dormant index touching a move would prohibit it
and only its flag is needed.

Thus along any chain of remaining queries the level strictly
decreases, with extra radius at most $C\sum_{q<l}R_q^a$.
Equivalently a bound $D R_l^a$ closes by taking $D$ twice
the direct search constant and $B$ large. For a connected set
all its subsets use only these same neighborhoods.
This proves the claim for each integrand with the interior
variables as parameters, hence for the integral and its
normalizer with the zero convention. Reading a prefix does
not require generating the history that led to it.
\end{proof}
\subsubsection*{Observation times and candidate readings}
At a physical test of grade $i$ use a finite net of $O(4)$
with mesh at most $c\,t^{-1}\sqrt{\xi m_i^p/s^4}$, left
rotated by an independent Haar element, retaining the required
determinant component. Here $s$ is a constant multiple of
$r_i^p$ as in \cite[Section 19]{H24}. In the reading with basis
matrix $T$ take constants $c_\pm$ bounding $|Tn|/|n|_\infty$
below and above, and $s=\lfloor\mathcal K r_i^p/(10c_+)\rfloor$.
The windows lie between cubical radii $s/10$ and $s$. Observe
the round band $c_-s/40\le |v|\le2c_+s$ and take as determining
region $c_-s/80\le |v|\le3c_+s$. These are in the clear
frame for large $\mathcal K$. In a current insertion the inner
auxiliary separating surface lies between $1.4c_+s$ and $1.6c_+s$.
We record the separation used below. Retain one reading
per earlier rejection for which we use a test, and the
current reading if there is one. For any two such tests
the determining regions are separated by at least
$c\max(s,s')$ steps even in the graph of \emph{all} listed
edges. To see this use a single witnessing placement before
the auxiliary calculation. At a given physical prefix an
inner trigger is within $1.05r$ of the center. This trigger
is still present at every later prefix in this comparison.
Indeed the densities use one configuration with increasing
sets of surviving births, so that no earlier birth being
read is deleted. Deficiencies do not change with this
restriction. For equal grades use the separation of distinct
classes. For $r'<r$ the smaller test's whole determining
region is within $C\mathcal K r'$ of its trigger. The
latter is either within $1.05r$ of the larger center or
outside $.45R$, even using the shortened frame. The
larger determining region lies between $c_-s/100$ and
$4c_+s$ from its center by the shell estimate of
Section~\ref{sec:packet}. Choose $\mathcal K$ sufficiently
large and then $B$ sufficiently large. This gives the
claimed gap in physical distance. Every listed step in
the witness has bounded length, which gives the graph
bound without any inverse development between the two
regions. The same argument puts earlier inner readings
inside the hole of the current band.

These regions and their addresses are fixed given the
graph, surviving physical flags and readings. Indeed class
membership is tested by the common reference labels of
Section~\ref{sec:packet}. Extension, comparison of origins
and the choice of the first one use just the lists with
these labels. Physical centers were used to prove separation
and need not be measured again.

Each candidate observes an independent local auxiliary run at
time $h(i)$, after exactly $h(i)$ moves of the sequence
(counting simultaneous replacements as one pass) and the
activations then due. Use the physical terms of births $<i$
and the constant candidate gauge. All orientation candidates
use that reading's coordinates. Under any physical orthogonal
change $W$ multiply the Haar element on the left by $W$,
so the averaged rule is equivariant also for negative
determinants. The mesh can be obtained by covering bounded
matrix entries with cubes and selecting one representative in
each intersected cube. Opposite components have operator
distance two, so restricting to the recorded sign gives a
net on that component. Failure means a surviving occupation
on the band or failure of a numerical test there at dilation
$a_i$ and threshold $\epsilon_p m_i^p$. The rejection probability,
before averaging the reading and Haar element, is
\[
 e^{-\rho_p m_i^p}+(1-e^{-\rho_p m_i^p})
              \prod_Q \Pr\{\text{failure at }Q\mid X\}.
\]
For the current success sum over a successful candidate and
a bin of width $s^{-2}$ for the common translation of the
observed positions, using a numbered point of the fixed
physical trace for $Y_*$. This point is distinct from the
distant anchor identifying a candidate reading. Only this
upper bound uses the bin. For the numerical tests themselves
the choice of origin drops out. The logarithmic cost is
$O(\log(2+ts))=o(m_i^p)$. For each earlier rejection retain
the floor or just one failure factor, chosen from the comparison
map using the geometric pins and the current bin, before
specifying the auxiliary marks. The map construction of
\cite[Section 8]{H24} is applicable if the success has positive
mass. A successful local sample witnesses nonemptiness of the
class in Section~\ref{sec:gauge}. At fixed graph, geometric pins,
trace, readings, Haar elements and current candidate and bin,
the class and our choice from it are independent of all free
positions and auxiliary randomness. The earlier candidates are
therefore fixed throughout that integral. Net rounding and
\eqref{eq:drift} cost $C\xi m_i^p+o(m_i^p)$ in squared thermal
gradients.

\subsubsection*{A conditional integral for simultaneous tests}
Fix the physical positions. For each retained test $u$ let
$i_u,h_u=h(i_u),s_u,D_u,D_u^+$ be its grade, observation time,
size, observed band and determining region. Write $O_u$ for the
positions and union of occupied vertices read on $D_u$ at
$h_u$. In its local run at $l<h=h_u$ omit newly issued
ordinary marks of orders $k$ with $CkR_l^a>c_*s_u2^{l-h}$,
where $C$ bounds the diameter of an entire certificate per
occurrence. The restriction is on newly issued random marks
only. Coefficients still sum over all old contents.

Use on the whole graph the list of the integral and the
chosen candidate frame throughout each $D_u^+$. There are no
geometric pins or earlier fixed prohibitions in these regions.
Run to $J\ge\max h_u$, protecting $D_u$ from $h_u$ onwards
regardless of the observed value. Write $d_{\rm list}$ for
distance using all listed edges of the fixed graph, with
distance infinity between components. Use this distance for
neighborhoods of sets in the following two comparisons,
including the enlargements at activation. The sets $D_u,D_u^+$
are sets of labels fixed by the readings. In particular neither
the neighborhoods nor their centers move with the auxiliary
positions. Let $\mathcal N$ require that at $J$, for every $u$,
each surviving physical index $\alpha$ of birth $k\ge i_u$
with center $v_\alpha$ satisfies
\[
 d_{\rm list}(v_\alpha,D_u^+)>C_{\mathcal N}R_{h(k)}^a ,
\]
with $C_{\mathcal N}$ larger than ten times the footprint constant.
Write $\mathbb E_{\rm all}$ for the conditional expectation under
this run. For any $q$ tests and nonnegative Borel functions
$f_u$ we claim
\begin{equation}\label{eq:joint}
 \prod_{u=1}^q\mathbb E_{{\rm loc},u} f_u(O_u)\le
 e^{o(1)q}\mathbb E_{\rm all}
        \left[{\bf1}_{\mathcal N}\prod_{u=1}^q f_u(O_u)\right].
\end{equation}
The tests relevant to the comparison are failures or a success
with a specified translation bin. The product on the left is
conditional on the original positions. It is important to apply
this inequality before subdividing by the auxiliary marks.
For the success bin keep the original trace site $Y_*$ fixed
in both tests of $O_u$. It is an external parameter, never
redrawn from the observed band. Use the candidate frame on
all of $D_u^+$ for the backward queries, with protection
imposed only on $D_u$ from the stated time.

We will need the following comparison of the joint laws since the
later integrations may use several observations at once. At fixed
physical positions let $\mathbb P$ be the law of the global
experiment, $\pi_u$ the indicated local observation law, and
$O$ the vector of all readings.
\begin{lemma}[Simultaneous observations]\label{lem:joint}
For any nonnegative measurable function $f$ of the observations,
\begin{equation}\label{eq:jointdom}
  \int f\,d\bigotimes_u\pi_u\ \le\
     \exp\!\left(C\sum_u e^{-c m^a_{h_u}}\right)
     \mathbb E_{\mathbb P}\big[{\bf1}_{\mathcal N}f(O)\big].
\end{equation}
Here the product is at the chosen physical positions, which
need not be independent in disjoint regions.
\end{lemma}

\begin{proof}
Work backwards, using deterministic supersets of
the possible queries. For the positions and all columns
of flags at a requested site use Lemma~\ref{lem:prefix}.
Thus for time $l+1$ a query of an older column needs
only its previous entry at that site and the decision
whether the site belongs to $S_l$. To assemble the new
column read activations and dormant flags from the
original physical coins. In the shorter list the ranges of these
initial queries, including the calculations of their
probabilities, are at most $CR_{h-1}^a$. They are terminal
queries and do not cost an additional layer at each backward
step. Take the full certificates of all allowed coins of
birth $l$ reaching a requested site. These cost at most
$c_*s2^{l-h}$ in radius, including the earlier flags they
need. Take every move that could affect a position or such
a flag and include its decision and draw queries. These cost
$CR_l^a$, since an erasure of any mark touching the region
requires a move reaching it. Include the initial edge splits
at the end. Thus tracing backwards costs at most
$CR_{h-1}^a+C\sum_{l<h}(R_l^a+c_*s2^{l-h})$ in radius,
including the last queries of the original physical tosses.
Take $c_*$ small and $B$ large. Thus the determining regions
contain the entire sets of required queries. This also defines
the local laws without any dependence on a distant boundary.
One may use a larger annulus with a frozen collar and full
coefficient formulas there. Every realized move glues back
to the original graph. Positive local probability of a success
in a bin therefore supplies the legal witness used to choose
the comparison map.

In the global experiment force absence at the initial toss
of every physical index listed by $\mathcal N$. At $l<h_u$
force absence of all the omitted long codes meeting that
band's region of queries for birth $l$. Use the union of
these prescriptions. An initial toss of birth $k$ suppressed
for $u$ and needed by $u'$ would have $i_u\le k<i_{u'}$.
By the ranges of its queries and its enlargement this
would give
\[
 c s_{u'}\le d_{\rm list}(D_u^+,D_{u'}^+)
 \le (C_{\mathcal N}+C)R^a_{h(k)}
 \le (C_{\mathcal N}+C)B^{-1}R^a_{h_{u'}},
\]
impossible since $s_{u'}\asymp R^a_{h_{u'}}$. An ordinary
coin needed by another test has its entire footprint inside
that test's separate determining region. Before each observation
the omitted physical tosses would be dormant. With their
flags absent they have no effect on the numerical kernels,
including inside earlier coefficients, since a dormant label
cannot occur among objects erased by a move.
The log likelihood cost per test is at most
\[
 C\sum_{k\ge i}(s+R_k^p)^C e^{-c m_k^p}
 +C\sum_{l<h}\sum_{k\ge c'(B/2)^{h-l}}
       (s+kR_l^a)^C (CR_l^a)^{Ck}e^{-c k m_l^a}=o(1).
\]
For the second sum $km_l^a\ge c'm_h^a(B/(2\tau))^{h-l}$
and $\log s\le\log R_l^a+C\log(2+k)$. Absorb the
counting factors in half the exponent by \eqref{eq:clock}.
Summing first over $k$ as a geometric tail, then over
$h-l\ge1$, gives $C e^{-c_1 m_h^a}$. In the first sum
$s\le C R_i^p$ and $m_i^p\ge m_h^a/(\tau\zeta)$, giving
the same estimate with a possibly smaller exponent.

Here is a precise density argument for those forced outcomes.
Denote the union of the prescribed physical absences by $I_0$
and the union of prescribed ordinary absences just after
moves of level $l$ by $I_{l+1}$. These are deterministic
lists at the data being held fixed. Let $H$ be the event
of absence on all of them, and let $p_\alpha$ be the
conditional probability of presence given the state just
before the corresponding family of independent tosses.
Write $\mathbb Q$ for the process in which these tosses
are set to absence and all other transition kernels are
unchanged on their actual input states. On the space of states
and recorded outcomes, with the random variables used to
generate the outcomes integrated out, we have
\[
 \frac{d\mathbb Q}{d\mathbb P}=
 {\bf1}_H\prod_{d=0}^J\prod_{\alpha\in I_d}(1-p_\alpha)^{-1}
 \le {\bf1}_{\mathcal N}\exp\!\left(C\sum_u e^{-c m^a_{h_u}}\right).
\]
In each family this follows by independence conditional on
the state. In a countable family the product of the absence
probabilities is positive by the summable bounds just
proved. Conditioning that family on the prescribed absences
retains the product measure on the rest, first on cylinders
and then on all events. The displayed identity follows by
iteration over the finitely many families. In particular
$\mathbb Q$ need not agree with the global process conditioned
on the single event $H$, since the denominators can depend
on the intermediate states.

Use independent uniforms indexed by levels and graph
addresses, identifying a class by its least center in a fixed
enumeration before its choice of reading. Progressing forward
over the sites requested in the backward calculation, the
retained queries of one observation have exactly their local
kernels under $\mathbb Q$. Distinct experiments use disjoint
sets of uniforms, since a needed random toss for one was
never suppressed for another, and the determining regions
are disjoint. Thus the law of $O$ under $\mathbb Q$ is
$\bigotimes_u\pi_u$. This proves \eqref{eq:jointdom} and
in particular \eqref{eq:joint}. In fact, writing $Y^{[l]}$
for the positions at time $l$, the observation identity is
\[
 O_u=\left.(Y^{[h_u]},\mathcal U_{h_u}^{[h_u]})\right|_{D_u}
     =\left.(Y^{[J]},\mathcal U_{h_u}^{[J]})\right|_{D_u}.
\]
This is pathwise by Lemma~\ref{lem:prefix}. Using the current
occupation $\mathcal U_J^{[J]}$ in the last expression would
also count later marks and activations.
\end{proof}
We next pass from these observations to the densities on which
we shall perform the exchange. There are two distinct issues.
At the time of activation an index has already affected the law
of the positions. Later, even a density factor centered far
away can read a position that has changed. We first compare
the two histories, then the products multiplying their laws.
We return to the choice of exterior after both comparisons.
\subsection{Comparison at the time of activation}\label{sec:activ}

Fix the graph, lifts, geometric pins, frames, list of physical
indices and deterministic schedule of protections. The same
argument works with an additional frozen boundary. The graph
is finite, but the order of an ordinary mark is unbounded.
We make precise the information retained from the two runs
in the comparison of \cite[Section 10]{H24}.
Apply Lemma~\ref{lem:queries} to both runs. In particular
one and the same certificate works for both probabilities
of a code even if the code fails on one of the two inputs.
A deficient root uses just the root and its terminal lists.
All the union flags are read at the sites they cover.

At a time $b=h(i)+1$ choose a fixed subset $B_b$ of the
physical indices activating then. In the first run prescribe
precisely $G\subset B_b$ present in this set and in the second
prescribe all of $B_b$ absent. For now specify common initial
positions, edge splits and all other initial tosses. Use
initial data of positive weight in the first prescription.
They have positive weight in the second, since removal replaces
a factor $U_i^p$ by one and changes no other initial weight.
Write $D=\bigcup_{\alpha\in G}D_\alpha$ and
$V=\bigcup_{\alpha\in G}V_\alpha$ for the initial and enlarged
sets. We stop after pass $b-1$, just before changing the flags
at $b$. The state includes the identities needed for this change.

Couple using the same draws on agreeing local inputs. A
difference of marks means a difference of presences or of
addresses, located on the whole certificate. A common old
address with different numerical weight is still common.
If at level $l$ all disagreements, including entire differing
certificates, lie in $D^{+q_l}$, identical randomness on
agreeing data confines move differences to
$D^{+(q_l+C R_l^a)}$. An object erased by just one move is
entirely inside that move since it cannot cross its clear
annulus. A common later activation enlarges the same set in
both runs. For $K_l=(B/2)^{b-1-l}$ enforce a common outcome
at every ordinary tag of order $k\ge\max(2,K_l)$ whose
certificate meets this deterministic enlarged set.
The two conditional probabilities of either outcome have
log ratio at most $Ce^{-.02d_a k m_l^a}$ by the bound for
$\Phi$ relative to $b_{lk}$. Therefore
\[
 q_0=0,\qquad q_{l+1}=q_l+C(1+K_l)R_l^a,\qquad
 q_b\le C_{\rm reach}R_{b-1}^a.
\]
Choose $C_{\rm prop}>2C_{\rm reach}$ with a fixed additional buffer.
The test for an old index eligible to be erased costs at most
$(C_p+2C_{\rm prop})R_{l-1}^a$ in radius. Reserve $r_l^a/1000$
for this in advance, and increase $B$ last. In this way the
constant used to choose $C_{\rm prop}$ does not depend on it. Thus fix
$C_{\rm reach}$ first, then $C_{\rm prop}$, then
$C_{\mathcal N}$, and finally the ratio $B$.
The logarithmic loss is bounded by
\[
 C|G|\sum_{l<b}\sum_{k\ge\max(2,K_l)}
 (R_{b-1}^a+kR_l^a)^C(CR_l^a)^{Ck}e^{-.02d_a k m_l^a}
                  \le C|G|e^{-c m_{b-1}^a}.
\]
Indeed, with $n=b-1-l$ one has $K_l R_l^a=2^{-n}R_{b-1}^a$
for the reach, and $K_lm_l^a=m_{b-1}^a(B/(2\tau))^n$ for the
cost. In the last sum $n\le\log k/\log(B/2)$, so the polynomial
count of possible roots and the list factor are absorbed in
half the exponential by \eqref{eq:clock}. Summing the geometric
tail in $k$ and then summing in $n$ gives the stated bound.

Denote the two laws on pairs of recorded paths by
$\mathbb P_1,\mathbb P_0$, as follows.
Use the deterministic supersets from the radius recursion
to decide which long coins are synchronized. At the others
use a common independent uniform for each address and the
two respective success probabilities. Identical local inputs
also use identical decisions and regular draws. For the
synchronized coins consider two joint transition rules. Use the first probability on both paths under rule 1 and
the second on both paths under rule 0. With either rule the
synchronized result uses a fresh independent random variable.
Under rule 1 the first marginal is exact, and under rule 0
the second marginal is exact, by the conditional kernels at
each step.

Record the two states and the decisions, integrating out the
driving uniforms. Given the paired past, the transition kernels
for all other decisions are identical under the two rules,
even for a draw supported on the diagonal. Thus the change
from rule 0 to rule 1 on recorded paths has density
\[
       \prod_{\alpha}
       \left(\frac{p_{1,\alpha}}{p_{0,\alpha}}\right)^{Z_\alpha}
       \left(\frac{1-p_{1,\alpha}}{1-p_{0,\alpha}}\right)^{1-Z_\alpha}
\]
over synchronized coins, with $Z_\alpha$ their common
outcomes and $p_{d,\alpha}$ the two conditional probabilities.
All entries are strictly between zero and one, including at
invalid codes. At one level the finite likelihoods converge
by absolute summability of their logarithms, uniformly bounded
above and below. Testing their limit on cylinders gives the
second product of conditional coin laws changed to the first.
The identity extends by monotone classes. Applying the conditional
identity successively at the finitely many levels gives
\[
 \frac{d\mathbb P_1}{d\mathbb P_0}
        \le e^{\delta_b |G|},\qquad
        \delta_b=C e^{-c m_{b-1}^a}.
\]
In particular this estimate holds on the pair, even for tests
which have to be compared before projecting onto a marginal.

Let $\mu_b^G,\mu_b^0$ denote the two unnormalized laws at
activation, with those indices present and absent respectively.
For a nonnegative test $f$ of common remote data,
\begin{equation}\label{eq:remote}
 \int f\,d\mu_b^G\le e^{o(1)|G|}
       \prod_{\alpha\in G}e^{-.85d_p m_{i(\alpha)}^p}\int f\,d\mu_b^0 .
\end{equation}
This follows by integrating the coupling against the common
initial variables and bounding $U_{i(\alpha)}^p$ on that
initial state. By remote data we mean the positions and split
edge data outside $V$ and in a fixed buffer inside its boundary,
the identities and presences of labels meeting this region
and the still dormant indices. In both lists exclude $B_b$.
These data agree on the two paths. The numerical weight of a label meeting this region
can have a hidden argument. We will not use \eqref{eq:remote}
on the product of the later weights.

\subsection{Removal of the temporary walls}\label{sec:descent}
Specifically, write $\omega_J(x)$ for the density at time
$J$, and $x_{<l}$ for the prefix in Section~\ref{sec:passes}.
Let $M$ be the number of sites, $\lambda_l$ the log site
constant and $\mathcal E_l=\sum_v(\log(1+A_l(\{v\}))+W_l[v])$ the
exceptional correction. For $J\ge b$ the exact identity is
\[
 \omega_J(x)=\omega_b(x_{<b})\prod_{l=b}^{J-1}
 \left[\mathcal L_l
 e^{M(\lambda_{l+1}-\lambda_l)-\sum_v W_l[v]+\mathcal E_l}
                    \prod_{\sigma\in F_l(x)}T_{l\sigma}\right],
\]
where the bracket is evaluated at $x_{<l}$, and $F_l(x)$ is
the surviving ordinary tag list of birth $l$. All coordinates
on the right are at the terminal positions. In the first
factor only, a restriction to a given presence pattern of
grade $b$ is a restriction on the original tosses, since
these labels could not be erased before activation. No such
restriction is made in the old integrals defining the later
brackets.

We shall apply this factorization in decreasing order of $b$.
For each already processed time $c>b$ fix the chosen pattern
$G_c\subset B_c$. In the density at $b$ restrict $B_c$ to
absence, with no renormalization. Denote this density by
$\omega_b^-$. In the subsequent factors keep the following
rules, starting from the exact product when there are no
processed times.
\begin{enumerate}
\item In the rejection product and the observations at time $l$
add the occupied set
\[
       V_l^{\rm old}=\bigcup_{c>b,\ c\le l}
                             \ \bigcup_{\alpha\in G_c}V_\alpha .
\]
An added set supplies only occupation, with no earlier prohibition,
no new weight at the current positions and no new inverse integral.
\item In a bracket at $l$ set each exceptional summand whose
determining set meets $V_l^{\rm old}$ to zero. At a present
ordinary tag of order $k$ whose certificate meets that set use
$T^0_{lk}=\exp(2b_{lk})-1$. Use the full lists of possible
queries, including skipped queries. Keep the regular terms
$W_l$ on their bounded extensions.
\item Evaluate the unchanged summands in the actual prefix with
the processed indices absent. Their original inverse formulas
still sum over every admissible predecessor. Only the arguments
of the later brackets have been specified.
\end{enumerate}

Let $x$ be the variable of $\omega_b^-$, $S_b(x)$ its set of
presences among $B_b$, and $F=(F_l)_{b\le l<J}$ the subsequent
ordinary tag sets. Let $H_b(x,F)$ be the product of these
brackets with the retained tests. Denote by $\widehat H_{b,G}$
the same expression after processing $G\subset B_b$ by the three
rules, so $V$ is added at every $l\ge b$. We impose the required
absences in $\mathcal N$ on the unprocessed labels. At a
processed time they are restrictions on the chosen pattern,
together with any restrictions still needed on exterior labels.

\begin{lemma}[Comparison with the later weights]\label{lem:weighted}
Retain the failures and the binned success of
Lemma~\ref{lem:joint}. On an obstruction retain only the
obstruction, and on a clear band read the numerical test.
One may also impose a trigger in the core and a clear
surrounding annulus at the terminal time and use a numerical
acceptance reading only this clear annulus and fixed data.
In each case discard patterns violating a prescribed absence
or meeting a required clear band at a time when they are active.
A further common nonnegative multiplier of remote data and
$F$ is allowed.

For every remaining $G$ and every $F$, on the paired paths
above with states $x,x'$ at $b$ in the two runs,
\begin{equation}\label{eq:paired}
 H_b(x,F)\le e^{\eta_b|G|}\widehat H_{b,G}(x',F),
 \qquad \eta_b\le C e^{-c m_b^a}.
\end{equation}
The constants are uniform in the terminal time, the graph,
the initial data and the previously processed patterns.
\end{lemma}

\begin{proof}
First, the counting space for $F$ is common. Each $F_l$ is a
finite subset of the universal list on the fixed graph.
Every such choice can be appended to either ordinary state
by rejecting all the moves of that pass and issuing exactly
these tags. Indeed there are finitely many classes with positive
rejection floors, all individual tag probabilities are strictly
between zero and one, and their sum is finite. Iterate this
observation. It gives versions of the ordinary bracket formulas
on both sides, even for codes invalid on one side. We use no
lower bound on the probability of this realization. Artificial
occupations change only the evaluation rules above.

Use \eqref{eq:flags} on the states obtained by appending
the lists $F$ to $x,x'$. For $b\le l\le J$,
\[
 \begin{aligned}
   \mathcal P_l(x,F)&=\mathcal P_l(x',F),\\
   \mathcal U_l(x,F)\cup V_l^{\rm old}
     &=\mathcal U_l(x',F)\cup V_l^{\rm old}\cup V .
 \end{aligned}
\]
Indeed all remaining dormant indices are common. Every
difference in a split, an ordinary mark or an index activated
before $b$ is confined to $V$, including the entire support
of an object erased in only one run. Physical indices
activating at or after
$b$ outside $B_b$ are common. The members of $G$ cover $V$
on the left. The later lists on the two sides coincide even
for a tag whose numerical weight differs. These equalities
hold for the terminal arguments of the brackets. We have
imposed no survival event on a forward run from $b$ to $J$.

We check equality of the rejection products, which can be
very small. Classes and representatives use the graph,
readings and flags. A failed representative admits no retry.
On an eligible reading the mask uses prescribed frames.
The feasibility gate uses a hypothetical filling at a
retained trace. Both endpoints of every old row in
$G_{\rm in}$ are within a bounded distance of radius
$2\mathcal K r_l^a$, strictly in the clear annulus. The
site, block and window data have their own margins there.
The recentered site variables are unchanged by the choice of
origin. Thus every actual coordinate read by the numerical
rule lies outside $V$, even if the core contains vertices
of $V$. The same argument covers a terminal auxiliary test.

For $h_u\ge b$ a clear observation misses $V$, and the
translation bin uses the same fixed trace site $Y_*$. An
obstruction needs no positions. For $h_u<b$ we have $i_u\le i$.
By $\mathcal N$ the center of every member of $G$ is farther
than $C_{\mathcal N} R_{h(i)}^a$ from $D_u^+$. This leaves
the entire earlier observation remote. Moreover a forbidden
center of birth $i_u\le k<i$ lies within
$C_{\mathcal N} R_{h(k)}^a$ of $D_u^+$. The gap between
the two centers is at least
$C_{\mathcal N}(1-B^{-1})R_{h(i)}^a$, enough for both
footprints and the buffer. Its absence is therefore a common
test. At birth $i$ use the restriction on $G$ itself. Other
labels of that birth were protected up to $b$ and have
common presences. This checks all still required absences.
The protection of $D_u$ is essential here, since it allows
the reading at $h_u$ to be recovered from the terminal prefix.

It remains to compare the numerical weights. In both products
temporarily omit every regular and exceptional log summand
whose full determining set meets $V$. Replace the weight of
every present ordinary tag meeting $V$ by $T^0_{lk}$.
The products so obtained are equal. Indeed the remaining
queries miss $V$, including the earlier flags in every
inverse calculation. A previously replaced term is still
constant. The common product can be zero because of the
tests, in which case both sides vanish.

To restore the factors, a regular term has absolute value
at most $e^{-.85d_a m_l^a}$ and an exceptional summand at
most twice this bound. For a tag, the derivative of
$\log(e^s-1)$ is $(1-e^{-s})^{-1}$. For large $t$ this gives
\[
   \left|\log\frac{T}{T^0_{lk}}\right|
       \le 2|\Phi|/b_{lk}\le (2/k)e^{-.02d_a k m_l^a}.
\]
Count all possible roots within $C k R_l^a$ of each enlarged
footprint, including the roots of invalid codes. The total
cost on both sides is at most $|G|$ times
\[
 C\sum_{l\ge b}\left((R_l^a+R_{b-1}^a)^C e^{-c m_l^a}+
 \sum_{k\ge2}(kR_l^a+R_{b-1}^a)^C(CR_l^a)^{Ck}
                   e^{-.02d_a k m_l^a}\right)
 \le C'e^{-c' m_b^a}.
\]
For the last bound use $R_{b-1}^a\le R_l^a$, sum the
geometric tail in $k$ and apply \eqref{eq:clock}. Only the
newly processed footprints enter this count. In particular
a regular term restored in a previous comparison and changing
again is charged here. The estimate also holds for $b=J$,
when the product of later brackets is empty.
\end{proof}

Write $\mathbb E_s$ for expectation under $\mathbb P_s$.
At the common initial data and for each fixed $F$ we now have
\[
  \mathbb E_1 H_b(x,F)
  \le e^{\eta_b |G|}\mathbb E_1\widehat H_{b,G}(x',F)
  \le e^{(\eta_b+\delta_b)|G|}\mathbb E_0\widehat H_{b,G}(x',F).
\]
The first marginal on the left and the second on the right
are exact. Integrate the common initial variables, bounding
each inserted weight by $u_\alpha=e^{-.85d_p m_{i(\alpha)}^p}$.
Sum over the identical lists $F$ by Tonelli. Thus
\begin{equation}\label{eq:descentpart}
\begin{split}
 &\int {\bf1}_{\{S_b=G\}}\sum_F H_b(x,F)\,\omega_b^-(x)\,dx\\
 &\quad\le e^{(\eta_b+\delta_b)|G|}
     \left(\prod_{\alpha\in G}u_\alpha\right)
     \int {\bf1}_{\{S_b=\varnothing\}}
          \sum_F \widehat H_{b,G}(x,F)\,\omega_b^-(x)\,dx .
\end{split}
\end{equation}
In particular the right side uses the exact density through
$b$ with just the additional initial absences. Fixing earlier
surviving marks inside $V$ would be invalid, since one run
could have protected them against erasure.

\paragraph{The result of the iteration.}
Write $\mathcal B=\bigcup_{1\le b\le J}B_b$ and let
$G\subset\mathcal B$ specify the patterns at all the
processed times. For $0\le l\le J$ put
\[
           V_l(G)=\bigcup_{\alpha\in G:\ b_\alpha\le l}V_\alpha .
\]
In the bracket for pass $l$ apply the three rules above
with $V_l(G)$ and denote the result by $L_l^G(x)$.
In particular the old rejection product uses
$\mathcal U_l\cup V_l(G)$ and the original $\mathcal P_l$
of the prefix with $\mathcal B$ absent. Keep the site
constants unchanged. Write $R(x)$ for the retained tests
and remote multiplier in Lemma~\ref{lem:weighted}, and
$R^G(x)$ for their versions using the same rules at the
respective times. Set $R^G=0$ for discarded patterns.
Use the same terminal coordinates on both sides, with
counting measure on the surviving lists. Then
\begin{equation}\label{eq:descentall}
\begin{split}
 &\int R(x)\,\omega_J(x)\,dx \\
 &\quad\le \sum_{G\subset\mathcal B}
   \left(\prod_{\alpha\in G}e^{-.84d_p m_{i(\alpha)}^p}\right)
  \int_{\mathcal B\ {\rm absent}}
       R^G(x)\,\omega_0(x_{<0})\prod_{l<J}L_l^G(x)\,dx .
\end{split}
\end{equation}
Here $x_{<0}$ retains the terminal positions, splits and
initial labels, with no ordinary marks. The restriction on
the integral is on these initial labels only. In particular
the inverse integrals inside $L_l^G$ can still include a
member of $\mathcal B$ erased by pass $l$.

For a direct induction, just before processing $b$ the
right side uses $\omega_b$ with the $B_c$, $c>b$, absent,
and the product from $l=b$ on with only the processed
patterns. Partition by $S_b$ and use \eqref{eq:descentpart}.
Now $B_b$ too is absent in $\omega_b$. To factor out
the bracket for $b-1$, all these absences can be imposed
in $\omega_{b-1}$ since none of the indices in question
could be erased by pass $b-1$. Also $V_{b-1}$ for the
processed patterns is empty. This is the induction
statement for the next time. For large $t$ the cost
$e^{\eta_b+\delta_b}u_\alpha$ per removed index is at most
$e^{-.84d_p m_{i(\alpha)}^p}$, even if other footprints
cover its entire support. At $b=1$ this gives
\eqref{eq:descentall}. If $J=0$ it is the identity.
This formulation explains why the artificial occupied
sets increase, even though their counterparts in the
original experiments could be erased. Only now choose
further pins, record the surviving ordinary marks and
subdivide the numerical failures.
\subsection{A prescribed trace and a common exterior}\label{sec:exteriors}

We need two applications of Lemma~\ref{lem:weighted}. The
trace of a shortened slot is always prescribed \emph{before}
integrating its contents. For a physical slot there is also
a second cut on the auxiliary graph. The exterior at this cut
is specified \emph{after} the auxiliary calculation.

\paragraph{An auxiliary slot.}
Fix the trace in \eqref{eq:single} at level $J$ in the auxiliary
procedure. We explain how to obtain its old weight $w_1$ with
the trace fixed from the start. Use the fixed graph and code
lists, forbidding earlier moves whose determining neighborhoods
meet the frozen exterior. In the initial measure keep exactly
the raw factors and constraints with a free argument, including
crossing edges, and sum the splits on these edges. Include the
physical indices activating by $J$ with enlarged footprints
internal to the cut. Dormant indices meeting the current move
are required absent. Retained exterior factors are common and
excluded on both sides. Use the same rules for any fixed
vertices added to read a patch, with no initial activity or
thermal integration there.

Require the clear annulus only at the output, the required
core trigger and no surviving exterior tags in the frozen
calculation. Strip the universal site shifts on extra fixed
vertices. The raw factors then agree with those in $w_1$.
A surviving active footprint cannot straddle this cut, and
every surviving inner certificate stops before the clear
band. Thus those presences have the same weights in both
prescriptions. In particular this argument does not require
that the collar was clear throughout a history.

The other factors which can differ at grade $l<J$ lie in a
strip of width $C R_l^a$ about the cut. For the induction
proving this assertion, a missing physical index eligible
for erasure has diameter $O(R_{l-1}^a)$ and, if relevant,
must meet the boundary. None is eligible at zero. An absent
dormant index contributes one. An old internal ordinary mark
of arbitrary order is stopped at the first forbidden visit
to its own collar. The remaining earlier queries add at
most $C\sum_{i<l}R_i^a$. This proves the strip assertion by
comparing the single formulas in order, including the
determining regions for rejections. The strip with all its
queries lies strictly in the present clear annulus.

Write $B_l,B_l^{\rm fix}$ for the affected products there,
respectively in the original and frozen prescriptions. Include
centers on the fixed side with a free argument. On the required
event the exact correction of the frozen density is
\begin{equation}\label{eq:striprestore}
                  \prod_{l<J} B_l/B_l^{\rm fix}.
\end{equation}
Both products consist of positive exponentials and rejections
with floors. No raw weight or presence weight is divided out.
At each comparison in \eqref{eq:paired} its arguments are
remote data and the common later list, since every removed
footprint is confined to the core by the terminal clear annulus.
Define the tested multiplier to be zero off the required event.
It therefore passes through \eqref{eq:descentpart} exactly.
This restores the original factors at the regenerated positions
without a cost proportional to the area. For $J=0$ the product
is one.

\paragraph{A physical slot.}
At physical grade $j$ use $J=h(j)$ with the winning $Q_0$
and bin fixed. In addition to the old graph take the ideal
one on the actual retained physical trace. On it make all
splits and passes with constant frame $Q_0$ through time $J$.
On each graph the initial physical list is exactly the one
assigned to its filling. Include an exterior center if an
argument can change. A term already assigned to the fixed
trace is never inserted a second time.
Use the same permanent prohibition and fixed layers at the
physical cut on both graphs. Each added vertex of the frozen
layer participates in all universal subtractions and tag sums.
Its coordinate is a parameter of the integral and its initial
site weight is one, since its physical activity has already
been assigned to the retained part. Thus
the total ideal mass is $Z_0$ by the exact replacement identity.
All included physical labels have activated by time $J$.
The earlier observed bands on the old graph are well inside
the hole of the current success band. Their protections are
present only on the old graph. We do not run the old rejection
tests on the ideal graph. Protection for the success itself
begins only at $J$.

Use the second surface, at material radius between $1.4c_+s$
and $1.6c_+s$, to separate \emph{labels}. For definiteness
take a half-integer nearest $1.5c_+s$. Every interpolation
window is inside $c_+s$. The exterior labels continue
uniquely from the physical trace. Denote their terminal
coordinates and surviving marks by $e$. As above they
have a common fixed numbering, even when the two inner
lists have different cardinalities.

\begin{lemma}[Exterior measure]\label{lem:exterior}
For every admissible physical trace, with the outer choices
above fixed, there is a common exterior measure $\lambda(de)$.
Let $I_0(e)$ be the ideal inner integral with no surviving
inner marks and no numerical success condition. Then
\begin{equation}\label{eq:extbound}
                  \int I_0(e)\lambda(de)\le Z_0 .
\end{equation}
Let $M$ be the old measure with the retained observations
after Lemma~\ref{lem:joint}, restricted to the required clear
band. Write $B(e)$ for the sum of the regenerated inner
integrals, including the factors in \eqref{eq:descentpart},
obtained by processing only the inner physical indices.
For each bounded measurable $g\ge0$,
\begin{equation}\label{eq:exteriortest}
                \int g(e)\,dM\le\int g(e) B(e)\lambda(de).
\end{equation}
In particular the inner comparison holds for $\lambda$-almost
every $e$ at this trace.
\end{lemma}

\begin{proof}
Write $\rho(de)$ for thermal measure on the moving exterior
labels times counting measure on their splits and finite
sets of marks. The fixed layers have no volume element. For
a complementary split use its two endpoints as support. For
a mark use the whole certificate or enlarged footprint.
A surviving occupation meeting both sides is ruled out by
the clear band. Regular crossing rows are inner factors. An absent mark has weight one. In particular
its address need not be transferred between two graphs.
The universal subtractions are fixed per site, including
at the unused addresses.

Impose the exterior part of the clear band on $e$ and the
remaining part in the inner integral. Assign each term with
a possible inner argument to the inner integral, even a
regular term centered on the exterior side. Use the same
determining buffers on the two sides. With $L(e)$ the
product of the remaining factors take
$\lambda(de)=L(e)\rho(de)$. No test asking for the existence
of an interior is made in $L$. The old graph multiplicity
belongs to the inner part. The exterior labels shed their
permutation factorial by unique continuation as in
Lemma~\ref{lem:oldpositions}.

Here is why the prescription is common. All paths of a
surviving exterior certificate are bounded-step paths and
cannot reach the other side of the clear band. A first
difference in a search between graphs would require visiting
the band, including for an invalid code. Absent codes leave
the universal site constants. The same argument applies to
the connected enlarged physical footprints. All other
lower-grade searches have radius at most
$C(R_{J-1}^a+R_{j-1}^p)$, omitting the second term at zero.
This is small compared with the clear margins. A path in the
list graph cannot bypass them, since its steps have bounded
physical length and the buffered chart covers the band.
There is no earlier prohibition or trigger near the surface,
and only regular interactions cross it. The frame is $Q_0$
throughout this exterior. The earlier tests in $\mathcal N$
concern only interior indices among the included births, since
$k<j$ and $B$ is large compared with $C_{\mathcal N}$. The
current success imposes no such absence.

Use Lemma~\ref{lem:move} on the realized old graph.
For the ideal graph we cannot assume there already is
one filling with which to compare a second. Here we
can check the combined variables directly. Denote by
$h$ the radius of the physical deletion, by $H_0$
the fixed collar width called $H$ in
Section~\ref{sec:packet}, and put $d=h+H_0+1/2$.
The labels of radius $<h$ come from the ideal inner
variables $y$ and from $e$ together.
The collar from $h$ to $h+3H_0$ is prescribed. When the
combined local chart tests pass, the interpolation $Y$
on $\mathcal B_d$ is an embedding by \eqref{eq:metric}
and fills the bounded side of the prescribed sphere.
For every new site $v$,
\[
 \operatorname{dist}(Y(v),Y(\partial\mathcal B_d))
   \ge(1-C\delta)(d-|v|)>R_*+2 .
\]
Here $H_0$ is fixed large enough once and for all. Thus
no exterior particle beyond this sphere can enter even a
list test at $v$. Retained sites on its bounded side are
already vertices of this chart. Nonminimal distances
in the chart are at least $(1-C\delta)2\sqrt2$ and all
minimal bonds involving new sites are tested. This proves
the claim about local tests, including fidelity of the
retained lists. The separating surface defining $e$ divides
labels only and imposes no further spatial constraint.
Thus $\lambda$ never tests the existence of a filling.
A missing ideal extension simply gives $I_0(e)=0$.

To see the factorization also at a trace of zero ideal mass,
write
$K_0(e,y)$ for the product assigned to this interior with
the empty inner marks and the remaining clear restrictions.
On the product parameter space the restricted ideal density
is $L(e)K_0(e,y)$. In fact, wherever the product is positive,
the raw initial factors at the very same positions are positive
with the indicated surviving splits and initial labels.
The chart argument just given makes this a legal input.
Rejecting all moves and issuing exactly the indicated
ordinary lists is possible by the floors and summability
as in Lemma~\ref{lem:weighted}. Conversely on a legal input
the formulas account for every factor of the restricted
terminal density. This argument requires no reference filling
chosen in advance. By Tonelli,
\[
 \int L(e)\left(\int K_0(e,y)\,dy\right)\rho(de)
 =\int I_0(e)\,\lambda(de)\le Z_0
\]
by mass preservation. The inequality includes $Z_0=0$.
On this part of the ideal graph all earlier sites whose
queries can see the inner labels have complete unobstructed
neighborhoods. Thus their rejection products equal one and
their exceptional corrections vanish. Their regular terms,
in particular those centered just outside the surface, are
precisely those retained in $K_0$. This identifies the
inner normalizer for the exchange below.

For the old measure take $B_b$ to consist of the indices
internal to this surface. A footprint crossing the surface
cannot survive since it meets the clear band. The remaining
exterior indices keep their exact weights and all effects of
their previous prohibitions. On a contributing pattern every
removed footprint lies strictly inside the hole of the clear
band. At a given $b$, the exterior coordinates and earlier
exterior presences, including absence of earlier crossing
marks, are common on the two paths. Indeed any different
earlier certificate, including one present on just one path,
is contained in $V$. An earlier crossing certificate common
to both paths has the same address and flag, sufficient for
the absence test. Its numerical value is never conditioned
on. Later exterior and crossing
tag choices are read in $F$. Hence $g(e)$ times the required
exterior indicators is an allowed multiplier in
\eqref{eq:paired} at each step. Sum \eqref{eq:descentpart}
and use the common factorization just proved. This yields
\eqref{eq:exteriortest}.

Taking $g$ to be indicators proves the assertion on densities.
For a simultaneous comparison on retained data first use a
countable generating algebra, then the monotone class theorem.
The null set of outputs may depend on the input trace. The
argument was made at that trace from the start and uses no
exceptional set of input traces. Further restrictions on the
regenerated inner integral may now be used to bound $B(e)$.
\end{proof}

In Section~\ref{sec:closing} we will bound $B(e)$ by a
multiple of $I_0(e)$ uniform in $e$, using the exchange at
fixed $e$. For the support assertion alone, Lemma~\ref{lem:extend}
constructs a filling directly wherever a regenerated part
contributes. No division by $I_0(e)$ enters either argument.

\section{Choosing a reference placement}\label{sec:gauge}
We prove \eqref{eq:gauge}. The same placement must work for every
choice of marked contacts. Choosing a rotation separately for each
subsequently marked edge could make a large increment
disappear from the estimates that are to pay for marking it.
We use the comparison of \cite[Sections 7--8]{H24}. Only
geometric pins and the designated observation data enter the
choice. All stencils below lie inside a fixed enlargement of
the complex obtained by taking the geometric pin collar wide
enough.

\subsection{Two estimates for a fit and a modification of a band}
On a ball or an annulus $D$ of fixed shape and size $r$, suppose
$e=\operatorname{dist}(DZ,aO(4))\le C\delta$ with constant sign
of the determinant. Use a smooth compactly supported probability
density $\rho_D$ rescaled with the domain and put
\[
 Q=\operatorname{polar}\Big(\int_D \rho_D DZ\Big),\qquad
 P(x)=aQx+\langle Z-aQx\rangle_D .
\]
Here brackets denote the volume average. Then
\begin{equation}\label{eq:bandfit}
 \langle |DZ-aQ|^2\rangle_D\le C\langle e^2\rangle_D,\qquad
 \langle |Z-P|\rangle_D\le Cr\langle e\rangle_D .
\end{equation}
The first estimate follows from \cite[Theorem 3.1]{FJM} applied
to $Z/a$ after correcting the sign, since the weighted
mean is within $C\langle e^2\rangle_D^{1/2}$ of the resulting
scaled rotation. For $v=Q^{\mathsf T}Z-ax$ expansion of the
Gram matrix gives $|\operatorname{sym}Dv|\le
 C(e+|DZ-aQ|^2)$, whose mean is $O(\langle e\rangle_D)$.
The displacement estimate modulo an infinitesimal rigid motion
is the Poincar\'e inequality for functions of bounded deformation
\cite{DR,TS}. We also give a kernel proof below.
If $Bx+b$ is that rigid
motion, the skew part of $\int\rho_D Dv$ vanishes. Integration
by parts yields $|B|\le Cr^{-1}\langle|v-Bx-b|\rangle_D$.
Subtracting the mean proves the second inequality.

We can make $Z$ equal to $P$ on a prescribed inset of positive
relative depth while preserving the original boundary collar
and controlling the integral of $\psi(te)$ within a constant
factor. A direct linear mixture of the two gradients could pass
far from the orthogonal group. Instead let $\beta$ be a smooth
cutoff with derivative $O(1/r)$, one on a neighborhood of
the inset, supported strictly inside $D$. Let $l(x)$ be a
smooth nonnegative radius, zero on a smaller boundary collar,
equal to $\gamma r$ near $\operatorname{supp}\beta$, with
$4l(x)\le\operatorname{dist}(x,\partial D)$ and
$|Dl|\le 1/20$. Choose $\gamma$ sufficiently small. For a
smooth even probability kernel $\eta$ supported in the unit
ball set
\[
 S(x)=\int\eta(z) Z(x+l(x)z)\,dz,\qquad
                      \widetilde Z=(1-\beta)S+\beta P .
\]
All collars have widths proportional to $r$. For $l(x)>0$
the kernel in the variable $y=x+l(x)z$ has $x$ derivative
bounded by $Cl(x)^{-5}$. Subtract the fitted affine function
on $U=B_{2l(x)}(x)$, which the averaging reproduces. By
\eqref{eq:bandfit}, $|DS(x)-aQ_U|\le C\langle e\rangle_U$.
In the support of $\beta$ use $P$ itself and get
$|DS-aQ|+r^{-1}|S-P|\le C\langle e\rangle_D$.
This bounds the new error by $C\delta$ and preserves the
sign. To integrate, apply Jensen using
$|v|^2/(1+|v|)\asymp\psi(v)$. The set of $x$ with
$|x-y|\le 2l(x)$ and $l(x)>0$ is contained in a ball of
radius $Cl(y)$ and $l(x)\asymp l(y)$ there. This bounds the
integrated weights at each $y$ and proves the energy claim.

For the discrete version sample at the original sites and
use their specified averages at the centers of cells. The
interpolated gradient on a simplex uses bounded coefficients
within a fixed radius $B_0$ and reproduces the gradient of
every affine map. On stencils meeting $\operatorname{supp}\beta$
use the preceding bound on the gradient relative to $P$ on
the entire stencil, subtracting a constant as well. Away from
that support with $l(x)>10B_0$ at the simplex center, use one
fit on $B_{3l(x)}(x)$ for the whole stencil. For smaller radii
use a fit on $B_{20B_0}(x)$. On the part used by the stencil
and its averaging kernels, the supremum of the original error
in position relative to this fit is at most a constant times
its integral on the larger ball, by norm equivalence on the
original simplices. Thus the new gradient error is bounded by
$C_{B_0}$ times the mean of $e$ on that larger ball. The fixed
balls have bounded overlap, and for variable balls use the
same weight calculation with the bounded number of simplex
centers per unit volume. The unchanged and affine collars
persist, with fixed room for stencils.

\subsection{A kernel for displacement}
Here are details giving both the displacement estimate used
above and the block estimates in Section~\ref{sec:bridge}.
In a convex region of diameter $O(r)$ containing a ball of
radius $cr$, average Taylor's formula from $y$ to $x$ against
a smooth density $\eta_0$ in that ball of size $O(r^{-4})$
with derivative $O(r^{-5})$. Remove the rigid field
$\int\eta_0(y)[u(y)+\operatorname{skew}Du(y)(x-y)]\,dy$.
For $E=\operatorname{sym}Du$ the remaining first derivative
term has kernel $O(r^{-3})$ against $E$. In the second-order
integral use
$\partial_{jk}u_i=\partial_j E_{ik}+\partial_k E_{ij}
-\partial_i E_{jk}$ at $z=\theta x+(1-\theta)y$.
Integration by parts in $y$ cancels the factor $1-\theta$
of the Taylor remainder. After the change to $z$ the kernel
is bounded by
\[
 Cr^{-3}\int_0^1 (1-\theta)^{-4}
    {\bf1}_{|z-x|\le Cr(1-\theta)}\,d\theta
                       \le C|z-x|^{-3}.
\]
Mollification on a slightly enlarged patch justifies this
for Lipschitz fields by dominated convergence. An annulus of
fixed proportions is covered by a bounded number of regions
star shaped with respect to interior balls of radii $cr$.
For a round annulus take sufficiently narrow angular sectors
with the ball near the outer part of each sector. To see the
segment property, the projection of every point of that ball
onto any radial direction of the sector exceeds the inner
radius. Thus segments to points of the sector stay outside
the hole, as well as inside the outer ball and the convex cone.
Use face slabs for a cubical annulus. Choose successive
overlaps of volume $\ge cr^4$ containing comparable balls.
Fit differences of rigid motions on these overlaps by linear
projection. The resulting extra kernels are $O(r^{-3})$ by
integrating $|z-x|^{-3}$ over an overlap and multiplying by
$Cr^{-4}$. This also proves the displacement inequality used
in \eqref{eq:bandfit} by integration in $x$.

On a tested annulus use the fixed interpolation and the local
linear formulas of Section~\ref{sec:linear} for the symmetric
gradient. On a round annulus we can use finitely many overlapping
rectangles in a slightly larger clear band. Integration over
the unit simplices gives, with $p_e=b_e\cdot D_eu$,
\[
 u(x)-\bar u-B_D(x-\bar x)=\sum_e K(x,e)p_e,\quad
       |K(x,e)|\le C(1+\operatorname{dist}(x,e))^{-3}.
\]
The skew part $B_D$ of the least squares affine gradient
and the prescribed centering on a fixed positive fraction
of the band give this same bound. After scaling, the projection
has entries $O(r^{-4})$ and fixes each rigid field. Row and
column absolute sums are $O(r)$, and the squared row norms
are bounded. On a block of side $l$ within $Cl$ of an edge
the averaged column is bounded pointwise by $Cl^{-3}$.
On the rest sum the squared kernel over dyadic shells starting
at $l$. The averaged column thus has squared norm $O(l^{-2})$.
Splitting the increments at one, applying the operator norm
bound $Cr$ to the small part and the averaged column bound
to the large part proves the two estimates stated earlier.
\subsection{Construction at the current cut}
Use the clear observation and the constants $s,c_\pm$ specified
in the preceding observation construction. The physical
dilation is $a=1+O(1/t)$. On the current successful test
fix the candidate $Q_0$ and the translation bin, which give
$P_0(v)=a Q_0 v+b_0$ relative to a retained anchor.
The bin has physical diameter $O(r^{-2}/t)$. Before introducing
any of the global auxiliary marks, a positive success weight
gives a witness $X$ for this graph, these geometric pins and
this success by the isolated experiment in the candidate
frame. Its changes glue back into the original packing by
the preservation of the graph. The complete regular part of
the observation band has
\[
       |D_bX-aQ_0 b|\le CL/t,\qquad |X(v)-P_0(v)|\le CrL/t.
\]
The second bound follows by averaging over centering sites
and using paths of length $O(r)$, including the bin error.

Every exchange window ends by radius $c_+s$. Choose the
whole-cell volume interface near $1.1c_+s$. Between radii
$1.2c_+s$ and $1.35c_+s$ multiply $X-P_0$ by a smooth cutoff
to zero, with gradient $O(1/r)$. Use the affine map out to
the boundary of a torus of large fixed size relative to $r$,
with physical periods $aQ_0$ applied to material periods.
The transition gradients differ from $aQ_0$ by at most
$CL/t$ by the product rule and affine reproduction. The
transition band with proportional buffers is embedded by
\eqref{eq:metric}, as are the two nested joins to the inner
and outer complexes. Their shared cells identify the two
interfaces so that the continued complex has multiplicity
one. Nearby particles at a join are in a common local chart
by the inverse metric bound on the buffered band. The points
beyond either buffer are separated from the join by a
distance of order $r$. Hence separation throughout the witness
is at least $2-CL/t$. In particular the designated lists and
their signs persist, and the relaxed variant of the multiplicity
argument in Section~\ref{sec:bridge} is available. The exact
volume comparison \eqref{eq:mean} uses only the legal region
and its unchanged collar for angular accounting. The artificial
transition is included entirely on the cell side of the cut.

If there are no deficiencies the inverse charts develop on
the universal cover. By \eqref{eq:metric} on arbitrarily
large balls this development is globally bi-Lipschitz.
Its image is open by local inversion and closed by completeness,
so it is onto. The period generators admit paths in the
affine exterior, determining the prescribed material
translations. This is a complete material torus. With
deficiencies present the complex omits a neighborhood of
each deficiency, so a nonempty complex has an exposed face
by the multiplicity argument. In a free box no continuation
is needed. Take the original placement as the witness.

\subsection{The reference and the resulting inequalities}
In the fixed lifts, hold only the geometric pins and the
period data fixed, requiring the simplex signs to agree and
the distance of each gradient from $aO(4)$ to be strictly
less than $C_0\delta$. In an insertion require also the
values $P_0$ from $1.4c_+s$ outward. Choose $C_0$ with slack
for the trial means and cutoff below. The witness shows
nonemptiness. The exposed faces are fixed and the signed
volume argument preserves multiplicity. Minimize $E_a$ to
within one in this class, obtaining $Z^*$. For measurability
the class is open in the remaining coordinates, so use the
first rational array within one of the infimum over rational
arrays. The energy and the finitely many tests are Borel
for every fixed graph and pin list.

The earlier disjoint determining regions have proportional
buffers by the observation construction. On each surrounding
band $D_i$ apply the modification above and replace its
rotation $Q_i^*$ by a net rotation $Q_i$ at distance at most
$C t^{-1}\sqrt{\xi m_i/r_i^4}$ in its determinant component.
Rotate about the center so that the extra gradient costs at
most $C|Q_i^*-Q_i|$. Since $\psi(x+y)\le C(\psi(x)+\psi(y))$
and $\psi(y)\le |y|^2$, the sum of these extra costs is at
most $C\Xi$. Use an inset containing the entire prescribed
$D_u^+$ with a fixed proportional buffer. This leaves room for
the modification since the eligible chart extends from $r$
to $R$ and $\mathcal K$ is fixed sufficiently large. On the
current band take the fit equal to $P_0$ itself. Use the
domain from radius $c_-s/200$ out to $1.9c_+s$, with inset
from $c_-s/100$ through $1.6c_+s$. Beyond the inset the
prescribed exterior is already affine. On the subannulus
from $1.5c_+s$ to $1.8c_+s$, $Z^*=P_0$. Comparing the fit
$P$ with $P_0$ there gives
\[
 |D(P-P_0)|+r^{-1}\sup_{D}|P-P_0|
 \le C r^{-1}\langle|Z^*-P|\rangle_D
 \le C\langle\operatorname{dist}(DZ^*,aO(4))\rangle_D .
\]
This is an allowed error for the cutoff. Join $P_0$ within
the inset and keep it outwards. We have obtained $Z$ with
multiplicity one, fixed signs, local error $O(\delta)$ and
\begin{equation}\label{eq:min}
        E_a(Z)\le C(E_a(Y)+1+\Xi)
\end{equation}
for every trial placement $Y$ in the class. A mean differing
from the specified exterior by at most $O(r^{-6})$ in thermal
position beyond the windows is allowed. Cut that error off
in the same transition strip as for $X$. The change of thermal
gradient on the fixed stencils is $O(r^{-6})$, costing a bounded
amount on $O(r^4)$ simplices by Lipschitz continuity of $\psi$.
Use the original mean for the two-map inequality, since it
still has the correct period data.

Use the polar star frames of $Z$ and their geodesic midpoints.
On the original graph in the insertion copy these frames up
to the constant part and extend by $Q_0$ on the exterior
needed for the tests. On a simplex the error of the nearest
scaled rotation at the comparison mean is bounded by a
constant times the maximum absolute length error on the
cell by \eqref{eq:cross}. Consequently
$E_a(Y)\le C(t\delta\#D+\sum_e\psi(s_e))$ on the comparison
complex, with $O(\#D)$ fixed collar cells each costing
$O(t\delta)$. Applying \eqref{eq:min} and the common-face
estimate in Section~\ref{sec:bridge} gives
\[
 \sum_{e=vw}\{\psi(t(Q_v-Q_w))+
                  \psi(t(D_bZ-aQ_eb))\}\le C E' .
\]
Use $\chi_H\le H\psi$ and the two-map bound on $Y-Z$ to
obtain \eqref{eq:gauge}. In estimates at heights one and
$L$, additional collar edges with a frame have contributions
$\le C\#D$ and $\le CL^2\#D$, respectively, within the
allowed budgets. On a complete unpinned torus take $Z=P_0$
and assign $Q_0$ except on the earlier test bands, where
the nearest net rotations to $Q_0$ are used. On a band of grade $i$
the frame error is $O(t^{-1}\sqrt{\xi m_i/r_i^4})$ by the mesh
bound, so it is $o(1/L)$ uniformly in $i$. Each band has $O(r_i^4)$
sites. Thus the sum of squared thermal differences from $Q_0$ over
both site and edge frames is $O(\Xi)$. Use \eqref{eq:affine} to obtain
the same bounds.
In particular every choice in this construction precedes
selection of complementary edges and their additional pins.

\section{The centered integral}\label{sec:regular}

In order to compare two packings we first fix their graphs and
their mean positions. The log integral at a prescribed mean is
obtained by optimizing over a linear tilt. Proposition~\ref{prop:reg}
gives two estimates for this integral. A displacement estimate will
allow us to pass between two boundary conditions. A second derivative
estimate will allow us to sum over the choices of mean positions.
The constants in both estimates must be independent of the number
of free vertices and the width of the rounded contact wall.

We use the fiber argument of \cite[Section 12]{H24}. The idea of
conditioning on noisy linear observations is related to Eldan's
stochastic localization~\cite{Eld}. Here we use a single observation
as in \cite{H24}. The smooth interactions from previous integrations
need not be convex. In Section~\ref{sec:shortcut}
we condition on a Gaussian observation to recover convexity and
estimate the contribution of the contacts for which the conditional
measure gives little mass to the wall.

Write $R(\mu)$ for the
least constant in $\operatorname{Ent}_\mu f^2\le2R\mu|\nabla f|^2$
and $B(\mu)=\sup_{\xi\ne0}|\xi|^{-2}\log\mu(e^{\xi\cdot x})$
for centered $\mu$. By \cite[Theorem 1.1]{LSI},
\begin{equation}\label{eq:lsiinput}
     R(\mu)\le C B(\mu)\qquad\text{for log-concave densities}.
\end{equation}
Indeed for $|\theta|=1$ integrate the bound on the moment generating
function against a Gaussian of variance $1/(4B)$. This gives
$\mu(\exp((\theta\cdot x)^2/(8B)))\le\sqrt2$, as required. The other
functional inequality we use for log-concave measures is
\cite[Theorem 1.1 and (3)]{KLS}, in the form
\[
 \operatorname{Var}_\mu f\le C\|\operatorname{Cov}(\mu)\|_{\rm op}
                                      \,\mu|\nabla f|^2 .
\]
Equivalently one may use \cite[Theorem 1.1]{BalKas} or
\cite[Theorem 6.1]{SongZhang}. The isotropic density statement
for locally Lipschitz $L^2$ tests has a Lean formalization
by Lazyfill~\cite{KLSLean}. To pass from the isotropic
statement, subtract the mean and apply $\Sigma^{-1/2}$ in
the span of the centered law, with $\Sigma$ its covariance
on this span. The Dirichlet integral after pulling back the
test is $\mu|\Sigma^{1/2}\nabla f|^2$. Thus this step is
uniform even if the smallest eigenvalue tends to zero.
In dimension zero the inequalities are immediate. In
positive dimension the densities in question have convex
positive sets in their spans, and their logarithms are
concave there. Smooth tests supported inside a chamber
extend by zero to tests on that span. The form approximation
below then gives the inequalities on the full form domain.

Use pin and collar conventions as in Section~\ref{sec:bridge}
and work off translations when unpinned. All tests of row
independence are on free coordinates. A free site has a complete
star and the fixed chart needed for each exposure, including
a pinned simplex within a bounded distance of any incident pin.
The pins in these hypotheses are the geometric pins of
Section~\ref{sec:linear}. The extra sites fixed when recording a
complementary contact need not have such a simplex. We restore
their coordinates in the trial law before applying the estimates
of this section in Section~\ref{sec:master}.
On the complete unpinned torus use flat transport, $S=0$ and
mean-zero coordinates. If a mass is positive on translations,
integrate out the constant mode by its Schur complement.
Assume the difference operator is injective on the chosen space.
In material axes
write $D_eu=U_{ij}u_j-u_i$ with orthogonal transport, allowing
a common rotation of the edge outputs. Write $B_eu=n_e\cdot
D_eu$ for one row per unoriented bond with a free endpoint.
Take a bounded diagonal stabilization $S$ such that
\[
      y=Ju=(Bu,Su),\qquad
       |Ju|^2\asymp\|Du\|_2^2+\|Su\|_2^2 ,
      \qquad K=J^*J+M,\quad 0\le M\le CI .
\]
The metric and point evaluation assumptions are those verified
in Sections~\ref{sec:linear} and \ref{sec:bridge}. On fixed
patches assume transport and normal errors $o(1/L)$ in
developed axes. Write $s_e=c_e+B_eu$ and
\[
 H=\tfrac12(|Su|^2+u^{\mathsf T}Mu)+\sum_e V(s_e)
     +\sum_i C_i(q_i+D_i u)+\mathcal W(w+Du).
\]
Here $V(s)=-\log\phi(s/\varepsilon)$, $C_i$ are scalar
caps with prefactors in a fixed interval $[c,C]$ and widths from
$L$ to $25L$, and $D_i$ are scalar components in at least
one and at most a fixed number of full orthonormal bases per
edge. Additional deterministic
parameters may be appended using zero random rows.
Assume $\mathcal W$ is globally $C^2$, with first partials
and Hessian operator norm bounded by $\omega\le c_0L^{-7}$.
For the interactions constructed here we use the extension
in Section~\ref{sec:passes}. In the local
parameter box $|q_i|\le L/8$ and $c_e$ is within a sufficiently
small constant of 2. Allow a doubling of this box for estimates
along paths. Optimizing over linear tilts gives
\[
               F(c,q,w)=\inf_\alpha\log\int e^{\alpha\cdot u-H(u)}du .
\]
The interior ball and bounded domain give coercivity and
positive definite covariance at finite volume, so the
minimizing tilt is unique and its law $\mu$ is centered.
Write $\mu_y$ for the law of $y=Ju$ under $\mu$, with the
induced Euclidean metric on $E=\operatorname{im}J$.

\begin{proposition}[Uniform estimates for the centered integral]\label{prop:reg}
Under the stated chart hypotheses and using \cite{KLS}
and either \eqref{eq:lsiinput} or Lemma~\ref{lem:adaptive},
for all sufficiently large $t$ there are uniform estimates
\begin{align}
 R(\mu_y)&\le CL,&
 \operatorname{Var}_\mu f&\le C\mu|K^{-1/2}\nabla_u f|^2,&
 W_{2,K}^2(\nu,\mu)&\le CL\mathcal D(\nu\Vert\mu).\label{eq:regfun}
\end{align}
For any required fixed $0<\rho<1$ and $1\le k<\infty$,
\begin{align}
 \mu\{s_e\in I_e,\ e\in J_0\}
    &\le\prod_{e\in J_0}(C_\rho |I_e|)^{1-\rho},
                                                 \label{eq:tiny}\\
 \|V^{(j)}\|_k&\le C_{k,\rho}\varepsilon^{-j+(1-\rho)/k},
 &\|C_i^{(j)}\|_k&\le C_k e^{-c_k L},\qquad j=1,2 .\label{eq:jets}
\end{align}
Here $J_0$ is a matching, possibly augmented by up to three
rows independent on the flat free coordinates and sharing no
free endpoint with the matching. In the local box
$\lambda_0\le F_{c_e}\le C$, $|F_{q_i}|\le Ce^{-cL}$,
$|F_{w_i}|\le\omega$. In directions $(h,k,l)$ of $(c,q,w)$,
\begin{equation}\label{eq:reghess}
 c|h|^2-C\omega |l|^2\le -F''\le
                C(|h|^2+e^{-cL}|k|^2+\omega|l|^2).
\end{equation}
The upper bound also controls the squared $W_{2,K}$ distance
between the two centered laws for parameters connected by the
stated increment inside the box. These local conclusions hold
also in the doubled box. For base data in the original box and
an arbitrary target with $c_e+h_e>0$ and $|q_i+k_i|<L_i$,
the one-sided estimate is \eqref{eq:tangent}. The statement is
for widths and chart operators fixed in this variation. Chart radii can be
chosen once for a finite list of required constants.
\end{proposition}

\subsection{Exposing a contact}
We prove Proposition~\ref{prop:reg} in the remainder of the section.
We first prove the part that does not differentiate the walls.
For the functional, fiber and simultaneous small-gap estimates
allow an arbitrary sublist of the lower walls to be replaced by
$V_e(s)=m_e(s_-)^2/2$, $m_e\ge L^2$, and cap widths up to $125L$.
In the following preliminary argument take a sequence with
$L\to\infty$ and available fixed chart radii tending to infinity.
There will be two continuity arguments. The preliminary
hypotheses for their respective crossing points are
\[
\begin{array}{ll}
 \mathcal W=0&
             \|\operatorname{Cov}(y)\|_{\rm op}=o(L^2),\\
 \mathcal W\ \text{present}&
       R=R(\mu_y)=o(L^2),\qquad\omega R=o(1).
\end{array}
\]
In the first line we use no uniform estimate on $R$.
In the second, covariance is bounded above by $R I$ by
linearizing the entropy inequality. In either case a fixed
list of caps is flat with room to spare except on a set of
probability $o(1)$. Indeed each centered argument $D_i u$
is a linear functional of $y$ of norm $O(1)$ by the metric
assumption. Its variance is $o(L^2)$ and the distance from
the mean argument to the edge of the flat region is at least
$cL$. We remove the two hypotheses in the order displayed.

Let $E=\operatorname{ran}J$ and let $p_0$ be the centered
density on $E$. The loss of convexity of $-\log p_0$ is at most
$\kappa=C\omega$. For finite $D_0=\mathcal D(\nu\Vert\mu_y)$
let $T$ be optimal quadratic transport to $\nu$,
$U=T-y$ and $A=D_{\rm ac}T-I$ on $E$. For a convex energy
term $P$ denote its first order remainder from $y$ to $T$
by $\mathcal B_P$. One has
\begin{equation}\label{eq:basicot}
 \mathbb E\operatorname{tr}(A-\log(I+A))+
 \int p_0\,d\operatorname{tr}(D^sT)+\sum_P\mathbb E\mathcal B_P
 \le D_0+\tfrac{\kappa}{2} W_2^2(\nu,\mu_y)
 \le (1+\kappa R)D_0 .
\end{equation}
For the last step we used the implication from logarithmic
Sobolev to quadratic transport \cite{OV}. We recall the
Hamilton--Jacobi proof of Bobkov, Gentil and Ledoux~\cite{BGL}
to check the domain issue. For bounded Lipschitz $f$ take
$Q_s f(x)=\inf_y(f(y)+|x-y|^2/(2s))$ in the ambient linear
space. Since $\partial_s Q_s f=-|\nabla Q_s f|^2/2$ almost everywhere,
the logarithmic Sobolev inequality applied to $\exp(sQ_sf/(2R))$
gives
\[
   \frac{d}{ds}\left(\frac Rs\log\mu_y(e^{sQ_sf/R})\right)\le0 .
\]
Here $R=R(\mu_y)$, and one can use the Lipschitz test by smoothing
and cutting off outside the compact support. Integrate from zero
to one and apply entropy duality and the dual formula for cost
$|x-y|^2/2$ to obtain $W_2^2\le2RD_0$. The argument also applies
after a nonsingular linear change of coordinates. At the preliminary
convex stage we put $\kappa=0$ and use only the first inequality in
\eqref{eq:basicot}.
The first inequality follows by the change of variables
\cite{McCann} in the entropy, keeping the quadratic terms and
the convex walls. Indeed the linear term in the potential is
$\mathbb E\operatorname{tr}A+\int p_0\,d\operatorname{tr}(D^sT)$
by integration by parts. For the extension of the transport
potential take the supremum of its supporting affine functions
at differentiability points with slopes in the bounded target
support. These recover the potential in the interior by
continuity since the points form a full measure set there.
The resulting convex function is Lipschitz. Its Hessian is
a locally finite positive matrix measure, while $p_0$ extends
by zero as a compactly supported $C^1$ function. All potential
terms are integrable at fixed graph by entropy duality and
$\int p_0^{1/2}<\infty$. This also proves the estimate under
a linear coordinate change of bounded norm and inverse, with
$\kappa R$ replaced by $C\kappa R$.

For any two sets of positive probability, displacement
interpolation of the conditioned laws gives
\[
 \mu((A_1+A_2)/2)\ge
       [\mu(A_1)\mu(A_2)]^{(1+\kappa R)/2}.
\]
Indeed the entropy at the midpoint exceeds the average by
at most $\kappa W_2^2/8$, and the triangle inequality through
$\mu$ bounds this squared distance by $4R$ times the sum of
the two input entropies. This estimate holds for affine
projections. Every fixed-dimensional weak limit is log concave. To see this use open neighborhoods of compact input sets, closed
neighborhoods of their midpoint sets, then shrink and iterate
the midpoint inequality.

We record a consequence for scalar projections. Mass at
least $b>0$ in $[-1,1]$ implies bounded moments of every
fixed order along the sequence. Write $p(r)$ for the larger
of the two one-sided tail probabilities outside $[-r,r]$.
Taking the other set in the midpoint inequality to be
$[-1,1]$ gives
\[
       p(2r+1)\le b^{-1}p(r)^{2/(1+\kappa R)} .
\]
For large indices the exponent is at least $3/2$. Starting
below $b^2/2$, divide each tail bound by $b^2$ and iterate.
After $k$ steps the quotient is at most $2^{-(3/2)^k}$.
It suffices therefore to bound an absolute $(1-\alpha)$
quantile for one fixed $0<\alpha<b^2/2$. If these quantiles
tend to infinity on a subsequence, divide the projections
by them. The same recurrence, since the central interval
has only shrunk, gives tightness of the rescaled laws.
Each has mass at least $\alpha$ outside the open unit
interval. A limit would be log concave, have mass at
least $b$ at zero and still have mass at least $\alpha$
outside that interval. A log-concave probability on a
line with an atom is a point mass, a contradiction. The
same argument applies to any fixed bounded central interval
after affine rescaling.

At a relaxed wall, conditioning on $s_e\ge c_e/2$ costs
$O(\log L)$ entropy since the mean is $c_e$ and $s_e\le CL$.
Its Taylor remainder from a negative source slack is at least
$m_e c_e(s_e)_-/2$. By \eqref{eq:basicot} the mean negative part
is $O(\log L/m_e)$. Thus the slacks have uniformly bounded
first absolute moments, then bounded fixed moments by the
preceding argument. Every limiting slack is nonnegative with
positive mean and no atom at zero. The local affine forces
$\alpha_i-((S^*S+M)u)_i$ are tight as well. Indeed a small
fixed neighborhood of the means of the finitely many incident
slacks has probability bounded below. Otherwise take a
log-concave limit with those limiting means, contradicting
containment of its barycenter in its support. Intersect with
flat caps. At the site vary one coordinate by a small fixed
amount with either sign, subtracting the constant mode on a
torus. The walls remain flat. One of the eight choices improves
the log density by at least a fixed multiple of the force
norm minus a constant, by the bounded quadratic and weak
derivative bounds. Partition the event according to a
maximizing choice. Each of the eight translations has
Jacobian one, so integration bounds the probability on
this event of force larger than $A$ by $8e^{-c A+C}$.
Thus each force coordinate has positive mass in a fixed
interval and the scalar argument applies. These facts
are uniform over sites by allowing the tested site to vary
along the sequence.

To prove \eqref{eq:tiny} let $P$ select the proposed lower
coordinates and let $R_0$ be a right inverse of $PJ$ obtained
by moving endpoints of the chosen rows. The matching gives
disjoint supports, and the exceptional triple has a bounded
right inverse since the flat choices are finite and independent.
Project off translations on the torus. Use coordinates
$x=c_{J_0}+Py,\ z=y-JR_0Py$ on $E$. The affine change and
its inverse have uniformly bounded linear parts. On lines
of an individual $x_e$ the conditional density is bounded
by $C_\rho$ on a set of lines of probability $\ge1-\rho/4$.
Indeed a typical witness has positive fixed lower margins,
flat caps and bounded forces on all touched sites. A fixed
segment around it has bounded log derivative. On each
outgoing ray the outward derivative can grow by only
$O(\kappa L)$, by the semiconvexity and the $O(L)$ length
of a line in this coordinate. Each more distant point thus
has a preceding fixed interval of comparable or larger density.
Normalization gives the bound. Transport in these coordinates
to the law conditioned on all the intervals. In a good line
the corresponding monotone component of the transport has
total variation at most $|I_e|$, so the conditional mean of
its absolutely continuous derivative is $\le C_\rho |I_e|$.
By Hadamard's determinant inequality in \eqref{eq:basicot}
and Jensen for $x-1-\log x$, this costs at least
$(1-\rho/4)\log(1/(C'_\rho |I_e|))$ for each sufficiently
short interval. Add the estimates, discarding constraints with
a trivial probability bound. The good lines are used separately,
with no intersection cost. To see the constants explicitly, in the transformed
orthonormal product coordinates the Hessian of the transport
potential is positive, so its determinant is at most the product
of its diagonal entries. Each diagonal entry $d_i$ contributes
$d_i-1-\log d_i\ge0$. On the good lines for a chosen
coordinate, one-dimensional monotonicity gives the derivative
integral bound above, including if there is a singular part.
Averaging first along those lines and discarding all other
nonnegative terms gives
\[
 (1+C\kappa R)\log(1/\mu(\text{joint event}))
 \ \ge\ (1-\rho/4)\sum_{e\in J_0}
          \big(\log(1/(C_\rho |I_e|))-1\big)_+.
\]
Independence of the conditioning events is unnecessary. Since
$\kappa R=o(1)$ this proves \eqref{eq:tiny} after enlarging
the constant.

We next need the following fiber property for each contact
and each fixed small $p>0$. Vary all free sites in a sufficiently
large fixed ball, holding the exterior fixed. On a complete
torus keep one site in the exterior as origin and recenter
every such variation before evaluating the energy. There are
convex parts of the fibers whose union has $\mu$-probability
at least $1-p$, with diameter, density ratio and reciprocal
inradius bounded on each part. The following convention
makes these parts measurable. Restrict the witnesses
constructed below to compact sets of the indicated probability
by inner regularity, allowing half the probability error
for this restriction. Project to the exterior variables.
On each resulting fiber take the whole convex part described
below and elsewhere the empty set. The projection of the
compact set is compact. The probability here is taken over
both the exterior and the interior. Each nonempty part
has a transverse
cylinder of fixed cross-sectional
radius reaching the contact, with other contact margins bounded
below. Use only the portion $s_e\ge\varepsilon/3$ for a
rounded wall and allow extension to $-2/\sqrt{m_e}$ for a
relaxed wall. The convex parts are defined by the cuts
$s_f\ge\varepsilon/3$ on all incident rounded rows,
$s_f\ge0$ on the relaxed ones. The cylinder extends a fixed
positive distance into these parts.

Away from pins use the exposure in Section~\ref{sec:coreexpose}.
The same path estimate follows by \eqref{eq:tiny}, and
negative relaxed slacks on a fixed patch cost probability
$o(1)$. The flat displacement can be rescaled by $1+o(1)$
to hit the prescribed transported row exactly. All other
slacks stay positive by the witness margins and finite
support of the change.

Near a pin take the neighboring pinned simplex. In a fixed
developed ball about it the flat increments in the normal
directions have bounded moments, since the error in each is
$O_{R_0}(\zeta_{\rm ch} L)=o(1)$ up to any fixed radius
$R_0$, where $\zeta_{\rm ch}$ is the chart error. This uses
paths from a pin and the caps. The bound once the error is
at most one is independent of $R_0$. By the finite contact
identities the interpolated symmetric gradient has expected
$p_1$-th power integral $O(r^4)$ in each ball of radius $r$,
for fixed $p_1>4$. Choose the infinitesimal rigid motion
$P_r(x)=b_r+B_r x$ from the kernel representation in
Section~\ref{sec:gauge}. H\"older's inequality gives
\[
  \sup_{B_r}|u-P_r|\le C r^{1-4/p_1}
                    \|\operatorname{sym}\nabla u\|_{L^{p_1}(B_r)} .
\]
Indeed $|x|^{-3}$ belongs locally to $L^{p_1/(p_1-1)}$
with norm of this order on $B_{2r}$. Thus the expected
error is $O(r)$. Center the balls at a vertex of the pinned
simplex. At the first fixed radius the simplex controls
both coefficients of $P_r$, since $u$ vanishes on its
vertices. Comparing two fits on the smaller ball gives
\[
   \mathbb E\big[|b_{2r}-b_r|+r|B_{2r}-B_r|\big]\le Cr.
\]
Adding over dyadic radii, we obtain
\[
                   \mathbb E\sup_{B_r}|u|\le Cr(1+\log r).
\]

Use the target field $f$ which is zero except at the free
endpoints of $e$, splitting the change $-c_e$ equally among
them in the normal direction and adjusting for the transport.
At the other edges the adverse projections are at most half
the imposed displacement up to $o(1)$, while an opposite step
has favorable sign. Thus the other margins are uniformly
positive. Interpolate from this field back to the witness
with a cutoff from one to zero at path distance one on free
vertices in lengths
\[
           c\,\frac{\min(1,(s_{ij})_+)}{1+|u_i|+|u_j|}.
\]
At a pin use the weight at its free neighbor for both endpoints.
The product rule bounds the row error on other steps by
$Cc\min(1,s_{ij})$, so all required slacks persist if $c$
is small. To control the support of the cutoff, crossing
the middle of the $k$-th dyadic annulus costs $c'2^k$ in
the unweighted lengths $\min(1,s_e)$ except with probability
$C2^{4k}e^{-c'2^k}$, by the simple path estimate and a union
over starting sites. First choose $k_0$ large enough also
to enclose the previously fixed distance to the pinned
simplex. Then choose $k_1$ large but fixed. Take the chart
to include $B_{2^{k_1+2}}$ and its interpolation stencil,
working with no negative slacks on this whole patch. Write
$X_k=(1+\sup_{B_{2^{k+2}}}|u|)/(k2^k)$ and
$H_0=\sum_{k_0}^{k_1}1/k$. The total weighted distance
is at least
\[
 c''\sum_{k_0}^{k_1}\frac1{kX_k}
              \ge c'' H_0^2\Big/\sum_{k_0}^{k_1}X_k/k .
\]
Since $\mathbb E X_k\le C$, the probability that the last
bound is below one is $O(1/H_0)$. This proves the required
fixed-ball localization.

On this fixed ball one can arrange $c\le s_e\le C$ on
each initial row, a positive buffer inside the flat part of
each cap and a uniform bound for the forces. The extra
probability discarded can be made arbitrarily small by
choosing $c,C$ after the radius. For a displacement $v$
supported there,
$\max_e(-B_ev)\ge c|v|$. In the flat case sum all the
normal increments and apply \eqref{eq:korn} to the zero
extension, then use compactness and perturbation. Thus the
restricted part has bounded diameter. Its log density has
bounded oscillation by the bounds on the initial forces,
on the quadratic operator, and on the weak derivatives on
the finite list of changed increments. The rounded energy
at $\varepsilon/3$ is bounded, and a relaxed wall costs
at most two on the extension. The original witness supplies
a whole interior ball. The displaced witness with only the
specified row tight supplies the desired cylinder. This proves
the fiber assertion with constants allowed to depend on $p$.

\subsection{Trace, covariance and logarithmic Sobolev bounds}

We give the fiber calculation in two norms. Work in the
ordinary coordinates of the finitely many moving sites, with
Lebesgue measure $dz$ there. On the torus these are differences
from a fixed exterior site, followed by subtraction of the
constant mode. The linear change to these coordinates has a
constant Jacobian on a fiber. It disappears from the conditional
inequalities below. Write $\partial_{\rm mov}$ for their
derivatives. Denote the good part of a fiber by $F$, the
cylinder by $C$ and its end strip of width comparable to
$\sigma$ by $I$. With $d\lambda$ the conditional measure, for
$q=1,2$ we have
\begin{equation}\label{eq:strip}
  \int_F |v|^q\,d\lambda
  \le C_p\left(\int_{F\cup C}|\partial_{\rm mov} v|^q\,d\lambda
                  +\sigma^{-1}\int_I |v|^q\,d\lambda\right).
\end{equation}
Indeed take a subcylinder $C_0\subset F\cap C$ of fixed
positive volume. The $L^q$ Poincar\'e inequality on the
convex set $F$ controls the left side by the first term
and $C_p\int_{C_0}|v|^q\,d\lambda$. For the change of
average from $F$ to $C_0$ use Jensen and the bounded ratio
of their volumes. Along each generator of the cylinder
compare every point of $C_0$ to every point of $I$ by the
fundamental theorem of calculus. Averaging along the strip
gives the second term, with the remaining derivative
integral over $C$. The density ratios and the dimensions
of the fibers are bounded in terms of $p$. This proves
\eqref{eq:strip} first for smooth functions. All bounds below
on its right can use the full conditional integrals, so the
particular cylinder chosen on each fiber is immaterial.

For a scalar field $W_e$ on the chamber this gives
\begin{equation}\label{eq:trace}
 |\mathbb E W_e|^2\le C_p\mathbb E\big(|\nabla W_e|^2+
         V_e''(s_e)W_e^2\big)+2p\mathbb E W_e^2 .
\end{equation}
Apply \eqref{eq:strip} with $q=2$, integrating over the
exterior. The slack coordinate on the strip is in
$[\varepsilon/3,\varepsilon/2]$ or
$[-2/\sqrt{m_e},-1/\sqrt{m_e}]$ respectively. Take
$\sigma=\varepsilon$ or $m_e^{-1/2}$. In these units
the curvature there is at least $c/\sigma^2$.
For the rounded wall this follows by strict log concavity
of the distribution function on compact subintervals of
$(0,1)$ in scaled units. Indeed if $f=\phi'$ then
$f>\phi(\log f)'$ by integrating the strictly decreasing
log derivative on $(0,x)$ against $f$. Thus the strip term is bounded by
$C_p\mathbb E V_e''W_e^2$. The squared integral on the
missing part is at most $p\mathbb E W_e^2$ by
Cauchy--Schwarz. Squaring the sum proves \eqref{eq:trace}.
All moving coordinate directions have bounded norm in strain
coordinates and after any uniformly bounded forward change
of metric. Thus \eqref{eq:trace} holds also with the gradient
in the new coordinates. The form approximation below extends
the estimate to the fields used there, by truncating the
values first if the curvature integral is finite.

For the optimal displacement $U$ in \eqref{eq:basicot}
the corresponding absolute-value bound is
\begin{equation}\label{eq:bary}
 |\mathbb E_\nu y|^2\le
       [C_p L(1+C\kappa R)+4pR]D_0 .
\end{equation}
On the indicated strip,
\[
 \frac{|z-s|}{\sigma}\le C
        \left(\sqrt{\mathcal B_{V_e}(s,z)}+\mathcal B_{V_e}(s,z)\right)
\]
by the curvature near the strip and linear lower growth of
the rescaled remainder farther out. More precisely, both
rescaled potentials have second derivative bounded below
on a fixed neighborhood of their indicated strips. Integrate
up to the end of that neighborhood and then use convexity.
Apply \eqref{eq:strip} with $q=1$ and integrate over the
exterior. On the strip the preceding bound cancels exactly
the factor $\sigma^{-1}$ in \eqref{eq:strip}. We get
$\int_{\rm good}|U_e|\,d\mu\le C_p(\alpha_e+\beta_e)$ where
\[
          \sum_e(\alpha_e^2+\beta_e)\le C_p(1+\kappa R)D_0 .
\]
Here are details of this accounting. Split $A$ at eigenvalue
one as $A_0+A_1$, retaining only eigenvalues above one in
$A_1$. The scalar function $x-\log(1+x)$ bounds a constant
times $x^2$ on $-1<x\le1$ and $x$ above one. In $\alpha_e$
put the integral of absolute values of the finitely many
entries of the $e$-th row of $A_0$ on moving columns,
and $(\mathbb E\mathcal B_{V_e})^{1/2}$. In $\beta_e$ put
the corresponding entries of $A_1$ and the singular variation,
and $\mathbb E\mathcal B_{V_e}$. For positive matrices twice
each absolute entry is bounded by the sum of its diagonal
entries, also for densities of positive matrix measures with
respect to their trace. The moving directions are columns of
$J$ with fixed local support, even after projection off
translations. Their incidences are bounded, proving the
displayed sum estimate by \eqref{eq:basicot}. For the absolute
variation argument mollify $U$ after the Lipschitz-potential
extension. The integral of a mollified absolute derivative
against $p_0$ is bounded by the original variation against
the reflected mollification of $p_0$, converging uniformly
on a common compact set. Undifferentiated integrals on the
strip converge by local $L^1$ convergence at fixed graph.
Apply the strip estimate after this limit. Since $|U_e|\le CL$,
the square of its good integral costs
$C_p(\alpha_e^2+L\beta_e)$. The remaining part uses
$p\mathbb E U_e^2$, with $\mathbb E|U|^2\le2RD_0$. The
$S$ components are controlled directly by their quadratic
remainder in \eqref{eq:basicot}. This proves \eqref{eq:bary}.

\paragraph{The weighted Laplacian on one finite graph.}
We justify integration by parts at the singular walls.
For this paragraph one may make any fixed invertible linear
change of coordinates and add any quadratic and linear terms
to the potential. The preliminary constants here may depend on
the finite graph and the change of coordinates. In particular
we will use no uniform estimates from compactness.

Locally in this argument let $V$ denote the \emph{whole}
negative log density in the chosen coordinates. Write
$d\mu=e^{-V}dx$ on the bounded open chamber $\Omega\subset E$
and put $d(x)=\operatorname{dist}(x,\partial\Omega)$.
Assume positive dimension. The origin has strictly
positive margin at every face.
The potential $V$ is locally $C^{1,1}$, including
at a join with a relaxed quadratic. For $g\in C_c^\infty(\Omega)$
let $v=g e^{-V/2}$. The transformed potential
$\mathcal V=|\nabla V|^2/4-\Delta V/2$, defined almost
everywhere on $\Omega$, satisfies
\begin{equation}\label{eq:barrier}
 \mathcal V+C\ge 2d^{-2}+c V^2 ,
 \qquad
 \mu|\nabla g|^2=\int_\Omega (|\nabla v|^2+\mathcal V v^2).
\end{equation}
The identity follows by integration by parts. For the bound,
a singular summand at clearance $a$ has growth comparable
to $a^{-m}$, its outward slope to $a^{-m-1}$, and its second
derivative is $O(a^{-m-2})$, with $m=1$ for a rounded lower
wall and $m=100$ for a cap. For the lower wall these assertions
follow from the defining integral, equivalently the endpoint
expansion below. The dot product of its gradient with $x$
is at least a fixed positive multiple of the large slope
for small $a$, by the strict margin at zero. All remaining
terms away from these singularities have bounded derivatives
through order two almost everywhere on the bounded domain.
Thus the large outward slopes have sum at most
$C(1+|\nabla V|)$ and $\Delta V=o(|\nabla V|^2)$
near the boundary. The nearest face has slope at least
$c d^{-2}$, and $|V|=o(|\nabla V|)$ there. Hence
the ratio of $\mathcal V$ to $d^{-2}+V^2$ tends to infinity,
which proves the estimate even at a corner.

Write $H^1(\mu)$ for the functions with locally weak
gradient for which the function and gradient are square
integrable. Smooth interior tests of compact support are
dense in this space. Truncate values, cut off at distance
$a$ from the boundary with gradient $O(a^{-1})$, and
mollify on the interior. For bounded functions the cutoff
cost tends to zero by the faster than polynomial decay of
the density. Thus $v\in H^1_0(\Omega)$ and
\begin{equation}\label{eq:chamberform}
  \int_\Omega |\nabla v|^2+c\int_\Omega(V^2+d^{-2})v^2
       \le\mu|\nabla g|^2+C\mu g^2
\end{equation}
on the whole form domain. Rellich compactness for $v$
gives compactness in $L^2(\mu)$ for $g$. In particular the
Poincar\'e constant is finite, since a function with zero
gradient on the convex chamber is constant.

We need approximation in the operator domain as well.
We use the distance cutoff in the confinement argument of
\cite[Theorem 4.2 and Lemma 4.3]{CdVT} and the identity
of \cite[Lemma 3.2]{NN}. No smoothness of the boundary
is needed here. Let $A$ be the nonnegative self-adjoint
operator of the form $\mu|\nabla g|^2$. On interior tests
$Ag=-\Delta g+\nabla V\cdot\nabla g$ and
\[
     e^{-V/2}Ag=(-\Delta+\mathcal V)(e^{-V/2}g).
\]
If $f\in L^2(\mu)$
is orthogonal to $(A+C)C_c^\infty(\Omega)$, with $C>0$
as in \eqref{eq:barrier}, then $u=f e^{-V/2}$ satisfies
\[
                (-\Delta+\mathcal V+C)u=0
\]
in distributions. Indeed to use a smooth test $\varphi$
of compact support first approximate $e^{V/2}\varphi$ in
$H^2$ by such tests on a common compact set.
As $\mathcal V$ is locally bounded, $u\in H^2_{\rm loc}$.
Test with $\chi^2u$ for $\chi=(d-a)_+$, $a>0$, and obtain
\[
 2\int_\Omega \frac{\chi^2}{d^2}u^2
 \le\int_\Omega\big(|\nabla(\chi u)|^2+
                        (\mathcal V+C)\chi^2 u^2\big)
 =\int_\Omega|\nabla\chi|^2u^2\le\int_\Omega u^2 .
\]
Letting $a$ decrease to zero gives $u=0$. Thus the range
on the indicated tests is dense. Applying $(A+C)^{-1}$
proves approximation by these tests in graph norm.

In the original coordinates take $V_0=-\log p_0$ and set
$\mathcal L=-\Delta+\nabla V_0\cdot\nabla$. For smooth tests
of compact support the Bochner identity is
\[
 \int(\mathcal Lg)^2\,d\mu=
      \int\big(|D^2g|^2+D^2V_0[\nabla g,\nabla g]\big)\,d\mu .
\]
Two integrations by parts give this also for locally
$C^{1,1}$ potentials. Graph norm convergence implies
convergence of gradients in $L^2(\mu)$ by the form identity.
Apply the identity to differences of approximating tests $g_n$,
moving the bounded negative part of the Hessian to the
left. Writing $B=(D^2V_0)_+$ in the spectral sense, we
see that $D^2g_n$ and $B^{1/2}\nabla g_n$ are Cauchy
in $L^2(\mu)$. Their limits are $D^2g$ and $B^{1/2}\nabla g$
by distributional convergence of the Hessians on the
interior, local boundedness of $B$ and strong convergence
of the gradients. Thus the identity
holds throughout the operator domain. In particular, with $P_\mu$ the Poincar\'e
constant, for every centered $f\in L^2(\mu)$, the weak
solution $\mathcal Lg=f$ has $W=\nabla_y g=JX$ satisfying
\begin{align}
 \mathbb E|W|^2&\le P_\mu\mathbb E f^2,\notag\\
 \mathbb E\big[|D_y W|^2+|SX|^2+X^{\mathsf T}MX+
      \sum_e V_e''W_e^2+\sum_i C_i''(D_iX)^2\big]
    &\le\mathbb E f^2+\kappa\mathbb E|W|^2 .\label{eq:boch}
\end{align}
The derivative norm is Hilbert--Schmidt. In coordinates
$\xi=H_0y$ let $g$ solve the Poisson equation for the
transformed density. Write $W=H_0^{-1}\nabla_\xi g$.
Replace the derivative term by $|D_\xi(H_0W)|^2$ and
the first bound by its analogue for $H_0W$. Indeed
\[
 D_\xi^2 V_0[H_0W,H_0W]=D_y^2 V_0[W,W]
\]
when the two potentials are written in their respective
coordinates. Thus a lower bound $bI$ on the part of the
original Hessian apart from the $S$ term, walls and caps
gives $b|W|^2$ on the left with no curvature loss on
the right. We will use this observation even for a
metric with no uniform lower eigenvalue bound.

For later use we also verify finiteness of the logarithmic
Sobolev constant and existence of an optimizer when
$R>P_\mu$, in any of the coordinates just considered.
On a bounded set of the weighted form domain,
$g^2(1+\log_+^2 g^2)$ has bounded $\mu$ integral. Use
$\log g^2=\log v^2+V$, \eqref{eq:chamberform} and the
Sobolev bound on $\|v\|_{2+\xi}$ for some $\xi>0$.
In particular $g^2\log g^2$ is uniformly integrable and
its integral is continuous under strong $L^2(\mu)$ convergence
there. Also, for $\mu g^2=1$, writing $E_g=\mu|\nabla g|^2$,
\[
 \operatorname{Ent}_\mu g^2
 =\int v^2\log v^2+\int V v^2
 \le C\log(2+E_g)+C\sqrt{1+E_g}.
\]
Use Jensen with probability $v^2 dx$ and then
\eqref{eq:chamberform}. A nonnegative normalized maximizing
sequence for $R$ thus has bounded energies. If $E_g\to0$
along a subsequence, put $a=\mu g\to1$ and
$k=(g-a)/\sqrt{E_g}$. The rescaled $k$ has mean zero
and $\mu k^2\le P_\mu$ by Poincar\'e. Taylor expansion gives
\[
              \operatorname{Ent}_\mu g^2
                    =2 E_g\mu k^2+o(E_g).
\]
Indeed $a^2=1-E_g\mu k^2$, and the quadratic coefficient
of $x^2\log x^2$ at one is three. For increments below a
fixed small size use continuity of the second derivative
near one. On larger increments the remainder divided by
$E_g$ is bounded by $C k^2(1+\log_+ k^2)$ there. The integral
on this set vanishes by the uniform integrability just proved
and $E_g\to0$. Hence the quotient is bounded at small
energies as well, proving finiteness of $R$. If $R>P_\mu$,
this excludes convergence of the energies to zero.
By compactness in $L^2(\mu)$, entropy continuity and lower
semicontinuity of the energy there is a nonconstant optimizer
$f\ge0$ with $\mu f^2=1$.

\paragraph{A covariance bound valid on selected rows.}
Consider a log-concave law of this form with additional
quadratic and weak Hessians together bounded below by $bI$
on $E$, $0\le b\le1$. Let $\Pi$ select the $S$ block and
any contact rows satisfying \eqref{eq:trace} for this law.
Use $G=b I_E+P_E\Pi|_E\succ0$, where $P_E$ is orthogonal
projection, and $\xi=G^{1/2}y$. The Poincar\'e constant
in these coordinates is bounded independently of the least
eigenvalue of $G$. Indeed take the top covariance eigenvalue
$\lambda$ in $\xi$ with unit eigenvector $v$ and use
$f=v\cdot(\xi-\mathbb E\xi)$. With $H_0=G^{1/2}$,
test its Poisson equation against all the linear functions
of $\xi$. This gives
\[
 H_0\mathbb EW=\mathbb E[f(\xi-\mathbb E\xi)]=\lambda v,\qquad
 \mathbb E|H_0 W|^2\le P_{\mu_\xi}\lambda
                         \le C_{\rm KLS}\lambda^2 .
\]
Here the last step uses \cite{KLS} on the image density.
In \eqref{eq:boch} keep $b|W|^2$ on the left as well as
the $S$ and contact terms, with no loss on the right.
Decompose $|\mathbb E H_0 W|^2$ into $b|\mathbb E W|^2$,
the squared $S$ coordinates and the selected contact squares.
Use Jensen on the first two terms. On the last use
\eqref{eq:trace} in $\xi$. The key estimates are
\[
 \|\Pi D_\xi W\|_{\rm HS}^2
     \le \|D_\xi(H_0W)\|_{\rm HS}^2,\qquad
 \mathbb E|\Pi W|^2\le\mathbb E|H_0 W|^2 .
\]
Both follow by applying $|\Pi x|^2\le x^*Gx$ to vectors
in $E$. Hence \eqref{eq:boch} with $\mathbb E f^2=\lambda$ gives
\[
            \lambda^2\le C_p\lambda+2p C_{\rm KLS}\lambda^2 .
\]
Take $2p C_{\rm KLS}<1/2$ and apply the Poincar\'e theorem
again. Only the constant in the first term depends on
the choice of the fiber radii.

For the convex law $\mathcal W=0$ start with an extra
$|Ju|^2/2$ and decrease its coefficient $\theta$ continuously to zero.
This replaces $M$ by $M+\theta J^*J$, still positive semidefinite
and uniformly bounded. The fiber estimates therefore apply along the path.
The top covariance eigenvalue is initially at most one
by strong convexity. It varies continuously, since at each
fixed graph the domain is common and bounded and the
equation for the centering tilt has invertible derivative.
If the final values $\lambda_f$ were unbounded, on a
subsequence tending to infinity stop at the first value
$\min(L,\lambda_f)$. This tends to infinity and is $o(L^2)$.
The first preliminary hypothesis therefore gives the fiber
estimate on all contacts at this point. The selected-row
estimate with $\Pi=I$, $b=0$ bounds this very eigenvalue
by a constant, a contradiction.

We can now use the fibers on the final convex law. Its
$R$ is finite at each graph by bounded support and
\eqref{eq:lsiinput}. Write $C_*=C_p L+4pR$ for the
coefficient in \eqref{eq:bary} at $\kappa=0$. Entropy
duality gives, for every $h\in E$,
\[
 \log\mu_y(e^{h\cdot y})\le
       \sup_{d\ge0}\{|h|\sqrt{C_*d}-d\}=C_*|h|^2/4 .
\]
Choose $p$ smaller than half the reciprocal of the constant
in \eqref{eq:lsiinput}. It follows that $R\le CL$. Alternatively
apply Lemma~\ref{lem:adaptive} at this point, bypassing
\eqref{eq:lsiinput}.

Next interpolate the weak interaction by $\theta\mathcal W$,
$0\le\theta\le1$. At each fixed graph $R$ is continuous
by bounded density comparison and continuity of the optimizing
tilt on the common compact support. Indeed the ratio of any two
nearby densities tends uniformly to one on their open domain.
For entropy comparison use
\[
 \operatorname{Ent}_\mu g
    =\inf_{c>0}\mu\big[g\log(g/c)-g+c\big],\qquad g\ge0,
\]
whose integrands are nonnegative. If the final values
$b_f$ of $R/L$ tend to infinity, stop when $R/L$ first reaches
$\min(\sqrt{b_f},\sqrt L)$. Then $L/R\to0$, $R\le L^{3/2}$
and $\kappa R^3=o(1)$. These imply the second preliminary
hypothesis. We prove the uniform Poincar\'e bound at this
crossing, then exclude the crossing in Section~\ref{sec:shortcut}.
The use of sequences yields
a fixed sufficient chart radius. Otherwise choose
violations with radii tending to infinity, $t\to\infty$
and chart errors times $L$ tending to zero. Each required
fixed list of probabilities and moment orders then holds
eventually.

\subsection{A uniform Poincar\'e bound}

We first record the estimates for the Gaussian observation
used here and in Section~\ref{sec:shortcut}. They involve
only the constants of the input law.

\begin{lemma}[Contraction under Gaussian observation]\label{lem:channel}
Let $X$ have law $\mu$ on a finite-dimensional Euclidean
space, with Poincar\'e and logarithmic Sobolev constants
$P,R$ respectively. For $s>0$ let $Y=\sqrt s\,X+G$, where
$G$ is an independent standard Gaussian. Write $\pi$ for
the law of $Y$ and $\mathcal T_s f(x)=\mathbb E[f(Y)\mid X=x]$. Then
\[
 \operatorname{Var}_\mu \mathcal T_s f\le\frac{sP}{1+sP}\operatorname{Var}_\pi f,
 \qquad
 \operatorname{Ent}_\mu \mathcal T_s q\le\frac{sR}{1+sR}\operatorname{Ent}_\pi q
                    \qquad(q\ge0).
\]
If the input law is changed to $\nu$ and the output to
$\nu^{\rm obs}$, then
\[
 \mathcal D(\nu^{\rm obs}\Vert\pi)
 \le \tfrac s2 W_2^2(\nu,\mu)\le sR\mathcal D(\nu\Vert\mu).
\]
\end{lemma}
\begin{proof}
For bounded $f$, differentiation of the Gaussian kernel gives
$\nabla \mathcal T_s f(x)=\sqrt s\,\mathbb E[G f(\sqrt s\,x+G)]$.
Bessel's inequality for the Gaussian coordinates bounds its
squared norm by $s(\mathcal T_s (f^2)-(\mathcal T_s f)^2)$. For $q$ bounded and
bounded away from zero, tilt this Gaussian by
$q(\sqrt s\,x+G)/\mathcal T_s q(x)$. The squared norm of its new mean is at
most twice its relative entropy, by testing entropy duality
on linear functions. Hence
\[
 \frac{|\nabla \mathcal T_s q|^2}{\mathcal T_s q}
       \le 2s\big(\mathcal T_s (q\log q)-(\mathcal T_s q)\log(\mathcal T_s q)\big).
\]
Apply Poincar\'e to $\mathcal T_s f$ and logarithmic Sobolev to
$\sqrt{\mathcal T_s q}$ and integrate. The remaining factors on the right
are the respective differences of variances and entropies,
giving the denominators as stated. Approximation by truncated
functions and lower semicontinuity remove the restrictions.
For the last assertion, mix the Gaussian translations using
an optimal coupling of inputs and apply joint convexity of
relative entropy, then the transport bound of
Section~\ref{sec:regular}.
\end{proof}

We now take $X=y$, $R=\max(1,R(\mu_y))$ and
$\kappa=C\omega+L^{-8}$ as a strict bound for the curvature
loss. For now assume $R\le L^{3/2}$ as at the putative
crossing. Use $s=2\kappa$ in Lemma~\ref{lem:channel}.
With $q=\mathbf1_B/\pi(B)$ the input density $\mathcal T_s q$ is that
of the law conditioned on $Y\in B$. Thus the first and
second observation inequalities we shall use are
\begin{align*}
 \mathcal D(\mathcal L(y\mid Y\in B)\Vert\mu_y)
        &\le 2\kappa R\log(1/\pi(B)),\\
 \mathcal D(\nu^{\rm obs}\Vert\pi)
        &\le\kappa W_2^2(\nu,\mu_y)
                        \le2\kappa R\mathcal D(\nu\Vert\mu_y).
\end{align*}

For each row $e$ choose the good fiber parts with probability
$1-p/2$, also requiring moving $S$ entries bounded by $CL$
there. The latter costs $o(1)$ by the bound on $R$ and the
fixed diameter. In observation space let $B_e$ be the event
that their posterior probability is below $1-p$ or that a
moving coordinate has $\sqrt{2\kappa}|Y_i|>1$ in the
ambient embedding of $E$. Then
\[
                  \pi(B_e)\le C_p e^{-c_p/(\kappa R)} .
\]
Indeed the first event changes the input law in total
variation by at least $p/2$ upon conditioning, so use Pinsker
and the first observation inequality. For the other event
use Gaussian tails and the subgaussian bound from log Sobolev
on each of the boundedly many coordinates. Off $B_e$ the
likelihood exponent $\sqrt{2\kappa}Y\cdot y-\kappa|y|^2$
has bounded oscillation on the selected fiber portions.
Consequently \eqref{eq:trace} holds on row $e$ for the
posterior there. It is log concave with extra curvature
at least $\kappa$ after paying for the weak Hessian.
Let $\Pi_Y$ select the $S$ rows and all contact rows with
$Y\notin B_e$. Apply the selected-row estimate with
$G_Y=\kappa I_E+P_E\Pi_Y|_E$ to obtain
\[
 \operatorname{Var}(f\mid Y)\le C\,\mathbb E
            [\langle\nabla_y f,G_Y^{-1}\nabla_y f\rangle\mid Y].
\]

Take a first nonconstant eigenfunction $f$ in $y$, with
mean zero and variance one, which exists by compactness.
Write $P=P_\mu\le R$. Then $\mathbb E|\nabla f|^2=P^{-1}$
and $\mathbb E|D^2 f|^2\le P^{-2}+\kappa/P$ by
\eqref{eq:boch}. On centered functions the adjoint of
$\mathcal T_s $ in Lemma~\ref{lem:channel} takes $f$ to
$\mathbb E[f\mid Y]$. The variance estimate there gives
$\operatorname{Var}\mathbb E[f\mid Y]\le 2\kappa P$.
In the quadratic dual formula enlarge the domain to the full
ambient space to bound the inverse of the compression $G_Y$
by the compression of $(\kappa I+\Pi_Y)^{-1}$. We obtain,
with $f_e=(\nabla_E f)_e$,
\[
 1-2\kappa P\le C/P+(C/\kappa)
                     \sum_e\mathbb E[f_e^2\mathbf1_{B_e}].
\]
Use the second observation inequality with normalized input
$f_e^2\,d\mu/\mathbb E f_e^2$ for each nonzero component
and entropy duality with test $s\mathbf1_{B_e}$,
$s=c_p/(2\kappa R)$. This gives
\[
 s\,\mathbb E[f_e^2\mathbf1_{B_e}]
 \le4\kappa R^2\mathbb E|\nabla f_e|^2+C_p e^{-s}\mathbb E f_e^2.
\]
After summation the error is at most
$C\kappa R^3(P^{-2}+\kappa/P)+CR e^{-s}/P=o(1)$ when
$P\ge1$. Also $2\kappa P=o(1)$, so $P$ is bounded.

Here is the passage to the full metric $K=J^*J+M$.
For general centered $f$ let $X=J^{-1}\nabla_y g$ in
\eqref{eq:boch}, using the inverse from $E$ to the site
space. We have
\[
 \mathbb E|K^{1/2}X|^2
 =\mathbb E|\nabla_y g|^2+\mathbb E X^*MX
 \le \big(P+1+\kappa P\big)\mu f^2 .
\]
Cauchy--Schwarz in $\mu f^2=\mu\langle\nabla_u f,X\rangle$
gives the Poincar\'e estimate of \eqref{eq:regfun}.
For transport, pull the optimal strain coupling back to
sites, with difference $\Delta u$. Its strain cost is
bounded by log Sobolev and its mass cost by the quadratic
remainder in \eqref{eq:basicot}. Thus
\[
 W_{2,K}^2(\nu,\mu)
 \le\mathbb E\big[|J\Delta u|^2+\Delta u^*M\Delta u\big]
 \le 2(R+1+\kappa R)\mathcal D(\nu\Vert\mu).
\]
The pulled-back coupling only supplies a competitor. These
bounds require no lower bound on the nonzero eigenvalues
of $J^*J$ or $M$. It remains to obtain $R\le CL$.

\paragraph{The law tilted by an optimizer.}
Return to any fixed chamber and metric. Locally write
$d\mu=e^{-V}dx$ and suppose $D^2V\succeq-\kappa I$ and
$R=R(\mu)>P_\mu$. Use the nonnegative optimizer $f$
constructed after \eqref{eq:boch}, with $\mu f^2=1$.

For a positive density $\sigma$ write
$A_\sigma=-\Delta-\nabla\log\sigma\cdot\nabla$.
Variation at $f$ gives the weak equation
$A_\mu f=R^{-1}f\log f$ with the right side zero at $f=0$.
It holds on the form domain by density, since the right
side is in $L^2(\mu)$ by \eqref{eq:chamberform} and the
logarithm bound above. Locally $f$ is $C^2$. For detail,
start with a local $H^1$ bound and estimate the
nonlinearity by $C_\gamma(1+f^{1+\gamma})$ for any
$\gamma>0$. In dimension $d_0=\dim E$, from local $W^{1,q}$
with $q<d_0$ this puts the nonlinearity in $L^q$ by choosing
$\gamma$ small. The drift is locally bounded, so interior
$W^{2,q}$ estimates improve the gradient exponent to
$d_0q/(d_0-q)$. At equality with $d_0$ first decrease
$q$ slightly. After reaching $q>d_0$ one obtains boundedness,
then $C^{1,\alpha}$ locally. Interior Schauder estimates
apply since $x\log x$ is H\"older on bounded nonnegative
intervals at every exponent below one.

Here is a positivity argument that does not assume a bounded
derivative of $x\log x$ at zero. Work on an interior ball on
which $f>0$ somewhere and take $u=C_0-\log(f+\epsilon)\ge1$
there, $0<\epsilon<1$, with $C_0$ fixed. The equation gives
\[
 \Delta u=|\nabla u|^2+\nabla V\cdot\nabla u+
                    \frac{f\log f}{R(f+\epsilon)}
          \ \ge\ \tfrac12|\nabla u|^2-Cu .
\]
For the last term use $x\log x\ge-1/e$ for
$x=f/(f+\epsilon)$. Choose a concentric smaller ball
still containing an open set where $f$ is bounded below,
and use the weight $\chi^2$, with $\chi$ the positive
part of radius squared minus squared distance from its
center. Integration by parts and Young's inequality yield
\[
       \int\chi^2|\nabla u|^2\le C+C\int\chi^2 u .
\]
The normalized weight is the projection of uniform
measure on a ball with four additional coordinates, since
the four-dimensional section volume is proportional to
$\chi^2$. Thus it has a finite Poincar\'e constant by the
ordinary ball inequality at this fixed dimension. The weighted
mean of $u$ is at most a constant plus a constant times
its weighted standard deviation by the set with $f$
bounded below. This bounds the last integral independently
of $\epsilon$. As $u(x)\exp(\sqrt C\,s)$ is subharmonic
in $(x,s)$, the interior mean value bound gives a uniform
upper bound for $u$ on compact subballs. Let $\epsilon$
decrease to zero. Enlarging the subballs and using overlapping
balls in the chamber proves $f>0$ everywhere inside.

Put $\eta=f^2\mu$, $h=\log f^2$, $w=\nabla h$ and denote
expectation under the tilt by $\mathbb E_*$. We have
\[
 D_0=\mathcal D(\eta\Vert\mu)>0,\qquad
                  I_0=\mathbb E_*|w|^2=2D_0/R .
\]
We use the optimizer argument of \cite[Lemmas 3.4--3.5]{LSI}.
There the measure is smoothed by a Gaussian, and the change
of reference is proved for a log-concave law with bounded
potential Hessian. We need the following conclusions on the
original chamber with its singular walls and the allowed loss
of convexity.
\begin{equation}\label{eq:optpost}
 R(\eta)\le R,\qquad
             \mathbb E_*|Dw|^2\le (R^{-1}+\kappa)I_0 .
\end{equation}
In fact $A_\mu h=R^{-1}h+|w|^2/2$.
For compactly supported smooth $g$ of unit second moment
under $\eta$, the Fisher information of $g^2\eta$ relative
to $\mu$ minus that relative to $\eta$ is
$\int g^2(|w|^2+2A_\eta h)\,d\eta=2R^{-1}\int g^2h\,d\eta$.
The entropy difference is $\int g^2h\,d\eta$, giving the
first claim. Bounded smooth tests can be cut off at the
boundary since $\int d^{-2} f^2\,d\mu$ is finite.
The inequality extends to the full finite energy domain
by truncation of values, boundary cutoff, interior approximation
and lower semicontinuity.

Differentiating the critical equation gives in weak form
$A_\eta w=(R^{-1}I-D^2V)w$. To check its use at the boundary,
\eqref{eq:boch} for $f$ with right side $R^{-1}f\log f$
gives $\int |D^2 f|^2 d\mu<\infty$. Hence each derivative
of $f$ is in the form domain. Apply \eqref{eq:chamberform}
to these derivatives to obtain
$\int d^{-2}|w|^2d\eta=4\int d^{-2}|\nabla f|^2d\mu<\infty$.
Test the vector equation with $w$ times a squared cutoff
rising from zero to one between distances $a$ and $2a$
from the boundary. The mixed term costs an arbitrarily
small multiple of the truncated gradient energy plus a
constant times $\int_{d<2a}d^{-2}|w|^2d\eta$, tending to
zero. Use $D^2 V\succeq-\kappa I$, let $a$ decrease to
zero and then let the multiplier vanish. This proves the
second estimate in \eqref{eq:optpost}.

\paragraph{The entropy and score pairing.}
Use an observation $Y$ whose realized likelihood on the
closed chamber is continuous and strictly positive. Suppose
the reference posterior $\mu^Y$ is log concave. The same
likelihood applied to $\eta$ gives $\eta^Y$, with density
ratio proportional to $f^2$. Use any fixed positive
definite quadratic transport metric given the observation,
and let $U$ be target minus reference in the optimal
coupling. This argument also applies to products of any
fixed finite number of copies, with a common observation
which may couple the copies, and with $w$ the list of their
original scores. Conditional couplings may be chosen measurably by finite quantizations
and uniqueness of the limiting optimal plan. We have
\begin{equation}\label{eq:scorepair}
       \mathcal D(\eta^Y\Vert\mu^Y)
                 \le \mathbb E_*[w(X)\cdot U\mid Y].
\end{equation}
Indeed relative entropy is displacement convex after the fixed
linear change of metric. At fraction $a$ toward the reference
its value is at most $1-a$ times the input entropy. Test the
dual lower bound there with the log density ratio of the
target against the reference, subtract, and divide by $a$.
For bounded smooth log ratios with bounded first derivatives
this proves the inequality by differentiation at zero.
For the actual ratio multiply its square root by a smooth
interior cutoff tending to one, add a positive constant tending
to zero, and renormalize. At each fixed $Y$ the reference has
bounded density ratio to $\mu$ in both directions by compactness.
Use cutoffs with derivative at most $C/a$ in $a<d(x)<2a$,
or with comparable support and bounds by smoothing. By
\eqref{eq:chamberform} the functions and gradients converge
in the weighted $L^2$ norm, and entropy converges as well.
Optimal plans converge by compactness, convergence of the
costs and uniqueness. For the score pairing first use an
interior compact cutoff, on which the scores converge uniformly.
The omitted contribution tends to zero by Cauchy--Schwarz,
using the squared gradient tails of the approximating square
roots and bounded transport cost. This proves \eqref{eq:scorepair}.

\subsection{A logarithmic Sobolev inequality for the perturbed measure}
\label{sec:shortcut}
We apply \eqref{eq:lsiinput} only to log-concave measures.
To handle the weak interaction, \cite[Section 12.3]{H24}
uses the estimate for small negative curvature in its
Lemma~11.1. Here we prove $R\le CL$ directly for the contact
law using the preceding optimizer calculation and the
conditional laws of a Gaussian observation.
The argument exploits both the bounded individual contact
coordinates and the local exposure of their walls. There is
no bound on the diameter of the whole chamber uniform in
the number of sites.

Use the strain space $E$ in Section~\ref{sec:regular}. By
the convex case and continuation, it suffices to exclude a
sequence with
\begin{equation}\label{eq:boot}
   L\ll R=R(\mu)\le L^{3/2},\qquad
   D^2(-\log\mu)\succeq-\kappa I_E,\qquad
   \kappa=C\omega+L^{-8}=O(L^{-7}) .
\end{equation}
Here $\mu$ denotes the centered strain law and $L\ll R$
means $L/R\to0$. All provisional estimates up to and including
the fiber assertions hold, as does the Poincar\'e bound
of Section~\ref{sec:regular}. Indeed the Gaussian observation
proof of that bound uses only $\kappa R^3=o(1)$ and the
provisional estimates. The transport consequence of log
Sobolev and the retained mass term in \eqref{eq:basicot}
give $W_{2,K}^2\le C R\mathcal D$ along this sequence.

\paragraph{Robust good fibers.}
For each contact row $e$ we may choose a function $a_e$ on
$E$ taking values in $[0,1]$ with $\mathbb E_\mu a_e\le p/4$,
where $p$ is a fixed small constant. There is a good fiber
part as used in the trace estimate, containing $\{a_e<1\}$,
and
\[
          \sum_e|a_e(Ju)-a_e(Jv)|^2\le C_p\|u-v\|_K^2 .
\]
To see this, take the high-probability initial witnesses in
the fiber proof with exceptional probability $p/4$ and require
in addition that the moving $S$ entries have size $\le L$
there. This last requirement costs $o(1)$ by \eqref{eq:boot},
with room from starting with error $p/8$. In a fixed ball
read the incident slacks, vector increments, the moving
$S$ entries and the components on the moving sites of
$\alpha-(S^*S+M)u$. Take the Euclidean distance of this list
to the compact set of witness lists, divided by a sufficiently
small fixed constant and truncated at one. Call this $a_e$.
A nearby list retains all initial margins and bounds with
adjusted constants. Use the displacement of a nearby
witness and correct the
specified row by moving a free endpoint by at most a constant
times the list error. All other positive margins persist,
and the cylinder and diameter proof applies unchanged.
Use the convex parts on exteriors reached from
$\{a_e<1\}$, enlarged along the cylinder into the relaxed
strip for estimates. The exterior set is measurable by
openness of linear projection to its range. Only finitely
many entries change on the fixed ball and the moving $S$
entries are bounded there by $CL$. The
display follows by bounded incidence, the metric assumptions
and $(S^*S+M)^2\preceq C(S^*S+M)$, also when $M$ is nonlocal.

\paragraph{An observed set of exceptional rows.}
Take $X\sim\mu$ and observe $Y=\sqrt{2\kappa}X+G$ with
independent standard Gaussian $G$ on $E$. Denote the observation
law by $\pi$ and the conditional reference by $\mu^Y$.
For each row let $B_e$ mean that either
$\mathbb E_{\mu^Y}a_e>p$ or $\sqrt{2\kappa}|Y_i|>1$
for some coordinate on the moving support. All these
coordinates are in the ambient row space, including $S$.
For every subset $J_0$ of contact rows,
\begin{equation}\label{eq:jointbad}
        \pi\left(\bigcap_{e\in J_0} B_e\right)
               \le \exp(-c_p|J_0|/(\kappa R^2)).
\end{equation}
First prescribe the first alternative on $k$ rows and call
this event $A$. The law of $X$ conditioned on $A$ changes
the expectations of the corresponding $a_e$ by at least
$3p/4$. The preceding Lipschitz and transport bounds give
$c_p k\le R\mathcal D(\mathcal L(X\mid A)\Vert\mu)$.
The first observation inequality in Section~\ref{sec:regular}
bounds this entropy by $2\kappa R\log(1/\pi(A))$.
For the other alternative choose the offending coordinates
and signs. Each coordinate occurs at bounded multiplicity.
The indicated signed sum over $k$ such occurrences is at
least $k/\sqrt{2\kappa}$. Its log moment generating function
at $\lambda$ is at most $C_p(1+\kappa R) k\lambda^2$
by centering and log Sobolev. Use the more numerous of
the alternatives and absorb the exponential count of choices
to get \eqref{eq:jointbad}.

\paragraph{Transport on the rows that pass.}
Let $\Pi$ select the $S$ entries and all contact rows with
$Y\notin B_e$. With $P_E$ the orthogonal projection onto $E$,
set $G_Y=\kappa I_E+P_E\Pi|_E$. For every $Y$ we claim
\begin{equation}\label{eq:posteriorT}
      W_{2,G_Y}^2(\sigma,\mu^Y)\le C L
                       \mathcal D(\sigma\Vert\mu^Y).
\end{equation}
In fact the posterior adds $2\kappa I$ to the potential
Hessian, leaving at least $\kappa I$ after paying for the
weak interaction. Each selected contact has good parts of
probability at least $1-p$ with the same bounded ratios.
The log likelihood $\sqrt{2\kappa}Y\cdot X-\kappa |X|^2$
has bounded oscillation on those parts by the moving coordinate
conditions. Use the centered version of $G_Y^{1/2}X$ and let
$R_Y$ be its log Sobolev constant, finite by strong convexity.

To bound $R_Y$ apply \eqref{eq:lsiinput} and repeat the proof
of \eqref{eq:bary} in these coordinates. Write $H=G_Y^{1/2}$ and
use the optimal transport
in the new metric, with displacement $U$ in the original
coordinates. The source need not be centered since the
argument estimates a difference of means. The entropy
$D_0=\mathcal D(\sigma\Vert\mu^Y)$ bounds the transport
Jacobian cost in the new coordinates, the sum of convex wall
remainders, and $\mathbb E(\kappa |U|^2+|\Pi_S U|^2)/2$.
Here $\Pi_S$ selects just the $S$ block. This application
of \eqref{eq:basicot} in the new coordinates uses only its
first inequality, with zero curvature loss. The posterior
retains the indicated quadratic forms by convexity of the
remaining potential.

To see the uniformity in the strip calculation, set
$v_e=H^{-1}P_E e$ for each selected contact coordinate $e$
and $z_i=HJ_i$ for the moving columns. Then
\[
 \sum_e v_e v_e^*\preceq
 H^{-1}(P_E\Pi|_E)H^{-1}\preceq I_E,\qquad
 \sum_e\sum_{i\in I(e)}z_i z_i^*\preceq C_p I_E .
\]
Here $I(e)$ is the list of moving coordinates for the
fiber of $e$. For the second bound use bounded incidence,
$\|J\|\le C$ and $\|H\|\le\sqrt{2}$. The derivative of
the contact displacement in the direction $i$ is
$v_e^* A z_i$ for the displacement derivative $A$ in the
new coordinates. We have
\[
 \sum_e\sum_{i\in I(e)} |v_e^* A_0 z_i|^2
       \le C_p\sum_e |A_0^*v_e|^2\le C_p\|A_0\|_{\rm HS}^2 .
\]
For $A_1\succeq0$, use
$2|v_e^*A_1 z_i|\le v_e^*A_1v_e+z_i^*A_1z_i$ and
$|I(e)|\le C_p$ to get a sum of absolute values bounded
by $C_p\operatorname{tr}A_1$. This works also for the
density of the singular part with respect to its trace.
These are exactly the two derivative costs in
\eqref{eq:strip} with $q=1$ and the proof of \eqref{eq:bary}.
One never needs an estimate on $\|H^{-1}\|$. Individual
contact displacements are bounded by $CL$ by the caps.
Thus the good fiber terms for the squared difference of
means cost at most $C_p L D_0$.
The remaining terms cost at most
$2p\mathbb E|\Pi U|^2\le4p R_Y D_0$. We conclude
\[
 |H(\mathbb E_\sigma X-\mathbb E_{\mu^Y}X)|^2
                 \le (C_p L+4p R_Y)D_0.
\]
Entropy duality and the log-concave inequality of
\cite[Theorem 1.1]{LSI} absorb the $pR_Y$ term for a small
fixed $p$. Hence $R_Y\le CL$. Alternatively apply
Lemma~\ref{lem:adaptive} with $b=\kappa$ at this fixed $Y$,
choosing the present $p$ at most one quarter of the constant
denoted by $p$ in the lemma. In either case the transport implication gives
\eqref{eq:posteriorT}.

Take the optimizing tilt $\eta$ and notation $w,D_0,I_0$
of \eqref{eq:optpost}, now in the original strain coordinates.
This is allowed since $R\gg L$ along the putative crossing
and the Poincar\'e constant has already been bounded.

\paragraph{Rows under the tilt.}
Let $\pi_*$ be the law of the observation $Y$ when the law of
$X$ changes from $\mu$ to $\eta$. Gaussian entropy contraction
and the transport inequality give
\[
      D_Y=\mathcal D(\pi_*\Vert\pi)\le2\kappa R D_0 .
\]
For the same Gaussian channel with input $\widetilde\eta$
and output $\pi_{\widetilde\eta}$ use \eqref{eq:optpost}
and the transport theorem again to obtain
\begin{equation}\label{eq:opto}
   \mathcal D(\pi_{\widetilde\eta}\Vert\pi_*)
      \le\kappa W_2^2(\widetilde\eta,\eta)
      \le2\kappa R\mathcal D(\widetilde\eta\Vert\eta).
\end{equation}

Set $d=c_p/(4\kappa R^2)$ using \eqref{eq:jointbad}.
Separate the contact indices into the deterministic list
$J_+=\{e:\pi_*(B_e)>e^{-d}\}$ and its complement $J_-$.
Expanding a product of indicators and applying
\eqref{eq:jointbad} gives for any list $J$
\[
 \log\mathbb E_\pi\exp(2d\sum_{e\in J}{\bf1}_{B_e})
 \le |J|\log(1+e^{-2d}) .
\]
Apply entropy duality with $J=J_+$. The right side is at
most $e^{-d}\sum_{J_+}\pi_*(B_e)$, so
\begin{equation}\label{eq:postcommon}
      \sum_{J_+}\pi_*(B_e)\le C D_Y/d
                   \le C\kappa^2 R^3 D_0 .
\end{equation}
On $J_-$ we need a bound weighted by the target score. For
a component with positive second moment $m_e=\mathbb E_* w_e^2$,
use \eqref{eq:opto} at $\widetilde\eta=w_e^2\eta/m_e$
and apply the log Sobolev bound of \eqref{eq:optpost}.
Entropy duality with $(d/2){\bf1}_{B_e}$ now gives
\[
 (d/2)\mathbb E_*[w_e^2{\bf1}_{B_e}]
 \le C\kappa R^2 \mathbb E_*|Dw_e|^2 + e^{-d/2}m_e.
\]
Indeed the cost of changing the input is at most
$2R\mathbb E_*|Dw_e|^2/m_e$, and under $\pi_*$ the
exponential moment of the test is at most
$1+e^{-d/2}$. Since the derivatives of the ambient
components have summed squared norm $|Dw|^2$, we may
sum and use \eqref{eq:optpost} to obtain
\begin{equation}\label{eq:postrare}
 \sum_{J_-}\mathbb E_*[w_e^2{\bf1}_{B_e}]
 \le C d^{-1}(\kappa R+e^{-d/2})I_0=o(\kappa I_0).
\end{equation}
The final equality is immediate if $I_0=0$. Otherwise divide by $\kappa I_0$.
The first contribution is $O(R/d)=O(\kappa R^3)$.
The other is at most $C L^8 e^{-d/2}/d$. Both tend to
zero since $d\ge c L^4$ and $\kappa\ge L^{-8}$.
The distinction between the two lists prevents an error
proportional to the total number of contacts.

\paragraph{Closing the entropy inequality.}
Use \eqref{eq:scorepair} with the observation $Y$ and
the optimal coupling in the metric of \eqref{eq:posteriorT}.
Again $U$ is target minus reference and the score is $w$.

The mean conditional entropy is $D_0-D_Y$. By
\eqref{eq:posteriorT},
\[
  \mathbb E_*[|\Pi U|^2+\kappa|U|^2]\le CL D_0
\]
where expectation includes the coupling. The selected
coordinates in the pairing thus cost
$C\sqrt{L D_0 I_0}$. The unselected rows in $J_-$ cost
$o(\sqrt{L D_0 I_0})$ by \eqref{eq:postrare} and the
$\kappa$ term. On the unselected rows in $J_+$ use the
deterministic bound $|U_e|\le CL$ and \eqref{eq:postcommon}
to bound the pairing by
$CL\kappa R^{3/2}\sqrt{D_0 I_0}$. Hence
\[
 (1-2\kappa R) D_0
 \le C(\sqrt L+L\kappa R^{3/2})\sqrt{D_0 I_0}.
\]
As $R=2D_0/I_0$, this contradicts \eqref{eq:boot}.
Thus $R\le CL$ uniformly. In particular $R\le L^{3/2}$ for
large $L$. The Poincar\'e argument above now applies to every
final law. Keeping the quadratic mass remainder in
\eqref{eq:basicot} gives the transport bound in the full metric.

\subsection{Control of the moving contact walls}

By \eqref{eq:regfun} and centering, the probability a scalar
cap is not flat is at most $Ce^{-cL}$, using the log Sobolev
bound on linear functions. For simultaneous cap costs
$C_i\ge b_i$ transport to the conditioned law. On the flat part
of each source row, of mass at least $1/2$, its Taylor
remainder is at least $b_i$. Summing in \eqref{eq:basicot}
gives the joint upper bound $\exp(-c\sum_i b_i)$ without
an independence assumption. Cap derivatives grow at most
polynomially in one plus their costs. Thus Cauchy--Schwarz
gives \eqref{eq:jets} for caps. The flat part of a lower wall
also has mass tending to one by \eqref{eq:tiny}, so the same
argument gives an exponential tail for its potential. The
endpoint expansion of the bump gives
\[
 |V^{(j)}(s)|\le C_j\varepsilon^{-j}(1+V(s))^{2j},
 \quad j=1,2,\qquad V''(s)\le C\varepsilon/s^3
                               \quad (0<s\le\varepsilon).
\]
Indeed put $x=s/\varepsilon$, $f=\phi'$ and $g=f/\phi$.
Integration by parts at zero gives
$\phi(x)=x^2f(x)(1+O(x))$. The cancellation in the second
derivative is seen from
\[
 \varepsilon^2 V''(\varepsilon x)
 =g(x)\big(g(x)-x^{-2}+(1-x)^{-2}\big)=O(x^{-3})
               \qquad(x\downarrow0).
\]
The first factor is $O(x^{-2})$ and the second is $O(x^{-1})$.
Since $V(\varepsilon x)\sim 1/x$, this also gives the
polynomial bounds. Away from zero use smoothness of the
rounded weight up to its flat part.
Use \eqref{eq:tiny} on $(0,\varepsilon)$ with a
slightly smaller $\rho$ and H\"older at a large fixed power
to get the remaining part of \eqref{eq:jets}.

The envelope derivative at a rounded row is
$\lambda_e=\mathbb E[-V'(s_e)]$. Its lower bound follows
from the strip where $-V'\ge c/\varepsilon$ and the fiber
estimate gives probability at least $c\varepsilon$.
For $z\ge b\ge\varepsilon$ the Taylor remainder from $s$
is at least $(-V'(s))(b-\varepsilon)$ by convexity between
$s$ and $\varepsilon$. Transport to $s_e\ge b$ and integrate
the resulting exponential tail in $b$. Since $\mathbb E s_e=c_e$,
$\lambda_e\le(1+\kappa R)/(c_e-\varepsilon)$. This works
with the other contacts relaxed. The remaining first derivatives
are bounded directly by the cap and weak estimates.

\paragraph{A formula for the centered Hessian.}
Use a line parameter $a$ with velocity $(h,k,l)$, and write
the tilt as $\gamma(a)\cdot y$. For the rounded law at fixed
graph the moving wall factors and their first two derivatives
vanish at excluded endpoints and extend by zero. The caps and
injectivity give a common bounded support locally. Therefore
differentiate the integral twice, with a differentiable optimal
tilt by positive covariance. Let
$f=H_a-\dot\gamma\cdot y-\mathbb E H_a$. Then
$\mathbb E(y f)=0$ by the mean constraint and
$-F''=\mathbb E H_{aa}-\mathbb E f^2$. Solve
$\mathcal Lg=f$ and put $U_*=-\nabla_y g$ so
$\mathbb E U_*=0$ by testing against linear functions. For
$E$-valued fields of finite form energy,
\begin{equation}\label{eq:hessrep}
 -F''=\min_{\mathbb E U=0}\mathbb E
       \left[|D_yU|^2+H''[(1,U),(1,U)]\right].
\end{equation}
Here $U\in H^1(\mu;E)$, with value $+\infty$ for the objective
if any nonnegative wall Hessian term is not integrable.
Indeed differentiating the weak equation in the interior gives
\[
 \mathbb E[D U_*:D U+H_{yy}[U_*,U]]
                  =-\mathbb E\nabla f\cdot U .
\]
It extends from compact interior tests by radial truncation
of the vector field, then cutting off near all faces and
mollifying. The cutoff cost on bounded fields tends to zero
since the density vanishes faster than any power at the faces.
The wall terms converge by Cauchy--Schwarz in the corresponding
nonnegative quadratic forms. Radial truncation multiplies
each linear row by a common scalar in $[0,1]$ tending to one.
Finiteness for $U_*$ follows from \eqref{eq:boch}. Testing
the original equation against $f$, which has finite form
energy by \eqref{eq:jets} at the fixed graph, gives
$-\mathbb E\nabla f\cdot U_*=\mathbb E f^2$.
Let $Q$ be the quadratic form on the left of the last
display. On mean-zero fields $\dot\gamma$ drops out of
$\mathbb E\nabla f\cdot U$, and $Q$ is nonnegative since
$\kappa P_\mu<1$. The objective in \eqref{eq:hessrep} is
therefore
\[
 \mathbb E H_{aa}-2Q(U_*,U)+Q(U,U)
   =\mathbb E H_{aa}-\mathbb E f^2+Q(U-U_*,U-U_*).
\]
This proves the formula, including the sign of the
covariance correction.

Write $U=JX$. The terms include
\[
 \mathbb E\left[|D_yU|^2+|SX|^2+X^{\mathsf T}MX+
                \sum_e V''(s_e)(h_e+B_e X)^2\right].
\]
The weak contribution is bounded below by
$-\omega |l|^2-C\omega\mathbb E|U|^2$ since $\mathbb E DX=0$.
Keep half the gradient term after absorption and use
\eqref{eq:trace} on $h_e+B_eX$. The sum of the exceptional
terms costs at most $2p(|h|^2+C\mathbb E|D_yU|^2)$. Taking
$p$ small proves the lower bound of \eqref{eq:reghess}.

\paragraph{Trial field for the upper bound.}
Join rows sharing a free endpoint. We claim that for a sufficiently
small constant $\eta_0$ any connected set of at most three
rows with $s_e\le6\eta_0$ is independent, with a uniformly
bounded right inverse. This claim uses the flat system first.
A minimal dependent set has no free vertex of degree one.
Degree two forces opposite steps and equal coefficients. A
straight chain can end only on pins and a triangle of these
steps cannot be straight. At degree three there is only one
free vertex, by simplicity of the graph. After excluding a
dependent pair, the three unit directions have mutual products
$x,y,z$ of absolute value at most $1/2$. Vanishing of
$1+2xyz-x^2-y^2-z^2$ forces all absolute values to equal
$1/2$ with negative product. Changing signs thus makes the
three vectors sum to zero. Even in the doubled box the sum
of three signed allowances is bounded away from zero by
odd parity. The positive chain and the signed triple both
contradict the small slacks. In the presence
of pins all fields on these fixed patches have size $O(L)$
by paths to the pin, so the $o(1/L)$ perturbations preserve
the conclusion. With no pins a dependent triple is impossible.

There is a quantitative check independent of the sign
classification. After multiplication by $\sqrt2$ each flat
row is integral, so an independent set of $k\le3$ rows has
Gram determinant at least $2^{-k}$. Its trace is at most
$2k$, giving a right inverse of norm at most $\sqrt{288}$.
For a dependent set the relations just described give a
null vector $w$ on the rows with
$|\sum w_i|/\|w\|_1\ge1/3$. Thus
$|\sum w_i c_i|/\|w\|_1\ge2/3-\max_i|c_i-2|$.

We give a local selection rule for the trial field. Make each
row a candidate independently with probability $\chi(s_e)$,
where $\chi$ is one up to $\eta_0$, zero from $2\eta_0$
and has derivative bounded by $C/\eta_0$. Independently,
for \emph{every} connected triple $T$ of distinct rows,
exclude one of its members, with probabilities
\[
 r_e=\varepsilon+s_e,\quad M_T=\sum_{f\in T}r_f,\qquad
 p_{Te}=\frac{(4r_e-M_T)_+^2}
                {\sum_{f\in T}(4r_f-M_T)_+^2}\quad(e\in T).
\]
Use all triples of the graph, whether or not their members
are candidates. Keep the candidates that escaped every
exclusion. Each surviving component contains at most two
rows, since any larger connected set contains a connected
triple. On each such component $C$ solve $B_C X=-h_C$ by
minimum norm on its free endpoints. Distinct components have
disjoint free endpoints. Use zero at the unused sites and
average this field over the choices at the given slacks.
We denote the average by $X$.

At a free site $i$ this computation uses only the surviving
rows incident to it and their neighbors. Each survival
decision uses just one candidate coin and the triples
through its row. Thus a fixed neighborhood $\mathcal U_i$
of bounded size contains all required rows. Let
$H_i^2=\sum_{e\in\mathcal U_i}|h_e|^2$. The finitely many
possible site values have norm at most $C H_i$. They are
constant functions of the slacks for fixed outcomes. Set
the value to zero on any component with dependent flat rows,
which has zero probability by the small-slack observation.
In particular $X_i$ is a polynomial in the local probabilities.
No derivative of a choice of component is needed.

The denominator in $p_{Te}$ is at least $M_T^2/9$ since
$\max_{f\in T}r_f\ge M_T/3$. Each slack has $y$-gradient of bounded norm, so
the derivatives of both numerator and denominator are
$O(M_T)$. Thus $|D_y p_{Te}|\le C/M_T$ on the open
chamber. Differentiating the finite average
by changing one probability vector at a time gives
\[
 |X_i|\le C H_i,\qquad
 |D_y X_i|^2\le C H_i^2
      \left(\eta_0^{-2}+\sum_{T\subset\mathcal U_i} M_T^{-2}\right),
\]
where only connected triples occur. For $0<u\le\eta_0$,
the event $M_T\le u$ requires three slacks at most $u$.
If the flat rows are dependent the event is empty.
Otherwise \eqref{eq:tiny} at $\rho=1/8$ gives probability
at most $C u^{21/8}$. Hence
\[
 \mathbb E M_T^{-2}\le\eta_0^{-2}
         +2C\int_0^{\eta_0}u^{21/8-3}\,du\le C_{\eta_0}.
\]
By bounded incidence and $\|J\|\le C$ this proves
$\mathbb E(|X|^2+|D_y(JX)|^2)\le C|h|^2$ uniformly in the
rounding width.

Whenever $V''(s_e)>0$, $s_e<\varepsilon$ and the row is
a candidate with probability one. Exclusion requires a
triple through $e$ with $M_T<4r_e\le8\varepsilon$.
In its absence the averaged field still solves that equation.
The union of these triple events has probability at most
$C\varepsilon^{21/8}$ for small $\varepsilon$. In all cases
the squared residual is bounded by
$C\sum_{f:\operatorname{dist}(e,f)\le2}|h_f|^2$ because
each retained component has size at most two. H\"older with
exponent eight for the wall derivative bounds the expected
cost by this same expression times
$C\varepsilon^{-2+(21/8)(7/8)}=C\varepsilon^{19/64}$.
This is the gain from solving two rows at a time. A bound
on the probability of a pair alone would lose a power of
$\varepsilon$ here.

Finally let $\psi_i$ be the product over incident slacks of
$1-\chi(s_e)$. By \eqref{eq:tiny}, after decreasing $\eta_0$
we have $\mathbb E\psi_i\ge1/2$ at every site. Replace
$X_i$ by $X_i-\psi_i\,\mathbb E X_i/\mathbb E\psi_i$.
The correction has norm and derivative bounded by
$C_{\eta_0}H_i$ and vanishes at all free endpoints of
each active lower wall. Hence it gives a centered trial field
with the same bounds. Project off translations last if
required, which preserves all differences.
The local solution bounds and \eqref{eq:jets}
bound the cap cost by $Ce^{-cL}(|h|^2+|k|^2)$. The quadratic
matrix has bounded norm. The weak contribution costs
$C\omega(|l|^2+|h|^2)$, giving the upper bound of
\eqref{eq:reghess}.

To pass from the minimizing field to transport we give the
dual argument for the action estimate of Benamou and
Brenier~\cite{AG,BB}. Parametrize the line of parameters by
$\tau\in[0,1]$. Write $\mu_\tau$ in coordinates
$\xi=K^{1/2}u$ and put $Z=K^{1/2}J^{-1}U_*$ at a given
$\tau$. The derivative of the density is $-f$ times
the density. Testing the Poisson equation gives
\[
 (\partial_\tau\mu_\tau)(\varphi)=\mu_\tau(\nabla\varphi\cdot Z),
 \qquad
 \mu_\tau|Z|^2\le
 C(-F''+C_1\omega|l|^2)
 \le A:=C_2(|h|^2+e^{-cL}|k|^2+\omega |l|^2).
\]
For the middle bound retain the mass term and half the
derivative energy in \eqref{eq:hessrep} after absorption,
then use Poincar\'e on the centered field. The test identity
extends to bounded Lipschitz functions by smoothing.
For $Q_\tau\varphi$ as in the Hamilton--Jacobi argument
above we have almost everywhere in $\tau$
\[
 \frac{d}{d\tau}\mu_\tau(Q_\tau\varphi)
 \le -\tfrac12\mu_\tau|\nabla Q_\tau\varphi|^2+
             \sqrt{A\mu_\tau|\nabla Q_\tau\varphi|^2}
 \le A/2 .
\]
Indeed on a fixed graph the densities extended by zero
are continuously differentiable in the parameter on a
common compact support. The infimal convolutions are
uniformly Lipschitz in space and time, so the integral
is absolutely continuous and Fubini gives the derivative
formula. Integrate and use quadratic cost duality to get
$W_{2,K}^2(\mu_0,\mu_1)\le A$ in site coordinates.
Only the pointwise bound on the field was used.

If the normal is varied on an ambient line at speed $p_e$
with $D,S$ fixed, freeze $y$ at the point of differentiation.
There is an extra $a_e=p_e\cdot D_eu$ in the wall square
and $2V'(s_e)p_e\cdot D_eX$ in the objective. In particular
\[
 \sum_e\mathbb E V''(s_e)a_e^2\le
                       CL^2\varepsilon^{-2}|p|^2
\]
by the caps and \eqref{eq:jets}. For the lower bound use
$(b+a)^2\ge b^2/2-a^2$, for the trial field use
$(b+a)^2\le2b^2+2a^2$. By Cauchy--Schwarz and
\eqref{eq:jets} the mixed terms cost at most
$C\varepsilon^{-1}|p|(\mathbb E|U|^2)^{1/2}$ since
$|DX|\le C|JX|$. Absorb an arbitrarily small multiple of
the derivative energy as before. This proves both Hessian
bounds and the velocity bound with additional error
$CL^2\varepsilon^{-2}|p|^2$. For the velocity on a curved
path use the ambient line tangent to the path at the
given parameter, since the density derivative only uses
the first variation.

\subsection{A one-sided estimate for large allowances}

We finish Proposition~\ref{prop:reg} by proving
\eqref{eq:tangent}. For cap widths increased by a factor five,
the centered log integral increases by $O(e^{-cL})$ per
row, integrating its log-width derivative $\mathbb E[xC_i'(x)]$.
For replacing one rounded contact by $m(s_-)^2/2$, $m=L^2$,
the increase is $O(1)$ uniformly in other relaxations. Indeed
for any $m\ge L^2$, the uniform second moments and positive
mean give $\Pr(s\ge c_e/2)\ge c$. Transporting to this event
as above yields $\mathbb E m s_-\le C$. Transport to
$s_->x$ instead from the flat part gives
$\Pr(s_->x)\le e^{-cm x^2}$. Splitting at $m^{-1/4}$
gives $\mathbb E m s_-^2\le C m^{-1/4}$. This bounds twice
the absolute log-strength derivative and integrates to a
constant up to infinity. The limit is the log integral for
$s\ge0$ by commutation of infima over tilt and strength.
That indicator is bounded above by the rounded weight at
$s+\varepsilon$, a change of $O(\varepsilon)$ by the upper
slope bound.

Let $\Delta$ be the left side of \eqref{eq:tangent}, with
target law $\nu$ and target log integral $F'$. Omit all
changes of lower offsets larger than a small fixed tolerance
and cap changes larger than $L/8$, retaining the entire weak
change. Call the omitted index sets $J_c,J_q$ and the
resulting centered law and pressure $\mu_*,F_*$. Relax the
omitted lower rows and widen the omitted caps by five,
giving $\widetilde\mu,\widetilde F$. The laws are centered,
so all linear tilt pairings vanish in their relative entropies.
In particular
\begin{align*}
 \mathcal D(\mu_*\Vert\widetilde\mu)&\le
       \widetilde F-F_*\le C|J_c|+C e^{-cL}|J_q|,\\
 \mathcal D(\nu\Vert\widetilde\mu)&\le
       \widetilde F-F'+CL^4 |J_c|.
\end{align*}
Indeed target increments are $O(L)$, and the widened caps
are flat even at the unshifted cap argument on the target.
Use the local Hessian and transport bounds from $\mu$ to
$\mu_*$, then the transport bound from $\widetilde\mu$
to both laws. The omitted linear terms cost
$C|h|^2+Ce^{-cL}|k|^2/L$. Since $|J_c|\le C|h|^2$ and
$|J_q|\le64|k|^2/L^2$, this gives
\[
 W_{2,y}^2(\mu,\nu)+L\mathcal D(\nu\Vert\widetilde\mu)
 \le CL[\Delta+C(L^4|h|^2+L^{-2}|k|^2+\omega |l|^2)] .
\]

First suppose the target lower allowances are bounded by
a large constant $A_0$. At a small fixed fraction
$\theta=\theta(A_0)>0$ towards the target the parameters lie
in the enlarged local box. Use optimal interpolation of the
two laws in $y$ at this fraction. It is centered and feasible
there. The lower Hessian bound, displacement convexity of
negative entropy, and joint convexity of the convex energy
terms give
\[
 c\theta^2|h|^2-C\omega\theta^2|l|^2\le\Delta_\theta\le
 \theta\Delta+C\omega\theta(1-\theta)
                    (W_{2,y}^2(\mu,\nu)+|l|^2).
\]
Substitute the last transport estimate and use $\omega L^5=o(1)$
to obtain $\Delta\ge c(A_0)|h|^2-C(A_0)\omega
(L^{-1}|k|^2+|l|^2)$.

Above $C_1 L$ a lower allowance is redundant by the caps.
Restore the larger allowances by truncating all of them at
$A_0 e^s$ up to this last threshold. Write $J_s$ for the
still truncated rows, $c'_e(s)$ for the allowances,
$h_s=c'(s)-c$, $\nu_s$ for the current target law and
$\lambda_{s,e}$ for its slope. Condition $\nu_s$ on the
integer parts of the slacks of $J_s$. Their joint discrete
entropy $I_s$ is at most $\sum_{J_s}(1+\log(1+c'_e(s)))$
by comparison with geometric variables. For each such outcome
apply the first inequality of \eqref{eq:basicot} from
$\nu_s$ to the conditioned law. For integer part $N_e\ge1$
the Taylor remainder is at least
$(-V'(s_e))(N_e-\varepsilon)$, and otherwise use zero.
Averaging over the outcomes with a fresh copy of the same
source in each comparison gives at least
$\lambda_{s,e}(c'_e(s)-1-\varepsilon)$ on each row.
For the transport error use the triangle inequality through
the relaxed law. The mean relative entropy of the conditioned
laws to it is exactly $I_s+\mathcal D(\nu_s\Vert\widetilde\mu_s)$.
Consequently
\[
 \sum_{J_s}\lambda_{s,e}c'_e(s)
 \le C I_s+C\omega L[\Delta_s+
          C(L^4|h_s|^2+L^{-2}|k|^2+\omega|l|^2)] .
\]
No functional inequality on the far target has been used.
Choose $A_0$ so that $CI_s\le(\lambda_0/8)\sum_{J_s}c'_e(s)$.
Differentiating the deficit between truncation points gives
$\Delta_s'=\sum_{J_s}(\lambda_e-\lambda_{s,e})c'_e(s)$.
Integrate the resulting differential inequality with factor
$e^{C\omega Ls}=1+o(1)$ on this interval of length $O(\log L)$.
Since $|h_s|^2\le CL\sum\psi(h_e)$, the loss in the coefficient
of the latter sum is $O(\omega L^6\log L)=o(1)$. The other
errors cost $C\omega(|k|^2+|l|^2)$. For detail let
$a_e=c_e+h_e$ and $b_e=\min(a_e,C_1L)$ here, with $C_1L>A_0$.
The integrated lower bound, including the bounded-target
estimate at the initial truncation, is
\begin{align*}
 \Delta \ \ge\ &c(A_0)\sum_e|\min(a_e,A_0)-c_e|^2
     -C\omega(|k|^2+|l|^2)-o(1)\sum_e\psi(h_e)\\
 &+\sum_e(\lambda_e-\lambda_0/4)(b_e-A_0)_+
                     +\sum_e\lambda_e(a_e-C_1L)_+ .
\end{align*}
Indeed the integrating factor discounts each recovered
slope by at most $C\omega L\log L\sup_e\lambda_e<\lambda_0/8$
for large $L$, in addition to the cost of $I_s$. Beyond
$C_1L$ the full original linear slope is recovered. Finally
\[
 \psi(h_e)\le |\min(a_e,A_0)-c_e|^2+2(a_e-A_0)_+
\]
by the Lipschitz bound on $\psi$. Reserve $\lambda_0/4$ per
restored unit, absorb the $o(1)\sum_e\psi(h_e)$ term and take $C_0=A_0$.
This proves \eqref{eq:tangent} and completes the proof of
Proposition~\ref{prop:reg}.

\section{Changing the interior at a fixed exterior}\label{sec:exchange}

We have two measures which agree in their interactions on an annulus.
The number of points on the inside can differ, as can the positions
on the outside. We want to exchange the interiors, keeping the two
exteriors fixed. The point of the argument is that we only pay for
the mismatch of a relatively small number of block averages. The
precise statement is Proposition~\ref{prop:swap}. Following
\cite[Section 13]{H24}, we use the following properties of the regular
measure.
\begin{enumerate}
\item For the law $\mu$ with optimal tilt, and any law $\nu$,
\begin{equation}\label{eq:T}
 W_g^2(\nu,\mu)\le CL\,\mathcal D(\nu\Vert\mu),\qquad
 \mathbb E_\mu|\langle f,u\rangle|^2\le C\|f\|_{4/3}^2
\end{equation}
on the common region. Here $W_g$ is quadratic transport distance
for the sum of squared increments, allowing the specified
quadratic site mass when present. For marginals on a common
region, lift the target by the conditional law of the reference
given that region. The entropy chain rule leaves its cost
unchanged. Project a full coupling onto the region and keep
only the common rows. This requires no uniform estimate at
prescribed exterior values. The second estimate uses the
Poincar\'e and Sobolev bounds. It holds on the full
regular torus with the remote Gaussian discussed in
Section~\ref{sec:bridge}. A torus with just one pin need not
satisfy the block estimate. For positive mass we use only the
first estimate and uniform site moments.
\item Site moments of any fixed order are bounded. Lower
clearances in intervals of width $w$ on a matching of $k$
edges have joint probability at most $(Cw^{7/8})^k$.
For the scalar caps the probability that each of $k$
prescribed distinct cap energies exceeds $D$ is at most
$(Ce^{-cD})^k$. The individual expected absolute lower and
cap forces are bounded. These are regular estimates at the
reference offsets only.
\item For a smooth term on a finite patch $A$ containing its
determining sites write $w_A$ for a common bound on its
absolute value, gradient norm and Hessian norm. We require
$\sup_i\sum_{A\ni i}w_A\le\omega$, $L\omega=o(1)$, and the
same sum with multiplier $(1+\operatorname{diam}A)^H$ bounded
for any fixed $H$ needed. This follows from \eqref{eq:clock}
for the terms of Section~\ref{sec:passes}.
\end{enumerate}
We use $\Phi$ for entropy minus expected energy including
additive constants, excluding optimizing tilts. In this section
$X,Y$ are arrays of thermal displacements in the common axes.
The old and new graphs need agree only in the annulus and
buffers. They can have different numbers of sites inside.
In each application the laws have densities in \emph{all}
their free site coordinates, finite second moments and finite
entropy and energy. The pins of the two graphs need agree
only on the common part. On a torus without pins we retain
the Gaussian translation variable throughout this section.
Completing the square as in Sections~\ref{sec:bridge}
and~\ref{sec:mass} is used to prove estimates on that law.
Restricting each sample to have zero average would make
a change of the annular variables alone inadmissible.

\subsection{A transition controlled by one of the two inputs}

Take nested cubical annuli inside the observed region, in the
basis of Section~\ref{sec:dlr}. The innermost and outermost
radii are comparable to $r$, with proportional gaps available
on both sides. Call a typical annulus $Q$, and use two
transition strips of coordinate width $c_*s$ at its cuts,
where $c_*$ bounds the number of coordinate layers crossed
by one contact and $cr/\log^2(2r)\le s\le cr$. Every row
meeting the change is identical on the two charts up to
interactions that travel intact with the exchanged parts or
a negligible tail of smooth terms. Assume the inputs have
absolute site values at most $Cr^{.04}$ on $Q$, and crossing
rows have absolute margin at least $c r^{-P_0}$ on both inputs.
There is no lower bound on the margins of the old displacement
field $X$ elsewhere. The second input $Y$ will be restricted
from $\mu$ on one event for all comparisons.

Assign each internal edge a length depending only on $Y$ by setting
\[
 d_e=\min\{1,g_e(Y)^2,\min_h[2(1-|z_{e,h}(Y)|/L)]^{53}\}.
\]
Here $z_{e,h}$ denotes each scalar cap argument. The lengths
are uniformly Lipschitz in the increments. For an energy of
one of the rows at input value $y$ and distance $a$ from a
wall, they satisfy
\begin{equation}\label{eq:curvature}
       d_e\le Ca,\qquad
       d_e^2\sup_{|u-y|\le a/2}|V''(u)|\le C .
\end{equation}
For the rounded tangent wall $|V^{(j)}(u)|\le C_j u^{-1-j}$
for $j=1,2$, and the cap curvature is at most
$CL^{-2}(a/L)^{-102}$. For a cap face with a different
allowed width use that width in this definition.

Fix a large constant $A$. Let $k_i$ be one plus the maximal
length in steps of a simple path from $i$ of average $d_e$
at most $2/A$, or one if none exists. For each fixed $P$,
outside an event of probability $O(r^{-P})$, we have
\begin{equation}\label{eq:paths}
 \max_i k_i\le C_P\log r,\qquad
 \sum_{i\in B\cap Q}k_i^2\le C|B|
       \quad\text{for cubes of side at least }r^{1/2}.
\end{equation}
On a path of average at most $2/A$, at least half the edges
have $d_e\le4/A$. Choose a matching containing a fixed fraction
of these edges and assign each a responsible row. On at least
half the matching the rows have the same type, cap or lower.
By the two estimates above, a prescribed pattern on a path of
length $n$ has probability at most $e^{-cn}$. Increasing $A$ makes
$c$ arbitrarily large, so we can sum over the exponentially many
paths from a given site and choices of edges.
In particular, fix $u$ sites at mutual graph distances $>5n$.
The probability that each starts such a path of length between
$n$ and $2n$ is at most $e^{-cnu}$, since the neighborhoods
are disjoint and the joint matching estimate applies. This proves the maximum
bound. For dyadic $n\le C_P\log r$ divide a cube $B$ into
$O(n^4)$ residue classes of spacing $\lceil10c_*n\rceil$.
In one class use $u=\lceil |B| n^{-9}\rceil$. The choice
of $u$ sites costs $\le(e|B|/u)^u$, absorbed in the bound
for large $n$. The total contribution of this length to the
normalized sum is $O(n^{-3})$ outside exceptions of
superpolynomially small probability. Sum over dyadic lengths
and polynomially many cubes and annuli. The same proof
gives bounded second moments of individual $k_i$.

Let $t_i^+,t_i^-$ be depths from the inner and outer cuts,
in layers divided by $c_*$. With a large fixed $p$ set
\[
 d_0=s/(1+p\log r),\qquad
 h_i=(s-\max(d_0,t_i^+))_+-(s-\max(d_0,t_i^-))_+ .
\]
For a profile returning to zero at both cuts use $-|h_i|$
instead. Define deterministic weights and an adaptive depth by
\[
 b_i=s-|h_i|,\quad D_i=b_i^2/s,\quad
 u_i=\exp(1-s/b_i),\qquad
 H_i=\min_j(h_j+A\operatorname{dist}_d(i,j)).
\]
Thus $H$ is the largest $A$-Lipschitz minorant of $h$ in
the path metric, by the cone formula of McShane~\cite{McShane}.
Use only paths in the common region. Write $b=1/100$ and set
\[
 \lambda_i=
 \begin{cases}
 (1-b)\exp(1-s/(s+H_i)),&H_i\le0,\\
 1-b\exp(1-s/(s-H_i)),&H_i>0 .
 \end{cases}
\]
An optimizing path has at most $k_i$ steps by comparison
with $j=i$ since $h$ changes by at most one per edge. Thus
$0\le h_i-H_i\le k_i$. Differentiating the displayed scalar
functions and using $|H_i-H_j|\le A d_{ij}$ gives
\begin{align}
 D_i&\ge cr/\log^4(2r),&
 u_i/D_i^2&\le C/s^2,\notag\\
 \min\{\lambda_i,1-\lambda_i\}&\asymp u_i,&
 |\lambda_i-\lambda_j|&\le C u_i d_{ij}/D_i.\label{eq:profile}
\end{align}
For instance $u_i/D_i^2=s^{-2}(s/b_i)^4 e^{1-s/b_i}$.
On distances $O(r^{1-\xi})$ with any fixed $\xi>0$ both
deterministic weights have ratios tending to one, by their
logarithmic slopes. The fraction is $1-b$ on the common
middle plateau after removing an extra $O(\log r)$ layers.
At the cuts it is within $O(r^{-p})$ of zero or one in the
required order. Its derivative on the set of differentiability
is a sum of edge differences on one minimizing path with
coefficient absolute sum $\le C u_i k_i/D_i$. For a pair
of good inputs, comparing both minimizing paths gives the
same finite difference bound with $k_i+k_i'$ and the largest
increment difference on the two paths.

\subsection{A bound on the loss of two marginal entropies}

Write $u_e=\min_{i\in e}u_i$ and choose a large fixed $M$.
On the common positions define two positive quadratic forms
\[
 \|v\|_K^2=\sum_{e\subset Q}u_e|D_ev|^2+
       \sum_{i\in Q}u_i(MD_i^{-2}+m_i^2)|v_i|^2,\qquad
 \|v\|_{K,u}^2=\|v\|_K^2\ \text{with }u_e,u_i
                                      \text{ replaced by }u_e^2,u_i^2 .
\]
Here $0\le m_i\le1$ is an optional mass, zero for the exchange.
For the annular marginals use optimal quadratic transport in
$K$, and sample the remaining coordinates independently across
the two copies given the marginals. Set
\[
 w=Y-X,\quad V_i=\lambda_i w_i-a_i f_i(Y),\quad
 X'=X+V,\qquad Y'=Y-V\qquad(i\in Q).
\]
For the exchange take $a_i=0$, swap the full interiors and
leave the exteriors unchanged. In a centered comparison with
the returning profile choose $f_i$ to be a smooth product of
internal incident cutoffs. For a fixed small $\alpha>0$,
apply a smooth step from $\alpha$ to $2\alpha$ separately
to each entry of the minimum defining $d_e$, and multiply.
The cap step is constant near zero cap argument. This gives
zero if any length is below $\alpha$ and one if all exceed
$2\alpha$, with no differentiation through a tie. Take the threshold small so that
$\mathbb E f_i\ge1/2$. Use $a_i=\mathbb E(\lambda_iw_i)/
\mathbb E f_i$ if needed to center the change. When both
inputs are centered up to restriction of probability
$1-O(r^{-P})$, comparing to the deterministic fraction with
$H_i=h_i$ and using Cauchy--Schwarz gives
\[
 |a_i|\le C u_i D_i^{-1}(\mathbb E|w_i|^2)^{1/2}
                                    +Cu_i r^{-P/2}.
\]
This uses the returning profile, which is $O(u_i)$.
Define
\[
 A_Q=\mathbb E\|w\|_K^2,\qquad
 B_Q=\mathbb E\sum_i u_iD_i^{-2} k_i^2|w_i|^2 .
\]

\begin{lemma}[Energy of the two outputs]\label{lem:two}
Given any fixed $n>0$, take the good event powers, taper
and smooth range moments sufficiently large. Then the two
outputs are admissible and
\[
  \Phi(X)+\Phi(Y)-\Phi(X')-\Phi(Y')
          \le C\omega A_Q+CB_Q+C_n r^{-n-10}.
\]
\end{lemma}
\begin{proof}
An internal row with input values $x,y$ has outputs equal to
the two convex combinations with coefficient $\lambda_i$,
plus opposite errors of magnitude at most
\[
  C u_iD_i^{-1}d_e |w_j|+C(|a_i|f_i+|a_j|f_j)=o(u_i d_e)
\]
by the site bounds and the support of $f_i$. Both convex
combinations inherit at least $c u_i$ times the regular
clearance, so both outputs are admissible. If they stay
between the inputs, convexity suffices. Otherwise
$|x-y|\le C|\mathrm{error}|/u_i$ and the four values are
within half a regular margin of $y$. Taylor expansion using
\eqref{eq:curvature}, comparing to the convex combinations,
costs at most $C|\mathrm{error}|^2/(u_i d_e^2)$. Indeed
the linear terms pair the error with a difference of first
derivatives bounded by the curvature times $|x-y|$. The
expected sum is $O(B_Q+r^{4-P})$. The mass terms use the
negative quadratic contribution of convex interpolation to
absorb the cross terms, leaving $C\sum_i |a_i|^2/u_i$.

At crossing rows the perturbation is $O(r^{-p+.04})$.
The derivative at half the margin is at most
$Cr^{100+101P_0}$ for caps since $L\le r$, and
$Cr^{2P_0}$ for the lower wall. Choose
$p>110(1+P_0)+n+40$. This retains at least half the crossing
margin with the claimed error. A weak patch of diameter
$\le r^{1/2}$ crossing a cut lies in the constant-depth
strip and is estimated the same way. For an internal small
patch reorder the two outputs so their fraction of change
is $O(u_i)$ throughout the patch. This is possible by
comparability of $u_i$, since a crossing between the preferred
orders forces $u_i$ bounded below. If the vector changes in
increments are $z,-z$, the pair of weak energies increases
by at most $w_A|z|(|z|+\|Dw\|_{2,A})$. The product rule
bounds $|z|^2$ by $C$ times the sum on the patch of
$u_i^2(|D_ew|^2+D_i^{-2}|w_j|^2)+|a_i|^2+|a_j|^2$.
Use Young's inequality with weights $u_i$ and $1/u_i$
and sum the incidence bounds. Longer terms cost
$O(r^{4-H/2})$ by their absolute values. This completes
the energy bound.

Here are details of the entropy estimate. Represent the
second quadratic form in $K$-orthonormal coordinates by
$0<G\le I$ and denote multiplication by $\lambda_i$ by
$P_\lambda$. Write $S_0=I-2P_\lambda$. Then
\begin{equation}\label{eq:contr}
 \|S_0v\|_K^2\le\|v\|_K^2-c\|v\|_{K,u}^2,\qquad
 \|S_0v\|_{K,u}\le C\|v\|_{K,u}.
\end{equation}
Indeed $(1-2\lambda_i)^2\le1-cu_i$. In the product rule
for increments the mixed terms use half the gain on the
gradients and $C\sum u_i^2D_i^{-2}|v_i|^2$, absorbed by
choosing $M$ large. Both estimates persist with adjusted
constants for $S_0$ perturbed by any matrix $F$ with
\begin{equation}\label{eq:smallF}
 |\langle z,Fv\rangle_K|\le o(1)\|z\|_{K,u}\|v\|_{K,u}.
\end{equation}
The adjoint of such a perturbed contraction $S$ also has the
first bound. Indeed
\[
 \|v\|_K^2-\|S^*v\|_K^2=
 \inf_z\big(\|v-Sz\|_K^2+\|z\|_K^2-\|Sz\|_K^2\big)
 \ge c'\|v\|_{K,u}^2
\]
by $\|v\|_{K,u}\le\|v-Sz\|_K+C\|z\|_{K,u}$.
This step uses the second bound of \eqref{eq:contr} as well
as the first. The minimum eigenvalue of $G$ never enters.

Write the differential of $V$ as $-B\,dX+A\,dY$ with
$B=P_\lambda$, $A=B+F$,
$(Fv)_i=w_iD\lambda_i[v]-a_iDf_i[v]$. Then
\begin{equation}\label{eq:Ftrace}
 \operatorname{tr}(F^*G^{-1}F)
   \le C\sum_i(u_iD_i^{-2}k_i^2 |w_i|^2+|a_i|^2/u_i).
\end{equation}
In fact $\|G^{-1/2}Fv\|_K\le C\|Fv\|_{\ell^2}$ by
weighted Cauchy--Schwarz in the definition of $K$ and bounded
incidence. Each row is a combination of differences at distance
$O(\log r)$, with absolute coefficient sum bounded by
$C(u_i k_i |w_i|/D_i+|a_i|)$. Those differences have dual
$K$ norm $O(u_i^{-1/2})$. Summing the squared row norms proves
\eqref{eq:Ftrace}. To obtain \eqref{eq:smallF}, use the same
calculation before taking the trace, comparing to the weighted
gradient of $v$ with weights $u_i^2$. Each edge occurs at most
$O(\log^4(2r))$ times and
$k_i r^{.04}/D_i=O(r^{-.96}\log^5(2r))$.
The estimate extends to differences on the good set,
which need not be convex. For two good pairs write
\[
 \Delta V=P_{\lambda}\Delta w+F\Delta Y
\]
using the first fraction. In each row of the remainder
freeze the second $w_i$ and compare the two minimizing paths
as in \eqref{eq:profile}. A scalar difference bounded by
$C_i$ times the largest vector increment difference is
the pairing of one such vector difference with a vector of
norm at most $C_i$. Use zero when all the differences
vanish. Apply this also to the cutoffs $f_i$ with their
bounded derivatives. This constructs a matrix $F$ for this
pair with the same bound \eqref{eq:smallF}, since both
paths are contained in the same $O(\log r)$ neighborhood.

\paragraph{Recovery from either output.}
For both differences and derivatives put $S=S_0-F$. The
adjoint bound and \eqref{eq:smallF} give a fixed $\eta_*>0$
such that
\begin{equation}\label{eq:dualS}
        SS^*\le I-2\eta_* G,\qquad
       \|G^{-1/2}FG^{-1/2}\|\le\eta_*/4 .
\end{equation}
Use $K$-orthonormal coordinates. Write $Z=(X+Y)/2$,
$z=\Delta Z$ and $d=\Delta w/2$. Monotonicity of the
optimal graph gives $|d|\le |z|$. Since $\Delta Y=z+d$,
the two output differences are $z\pm(Sd-Fz)$. Now
\[
 |\langle z,Sd-Fz\rangle|
    \le |S^*z|\,|d|+\tfrac{\eta_*}{4} z^*Gz
    \le |z|^2-\tfrac{3\eta_*}4 z^*Gz,
\]
using $2|S^*z|\,|d|\le |S^*z|^2+|d|^2$. In particular
\begin{equation}\label{eq:recover}
    \min\{\langle z,\Delta X'\rangle,\langle z,\Delta Y'\rangle\}
                      \ge \tfrac{3\eta_*}4 z^*Gz .
\end{equation}
Each annular output therefore recovers the midpoint, hence
both annular inputs. At fixed volume the inverse is Lipschitz.
The Lipschitz constant of this inverse may depend on the
least eigenvalue of $G$. It will play no role in the estimate.

\paragraph{The midpoint parameter.}
All four changes on the annulus can be calculated from
one Lipschitz parameterization. In the same coordinates let
$Y\in\partial\varphi(X)$ be the graph of the optimal
coupling \cite{Brenier}.
Here and below the coordinates are just the free
annular positions. Both input marginals have densities,
so we can take a full-measure part of the graph on which
each determines the other, by applying the transport
theorem in both directions. On this graph
\[
 X=X(Z)=\underset{x}{\operatorname{argmin}}\,
       \big\{\varphi(x)+\tfrac12|x-2Z|^2\big\},
 \qquad Y=2Z-X(Z).
\]
Take the closed convex potential. The minimizer is unique
and exists for every $Z$ by the affine minorant and
coercivity. Monotonicity gives
$|\Delta X|^2\le 2\Delta X\cdot\Delta Z$ and the same
for $Y$, hence both maps are 2-Lipschitz. In particular
$Z$ has a density since the $X$-image of a null set of
$Z$'s is null. The first map is a gradient, of the
supremum over $x$ of
$Z\cdot x-\varphi(x)/2-|x|^2/4$, by comparing the two
maximizers at neighboring parameters. Its derivative is
symmetric almost everywhere by commutation of weak
derivatives. Consequently
\[
       D_Z X=I-T,\qquad D_Z Y=I+T,\qquad T=T^*,
                  \qquad -I<T<I
\]
at almost every sampled $Z$. Indeed monotonicity gives
the non-strict bounds. The area formula \cite{AFP}
sends either singular-derivative set to a null set for
the corresponding input, proving strictness.
This calculation requires no differentiability of the
inverse of a transport map.

In the same parameter the outputs have derivatives
\[
        D_Z X'=I-R,\qquad D_Z Y'=I+R,\qquad
                    R=(I-A-B)T-F .
\]
At fixed volume the maps on the bounded data are
Lipschitz. For the adaptive depth use the minimum over
finitely many simple paths. At ties the derivatives agree
almost everywhere on the tie set. The derivative along
$Y$ may be used since its law has a density.
The product of the two output Jacobians divided by the
product of the two input Jacobians is therefore
$|\det(I-R^2)|/\det(I-T^2)$.

\paragraph{A weighted determinant estimate.}
For $R=ST-F$ we claim
\begin{equation}\label{eq:detgain}
  \log\frac{|\det(I-R^2)|}{\det(I-T^2)}
       \ge -\frac{16}{15\eta_*}\operatorname{tr}(F^*G^{-1}F).
\end{equation}
Choose a unitary Schur basis $v_i$ for $R$ and put
$z_i=v_i^*Rv_i$, $\tau_i=|Tv_i|<1$,
$\theta_i=\eta_* v_i^*Gv_i$ and $e_i=|v_i^*Fv_i|$. By
\eqref{eq:dualS}, valid also on the complexification,
\[
 |z_i|\le |S^*v_i|\tau_i+e_i
       \le (1-\theta_i)\tau_i+\theta_i(e_i/\theta_i),\qquad
             0\le e_i/\theta_i\le 1/4 .
\]
In particular $|z_i|<1$. The function $g(x)=\log(1-x^2)$
is decreasing and concave on $[0,1)$. Thus
\begin{align*}
 \log|1-z_i^2|
   &\ge (1-\theta_i)g(\tau_i)+\theta_i g(e_i/\theta_i)\\
   &\ge g(\tau_i)-\tfrac{16}{15}e_i^2/\theta_i ,
\end{align*}
since $g(x)\ge-16x^2/15$ for $x\le1/4$. Sum over $i$,
using $e_i^2/\theta_i\le |G^{-1/2}Fv_i|^2/\eta_*$ and Hadamard's
inequality $\det(I-T^2)\le\prod_i(1-\tau_i^2)$ in this
basis. This proves \eqref{eq:detgain} with no dependence on
the condition number of $G$.

For clarity all the entropy changes here are finite.
Each input marginal has integrable log density, by
projecting finite relative entropy against a product
Gaussian and using finite second moments. Its Jacobian
from $Z$ is bounded above at fixed dimension. Thus
$p_Z=p_X(X(Z))|\det D_Z X|$ has integrable positive
log part under its own law by injectivity and the area
formula. The negative part is integrable by bounded
support. The two input log Jacobians are therefore
integrable. For the outputs their upper bounds at
fixed volume and \eqref{eq:detgain} give the same
conclusion, using \eqref{eq:Ftrace}. The outputs have
densities by the positive Jacobians. Indeed the preimage
of a Lebesgue null set has zero Jacobian integral on the
sampled graph in $Z$ coordinates, so has zero probability.
For each of the four maps $\mathcal T$ from the midpoint, the
area formula gives
\[
          \mathrm h(\mathcal T(Z))=\mathrm h(Z)+
                                  \mathbb E\log|\det D_Z\mathcal T|.
\]
A fixed linear coordinate change cancels from the difference
of the two sums. On subtracting we obtain exactly the
expectation of the left side of \eqref{eq:detgain}.
The inverse in \eqref{eq:recover} is continuous on its
image and extends to its closure. Thus conditioning on either
annular output determines both inputs there.
For an exchange, write $C_X,D_X$ for the free coordinates
of the interior and exterior of $X$, and similarly for $Y$.
Keep any prescribed pins, records and sector choices fixed.
The conditional law off $Q$ in the first output is the
product of the laws of $C_Y$ given $Y_Q$ and of $D_X$
given $X_Q$. The other output uses the complementary pair.
This follows from the independent conditional draws and
recovery of both annular inputs from either annular output.
Thus, writing $\mathrm h$ for differential entropy, the
full identity is
\begin{align*}
 &\mathrm h(X')+\mathrm h(Y')-\mathrm h(X)-\mathrm h(Y)\\
 &=\mathbb E\log\frac{|\det(I-R^2)|}{\det(I-T^2)}
       + I(C_X;D_X\mid X_Q)+ I(C_Y;D_Y\mid Y_Q).
\end{align*}
Both conditional mutual information terms are nonnegative,
being averages of divergences from conditional product laws.
All conditional entropies are finite by the same projection
argument on each sublist. The two interiors can have different
dimensions. Without exchange of the cores each complementary
pair retains its original conditional law and both information
terms are omitted. Taking expectations in \eqref{eq:Ftrace}
proves the lemma.
\end{proof}

The small loss in \eqref{eq:detgain} has a role even when
both marginal maps are invertible. For example, $T=0$ and
a small nonzero symmetric $F$ can give a negative log ratio.
\subsection{Localization by repetition}

In blocks of side $l\asymp r/N$, $N=N_r$, repeat the averages
with operator $\Pi_l$. Partition the annulus first along the
planes of the inner faces, then into rectangles with all sides
comparable to $l$. This uses basis steps in the contact set.
Write $T_0$ for an upper bound on
$r^{-2}\mathbb E(\|\Pi_l X\|_2^2+\|\Pi_l Y\|_2^2)$.
The costs of the preceding lemma satisfy
\begin{align}
 B_Q &\le C N^{-2}\log^C(2r) A_Q+C(r/s)^2 T_0,\label{eq:A1}\\
 A_Q &\le(1+o(1))W_{g,Q}^2(X,Y)+C(r/s)^2 T_0.\label{eq:A2}
\end{align}
For the first inequality bound the part due to the averages
by \eqref{eq:paths} and $u_i/D_i^2\le C/s^2$. Apply the
ordinary block Poincar\'e inequality to the remainder with
constant $Cl^2$, using $\max k_i=O(\log r)$ and comparability
of weights. Indeed the blocks have diameter $O(r^{1-\eta})$
and side at least $r^{1/2}$ for large $t$. The log variation
of either deterministic weight there is
$O(N^{-1}\log^4(2r))=o(1)$ by \eqref{eq:profile}. Thus the
ratio is at most two after increasing the threshold for $t$,
even for arbitrarily small fixed $\eta$. For each block $B$
its enclosing cube also gives $\sum_{i\in B}k_i^2\le C|B|$.
This makes the coefficient on the block averages independent
of $\eta$.
For the second estimate use a coupling minimizing
the gradient cost and handle its extra diagonal $MD_i^{-2}$
in the same fashion without $k_i$. The coefficient loss in the
gradient estimate is $O(N^{-2}\log^C(2r))=o(1)$.
A block average of a regular input has second moment at most
$C\|\mathbf 1_B/|B|\|_{4/3}^2=C|B|^{-1/2}\le Cl^{-2}$
by \eqref{eq:T} whenever the indicated Sobolev bound holds.
The restriction to an event of probability at least $1/2$
costs a factor of at most two. Thus the contribution to
$T_0$ from this input is at most $Cr^{-2}r^4l^{-2}=O(N^2)$.

We record also the estimates when the metric includes a
mass $m_i\ge m_*>0$ with $m_*r/\log^5(2r)\to\infty$.
Use $W_{g,Q}$ with the same diagonal mass terms.
By \eqref{eq:paths} and \eqref{eq:profile},
\[
 B_Q\le C\frac{\log^{10}(2r)}{(m_*r)^2} A_Q,\qquad
 A_Q\le(1+o(1)) W_{g,Q}^2(X,Y).
\]
Indeed the additional diagonals in the two estimates
are bounded pointwise by this multiple of the corresponding
mass diagonals. This proof uses only the maximum of $k_i$.
It works with common orthogonal transports, since the
product rule only rotates the last vector by an isometry.
The mass here describes the metric. The energy in
Section~\ref{sec:mass} will have a different quadratic form.
For a fixed $n\ge1$ take $J=\lceil(2n+100)\log_2 r\rceil$ nested
regions $Q_0\subset\cdots\subset Q_J$. Use transition widths
$s_j=cr/(j+1)^2$ small enough so that $Q_{j-1}$ is contained
in the plateau of $Q_j$. The sum of the gaps is $O(r)$ and
each gap greatly exceeds $r^{.1}$, leaving that many successive
choices near each cut and $O(\log r)$ additional layers.
A common inner subregion lies on the plateau of $Q_0$.
Restrict each reference law once to \eqref{eq:paths}, the site
bound and the required margins on all selected crossing rows.
Use moments of order $>25(P+10)$ and $7P_0/8>P+10$ in a union
bound to keep probability $1-O(r^{-P})$, with $P=80$ for
bounded error or $P$ sufficiently large for a prescribed
power of decay. In the exchange we restrict only its regular
input. The total number of possible separate partitions and
rows is polynomial. The tests apply at fixed parameters,
on the finite lists being compared. In particular we never
take a union over all possible offsets.

For later use in Section~\ref{sec:mass}, suppose both inputs
are restrictions of centered regular laws on their full free
coordinates and use the metric with mass just described.
Take the returning profile with its mean correction.
Write $A_j,B_j$ for the two costs at $Q_j$ and let $Y'_j$
be the second output. If $\mu_Y$ is the unrestricted second
law, then
\begin{equation}\label{eq:localcouple}
 A_{j-1}\le 4b^2 A_j+C L\big(\mathcal D(Y'_j\Vert\mu_Y)
                                      +r^{-n-10}\big).
\end{equation}
Indeed on $Q_{j-1}$ the fraction is exactly $1-b$
since the minimizing paths stay on the plateau. Hence
$|a_i|\le Cr^{-P/2}$ there by centering before restriction
and the second moments. The difference from the first
input to $Y'_j$ is $b w+a f$ there. With $u_i=1$ the
squared cost is bounded by $(1+o(1))b^2 A_j+O(r^{-n-10})$
by Young's inequality with $P$ sufficiently large. Pass
from $Y'_j$ to $\mu_Y$ and from $\mu_Y$ to the restricted
second law by \eqref{eq:T} on the common part. The last
relative entropy is $O(r^{-P})$. Square the triangle
inequality for these three comparisons and use
$A_{j-1}\le(1+o(1))W_{g,Q_{j-1}}^2(X,Y)$.
This proves \eqref{eq:localcouple}.

The terminal cost is $O(r^5)$ by the site cutoff.
To remove a restriction of probability $1-O(r^{-P})$,
couple to the original law by keeping each sample on
the event and redrawing conditionally on it otherwise.
Fourth moments and Cauchy--Schwarz bound the additional
squared cost by $O(r^{5-P/2})$. For a cube without a
hole omit the inner transition. At common Dirichlet pins
use the fraction of the free endpoint on each incident row.
The argument below for exchange instead uses the block
estimates, since it has no diagonal mass on the annulus.

\subsection{Exchange at fixed exterior data}

Use the annuli just constructed with $n=1$ and the successful
cuts fixed. At the actual exterior write $Z_{\rm id}$ for
the ideal inner integral including all crossing interactions.
Compare with the reference ideal torus and its regular exterior
of side comparable to a large multiple of $r$. Keep the
quadratic remote translation cost $r^2|\bar v_{\rm far}|^2/2$
on that side. At both joins take displacements in common
orthogonal axes $Q_0$ about the candidate affine placement
$Q_0 A$. The vector arguments are then
\[
     Q_e^{\mathsf T}Q_0(tAb+D_ev)-tb.
\]
A physical success has the constant frame on the band, and
an auxiliary success uses the same prescribed frames on all
four combinations, continued by $Q_0$ farther out. No
absolute-site or independent rigid-motion cost occurs from
using these common axes.

\paragraph{Admissibility at the two joins.}
We spell out how the row inequalities in Lemma~\ref{lem:two}
give admissibility for the actual integral, including when an
extension of this particular exterior was not known beforehand.
Take a fixed buffer of layers wide enough for every list test
meeting either transition. At the inner transition the unchanged
ideal core comes from the regular torus. At the outer transition
the actual exterior is kept. On both sides of each transition
the same material labels and orientations are used in the buffer.
This is true throughout the observed annulus, irrespective of
any mismatch in the number of sites deeper inside. The window
tests supply the crossing margins. No artificial occupation,
marked edge or geometric pin reaches a transition buffer.

An internal output step in these buffers satisfies the tangent
and cap inequalities by the convex interpolation with its error
in Lemma~\ref{lem:two}. Across a cut it satisfies them by the
retained half margin. The tangent inequality gives length at
least two by projection. For the signed fits, in the physical
comparison the edge frame is $Q_0$ on the whole buffer. In the
auxiliary comparison $t\|Q_e-Q_0\|=O(r^{-1000})$ in the common
reading by the mask. Thus every step differs from $Q_0 b$
by $O((1+L)/t)$. Sum on the bounded paths in each list,
including paths across the join. This gives strict fits of
the prescribed sign, since $(1+L)/t=o(\delta)$. All
unchanged lists away from the joins travel with the piece
that supplied them.

For an auxiliary slot Lemma~\ref{lem:move} now applies on the
fixed graph, including the actual exterior. Alternatively on
a complete local patch use the portion through $3R/4$ for
the same argument at the inner ball. For a physical slot,
the ideal core with this common collar is a complete material
ball. Its interpolation is injective by \eqref{eq:metric}
and fills up to the retained surface with the prescribed
orientation. For instance use the surface of
Section~\ref{sec:exteriors} with its bounded stencil entirely
beyond the last window. Every particle in a fixed neighborhood
of that surface is in the common chart, by coverage and hard
exclusion on the retained side. The remaining exterior stays
separated from the changed sites by the intervening band.
Thus the tests suffice also for the full ideal filling with
the exterior $e$. This last application only uses exterior
data carried by the old measure and the common chart tests.

The other output joins the old core to the regular torus.
Use the continuation of Section~\ref{sec:gauge} as a witness
for its complex in the physical comparison. The core has the
same labels, signs, geometric pins and lifts as this witness,
including when its positions have changed. The new exterior
has the same periods. Across the joins we have just verified
the fixed list tests, so the multiplicity argument in
Lemma~\ref{lem:move} applies with the relaxed initial separation.
With a complete auxiliary chart the witness is the affine
torus itself. In both cases the second interpolation uses the
same buffers, with the first half margins in place of the
original ones. It leaves the two complementary pieces fixed.
This argument does not sum a positional error over paths of
length comparable to the radius.
\begin{lemma}[An ideal filling at the prescribed trace]\label{lem:extend}
One configuration of positive weight passing the site and
crossing tests in the regular band suffices for $Z_{\rm id}>0$.
Here all complementary rows, pins and obstructions of the
interior lie in the hole enclosed by the band. The assertion
also holds at the separating surface of
Lemma~\ref{lem:exterior}, with $Z_{\rm id}=I_0(e)$.
\end{lemma}
\begin{proof}
Use thermal displacements about the chosen affine placement,
with the chosen translation. On the site test band these have
size at most $Cr^{.04}$ by the site test and the bin width.
At displacement zero every signed margin of the regular rows
is at least a constant $c>0$, by the dilation, the small
affine box and the frame mask. At the old displacements $x$
all these margins are positive.

Take a tested outer cut of coordinate radius $b$ and an
inner radius $a<b$ in the common chart, with $b-a\ge cr$ and
the intervening layers and a fixed buffer in the site band. Put zero displacement
on the ideal core up to $a$ and keep $x$ beyond $b$. Between
them, at coordinate radius $q$, use $(1-\theta(q))x$ with
\[
 \theta(q)=r^{-p(q-a)/(b-a)},\qquad a\le q\le b,
 \qquad p>P_0+2 .
\]
Extend $\theta$ by one below $a$. For a row on an edge $ij$
within radius $b$, using $\theta_i$ at both ends would give
margin at least $c\theta_i$ by affinity. The actual error on
an edge meeting the transition is bounded by
\[
 C r^{.04}|\theta_i-\theta_j|
       \le C_p r^{-.96}\log(2r)\,\theta_i ,
\]
since one step changes $q$ by at most a constant. A crossing
at $b$ costs $O(r^{.04-p})$ against a margin at least
$c r^{-P_0}$. Thus every regular row with an inner argument
is strict. The gate $G$, if used, is unchanged farther out.

The chart and separation check at the joins above now gives
a legal ideal filling. All listed fits with a free argument
are strict by the caps on this complete chart. The finite
list of strict tests persists on an open neighborhood in the
free coordinates. The remaining regular factors are positive
exponentials, proving the assertion.
\end{proof}

This construction needs no estimate on the volume of that
neighborhood. We use the two marginal entropies to compare
the sizes of the two integrals.
In the physical case the optimal regular source is zero. Indeed
the mean-zero variables $x$ of Section~\ref{sec:bridge} have mean
zero by label invariance and the sum constraint, and the independent
remote Gaussian is centered.
For the auxiliary torus let $F_{\rm hom}$ denote the centered
log integral when all frames are the common frame, and let
$F_*,h_*$ be the integral and tilt at the actual frames.
Then
\begin{equation}\label{eq:tiltsmall}
 |F_*-F_{\rm hom}|\le C r^{4-1000},\qquad
                  \|h_*\|_\infty\le C r^{(4-1000)/2}.
\end{equation}
For the first estimate allow a prescribed mean $\sigma e$
for one coordinate with small $|\sigma|$. Translating that
coordinate to center it shifts just the incident offsets and
adds the same deterministic Gaussian cost. Vary all frames
along the shortest arcs at speeds $O(r^{-1000}/t)$. The
Korn bound persists by a small perturbation in the gradient
norm. The capped differences bound scalar argument speeds
by $O(r^{-1000})$. For relative matrices in smooth terms
use also the summable range moments. The optimizing derivative
in the source cancels, and absolute mean forces are bounded
at the regular parameters, without a factor $\varepsilon^{-1}$.
Sum over $O(r^4)$ sites. Since $F_{\rm hom}$ has zero
source and bounded second derivative in this mean direction,
using $h_*$ as a trial tilt gives
\[
 F_*-\sigma h_*\cdot e\ge F_*(\sigma)\ge
             F_{\rm hom}(0)-C\sigma^2-Cr^{4-1000}.
\]
Take $\sigma=\pm r^{(4-1000)/2}$ to prove \eqref{eq:tiltsmall}.

\begin{proposition}[Exchange at a fixed exterior]\label{prop:swap}
Suppose $X$ has finite entropy and energy on a bounded part
with the chart and buffer conditions of this section, passing
the site and crossing tests and all the separate block tests
$r^{-2}\|\Pi_l X\|_2^2\le T$ at the chosen translation.
When the outer gate is used, include its negative logarithm
in the actual energy on both sides.
Under the regular estimates, $Z_{\rm id}>0$ and there is a
trial law $\Pi$ for the old interior with regular exterior
satisfying
\begin{equation}\label{eq:swap}
 \Phi(X)-\log Z_{\rm id}
           \le\Phi(\Pi)-F_*+C T+C N^2 .
\end{equation}
Its interior marginal strictly inside every inner cut agrees
with the old one, and the exterior beyond every outer cut has
the regular marginal up to restriction of probability at least
$1-O(r^{-80})$. The constant on $T$ is independent of the
block exponent and the scale ratio.
\end{proposition}
\begin{proof}
Restrict the regular input once as above, calling the result
$Y$. The restriction costs $O(r^{-80})$ in relative entropy
and changes each site mean by $O(r^{-40})$, so
$F_*-\Phi(Y)=O(r^{-10})$ including the source by
\eqref{eq:tiltsmall}. Write $U_0=T+N^2$ and
$\sigma=C\omega+C N^{-2}\log^C(2r)$.
For each $j=1,\ldots,J$ use the exchange profile coupling on
$Q_j$, with outputs $X'_j,Y'_j$. By Lemma~\ref{lem:two} and
the verification at the joins, the law of $X'_j$ has a
density in the free coordinates of the ideal filling and
gives full probability to the set where its weight is positive.
In particular the outer factor $G$, when present, has its
original arguments and is positive almost surely under the
accepted input. This also gives an independent check of
positivity in Lemma~\ref{lem:extend}. Applying
$\Phi(X'_j)\le\log Z_{\rm id}$, Lemma~\ref{lem:two}
and \eqref{eq:A1} gives
\begin{equation}\label{eq:firstswap}
 \Phi(X)-\log Z_{\rm id}\le\Phi(Y'_j)-F_*+
                        C(j+1)^4 U_0+\sigma A_j .
\end{equation}
Here all energies traveling with an unaltered part cancel,
including any outer gate in both actual energies.

A second, returning interpolation removes the cost of $A_j$.
Couple $Y'_j$ to another copy $Z$ of the restricted regular
law on the same $Q_j$, with optimal cost $\widetilde A_j$.
It is at most $A_j$ since $Y'_j-Y=-P_\lambda w$ and
$\|P_\lambda\|_{K\to K}\le1$ by \eqref{eq:contr}. The first
operation retained at least half the margins at the cuts.
Use the returning profile $\gamma$ with $Z$ the regular input,
without a mean correction, producing
$\Pi_j=Y'_j+\gamma(Z-Y'_j)$ and
$Z'_j=Z-\gamma(Z-Y'_j)$ on $Q_j$. Both $\Pi_j$ and $Y'_j$
have the asserted marginals outside the matched region.
On each block replace $\lambda_i$ by a fixed value there.
Its oscillation is $O(lu_i/D_i)$ by coordinate paths, so
Jensen's inequality gives
\[
 r^{-2}\mathbb E\|\Pi_lY'_j\|_2^2\le C U_0+C N^{-2}B_j .
\]
Indeed the summed squared residual before division by $r^2$
is bounded by $Cl^2B_j$. Thus \eqref{eq:A1} applies on
the second interpolation with $C(U_0+N^{-2}B_j)$.

Let $U$ be the maximum of $\Phi$ over the $2J$ trial laws
$Y'_j,\Pi_j$, and set $D_j=U-\Phi(Y'_j)$. The bound on
the second interpolation gives
\[
 \mathcal D(Z'_j\Vert\mu_*)\le
             D_j+C(j+1)^4 U_0+C\sigma A_j .
\]
Here the source pairing with the change on the annulus is
$O(r^{4+.04-100})$, and $(j+1)^4 N^{-2} B_j$ is absorbed
using \eqref{eq:A1} and $j=O(\log r)$. The two fractions
are $1-b$ on $Q_{j-1}$. To give the transport estimate
explicitly, on this smaller region
\[
 Y'_j-X=b(Y-X),\qquad Z'_j-Y'_j=b(Z-Y'_j).
\]
Their squared gradient costs are at most $b^2 A_j$ and
$b^2\widetilde A_j$ since $u=1$ there. Join these two couplings
using the common marginal of $Y'_j$. For the next two
couplings use \eqref{eq:T} on $Z'_j$ and $Y$ relative to
$\mu_*$, projecting to this region. Squaring the sum of the
four distances gives at most
\[
  8b^2 A_j+CL\big(\mathcal D(Z'_j\Vert\mu_*)+r^{-80}\big).
\]
Here the two couplings ending at $\mu_*$ need only agree on
the marginal used in the triangle inequality. In
\eqref{eq:A2} for $Q_{j-1}$ the input block term is at most
$C(j+1)^4 U_0$. The coefficient of $A_j$ is at most
$8(1+o(1))b^2+CL\sigma$. Since $b=1/100$ and $L\sigma=o(1)$,
we obtain
\[
             A_{j-1}\le A_j/8+CL(D_j+(j+1)^4 U_0).
\]
For clarity set $S_A=\sum_{j=1}^J2^{-j}A_j$ and
$S_D=\sum_{j=1}^J2^{-j}D_j$. Multiplying by $2^{-j}$
and summing gives
\[
  (A_0+S_A-2^{-J}A_J)/2
          \le S_A/8+CL(S_D+U_0).
\]
The initial nonnegative $A_0$ can be dropped, and
$2^{-J}A_J=O(2^{-J}r^5)$, so $S_A\le CL(S_D+U_0)$.
In the same weighted sum of
\eqref{eq:firstswap}, write $\Phi(Y'_j)=U-D_j$ and absorb
the costs by the negative deficits since $L\sigma=o(1)$.
Explicitly $-S_D+\sigma S_A\le-(1-CL\sigma)S_D+
CL\sigma U_0$. The coefficient used on $U_0$ can be
bounded by one for sufficiently large $t$, however small
the fixed block exponent. The other coefficient on $U_0$
comes from the convergent sum of $2^{-j}(j+1)^4$ with
fixed transition constants. Divide by $1-2^{-J}$ and choose
a maximizing trial to obtain \eqref{eq:swap}.
\end{proof}

The translation bin changes each site by $O(r^{-2})$ and the
squared block bound to at most $2T+O(1)$. It is a fixed
translation on the chosen part and is undone on the actual
output. For normalization of an old weight multiplied by
any additional $0\le f\le1$ its log integral is
$\Phi(X)+\mathbb E_X\log f\le\Phi(X)$, with $X$ the normalized
law. Here is the finiteness check even on a part of very
small positive mass. Absorb a fixed lower energy bound into
the constant, leaving a nonnegative energy $H$ on a bounded
set. Both $fH e^{-H}$ and $e^{-H} f|\log f|$ are bounded.
Thus after normalization the expected energy and the
absolute log density are finite. The estimates at the
joins give finite expected energy for the new marginals
by the two-input bound, since each energy has a lower
bound, including the unchanged gate cost. No quantitative
lower bound for the part enters the comparison. Taking
$T=\epsilon_* m$ in \eqref{eq:swap} and using
\eqref{eq:blocks} proves \eqref{eq:exchange} with its required
uniform coefficient.

\section{The pressure and its derivatives on a finite graph}\label{sec:mass}

We next compare the regular integral on a graph with pinned vertices
to the integral on the full lattice. Applying a surface estimate
separately in each region of the graph gives an error much larger
than the gain from the pins. Instead we introduce a quadratic
penalty on averages of the displacement field and remove it at
successive scales as in \cite[Section 15]{H24}.

Write $D$ for the transported differences with zero data at
the pins, $A=D^*D$, and use the hypotheses of
Section~\ref{sec:regular} throughout. First use flat transports,
in material axes, which can have holonomy around the deficiencies.
In a developed ball they are the identity. Suppress smooth terms
whose determining patches, enlarged to allow connecting paths,
hit the pinned collar. If the dyadic diameter is $b\le n$ this
affects at most $Cb^4N_b$ roots and otherwise at most $Cn^4$,
where $n$ is a dyadic bound comparable to the box size.
Thus it costs $O(\mathcal B_\nu)$ in pressure uniformly in the
offsets by using range moments of order six. We restore these terms at the end.

\begin{proposition}[Comparison with the homogeneous lattice]\label{prop:mass}
For invariant homogeneous offsets and interactions there are limits
$f$ and $\sigma_*$ for which
\begin{equation}\label{eq:massmain}
 |F-N_{\rm free} f|+\|\sigma-\sigma_*\|_2^2
                   \le C_\nu L^{C_\nu}\mathcal B_\nu .
\end{equation}
Here $f$ and $\sigma_*$ are respectively the per-site log integral
and local derivatives in the infinite homogeneous lattice. The
finite values are optimized over the centering source. On a
complete torus the massless normalization integrates on the
orthogonal complement of translations. The precise normalizations
of derivatives are given below. Add one point to the exceptional
set on every torus to include its top scale.
\end{proposition}

We prove Proposition~\ref{prop:mass} over the next four subsections.
\subsection{Low-frequency quadratic forms}
The graph has growth at most $Cr^4$ since it embeds with separated
vertices and bounded edge lengths. For scalar functions with zero
values at pins we have
\[
 \|v\|_4^2\le C(\|dv\|_2^2+n^{-2}\|v\|_2^2).
\]
Indeed interpolate in the realized complex as in
Section~\ref{sec:bridge}, and apply the four-dimensional Sobolev
inequality after zero extension. On every simplex finite-dimensional
norm equivalence controls vertex values by the integral norm.
The new vertices are fixed averages and the simplex gradients
are controlled by bounded paths of contacts. At a pinned vertex
in the complex the mean-subtracted interpolant has value equal
to minus the mean. If there is a complement one can also use a
zero set of fixed positive volume. Applying the mean-zero
inequality on the ambient torus and evaluating on a single
simplex therefore gives $\|v\|_\infty\le C\|dv\|_2$. Use zero
extension to space for a box. The scalar bound applied to $|v|$
and $|d|v||\le |Dv|$ gives the gap $A\succeq cn^{-4}I$ for
pinned vector fields. On an unpinned flat torus work off constants,
where the gap is $cn^{-2}$ and point evaluation follows as above.

Let $P=I-a_0 A$ with $0<a_0$ less than the reciprocal of twice
the maximal degree. The spectrum is in $[0,1]$ and $P^k$ is
dominated in block norm by the corresponding scalar killed walk.
We use a polynomial in $P$ to limit how far an average can
reach. Compare the Chebyshev representation of a random
walk in \cite{Carne} and the support property in
\cite[Lemma 5.4]{HVG}. Here a squared Fej\'er kernel gives
range at most $2r$ with the required row estimates in
dimension four. Namely, for dyadic $1\le r\le n$, put
\begin{equation}\label{eq:jackson}
 J_r(\cos\theta)=\left|\frac1r\sum_{h=0}^{r-1}e^{ih\theta}\right|^4,
 \qquad K_r=J_r(P),\qquad M_r=r^{-2}K_r^*K_r .
\end{equation}
This is the Jackson kernel of \cite[Section 1.2.4]{Tem},
normalized to equal one at the origin of the angle variable.
We have $K_1=I$. For $x=\cos\theta$,
\[
 0\le J_r(x)\le \min\{1,4r^{-4}(1-x)^{-2}\},
 \qquad (1-J_r(x))^2\le \tfrac13(r^2-1)(1-x).
\]
The first estimate follows by summing the geometric series.
For the second, $J_r$ is the mean of
$\cos((h_1+h_2-h_3-h_4)\theta)$ over four independent
indices. The signed sum has second moment $(r^2-1)/3$.
Use $(1-J_r)^2\le 1-J_r$ and
$1-\cos(k\theta)\le k^2(1-\cos\theta)$.
The same formula proves that $J_r$ is a polynomial of
degree $2(r-1)$. In particular $(K_r)_{ij}$ vanishes unless
$i,j$ are joined by a free path of at most $b_r=2r$ steps.

We claim the bounds
\begin{equation}\label{eq:jackrow}
 \sum_j\|(K_r)_{ij}\|_{\rm HS}^2\le C r^{-4},
 \qquad \sum_j\|(K_r)_{ij}\|_{\rm HS}\le C .
\end{equation}
For the second use the first and growth of the graph.
The column bounds are identical. For the first we use
Nash's argument~\cite{Nash}. For the scalar walk let
$v_j$ be the distribution at time $j$ from one site, with
killing, and put $x_j=\|v_j\|_2^2$. By
interpolation and the Sobolev inequality above,
\[
 \|v_j\|_2^3\le C\big(\|dv_j\|_2^2+n^{-2}\|v_j\|_2^2\big)\|v_j\|_1 .
\]
Since the walk is lazy and $\|v_j\|_1\le 1$, it follows that
$x_{j+1}\le (1+Cn^{-2})x_j-cx_j^{3/2}$. The inverse square root of
$x_j/(1+Cn^{-2})^j$ increases by at least a fixed constant at
each step until extinction. Thus $x_j\le C(1+j)^{-2}$
for $0\le j\le n^2$.

Let $\mu_i$ be the trace of the $ii$ block of the spectral
measure of $I-P$. Then
\[
 \int (1-s)^{2j}\,d\mu_i(s)=\sum_k\|(P^j)_{ik}\|_{\rm HS}^2
                                      \le 4x_j
\]
by block domination. For $n^{-2}\le u\le1/2$ use
$j=\lfloor1/u\rfloor$. The integrand is bounded below
by a positive constant for $0\le s\le u$, giving
$\mu_i([0,u])\le Cu^2$. The same bound holds for $u>1/2$
by total mass four. Now the squared row sum of $K_r$ is
$\int J_r(1-s)^2\,d\mu_i(s)$. Up to $r^{-2}$ use the
bound just proved. On $2^k r^{-2}<s\le2^{k+1}r^{-2}$,
$k\ge0$, the contribution is at most
$C2^{-4k}(2^{k+1}r^{-2})^2$. Summing proves
\eqref{eq:jackrow}. No sign condition on entries of the
averaging matrix was used.

During a step $r\to2r$ interpolate the squared terms
$r^{-2}|(K_rv)_i|^2$ to $(2r)^{-2}|(K_{2r}v)_i|^2$ with
independent fractions in $[0,1]$. The resulting mass $M$ satisfies
\begin{equation}\label{eq:mspectral}
 \tfrac18(A+r^{-2}I)\preceq A+M\preceq \tfrac54(A+r^{-2}I).
\end{equation}
Indeed, for $q=r,2r$ the second polynomial estimate gives
\[
 \|(I-K_q)v\|_2^2\le \tfrac13 a_0(q^2-1)\|Dv\|_2^2.
\]
At each site use $|v_i|^2\le
2|(K_qv)_i|^2+2|((I-K_q)v)_i|^2$ for each $q$, multiplied
by its fraction. The fractions sum to one at this site.
Sum over the sites, dropping the fractions only in the
two error terms. This gives
\[
 \|v\|_2^2\le 8 r^2 v^*Mv+\tfrac{10}3 a_0 r^2\|Dv\|_2^2.
\]
Since $a_0<1/2$ this proves the lower bound. The upper
bound follows by dropping both fractions and using
$\|K_q\|\le1$. In particular this comparison works without
any regularity of the fractions across edges.

For massive integrals on an unpinned torus use all site
coordinates. Writing $J$ for inclusion of constant fields,
complete the square along translations. The new mass on
mean-zero fields is the compression of
$M-MJ(J^*MJ)^{-1}J^*M$, between zero and $M$. The remaining
coordinate is an independent Gaussian of precision $J^*MJ$.
The same change diagonalizes the metric. For clarity,
write $u=x+Jc$ with $x$ orthogonal to the constant fields,
$B=J^*MJ$ and $z=c+B^{-1}J^*Mx$. The two parts of the
quadratic cost of a difference are
\[
 \langle\Delta x,(A+M-MJB^{-1}J^*M)\Delta x\rangle
                  +\langle\Delta z,B\Delta z\rangle .
\]
The change of variables is linear and preserves centering.
The minimizing source gives the product of the centered
law on $x$ and the centered Gaussian on $z$. For the
Poincar\'e estimate condition on one factor and apply
the two estimates successively, using Jensen on the
gradient of the conditional mean. For arbitrary finite
entropy targets couple the $x$ marginals first. Given
the target $x$, couple its conditional $z$ law to the
fixed Gaussian in the $B$ metric. The reference Gaussian
so obtained is independent of both $x$ variables, and
the conditional transport bound sums to the full bound
by the entropy chain rule. In comparing changes of offsets
at fixed mass, both $z$ laws are the same independent
Gaussian and can be coupled identically. This proves
the required estimates in full coordinates. In particular
they also apply to a quadratic cost on the mean over a
remote set, with this same change of variables and no
lower bound on the Schur complement itself. By \eqref{eq:mspectral} the covariance is
bounded above by $C(A+r^{-2}I)^{-1}$, with bounded diagonal
blocks by point evaluation and the $O(r^2/n^4)$ constant
contribution. For a scalar site component $X$, applying the
Poincar\'e bound to $|X|^j$ gives
$\mathbb E|X|^{2j}\le(\mathbb E|X|^j)^2+
C j^2\mathbb E|X|^{2j-2}$. Induction from $j=2$ supplies
the required fixed moments. In particular
\begin{equation}\label{eq:mcost}
       \mathbb E|(K_qv)_i|^2\le Cr^{-2}
       \qquad(q=r,2r),
\end{equation}
using the row estimate and the operator bound $Cr^2$ for
covariance. Differentiation of the optimized pressure in
the fractions thus costs $Cr^{-4}$ per changed row.

\subsection{Decay at a fixed positive mass}
In this section a rapid bound in $R$ means a bound by
$C_N L^{C_N} R^{-N}$ for each required fixed $N$, using
the corresponding finite list of range moments. The following
statement will be used both for the pressure and for its
derivatives. Put $D_1=6$ and write
\[
                   d(r)=r(L+\log(2r))^{D_1}.
\]
We check below that this exponent suffices for every
fixed decay power.

\begin{lemma}[Decay at positive mass]\label{lem:rapidmass}
Take any two centered laws at a round $r\to2r$, allowing
separate interpolation fractions at the sites. Identify a
common region $U$ of diameter $O(R)$ with buffer of width
$cR$, where $R\ge C d(r)$. Assume the rows of
the two Hamiltonians there agree, including the mass profile
and all smooth terms of range $\le R^{1/2}$ that meet the
inner half of the buffer or $U$. The centering sources may
differ. We allow either a common complete patch or a common
part of a fixed graph with pins. There is a coupling satisfying
\begin{equation}\label{eq:rapidmass}
 \mathbb E\left[
  \sum_{e\subset U}|D_e(X-Y)|^2+
           r^{-2}\sum_{i\in U}|X_i-Y_i|^2\right]
                     \le C_N L^{C_N} R^{-N}.
\end{equation}
Include all incident pin rows in the first sum. In the
second case distances between free sites are taken in
the free graph.
\end{lemma}

\begin{proof}
Use the returning profiles of Section~\ref{sec:exchange} with
the diagonal mass $1/r$ in the metric, allowed by
\eqref{eq:mspectral}. Count every center within $b_{2r}$
free steps of a cut as crossing, even if some polynomial
coefficients cancel. For each remaining row affected by
the change, every nonzero column is reached by a free path
of length at most $b_{2r}$ within the common region. A
pinned site has no column in the walk. For such an interior
row $S=(K_q)_{x,\cdot}$ put $p_j=\|S_j\|$. With $V,w,\lambda,a$
from that comparison,
\[
 SV=\lambda_xSw+e,\qquad
 |e|^2\le C\sum_j p_j
 \left(u_x^2 b_{2r}^2 D_x^{-2}|w_j|^2+|a_j|^2\right).
\]
Indeed along paths to the row center the deterministic weights
are comparable since $b_{2r}=4r=o(d_0)$ as verified below.
Use \eqref{eq:profile} and the row sums. The increase
of the two half squares is
$|SV|^2-\langle Sw,SV\rangle\le C|e|^2/u_x$ since
$\lambda_x(1-\lambda_x)\ge cu_x$. The column sums, after
multiplication by $q^{-2}$, give cost
\[
 C\mathbb E\sum_j u_jD_j^{-2}|w_j|^2
                       +C r^{-2}\sum_j |a_j|^2/u_j .
\]
For a row crossing a cut its whole support is within $2b_{2r}$
steps of that cut. Here the relevant range is the degree
of the polynomial, including on the graph with pins.
For large $L$ the function $x/(L+\log(2x))^{D_1}$ is
increasing for $x\ge1$. Evaluate it first at $d(r)$ and
then at $R\ge d(r)$ to get
\begin{equation}\label{eq:rangebuffer}
  r/R\le C_{D_1}(L+\log(2R))^{-D_1}.
\end{equation}
In particular $b_{2r}=o(R/\log^3 R)=o(d_0)$ for
$D_1>4$, uniformly as $L$ increases.
Impose the site restrictions on these additional layers too.
The returning profile gives $|V_i|\le C R^{.04-p}$ there,
with zero change off the modified region. The absolute row
sum is bounded, so each crossing square changes by at most
$C R^{.08-p}$. There are $O(R^4)$ such rows. Increasing $p$
therefore gives any required power of decay.

Use \eqref{eq:localcouple} with $R$ as the annular radius,
$n=N+2$ and $m_i=m_*=1/r$ in the metric. By
\eqref{eq:mspectral} the full gradient and diagonal cost
is bounded by a constant times the full metric with the
actual mass. Thus \eqref{eq:T} applies after projection,
even though an averaging row can have columns on both
sides of a cut. On each nested region the extra diagonal
in $A_j$ and the error $B_j$ cost at most
$C(r/R)^2\log^{10}(2R)$ times the diagonal mass cost.
The mean correction satisfies
\[
       r^{-2}\sum_i |a_i|^2/u_i
             \le C r^{-2} B_j+C r^{-2} R^{4-P}.
\]
The preceding estimate of the mass terms and
Lemma~\ref{lem:two} for the other terms now bound the sum
of the relative entropies of the two outputs, each taken
against its own unrestricted regular law, by
\[
 C\big(\omega+(r/R)^2\log^{10}(2R)\big) A_j
                                + C_N R^{-N-12}.
\]
Indeed the two restrictions cost $O(R^{-P})$ and the
linear tilts cancel separately since the changes are
centered at every site. Take the powers for the restrictions,
the taper and the range moments sufficiently large here.
Their choice for this comparison need not change the tests
in a replacement.

By \eqref{eq:rangebuffer} we have
\[
 L(r/R)^2\log^{10}(2R)\le C(L+\log(2R))^{-1}.
\]
In particular $m_*R/\log^5(2R)\to\infty$ as required.
Since also $L\omega=o(1)$, \eqref{eq:localcouple} gives
\[
                 A_{j-1}\le A_j/4+C_N L R^{-N-12}.
\]
Use $\lceil(2N+104)\log_2 R\rceil$ regions, the terminal
bound $CR^5$ and the removal of restrictions in
Section~\ref{sec:exchange}. On the innermost plateau the
metric dominates both terms in \eqref{eq:rapidmass},
proving the claim. For an averaging row supported in $U$,
its expectation in \eqref{eq:mcost} then has rapid discrepancy
by the row bound and Cauchy--Schwarz, increasing the requested
power to cover the factor $r\le C R$.

For the fixed graph take nested neighborhoods of the set in
the free graph with successive gaps $cR/(j+1)^2$ inside the
ambient buffer. The depth is distance from the free complement
minus one, truncated at the strip width. A whole component
uses the plateau. At a pin use the fraction of the free
endpoint, counting that edge in both gradient costs and its
margin in $f_i$. The scalar depth is one-Lipschitz on free
edges. Only the maximum part of \eqref{eq:paths} is used,
with a union bound on $O(R^4)$ sites. All paths and all rows
of the averages use free paths. The smooth terms were chosen
to have connecting paths in the enlarged determining patches.
Thus neither a block Poincar\'e inequality on a perforated
region nor a lower bound on its growth is needed. On a
complete patch at physical distance $R$ from any defect we
can work inside a material ball of radius $cR$. Lift segments
from the developed center using successive local inverses.
Their uniform Lipschitz constants keep each lift in the
physical ball, hence continuation reaches its endpoint by
compactness. A finite chain of local inverse neighborhoods
gives continuous dependence and a single branch over the
material ball. Shrink once for the fixed collar.
\end{proof}
\subsection{Starting and summing the pressure comparison}

We first justify the starting mass $I$. For $m\ge1$ use
$m^2I$, $v=mu$. In the $v$ coordinates the potential minus the
convex walls has Hessian at least $I/2$. At arbitrary tilt the
Brascamp--Lieb variance inequality~\cite{BL} and integration along
a line of sources give Gaussian tails about the mean in unit
directions. Quadratic transport with a constant independent
of $L,m$ follows directly by displacement convexity, retaining
the convex wall remainders. At the centering tilt and
after a shift $\pm c$ in the source of any one scalar
$v$ coordinate, all mean slacks are bounded below by a
fixed positive constant. In fact the source derivative of
such a mean is a covariance bounded by $C/m$ by the same
inequality. Choose $c$ small. The second moments are bounded,
so the event that a specified slack exceeds half this lower
bound has probability bounded below. Transport to this event
as for the force estimate in Section~\ref{sec:regular}
to get $\mathbb E|V'(s_e)|\le C$ under all three laws.
The cap derivative moments are $O_k(\exp(-c_km^2L^2))$
by the Gaussian tail for leaving the flat part and the
transport estimate for cap energy. Since
$1+|v_{i,l}|\le C_c(e^{cv_{i,l}}+e^{-cv_{i,l}})$ and the
two changes of normalizer are bounded, we have
$\mathbb E[(1+|v_i|)|V'(s_e)|]\le C$ in the centered law.
Integration by parts against the four components of $v_i$
now gives
\[
           |\mathbb E |v_i|^2-4|\le C/m .
\]
The source term vanishes by centering, each force has a
factor $1/m$ and the incidence is bounded.

For clarity, the local comparison in $v$ here has constants
uniform in $m$. For a matching of $k$ tangencies an interval
of width $h$ per slack costs $(Cmh)^k$. Translate one endpoint
of each by an independent uniform amount on $[-1,1]$ in the
normal direction in $v$. Enlarge touched allowances and both
half caps outward by $C/m$, so the wall weights can only
increase. Keep the source fixed. By Pr\'ekopa's theorem~\cite{Pre}
the log integral is concave
in the outward displacements of the walls. Its increment
is bounded by the initial slopes paired with these displacements,
hence by $Ck$. For concavity, the remaining energy has
positive Hessian, and one splits a cap into its two convex
halves constant past the center. For the weak, mass and tilt
terms the averaged cost is $O(k)$ by Taylor's formula and
symmetry. In detail, let $E$ be the simultaneous interval
event, $p$ the normalized starting density, $\widetilde p$
the widened density with the \emph{old} normalizer, and $u$
the translation just described. For $v\in E$,
\[
 p(v)\le e^{Ck}\exp\{\mathbb E_u\log\widetilde p(v+u)\}
       \le e^{Ck}\mathbb E_u\widetilde p(v+u).
\]
Integrate over $E$ and translate $v$ first. For each fixed
translated configuration the inverse scalar translations
are confined to independent intervals of length $mh$,
because the endpoints were disjoint. The widened density
has integral at most $e^{Ck}$, proving the estimate. Near zero
the Gaussian bound on the sum of the slacks also gives
$C^k e^{-cm^2 k}$ since the squared norm of the sum row
is $\le 2k/m^2$. The geometric mean yields $(C\sqrt h)^k$,
enough for the path estimate. For the cut margins take
$P_0/2>P+10$ in the union bound at this step. For a cap
use fractional margin
$1-|z|/L$ with the actual cap width in place of $L$.
On half the margin $R^{-P_0}$ the derivative is
$O(L^{-1}R^{101P_0})$. The simultaneous cap estimate follows
from the retained convex remainders, with probability at least
$1/2$ of a flat cap on the source side. Thus all estimates of
the massive comparison apply with actual lower slack
$c_e+B_ev/m$, in scaled variables with mass one. The
transport constant here is absolute by strong convexity.
Thus the contraction uses $C$ in place of $CL$, and the
fractional cap margins suffice even for $R<L$. More
precisely the mass in the new variables is the identity,
so there are no crossing mass rows, $D_e v$ controls the
row variation with the additional factor $1/m$, and the
coefficient besides the plateau term is bounded by
$C(\omega+R^{-2}\log^C(2R))$. It is small for all large
$R$ independently of $L,m$. The bounded site moments take
care of bounded $R$. The discrepancy for
$\mathbb E|v_i|^2$ is therefore at most $C_NR^{-N}$
uniformly in $m\ge1$.

Subtract the independent Gaussian log normalizer. The derivative
in $\log m$ is $\sum_i(4-\mathbb E|v_i|^2)$. At a site of
distance $R\ge1$ from the exceptional set, the discrepancy
between two matching laws is bounded by
\[
 \min\{C/m,C_{2N}R^{-2N}\}\le C_Nm^{-1/2}R^{-N}.
\]
This is
integrable in $\log m$ and summable over layers of size
$CR^4N_R$. At $m=\infty$ the normalized pressure tends on
each graph to minus the energy at zero. The untilted integral
gives the upper limit by dominated convergence, and the
standard Gaussian restricted to large symmetric product balls
in $v$ gives the lower limit by the centered variational
principle. Missing smooth terms have already been charged.
This proves the initial pressure comparison and existence of
the corresponding homogeneous limit at mass one.

Next interpolate simultaneously in all rows at each dyadic
round. At site $i$ the increment is the integral from zero
to one of
\[
 \tfrac12 \mathbb E_\theta
     [r^{-2}|(K_r u)_i|^2-(2r)^{-2}|(K_{2r}u)_i|^2].
\]
Its homogeneous limit exists by massive comparison and is
$O(r^{-4})$ by \eqref{eq:mcost}. Round $C d(r)$
up to a dyadic $b$, clamping it at $n$. Beyond distance
$Cb$ the discrepancy is rapid in the distance. At nearer
sites the bound is $C(b/r)^4 N_b$ in all. Summing gives
$C_\nu L^{C_\nu}\mathcal B_\nu$, even with weights
$(1+\log r)^2$. Indeed at distances comparable to $d\ge Cb$
there are at most $C d^4 N_d$ sites. Over the rounds for
which this layer is far there are at most $C\log(2d)$
dyadic radii and each weight is at most $C\log^2(2d)$.
Use rapid decay with exponent greater than eight. For the
near part before clamping, a given $b$ comes from boundedly
many $r$ and
\[
     (1+\log r)^2(b/r)^4
                 \le C(L+\log(2r))^{4D_1+2}
                 \le C_\nu L^{C_\nu} b^\nu .
\]
For the clamped rounds sum $n^4(1+\log r)^2 r^{-4}$
starting at $c n/(L+\log(2n))^{D_1}$. This costs at most
$C(L+\log(2n))^{4D_1+2}\le C_\nu L^{C_\nu}n^\nu$,
paid by the top cube. The
unused homogeneous tail beyond $n$ costs $O(1)$ on the
whole chart.

For the last step set $N=M_n$, $T=A^{-1/2}N A^{-1/2}$.
Differentiating at $sN$ and using covariance bounds gives
\begin{equation}\label{eq:masstrace}
  0\le F(0)-F(N)\le C\int_0^1\operatorname{tr}(N(A+sN)^{-1})\,ds
         =C\log\det(I+T)=O(\log(2+n)).
\end{equation}
Indeed $\operatorname{tr}N\le Cn^{-2}$ by the row bound.
From \eqref{eq:mspectral} with the last profile,
\[
 \operatorname{tr}\{T(I+T)^{-1}\}
      =\operatorname{tr}\{N(A+N)^{-1}\}
      \le C n^2\operatorname{tr}N\le C .
\]
For eigenvalues $x\le1$ sum $\log(1+x)\le2x/(1+x)$.
Only boundedly many eigenvalues exceed one, each at most
$\|N\|\|A^{-1}\|\le Cn^2$ by the pinned gap. For a complete
torus do this on the complement of translations. At the last
profile $K_n$ fixes the constants and preserves their orthogonal
complement. Thus the omitted four orthonormal constant
coordinates give precisely $(2\pi n^2)^2$ in the massive
integral. Their removal costs $O(\log(2+n))$ and has no
derivative in any offset.
This proves the pressure part of \eqref{eq:massmain}.

\subsection{Stress in the flat connection}
Multiply the increment of an allowance by one, a cap shift
by $e^{-c'L}$ with sufficiently small $c'$, and an independent
weak argument by $w_A^{1/4}$, omitting zero weights. Denote
the derivative in these coordinates by $\sigma$. The Hessian
bound and displacement response from
Section~\ref{sec:regular} apply with constant $C$ in these
coordinates. For independent weak shifts append zero random
rows and absorb the inverse factors in the function. The first
and second derivatives have bounds $w_A^{3/4}$ and $w_A^{1/2}$
whose incidence sums with the required range powers are
$o(L^{-7})$ by \eqref{eq:clock}. The stress is bounded per
root in squared norm, with individual cap components at most
$Ce^{-c'L}$ and weak ones at most $Cw_A^{3/4}$.
The map back to physical edge forces multiplies by the weights
and row directions and sums at each edge. Its operator norm
is bounded by Cauchy--Schwarz and the squared weight sums.

There is a direct way to obtain locality of the lower forces
from locality of displacements. Its constants are independent
of the rounding width $\varepsilon$. It uses only a single
slack distribution on each chart.

\begin{lemma}[Reading a stress from one slack]\label{lem:slackstress}
Let $X,Y$ be two centered regular laws satisfying the estimates
of Section~\ref{sec:regular}, each in its local parameter box.
Take one rounded contact on each with the same function $V$
and let $\gamma_X,\gamma_Y$ be the distributions of their
respective slacks, with lower slopes $\lambda_X,\lambda_Y$.
Then
\begin{equation}\label{eq:slackstress}
  |\lambda_X-\lambda_Y|
       \le C W_2(\gamma_X,\gamma_Y)^{2/5}.
\end{equation}
The two graphs, centering tilts, offsets and masses need
not agree. Use the uniform incidence and derivative bounds
on the weak terms above.
\end{lemma}
\begin{proof}
First, the slack law $\gamma$ has Lebesgue density bounded
by $C$. Choose a displacement $v$ on one free endpoint
with $B_ev=1$ and norm one before removing translations.
The directional derivative of the log density has bounded
first absolute moment. Indeed the terms apart from the
source and quadratic cost use just the incident forces
and the bounded weak derivatives. For the quadratic matrix
$M_0$ including any stabilization, the random part satisfies
\[
 \mathbb E|v^*M_0u|^2\le C v^*M_0 K^{-1} M_0 v
                         \le C v^*M_0v\le C
\]
by \eqref{eq:regfun}. The directional source is bounded by
taking expectations in integration by parts. Integrate
the directional derivative of the density along lines
in direction $v$, with the slack as coordinate, to bound
the marginal density by this first absolute moment. The
density vanishes at any finite chamber endpoint. Equivalently
one can test against a smooth primitive of an approximate
identity on the slack line.

Write $\phi_\varepsilon(s)=\exp(-V(s))$ and
$r_a(s)=\phi_\varepsilon(s-a)/\phi_\varepsilon(s)$ for
$a\ge0$, $s>0$. For $a$ less than a fixed constant we claim
\begin{equation}\label{eq:ratioforce}
          \int (1-r_a)\,d\gamma=\lambda_e a+O(a^2).
\end{equation}
Tighten this one allowance by $a$, keeping the original
tilt $\alpha$ in the integral. As the new support is inside
the old support, the resulting partition function divided
by the old one is exactly $\int r_a\,d\gamma$. Its logarithm
is
\[
    F_a-F_0+\log\mathbb E_a\exp((\alpha-\alpha_a)\cdot u),
\]
where the subscripts denote the reoptimized values and
centered law after tightening. By \eqref{eq:reghess} the
first term is $-\lambda_e a+O(a^2)$. For the second term,
integration by parts writes the centering source as $D^*$
applied to the expected edge gradients of the nonquadratic
terms. The quadratic mean force is zero. The force conversion
above and the normalized Hessian bound give
$\|K^{-1/2}(\alpha-\alpha_a)\|\le Ca$, by the strain
comparison. This argument also applies when the constant
mode has been integrated out. Put $X_0=(\alpha-\alpha_a)\cdot u$
and $H(l)=\mathbb E_a e^{lX_0}$. By Poincar\'e applied to
the half exponential,
\[
            H(l)-H(l/2)^2\le C l^2 a^2 H(l),\qquad 0\le l\le1.
\]
Thus $\log H(l)\le2\log H(l/2)+C'l^2 a^2$ for small $a$.
Iterate and use centering to give $0\le\log H(1)\le C''a^2$.
This proves \eqref{eq:ratioforce}.

For $0<h\le h_0$, integrate the lost mass over $0\le a\le h$. Put
\[
       B_h(s)=\int_0^h(1-r_a(s))\,da .
\]
This function is nonincreasing by log concavity of
$\phi_\varepsilon$, takes values in $[0,h]$ and satisfies
\[
  0\le -B_h'(s)
  \le\int_0^h\frac{\phi_\varepsilon'(s-a)}
                         {\phi_\varepsilon(s)}\,da\le 1 .
\]
Extend by $h$ on $s\le0$. Hence $\int |B_h'|^2\,ds\le h$.
Let $S_X,S_Y$ be the quantile coupling. Each interpolation
$(1-l)S_X+l S_Y$ has density at most $C$ because the increments
of each quantile between $p$ and $q>p$ are at least $(q-p)/C$.
Apply the fundamental theorem along this interpolation and
Cauchy--Schwarz, then integrate \eqref{eq:ratioforce} to get
\[
 \tfrac12 h^2|\lambda_X-\lambda_Y|
 \le C h^3+|\mathbb E[B_h(S_X)-B_h(S_Y)]|
 \le C h^3+C\sqrt h\, W_2(\gamma_X,\gamma_Y).
\]
Choose $h=W_2^{2/5}$ when small. For distance zero take
the limit and otherwise use the uniform bound on the slopes.
\end{proof}

For two massive charts matching to distance
$R\ge C d(r)$ at an edge, the squared transport
distance for that slack is rapid in $R$ by the coupling
already proved. By Lemma~\ref{lem:slackstress} the lower slope
discrepancy also decays faster than any fixed inverse power of $R$.
For a cap, $C_i''$ is nondecreasing as a function of the
absolute argument. Bound the difference of first derivatives
by the displacement times the sum of the two endpoint second
derivatives and use Cauchy--Schwarz with \eqref{eq:jets}.
This retains an exponential factor for the normalization.
For weak arguments use directly the massive coupling on the
inner ball and the $Cw_A^{3/4}$ Lipschitz bound for each
derivative on diameter $\le R^{1/2}$, using the range tails
for the others. The squared sum per root is rapid.
These statements are uniform for a common change $h$ in
a cap or allowance in the local box. In particular integration
gives, for the list of offsets $P$,
\begin{equation}\label{eq:localincrement}
 [F_X(P+h)-F_X(P)]-[F_Y(P+h)-F_Y(P)]
                      \quad\text{rapid in }R .
\end{equation}
If only distant mass rows on the \emph{same} graph change,
use Lemma~\ref{lem:rapidmass} at one free site at a time.
In fact a change outside a sufficiently large enlargement
of a physical cube of side $R$ leaves a buffer of $cR$
free steps at each such site of the cube. Each step has
bounded physical length, and each averaging row has range
at most $4r$ steps. A common weak term of diameter at most
$R^{1/2}$ uses the permitted connecting paths. Thus for
$R\ge C d(r)$ the same proof works even at a pin row,
starting at its free endpoint. We may sum the rapid bounds
over $O(R^4)$ roots by increasing the requested power.
This requires no connectivity of the free vertices inside
a physical cube.
For changing any set $J$ of rows at round $r$ there is also
a global estimate
\begin{equation}\label{eq:stressround}
                    \|\Delta\sigma\|_2^2\le C|J|r^{-4}.
\end{equation}
Indeed each half of the mass derivative is given by
$N=q^{-2}K_q^*{\bf1}_J K_q$ for $q=r,2r$, up to sign. We
have $N\preceq C(A+M)$ and $\mathbb E u^*Nu\le C|J|r^{-4}$.
For an offset increment $h$ use the response coupling and
factor the difference of squares. The difference of these
expectations is at most $C|h|(|J|r^{-4})^{1/2}$. Indeed for
the coupled fields at the two offsets,
\[
 \big|\mathbb E[u^*Nu-(u')^*Nu']\big|
   \le (\mathbb E|N^{1/2}(u-u')|^2)^{1/2}
       (\mathbb E|N^{1/2}(u+u')|^2)^{1/2}.
\]
The first factor uses the displacement bound for normalized
offsets and $N\preceq C(A+M)$. The second uses
\eqref{eq:mcost} for both laws. Integrate in the mass
parameter, take directional difference quotients in the
offsets at the two ends of that integral and use duality.
This gives \eqref{eq:stressround} without differentiating
a coupling or a moving contact force.

At mass one use the rapid estimate away from the defects and
the uniform per-root bound nearby. For each later round use
the same distance layers as for the pressure. Outside $Cb$
compare both endpoints with their homogeneous limits. For
each of the $O(N_b)$ nearby cubes first change just the rows
in a large proportional enlargement, at total squared cost
$C(b/r)^4$ per cube by \eqref{eq:stressround}. The rest of
the change has rapidly small effect there by the comparison
on a fixed graph. The homogeneous cost satisfies the same
bound by translation invariance in \eqref{eq:stressround}
on complete tori. At $b=n$ change all rows at once. Sum with
weights $(1+\log r)^2$ as above. More precisely, if
$D_r$ denotes the vector of discrepancies of the finite
round from its homogeneous counterpart, then
\[
 \left\|\sum_r D_r\right\|_2^2
 \le\left(\sum_r(1+\log r)^{-2}\right)
                    \sum_r (1+\log r)^2\|D_r\|_2^2.
\]
The first sum is over dyadic $r$ and is finite. In the
second, the near part in a round uses the bound on the
change of stresses in that round. Using only a bounded
stress per root there would cost $b^4N_b$, losing the
factor $r^{-4}$. The homogeneous tail has norm per root
$O(\sum_{r\ge n}r^{-2})=O(n^{-2})$, giving bounded squared
cost over the chart.

For mass $sN$ in the last step, $N=M_n$, write
$H(s)=C\operatorname{tr}(N(A+sN)^{-1})$. On $[n^{-8},1]$
the preceding response argument with $N\preceq s^{-1}(A+sN)$
bounds the stress change in norm by the integral of
$C\sqrt{H(s)/s}$, at most $C\log(2+n)$ by
\eqref{eq:masstrace} and Cauchy--Schwarz. Below $n^{-8}$ use
$N\preceq Cn^4 A$ and $H(s)\le Cn^4$. The final Gaussian
translation normalizer has no parameter dependence.
This proves the stress assertion of \eqref{eq:massmain}.
On a complete torus convergence of pressure in a neighborhood
and the uniform normalized Hessian bound per site identify the
limits of stresses with the derivatives in homogeneous
directions. Noninvariant directions are used only in one
global numbering. Finally restore the suppressed weak terms.
Their pressure cost is uniformly $O(\mathcal B_\nu)$.
Taylor expansion along a small fixed multiple of the
normalized gradient difference bounds its squared norm by
the same order. The individual bounds ensure the step stays
inside the local box. This proves Proposition~\ref{prop:mass}.

\paragraph{The finite number of exponents needed here.}
The estimates above were stated with arbitrary fixed decay
powers. To check the order of the choices, one can throughout
request power $200$ for the squared coupling cost in
\eqref{eq:rapidmass} and in its strong mass proof. A bound
by $C_\nu L^{C_\nu}R^{-12}$ for the final local discrepancies
suffices in all the layer sums. For example the root mean
square error of a row of differences is then $O(R^{-100})$
up to the prefactor, and that of a site value at most
$O(R^{-99})$ because $r\le CR$. The exponent $2/5$ in
\eqref{eq:slackstress} still leaves power $40$. For the
strong mass start the comparison is uniform in $L$ and
integrating the geometric mean with $C/m$ still leaves
more than power $12$. In Section~\ref{sec:rot} the tests
involve one site times an increment function, so the same
root mean square estimates apply by Cauchy--Schwarz and
the fourth moment bounds there. Sums over the small weak
terms use their incidence bounds, and the tails beyond
$R^{1/2}$ use fixed higher range moments. The layer sum
allows every fixed power of the logarithm in $d(r)$.
\section{Rotations between neighboring frames}\label{sec:rot}
Proposition~\ref{prop:mass} compares pressures when the increments
are taken in material coordinates. In the variational calculation
the random displacements are given in physical coordinates. Here
we estimate the cost of passing between the two. The estimate must
be quadratic in the differences of the neighboring rotations, since
\eqref{eq:gauge} provides only a sum of squares.

In a common numbering at $e=ij$ put
\[
 G_e=\tfrac12\log(Q_i^{\mathsf T}Q_j),\quad
 (D_s u)_e=e^{sG_e}u_j-e^{-sG_e}u_i,\quad
 B_{s,e}u=n_e\cdot (D_s u)_e,\qquad 0\le s\le1 .
\]
The frame of an edge is $Q_i e^{G_e}=Q_j e^{-G_e}$.
In separate site coordinates let $U_{ij}$ carry a vector
from the reading at $j$ to that at $i$. The same formulas
in the reading at $i$ replace $u_j,Q_j$ by $U_{ij}u_j$ and
$Q_jU_{ij}^{-1}$. In particular,
\[
 (D_0u)_e=U_{ij}u_j-u_i,\qquad
 (D_1u)_e=Q_e^{\mathsf T}(Q_j u_j-Q_i u_i).
\]
The physical vector $Q_i u_i$ is independent of the reading.
We only use the flat material connection at $s=0$ and the
physical displacement field at $s=1$. No choice of consistent
axes around a hole is needed at intermediate $s$.
The deterministic shifts in the weak functions, including all
their explicit frame parameters, stay fixed along this path.
Only the independent random increment arguments change. Write
$g^2=\sum_e|G_e|^2$ on unoriented edges. We prove the following
comparison using the method of \cite[Section 16]{H24}.

\begin{proposition}[Cost of rotating the frames]\label{prop:rot}
On the pinned chart use the frames of the compatible reference
placement of Section~\ref{sec:gauge}. At invariant homogeneous
offsets with $L\max_e |G_e|=o(1)$, the pressure and normalized derivatives
satisfy
\begin{align}
 |F_1-F_0|&\le C\varepsilon^{-4}g^2+
                   C_\nu L^{C_\nu}\mathcal B_\nu,\label{eq:rot}\\
 \|\sigma_1-\sigma_0\|_2&\le C\varepsilon^{-2}g .\notag
\end{align}
On a complete torus, work off translations in a single physical
frame. The same estimates hold for $(D_su)_e=e^{sH_e}(u_j-u_i)$
with $H_e^{\mathsf T}=-H_e$, $L\max_e |H_e|=o(1)$ and
$g^2=\sum_e|H_e|^2$. The defect cost is the top cube and can
be omitted for periods $k\Lambda$.
\end{proposition}

\begin{proof}
On the pinned path add the energy $\|Su\|^2/2$, where
$S_{ii}^2=I\sum_{e\ni i}|G_e|^2$. We hold $S$ fixed
when differentiating in $s$ or changing individual edge
angles. Its removal is a separate comparison at each
endpoint. Then
\[
 K=D_0^*D_0+S^2\asymp D_s^*D_s+S^2\asymp B_s^*B_s+S^2 .
\]
Indeed the row discrepancies have squared sum $\le C\|Su\|^2$,
and the flat Korn inequality applies. Each free component
meets a pin by scalar point evaluation, so the transported
differences are injective. They are orthogonal transports
after factoring $e^{-sG_e}$ out of each row. At the endpoints
we also have the unstabilized Korn inequality. In detail, on
the physical realization used to construct the frames, interpolate
$w_i=Q_i u_i$ on the realized simplices. In one fixed patch
rotate both the placement and $w$ back by its central frame.
By the infinitesimal rigidity of a cell the reference derivative
differs from a skew matrix by at most
$C\max(|B_1u|+\delta|D_1u|)$ there. The gradient changes
by at most $C\delta$ times its norm on passing to the realized
simplex in these axes. Thus
\[
 \|\operatorname{sym}\nabla w\|_2^2
        \le C(\|B_1u\|_2^2+\delta^2\|D_1u\|_2^2),
 \qquad \|D_1u\|_2^2\le C\|\nabla w\|_2^2 .
\]
Apply whole-space or periodic Korn after zero extension and
absorb. These facts permit Proposition~\ref{prop:reg} with
$S$ along the path, and with zero stabilization and arbitrary
mass $lS^2$ at the endpoints for $0\le l\le1$. In the latter
case use $K=D_s^*D_s+lS^2$. All diagonal blocks of $K^{-1}$
are bounded by scalar point evaluation. The corresponding
facts for flat averaging masses were checked above.

Here is the variance estimate needed for a rotation. Let
$f_j$ depend on increments on a patch $A_j$ of diameter $b_j$.
Suppose its fourth norm and the fourth norm of its gradient
in increments are bounded by $Cw_j$, with
$\sup_e\sum_{j:e\in A_j}(1+b_j)^5w_j^2\le C$.
For $T_j=f_j u_{i(j),l(j)}$ with one coordinate of a site in
the patch we have
\begin{equation}\label{eq:varrot}
 \operatorname{Var}\sum_j c_j f_j+
 \operatorname{Var}^{\perp}\sum_j c_j T_j\le C\sum_j c_j^2 .
\end{equation}
The second variance is the squared distance in $L^2$ to
affine functions of all site variables. For the first use
Poincar\'e and $D_s K^{-1}D_s^*\preceq CI$. The derivative
at an edge has second norm at most $C\sum_{j:e\in A_j}|c_j|w_j$.
Cauchy--Schwarz with the incidence weights and
$|A_j|\le C(1+b_j)^4$ give the result. In the second variance
replace $f_j$ by $f_j-\mathbb E f_j$ at the cost of an affine
function. Derivatives on $f_j$ are handled as before by
H\"older and the site fourth moments. Derivatives on the
other factor give $N(f-\mathbb E f)$ with columns of $N$
equal to the pertinent coordinate vectors times $c_j$. The
first estimate gives $\operatorname{Cov}(f)\preceq CI$, so
\[
 \mathbb E\|K^{-1/2}N(f-\mathbb E f)\|^2
 \le C\operatorname{tr}(N^*K^{-1}N)\le C'\sum_j c_j^2 .
\]
Only the diagonal bound enters the last inequality.

Let $U_s$ denote energy with the stabilization included.
Take the derivative in a skew parameter at each edge separately
in an orthonormal basis of skew matrices, multiplying it by
$\varepsilon^2$, and denote the resulting array of tests by
$T$. Thus $\partial_sU_s=\varepsilon^{-2}G\cdot T$.
A derivative of an exponential matrix has bounded coefficients
on the path and acts on the two endpoint vectors. The lower
wall derivative and its next derivative have fixed $L^p$
norms $\le C_p\varepsilon^{-1}$ and $\le C_p\varepsilon^{-2}$,
respectively, by the wall moment estimates. For suprema along
a segment joining two coupled slacks use the bound
$|V^{(j)}|\le C_j\varepsilon^{-j}(1+V)^{2j}$ from the proof
of \eqref{eq:jets}. By convexity $V$ on the segment is at most
the larger endpoint energy. Both endpoint energies have
uniform exponential tails by the same proof.
For caps retain an exponentially small factor by H\"older,
since both endpoints are flat except on a set of probability
$O(e^{-cL})$. For a smooth occurrence split off
$\sqrt{w_A/C_0}$ into its coefficient for $C_0$ larger than
the incidence sum. The remaining test and gradient have
bounds $C\sqrt{w_A}$ with at most fixed powers of the range.
The incidence hypothesis of \eqref{eq:varrot} follows.
Consequently
\[
 \operatorname{Var}^{\perp}\partial_s U_s
     \le C\varepsilon^{-4}g^2,\qquad
 \mathbb E|\partial_s^2 U_s|\le C\varepsilon^{-2}g^2 .
\]
The latter bound follows from the chain rule and site moments,
summing squares of sums of $|G_e|$ on each list with its range
weight. At fixed volume differentiability follows by the zero
extensions of the wall factors and invertibility of the
covariance in the centering equations. Differentiating the
optimized integral twice gives precisely the first variance
minus $\mathbb E\partial_s^2 U_s$. The affine projection
accounts for the varying tilt. This bounds the quadratic
remainder in \eqref{eq:rot}.

We detail the linear term. At zero rotation and zero mass,
\begin{equation}\label{eq:rotlinear}
                    \|\mathbb E T\|_2^2\le C_\nu L^{C_\nu}\mathcal B_\nu .
\end{equation}
On a homogeneous periodic lattice reflect in the midpoint
of the edge $ij$. Put $(\iota u)_x=-u_{i+j-x}$.
Turn just this edge through a skew parameter $\theta A$.
In its original orientation the new row at $\iota u$ is
\[
 e^{\theta A}(-u_i)-e^{-\theta A}(-u_j)
                  =e^{-\theta A}u_j-e^{\theta A}u_i .
\]
All other rows transform by the usual permutation and
change of axes. The extended rule on independent increments
is equivariant, by the construction in
Section~\ref{sec:passes}, and the homogeneous averaging
mass is a polynomial in the flat Laplacian. Consequently
$U(\theta,\iota u)=U(-\theta,u)$. The centered law at zero
is invariant by uniqueness of the centering tilt. Thus
the expected derivative at this particular edge is zero,
including the contributions of terms rooted elsewhere.
This calculation concerns opposite rotations of the two
endpoints. The common rotation of an increment is treated
separately below.

To pass to the pinned graph use the stress summation of
Section~\ref{sec:mass}. First, for both kinds of matches,
the massive coupling gives rapid discrepancy for each
expectation. For terms of range $\le R^{1/2}$ separate the
site difference from the force difference, use the segment
derivative bounds and fourth moments, and absorb the factor
$r$ in the site norm by increasing the decay exponent. Use
the range tails for other terms. Second, for a set of changed
rows as in \eqref{eq:stressround}, each half derivative matrix
$N$ satisfies $N\preceq CK$ and
\[
 \operatorname{Var}(u^*Nu)
     \le C\mathbb E u^*N K^{-1}Nu\le C|J|r^{-4}.
\]
For a fixed test $T$, the derivative of its mean is
$-\mathbb E[(T-\Pi T)(\dot H-\Pi\dot H)]$, where $\Pi$
projects in the current $L^2$ law onto the affine functions
of the site variables. Indeed the differentiated centering
constraint removes the linear part of the score, and the
partition function removes the constant. Hence
\eqref{eq:varrot} and duality give exactly
\eqref{eq:stressround} for this array. At the last mass the
same reasoning gives the integrable bound
$C\sqrt{H(l)/l}$ of Section~\ref{sec:mass}, with $l^{-1}$
replaced by $Cn^4$ near zero. The same weighted summation
proves \eqref{eq:rotlinear}. If suppressed smooth terms
are restored linearly, write $a_e$ for their total derivative
bounds counted at $e$. Then $\sup_e a_e\le C$ and
$\sum_e a_e\le C\mathcal B_\nu$. Their summed energy has
variance $O(\sum_e a_e^2)$ by Poincar\'e. Use
\eqref{eq:varrot} for the covariance part of the derivative
and $Ca_e$ per edge for the direct expectation change.

Adding the stabilization costs $Cg^2$ in pressure at either
endpoint by site moments. It changes $\mathbb E T$ at the
flat endpoint by at most $Cg$ in norm, since
$\operatorname{Var}\|Su\|^2\le C l^{-1}\mathbb E\|Su\|^2
\le C l^{-1}g^2$ at mass $lS^2$. Use \eqref{eq:varrot} and
integrate $l^{-1/2}$. Thus the first derivative in the
stabilized pressure has magnitude bounded by
$C\varepsilon^{-2}g(g+C_\nu L^{C_\nu}\sqrt{\mathcal B_\nu})$.
Young's inequality gives the pressure bound.
For the stress change at either endpoint use the response
in $K$ for a normalized increment $h$. Factoring the difference
of squares gives
$|\partial_h\mathbb E\|Su\|^2|\le C l^{-1/2}g|h|$ at the
same mass. This integrates to $Cg|h|$. Along the path couple
the two optimizers, writing $v=\widetilde u-u$ so that
$\mathbb E v=0$ and $\mathbb E\|K^{1/2}v\|^2\le C|h|^2$.
In the difference of product tests write
\[
  \widetilde f_j\widetilde u_{i,l}-f_j u_{i,l}
       =f_jv_{i,l}+(\widetilde f_j-f_j)\widetilde u_{i,l}.
\]
For the first part subtract $\mathbb E f_j$ by centering and
use the trace bound for $N(f-\mathbb E f)$ in the proof of
\eqref{eq:varrot}. For the second integrate along the segment
of parameters and increments with velocity $z=(h,D_s v)$,
of expected squared norm at most $C|h|^2$. Here are the
details for the sum over tests. Write $c_j$ for the
coefficients of the product tests in
$\varepsilon^2\partial_s U_s$, after the splitting above.
Then $\sum c_j^2\le Cg^2$. Let $I_j$ be the coordinates
used by $f_j$ and put
\[
 a_{jp}=\left\|\widetilde u_{i(j),l(j)}
                \sup_{\rm segment}|\partial_p f_j|\right\|_2
                \quad(p\in I_j).
\]
We have $\sup_p\sum_{j:p\in I_j}|I_j|a_{jp}^2\le C$.
Indeed use fourth moments on both factors. The lower wall
costs at most $C\varepsilon^{-2}$ before multiplication
by $\varepsilon^2$. For the cap choose $c'$ smaller than
the decay exponent in the fourth moment norm. On a weak
occurrence of range $b$ an independent normalized argument
derivative leaves $C(1+b)^C w_A^{1/4}$ after both
normalizations. This is square summable with the incidence
and list size factors by \eqref{eq:clock}. Thus
\[
 \sum_p\left(\sum_{j:p\in I_j}|c_j|a_{jp}\right)^2
 \le C\sum_p\sum_{j:p\in I_j}\frac{c_j^2}{|I_j|}
 \le Cg^2 .
\]
Pairing with $(\|z_p\|_2)_p$ gives $Cg|h|$ for the second
part. No fourth moment of the coupling displacement is used.
This proves $|\partial_h\mathbb E\partial_sU_s|\le
 C\varepsilon^{-2}g|h|$ and hence the stress bound by integration.

On a complete torus the common rotation acts on increments
alone. Absorb its small row error in the gradient norm, so
there is no stabilization. All tests use increments and the
first variance in \eqref{eq:varrot} suffices. For $k\Lambda$
periods the expectation of the derivative at a step is fixed
in the skew representation of its stabilizer. For
$\sqrt2(1,1,0,0)$ the independent sign flips of coordinates
three and four leave only the first skew block, killed by
interchange of coordinates one and two. This proves vanishing
on every step. On other bounded-shape tori compare to these
symmetric tori at masses with $n\ge C d(r)$ on
a complete patch of radius $cn$. The rapid discrepancy
estimate applies there. Above this scale \eqref{eq:stressround}
gives cost $C(n/r)^2$ in norm per round. These radii
satisfy $r\ge cn/(L+\log(2n))^{D_1}$, so the sum is
at most $C(L+\log(2n))^{2D_1}$. Removing the last mass
costs at most $C\log(2+n)$ as before. The squared cost fits
the top cube $C_\nu L^{C_\nu}n^\nu$.
\end{proof}

In our applications \eqref{eq:gauge} gives $g^2\le C\delta E'/t$.
Since $\varepsilon^{-4}=t$, the term $C\varepsilon^{-4}g^2$ and
the squared stress error are $O(\delta E')$. The pressure bound
still contains $C_\nu L^{C_\nu}\mathcal B_\nu$. We will sum this
term over the geometric defects in Section~\ref{sec:cost}.

\section{The dilation and the free energy}\label{sec:master}
We now compare the entropy and expected energy of a trial measure
with the pressure of the regular packing. The first variation from
Section~\ref{sec:geom} enters once, at the end of the proof of
Proposition~\ref{prop:variational}.

We use $p_j$ in site units throughout. At a finite physical stopping
time $j$, let $H_j$ denote $t-4\log t$ plus the universal log
activity shifts of the preceding physical and auxiliary passes,
and $f_j(s)$ the infinite-volume log integral per site with
regular factors at $a(s)=1+s/t$, omitting $H_j$ and the translation
mode. Here $s$ varies near one.

\subsection{Choosing the dilation}

Hold the parameters from all previous integrations fixed. We first
show that
\begin{equation}\label{eq:dilscale}
 |f_j(s)|\le C,\qquad
              s f'_j(s)=4+O(e^{-cL})
\end{equation}
uniformly in $j$ for $s$ in the local interval about one.

Use a symmetric torus with $N$ sites, flat frames and
mean-zero displacement variables $u$. The centered tilt
vanishes by label translation symmetry. Write $F_N(s)$
for the finite log integral, and
\[
        g_e=2s+B_eu,\qquad z_e=sb+D_eu .
\]
The cap arguments are scalar components $z_i$ of the
specified images of $z_e$. All the weak terms together
are denoted by $\mathcal W$ evaluated on the $z_e$'s,
with the matrix arguments fixed. For a lower bound restrict
each $u_v$ to a small fixed ball before subtracting their
average, with one site initially fixed at zero. The
Jacobian to mean-zero coordinates is $N^{-2}$, since
in each scalar coordinate the projection of this
coordinate hyperplane has volume factor $N^{-1/2}$.
All lower and cap weights are one, and weak energies
cost at most $CN$. For the upper bound the centered
regular law has uniformly bounded second moments at
each site by \eqref{eq:regfun} and the mean-zero Sobolev
bound. More explicitly, for the dual of one coordinate
evaluation, \eqref{eq:korn} and the torus Fourier sum
give the squared bound
\[
      \frac C{n^4}\sum_{0\ne\theta\in
             (2\pi/n)\Z^4\cap[-\pi,\pi)^4}|\theta|^{-2}\le C,
        \qquad N=n^4 .
\]
Compare its entropy on the mean-zero subspace to a
standard Gaussian there. The energy is bounded below
by $-CN$, hence $|F_N|\le CN$.

To differentiate, make the substitution $u=s v$ in the
integral. The dimension is $4(N-1)$, each $g_e$ and
$z_e$ is multiplied by $s$ from its value at unit scalar
parameter, and no lattice or domain derivative is needed.
The zero extensions at the singular walls justify the
derivative at fixed $N$. This gives the exact identity
\begin{align}
 s F_N'(s)=4(N-1)-\mathbb E\left[
   \sum_e V'(g_e)g_e+\sum_i C_i'(z_i)z_i+
                         \sum_e\partial_e\mathcal W\cdot z_e\right].
                                               \label{eq:virial}
\end{align}
The first sum has mean absolute value at most
$C\varepsilon N$.
Indeed $V'$ is nonpositive, vanishes above
$\varepsilon$ and the individual mean absolute forces
are bounded. The cap sum costs $CNL e^{-cL}$ by
\eqref{eq:jets}. The last sum costs
$CNL e^{-cL^{7/2}}$ by the incidence and range estimates,
since $|z_e|\le CL$. Divide by $N$ and pass to the limit
using the uniform second derivative bound below.
Since $\varepsilon=t^{-1/4}$ this proves \eqref{eq:dilscale}.

To justify the derivative limit, note that the squared speed of the
scalar allowances is $12N\cdot 2^2=48N$. The remaining squared
speeds, with their weights in \eqref{eq:reghess}, sum to $o(N)$.
Thus $-C\le F_N''/N\le-c$. The difference quotient of $F_N/N$
over an interval of length $u$ differs from its derivative by
$O(|u|)$ uniformly in $N$. Passing first to the volume limit and
then letting $u\to0$ proves convergence of the derivatives. In
particular $f_j'$ is Lipschitz and $-C\le f_j''\le-c$ almost everywhere.

Put $p(s)=(H_j+f_j(s))/a(s)^4$. By \eqref{eq:clock},
$H_j=t-4\log t+O(e^{-cL^{7/2}})$. Differentiating and using
\eqref{eq:dilscale} gives, uniformly on the fixed interval about one,
\[
 p'(s)=4(1/s-1)+O(e^{-cL}+(\log t)/t),\qquad
 p''(s)=a(s)^{-4} f_j''(s)+O(1/t)
 \quad\text{a.e.}
\]
Thus $p$ is uniformly strictly concave for large $t$. Its unique
maximizer $s_j$ is interior and satisfies $|s_j-1|\le Ce^{-cL}$.
Writing $p_j=p(s_j)$, the stationarity equation gives
\begin{equation}\label{eq:cal}
 H_j+f_j(s_j)=p_j a_j^4,\qquad
 f_j'(s_j)=4(p_j/t)a_j^3,\qquad a_j=1+s_j/t.
\end{equation}

Let $\lambda$ be the homogeneous derivative in a lower allowance
and $\gamma n_b$ the total vector derivative at an edge, including
all its occurrences in caps and weak interactions, $n_b=b/2$.
These forms follow from the stabilizer calculation in
Section~\ref{sec:linear}. The regular estimates imply
$|\gamma|\le Ce^{-cL}$. Since each edge supplies
$2\lambda+\gamma n_b\cdot b=2(\lambda+\gamma)$ and there
are twelve edges per site, we obtain
\begin{equation}\label{eq:match}
                 \lambda+\gamma=(p_j/t)a_j^3/6 .
\end{equation}
This identifies the linear coefficient used in the introduction.

\subsection{The variational inequality}
We work with the two types of trial measure from
Section~\ref{sec:exchange} and with the corresponding measure on a
free box. We use the argument of \cite[Section 21]{H24}.
The geometric pins surround all deficiencies. On remaining edges
split the weights and call the complementary edges $J$. Fix their
endpoints as additional pins. Let $I$ be separated narrow rows
in otherwise regular regions, of widths $w_i$, with a free
endpoint. Let $\mathcal J$ denote the differential entropy
of a trial law on the remaining coordinates, plus all site
constants, minus the mean energy of regular factors off $J$,
the restored smooth terms and the translation cost when present.
Keep the hard restrictions on $J$. Write $Y$ for the mean placement
and
\[
 E=t\delta\#D+\sum_{e\in E_f\cup E_p}\psi(s_e),\qquad
 G=\tfrac12r^2|\overline u_{\rm far}|^2
\]
where $\overline u_{\rm far}$ is the trial mean of the remote
average about the selected translation in thermal units. Set $G=0$
when there are geometric pins or no anchor. Additional
temporary pins on a complete anchored torus leave the remote
Gaussian in place. For the auxiliary
comparison on a complete torus replace $E$ by
$\sum_e\psi(\sigma_e)$ from \eqref{eq:affine}, set $\Xi=0$
and use the accepted map $A=I+(S+\Omega)/t$ in common axes.
In this application take the tolerance in the numerical gate
small enough that $|n_b\cdot(S-I)b|\le2\|S-I\|_F$ lies
strictly inside the local scalar box of Section~\ref{sec:regular},
also after mesh enlargement. The skew part contributes zero
to this scalar and the vector offsets are bounded. Merely
taking $A=I+O(1/t)$ would allow vanishing lower allowances.
Denote by $F_*$ the
log normalization of the reference regular integral with its
translation Gaussian and common site constants.

\begin{proposition}[Free energy of the trial measure]\label{prop:variational}
Suppose the trial measure obeys the retained hard constraints, the
recorded intervals and the sign and chart conditions above. In a
comparison across an annulus take the inner and outer marginals as in
Proposition~\ref{prop:swap}. Then in the auxiliary and physical
comparisons, respectively,
\begin{align}
 \mathcal J-F_* &\le -c E-G-\sum_{i\in I}\log(1/w_i)
             +C(1+|I|+|J|),\label{eq:auxabs}\\
 \mathcal J-p_j V &\le -c(E+t V_{\rm void})-G
          -\sum_{i\in I}\log(1/w_i)
          +C(1+|I|+|J|+\Xi)+C_\nu L^{C_\nu}\mathcal B_\nu .
                    \label{eq:physabs}
\end{align}
In the second comparison, $V$ is the volume of the comparison
torus or the box, in site units. The set counted in
$\mathcal B_\nu$ uses only the geometric pins, the free boundary
if present and the top scale. The pins introduced for $J$ are
integrated back into the trial measure in the proof. In a free box add a boundary error
$O_t(|\partial\Omega|)$.
\end{proposition}

\begin{proof}
For the boundary error in a box periodically repeat the
witness after padding it by an empty strip wider than the fixed
chart radius. The lists are unchanged and the added volume only
costs a boundary term. In a physical annulus $p_j V$ can be
replaced by $F_*$ for the ideal torus at additional cost
$C_\nu L^{C_\nu}r^\nu$. Use \eqref{eq:cal} and the pressure
comparison \eqref{eq:massmain} with just the top box.
The logarithm of the translation factor $(2\pi N/r^2)^2$
computed in Section~\ref{sec:bridge} is absorbed in this error.

We distinguish the geometric pins from the additional pins at
endpoints of marked edges. Every site, including every pin, contributes
its site constant. In the physical comparison we may now omit smooth
terms whose enlarged determining sets, including paths to their
frame origins, meet the geometric pins. For a term of range $b$,
at most $C(1+b)^4\#D$ roots are affected, in addition to a boundary
strip in a box. The sum of absolute bounds with this range factor is
finite by \eqref{eq:clock}. Applying the same convention on the
reference side costs at most $C\#D$ and the stated boundary error.
This is done only in the trial bound after the exchange. No interaction
across the prescribed trace has been omitted from $Z_{\rm id}$.
In particular this convention gives us frames on every path used below.
We keep the smooth terms involving additional pins.

The empty box configuration satisfies \eqref{eq:physabs} directly
for $c$ small, since $p_j/t\to1$. A nonempty packing in a free box
has a deficient site at a maximum of any nonzero linear functional,
since a full star contains a step of strictly positive projection.

The mean on an unmarked edge obeys
the tangent inequality by convexity. On a marked edge the
endpoints are fixed. Relative to an admissible sample, increments
with a moving endpoint change by $O(L/t)$, hence the signed
fits persist to accuracy $O(\delta)$. After exchange, the far
exterior mean is within $O(r^{-40})$ in thermal units of the
prescribed map by the bounded second moment there and omission
of probability $O(r^{-80})$. This allows the use of the
comparison map in \eqref{eq:gauge} with a bounded extra cost.

Write $E'=1+E+\Xi$ and $q=|I|+|J|$. A reference displacement
row is $Q_e^{\mathsf T}(u_y-u_x)$, with scalar and vector offsets
$(2s_j,s_j b)$ in the physical case, and
$(n_b\cdot t(A-I)b,t(A-I)b)$ in the auxiliary case.
Denote these reference offsets by $(c_e,z_e^0)$. Let
$d_e=t(Q_e^{\mathsf T}D_bY-b)-z_e^0$. In the physical case
increase the lower offset by $\widehat h_e=s_e$. This dominates
the projected change. In the auxiliary case use
$\widehat h_e=n_b\cdot d_e$ except on $J$, where one uses
$\sigma_e$. In the axes of the frame $Q_0$ of the current candidate set
$q_e^0=t(Q_0^{\mathsf T}D_bY-Ab)$, with $A$ expressed in those
axes.
Then $d_e=q_e^0+O(r^{-1000})$ in these axes. We have
\[
 |\sigma_e-n_b\cdot q_e^0|\le C(|q_e^0|+|q_e^0|^2)/t,\qquad
 \sum_e|q_e^0|^2/t
 =\sum_e(2|Ab|\sigma_e+\sigma_e^2/t)\le C\delta E .
\]
The first bound follows on expanding the norm at $Ab$,
whose unit direction differs from $n_b$ by $O(1/t)$.
For the identity square the two lengths and sum, using
$\sum_{e\parallel b} q_e^0=0$ in fixed affine periods.
The final inequality follows from \eqref{eq:affine} and
$|\sigma_e|^2/t\le C\delta\psi(\sigma_e)$.
Consequently, with $d_e^0=\sigma_e-n_b\cdot q_e^0$,
\[
 \sum_{e\in J}|d_e^0|\le C(|J|+\delta E),\qquad
 \sum_e\psi(d_e^0)\le C\delta E.
\]
For the first use $|q|\le 1+|q|^2$ on $J$. For the second
use $C|q|^2/t^2$ on $|q|\le1$ and $C|q|^2/t$ elsewhere.
No first power of a small increment was summed over the
entire torus.

\paragraph{Restoring the additional coordinates.}
Let $P_J$ be the set of endpoints of $J$ other than the
geometric pins. At present the trial law has a density only
in the remaining free coordinates. For each $i\in I$ choose
a free endpoint outside $P_J$ and use its coordinate along
the signed unit direction of the row, including for a cap. These axes
are orthonormal by separation. Write $U_\parallel$ for these
scalar coordinates and $U_\perp$ for the other coordinates in
an orthonormal basis.
At fixed $U_\perp$ the opposite endpoints are fixed and $U_\parallel$ is
confined to a box of volume at most $\prod_i w_i$.
Use the full interval widths here. Fixed factors in those
widths cost at most $C|I|$ in the estimate.

Use independent centered uniform noises $Z,Z_{P_J}$ in unit
cubes of dimensions $|I|,4|P_J|$, independent of the trial.
As in \cite[Section 14]{H24}, the entropy gain satisfies
\begin{align*}
 &\mathrm h(U_\parallel+Z\mid U_\perp)-\mathrm h(U_\parallel\mid U_\perp)+\mathrm h(Z_{P_J})\\
 &\qquad\ge\ \mathrm h(Z)-\sum_{i\in I}\log w_i
 \ =\ \sum_{i\in I}\log(1/w_i).
\end{align*}
Indeed condition also on $U_\parallel$ in the first term. All volumes
here are in thermal coordinates. Each site of $P_J$ is restored
just once, even at a common endpoint. The resulting law has
a density on the whole space used in Section~\ref{sec:regular}
with just the geometric pins, or on all site coordinates
when a translation Gaussian is retained. These additions
preserve the mean placement and touch at most $Cq$ edges.
Take for the remote
average a fixed set of $\asymp r^4$ labels a distance
$\ge cr$ beyond all exchanges, in the untouched exterior.
For a remote penalty present on the trial side its expected
increase is at most $C r^2 q/r^8$ by independence. After
subtracting the mean placement, this quadratic penalty
is the sum in expectation of $G$ and its centered
counterpart. If geometric pins are present we may drop
the entire penalty in the upper estimate. In that case
the translation normalizer on the ideal side is included
in the stated top-scale cost.
On all touched edges add a fixed large clearance to $\widehat h_e$
to obtain $h_e$, and widen caps to $5L$ at both ends of the
comparison. Use cap changes $k$ given by projections of $d_e$ off
$J$, zero on $J$. Thus the touched hard walls and caps are flat
on the centered noisy law. On $J$ this uses the bound
$c_e+\sigma_e\ge-C/t$ in the affine case. Untouched lower
weights can only increase. A smooth term $T$ of norm bound $w_T$
uses the shifts $d_e$ and $t(Q_*^{\mathsf T}Q_v-I)$ in its
patch. The latter are the matrix arguments of the polar extension
in Section~\ref{sec:passes}, with $Q_*$ at the center of this
particular patch. Set components of absolute value above one to zero, giving
$l_T$ from the original $l_T^0$. The elementary estimates are
\begin{align*}
 \sum_e\psi(h_e)&\ge c\sum_{E_f}\psi(s_e)-C(1+q)-o(1)E',\\
 \sum_e|\min(c_e+h_e,C_0)-c_e|^2&\le C(E'+q),&
 |k|^2&\le CL E',\\
 \sum_T\big(w_T^{1/2}|l_T|^2+w_T|l_T^0-l_T|\big)
      &\le Ce^{-cL}\log(2+t)E'.
\end{align*}
Here is the accounting. In the auxiliary case replace the
sum over $E_f$ in the first line by $E$. This follows from
the preceding two error bounds, the $O(r^{-1000})$ errors,
and $\psi(v+w)\le C(\psi(v)+\psi(w))$. In both cases adding
fixed clearances costs $Cq$ by the Lipschitz bound for $\psi$.
For $c_e$ in the base interval and $c_e+h_e>0$,
\[
      |\min(c_e+h_e,C_0)-c_e|^2\le C\psi(h_e) .
\]
Before adding clearances the sum of $\psi$ of the chosen
shifts is also bounded above by $CE'$ by the same estimates.
On unmarked edges all cap arguments of the actual mean are
bounded by $L$, by convexity. Hence $|d_e|\le CL$ there.
Apply the clipped increment estimate at height $CL$ in
\eqref{eq:gauge} or \eqref{eq:affine} to obtain the cap
bound. This is why the full vector on a marked edge is not
used as a cap shift.

For a scalar component $u$ of a smooth argument and
$v=u\mathbf1_{\{|u|\le1\}}$, we have
$|v|^2+|u-v|=\psi(u)$. For a relative frame use a path
of length $m$ to the anchor. Orthogonality gives the
bound by a sum of $m$ neighboring differences, and
convexity of $\sqrt{1+x^2}-1\asymp\psi(x)$ bounds the
cost of that sum by $Cm$ times the sum of the individual
costs. Absorb all fixed powers of the range in the summable
weights. The dyadic sum of \eqref{eq:gauge} or
\eqref{eq:affine} up to height $Ct$ costs at most
$C\log(2+t)E'$. In the auxiliary setting each relative
frame change has size $O(r^{-1000})$ and there are $O(r^4)$
rows. This proves the last estimate, whose right side is
$o(E')$ since $\log t=L^{40}$.

To apply Proposition~\ref{prop:reg} with many weak arguments,
write the weak energy as a function of the common random
increments $y$ and deterministic blocks $p_T$,
\[
               \sum_T W_T(L_T y+z_T^0+w_T^{-1/4}p_T).
\]
Omit identically zero terms. The map $L_T$ reads the required
increments, padding by zeros in matrix positions. Its entries
and the number of input and output coordinates per term are
bounded by fixed powers of the diameter plus one. The actual
shift in $p_T$ is $w_T^{1/4}l_T$. Each first partial costs at
most a polynomial in the diameter times $w_T^{3/4}$ per term.
The analogous bound for the absolute row and column sums of
the Hessian uses $w_T^{1/2}$. Summing over occurrences by
\eqref{eq:clock} gives $\omega=o(L^{-7})$, even for independent
shifts, by the row and column norm test. In particular the last
elementary estimate uses exactly the squared norm of the
normalized weak shifts. This same normalization is used in
the stress comparisons.

Apply the centered variational inequality to the new law.
The enlarged widths change the centered reference integral and
the squared normalized slope difference by $O(e^{-cL}q)$.
For the first assertion integrate the cap derivative in log width,
using the cap tail bound. For the second apply the bounded
Hessian estimate to the difference along a small multiple of
its normalized gradient, uniformly over the enlarged local box.
Normalization here weights scalar offsets by one, cap offsets
by $e^{-c'L}$ for small $c'>0$ and weak arguments by $w_T^{1/4}$,
with slopes scaled inversely. The direction used here is
admissible even if the number of changed widths is large.
Indeed in the original coordinates the step on each scalar
allowance is bounded by $C$ times its step multiplier, on
each cap by $Ce^{(2c'-c)L}$ times that multiplier, and
on a weak block by a fixed polynomial in its range times
$w_T^{1/2}$ times the multiplier. These follow from the
individual first derivative bounds for both width choices.
Take $2c'<c$. A sufficiently small fixed multiplier now
works in the whole box. With either sign available, Taylor's
inequality bounds the squared normalized gradient of the
difference by a constant times its uniform absolute bound.
For clarity let $F^+$ be the base pressure after the indicated
widenings, with lower, cap and weak derivatives $\lambda^+$,
$\beta^+$ and $\zeta^+$. Write $p_T=w_T^{1/4}l_T$ and
$x_e=(c_e+h_e-C_0)_+$. Use the centered noise law as a
competitor at the shifted parameters. Equivalently its
entropy minus energy is bounded above by that log integral
at every tilt because its mean vanishes. In particular the
direction of comparison is
\[
 \mathcal J+G+\sum_{i\in I}\log(1/w_i)
 \ \le\ C(1+q)+o(1)E'+\text{site constants}
       +F^+(h,k,p).
\]
Here the tilted log integral on the right is optimized and
the arguments denote shifts from the base. If the chart is
complete and anchored it contains the centered translation
normalizer on both base and shifted sides. The possible
noise changes of the smooth terms cost $O(q)$ by the
incidence sums. The weak shifts discarded in clipping cost
$o(1)E'$ by the last of the three estimates above.
On every untouched unmarked row the shifted scalar allowance
is at least the sample's mean tangent clearance. On a
touched unmarked row the actual cap projection before
centering is within $L$, so even after bounded noise it
lies in the flat region of the widened cap. Both endpoints
on $J$ fluctuate only by the new bounded noises and we used
$k=0$ there. All target offsets are therefore admissible
in \eqref{eq:tangent}. Applying that estimate gives
\begin{align*}
 F^+(h,k,p)-F^+(0,0,0)
 &\le \lambda^+\cdot(h-x)+(\lambda_0/2)\sum_e x_e\\
 &\quad+\beta^+\cdot k+\zeta^+\cdot p
           -c\sum_e\psi(h_e)+o(1)E'.
\end{align*}
For the homogeneous lower slopes $\lambda^*_e\ge\lambda_0$,
\[
 \lambda^+\cdot(h-x)+(\lambda_0/2)\sum_e x_e
 \le \lambda^*\cdot h+(\lambda^+-\lambda^*)\cdot(h-x)
                        -(\lambda_0/2)\sum_e x_e .
\]
In particular only $h-x$ is paired with a stress error.
Its squared norm is at most $C(E'+q)$, even when a marked
contact has a gap of order $t\delta$ in thermal units.
The normalized squared costs for $k,p$ are $o(1)E'$.
The three estimates and Young's inequality thus allow
replacement by homogeneous slopes at cost
\[
 \eta E'+C_\eta(1+q+\mathcal R),\qquad
 \mathcal R=
 \begin{cases}
  1&\text{in the auxiliary case},\\
  C_\nu L^{C_\nu}\mathcal B_\nu+o(1)E'&\text{in the physical case}.
 \end{cases}
\]
To see which pins enter the physical error, recall that the
independent noises have already restored the variables at the
additional pins. Widening the caps affects $O(q)$ rows on this
same graph. We now apply Propositions~\ref{prop:mass} and~\ref{prop:rot}
at homogeneous offsets, setting all explicit relative frame
arguments to zero. At this step the rotations occur only in
the random increments. Thus $\mathcal B_\nu$ sees only the
geometric collar, the free boundary and the top scale.
On a pinned graph $\varepsilon^{-4}g^2=tg^2\le C\delta E'$ by
\eqref{eq:gauge}. On a complete torus use the common axes form of
Proposition~\ref{prop:rot} with $H_e=\log(Q_e^{\mathsf T}Q_0)$.
The last estimate of Section~\ref{sec:gauge} gives
$t^2\sum_e|H_e|^2\le C\Xi$, hence $\varepsilon^{-4}g^2\le C\Xi/t$.
The terms omitted at geometric pins have
the same bound for the squared stress error as for the pressure
error, by the last argument in the proof of
Proposition~\ref{prop:mass}. In the auxiliary
case the base with rotated random rows uses the common
offsets $(c_e,z_e^0)$ and zero relative frame arguments.
Here is a direct comparison that works also at nonscalar $A$.
In particular it needs no stabilizer cancellation for these
offsets. Interpolate the rotations of the random rows to
the common frame as in \eqref{eq:tiltsmall}, keeping all
deterministic arguments fixed. Even with arbitrary common
perturbations of these arguments in the doubled local box,
a capped difference has size $O(L)$ and its rotation has
speed $O(Lr^{-1000}/t)$. The mean absolute forces and the
summed weak bounds are uniform there. Hence the log integrals
differ by at most $Cr^{4-1000}$ throughout that box.
This also bounds the \emph{squared} normalized stress
difference by $Cr^{4-1000}$. Indeed let $D$ be the difference
of log integrals in normalized parameters and $v=\nabla D(0)$.
The same component bounds as for widening the caps allow
a fixed small step $\theta v$ from zero, uniformly in the
number of rows. The bounded normalized Hessians give
\[
  2\sup|D|\ \ge\ D(\theta v)-D(0)
                \ \ge\ (\theta-C\theta^2)|v|^2 .
\]
This compares the base to the homogeneous integral on the
same torus, whose slopes are constant on each oriented
step by translation of labels. The actual $F_*$ in
\eqref{eq:tiltsmall} also has the offset
changes $(Q_e^{\mathsf T}Q_0-I)tAb$ and their normal projections,
as well as relative frame arguments. They are $O(r^{-1000})$
each. Integrating the local first derivative bounds, with
the summable incidence weights for weak terms, costs only
$O(r^{4-1000})$ in log integral. This last change is needed
only for the value of the reference integral. The tangent
estimate starts from the common offsets, as $d_e$ already
contains the entire change in mean.
Undo the fixed extra clearances for $O(q)$ and restore
the weak and marked cap linear shifts at cost
$o(1)E'+O(q)$. For the marked cap part this uses
\[
 e^{-c L}\sum_{e\in J}|d_e|
   \le C e^{-c L}\big(|J|+\log(2+t)E'\big),
\]
by the same clipped bounds. In the auxiliary case all
explicit frame arguments cost $O(1)$ in total. Replace
$d_e$ by $q_e^0$ throughout at the same cost, and replace
$\sigma_e$ on $J$ by $n_b\cdot q_e^0$ at cost
$O(|J|+\delta E)$. The remaining linear expression has
the form
\[
       \sum_{b\in\mathcal S} v_b\cdot
                        \sum_{e\parallel b}q_e^0=0 ,
\]
with $v_b$ independent of the initial vertex of the bond.
This proves \eqref{eq:auxabs}.

For the physical case write $G_e=\log(Q_i^{\mathsf T}Q_k)/2$
on a local path. The explicit relative matrices have expansion
$2t\sum G_e+O(t(\sum |G_e|)^2)$ by telescoping products of
orthogonal matrices. Remainders cost
$Ce^{-cL}t\sum_e|G_e|^2=o(1)E'$ by the range moments.
Indeed bound the product remainder by summing
$\|e^{2G_e}-I-2G_e\|\le C|G_e|^2$ and the products of
two first differences, keeping the other factors orthogonal.
Choose paths equivariantly by averaging over all images
under the finite point group. At a fixed edge collect all
linear skew contributions in the homogeneous lattice.
The inversion in its midpoint is an affine symmetry.
It pairs the occurrences and reverses the direction of the
edge, while conjugation by $-I$ fixes every skew matrix.
The linear functional on this edge is thus its own negative.
This cancellation can be made at each range separately.

For range $b$ the remaining terms are those with missing
occurrences near geometric pins or a boundary. There are
at most $C(1+b)^4\#D$ affected rows besides the boundary
strip. This bound also covers the vector contributions
missing from the homogeneous derivative. A coefficient
on a row of $d_e$ or $tG_e$ is bounded by its range weight
times a fixed polynomial in $1+b$. Charge the constant in
$|x|\le1+\psi(x)$ just on the affected rows and use the
summed increment bounds on the other part. Range summability
gives $O(\#D)+o(1)E'$ and the allowed boundary cost.
The remaining
linear term is
\[
 \sum_{E_f}(\lambda s_e+\gamma n_b\cdot d_e)
        =(p_j/t)(a_j^3/6)\sum_{E_f}s_e+o(1)E'.
\]
Indeed with $v=tQ_e^{\mathsf T}D_bY=2ta_j n_b+d_e$,
\[
 0\le s_e-n_b\cdot d_e=|v|-n_b\cdot v
                  \le \frac{|d_e|^2}{4ta_j} .
\]
The last inequality follows by subtracting
$(|v|-2ta_j)^2$ from $|v-2ta_j n_b|^2$. Taking $H=Ct$
in \eqref{eq:gauge} gives $\sum |d_e|^2\le Ct E'$.
It is the factor $|\gamma|\le Ce^{-cL}$ on this error
that gives $o(1)E'$. The remaining coefficient is
$\lambda+\gamma$ by \eqref{eq:match}.
The activity and reference part is $N p_j a_j^4$ up to
$O(\#D)+\mathcal R$ and the translation contribution.
Multiplying \eqref{eq:mean} by $p_j/t$ cancels precisely the
linear term and supplies both the pinned energy and the
defect and void costs. Choose $\eta$ small and then $t$ large.
This gives \eqref{eq:physabs}.
\end{proof}

\section{The cost of defects}\label{sec:cost}

The negative terms in Proposition~\ref{prop:variational} must pay
both for the positions of the pinned points and for the number of
ways of specifying the defects. We first integrate the additional
pins, then estimate the cost of a failed test and finally count
the possible records. We use the component construction of
\cite[Section 20]{H24}. A sector specifies the graph, marks and
discrete test records still to be integrated. A prefix refers to
the surviving objects born before a specified time. The number of
defects along a history need not be monotone.

\subsection{Integration of the additional pins}
Put $\widehat E=1+E+\Xi+G$. We retain the translation
penalty $G$ because a gradient bound alone leaves the mean
undetermined on a complete torus. For each complementary
edge at least one endpoint was originally free. Call such an
edge large if $|t(D_bY-Q_e b)|\ge c_1 L$ for some fixed
$0<c_1<1/2$, and a shell edge otherwise. Its endpoints now
have their actual positions. A shell edge satisfies
\begin{equation}\label{eq:shell}
 -CL^2/t\le (Q_e b/2)\cdot t(D_bY-Q_e b)\le t^{-1/4}.
\end{equation}
The first inequality is obtained by squaring the hard constraint.
In this range the cap is flat, so positive complementary weight
requires the second. Use this alternative also when one endpoint
is a geometric pin.

For a fixed small $c>0$, uniformly in the new pin list $J$ and
its types, the integration over the new thermal coordinates
$z$ satisfies
\begin{equation}\label{eq:pincost}
 \int\sup_{Y:\,tY_{\rm new}=z}e^{-c \widehat E(Y)}\,dz
       \le\exp\{C|J|\log\log t-c'|J_s|\log t\},
\end{equation}
where $J_s$ is the set of shell edges. Indeed compare with
the fixed reference placement, using the two-map estimate
before \eqref{eq:gauge}. The components $q_i$ of $Du/\log t$
on the simplices, with a penalized mean appended if present,
satisfy $\sum\psi(q_i)\le C\widehat E$. Every new coordinate divided
by $\log t$ is affine in this list with bounded row norm, by
point evaluation after subtracting the mean or fixing a pin.
The reference is fixed before any of the pin coordinates
are integrated. In a pinned component, extend the physical
interpolant of the difference by zero and use the
point-evaluation bound of Section~\ref{sec:linear}. On a
complete torus subtract its spatial average first. A remote
average in the translation penalty is a convex combination
of site values and hence differs from that subtracted constant
by at most the same bound. Thus one may use the remote average
itself as the additional coordinate. Each evaluation on the
range of the combined linear map has bounded Euclidean dual
norm. Extend by orthogonal projection on this range.
For any $k$ such rows $T$ one has
\[
  \int_{\R^k} \sup_{Tq=x}e^{-c_2\sum_i\psi(q_i)}\,dx\le C_{c_2}^k .
\]
Here is a direct proof, including for dependent rows.
Let $X$ have independent coordinates of common density
proportional to $\exp(-c_2(\sqrt{1+s^2}-1))$ and write
$f$ for its joint density. Each row has bounded norm,
so $\mathbb E|TX|^2\le Ck$. Thus the ball $B$ about
zero of radius $C'\sqrt k$ has
$\Pr(TX\in B)\ge1/2$ and $|B|\le C_3^k$.
The second difference of $\sqrt{1+s^2}$ under shifts
$\pm a$ is at most $\min(a^2,2|a|)\le 2\psi(a)$.
By the arithmetic-geometric mean,
\[
       \tfrac12(f(v+q)+f(v-q))
                  \ge f(v)e^{-c_2\sum_i\psi(q_i)} .
\]
For $Tq=x$ integrate on $Tv\in B$. The two translated
probabilities agree by symmetry. Consequently
\[
       \sup_{Tq=x} e^{-c_2\sum_i\psi(q_i)}
                   \le 2\Pr(TX\in B+x).
\]
Use zero for an empty fiber.
The integral of the right side is $2|B|$ by Fubini.
Scaling back costs at most $C\log t$ per retained coordinate.
Choose a matching containing a fixed fraction of the shell
edges. Drop the normal coordinate at one originally free
endpoint of each matching edge and integrate these coordinates
last in the bound on each fiber. The remaining intervals
have lengths $O(t^{-1/4})$ by \eqref{eq:shell}, independently.
This gives \eqref{eq:pincost}. Equivalently first fix
all the other coordinates, including the opposite endpoint
of every matching edge. On that slice the allowed set of
omitted coordinates lies in a rectangle of the stated side
length. The supremum estimate uses just the retained linear
rows and is constant on the slice, so no regularity of a
choice of maximizing mean is required.

\subsection{Cost of a large vector}
Let $J_v$ denote the large edges. Among those with both endpoints
originally free take a disjoint family of $n_L$ available material
balls of radius $L$, centered at one of their endpoints. Require
the full stencil and oscillation of $tQ$ at most one in the ball.
Then
\begin{equation}\label{eq:large}
                    L|J_v|+L^4 n_L\le C \widehat E.
\end{equation}
The first term follows by clipping at $L$ in \eqref{eq:gauge}
or \eqref{eq:affine}, since the reference steps differ from
$Q_e b$ by $O(1/t)$.

For the second term take the concentric ball of radius
$s=\beta L$ with $\beta$ small and fixed. Write $A=aI$ in the
physical comparison and use the actual affine reference $A$
in the auxiliary comparison. Put
\[
 f_A=t\operatorname{dist}(DY,O(4)A),\qquad
 f=t\operatorname{dist}(DY,aO(4)).
\]
In the auxiliary comparison take $a=1+1/t$.
By \eqref{eq:cross} and the simplex estimate following
\eqref{eq:affine}, the integral of $\psi(f_A)$ is controlled
by the energy on the cells meeting the ball. If this integral
exceeds $s^4$ we have the desired cost on this ball. Otherwise
$\int f_A\le Cs^4$, since $x\le C(1+\psi(x))$ for $x\ge0$.
Only now use $f\le f_A+t|A-aI|\le f_A+C$. We obtain
$\int f\le Cs^4$ and $\sup_{B_{3s/4}}f\le Cs^4$ by the lower
bound on simplex volumes. For the affine fit $aQx+b_0$ of
\eqref{eq:bandfit} on $B_{3s/4}$, the residual
$v=t(Y-aQx-b_0)$ satisfies
\[
        \sum_{x\in B_{s/2}}|v(x)|\le Cs^5,\qquad
        \sup_{B_{s/2}}|Dv|\le Cs^4 .
\]
The latter follows by the squared rigidity estimate and
$\int_{B_{3s/4}} f^2\le Cs^8$. On steps in the inner third,
squaring $|D_bY|\ge2-C/t$ gives
\[
                   (Qb/2)\cdot D_bv\ge-C-Cs^8/t\ge-C'.
\]

The steps outside any proper subspace spanned by steps still
span $\R^4$, by the subgroup fact in Section~\ref{sec:linear}
applied to a normal. Since there are finitely many such spaces
and the step set is symmetric, a step outside the current
span has projection at least $c|v(x)|$ in the form
$(Qb/2)\cdot v(x)$ for a suitable choice of $b$. At either
central endpoint choose such a step and take from 1 to
$\lfloor s/80\rfloor$ steps in that direction. Repeat for a
total of four independent directions, choosing again at the
start of each run. The final norm is at least
$c^4 |v(x)|-Cs$ by the last inequality. The number of distinct
endpoints is at least $c's^4$, since any ordered list of
directions and endpoint determines all four lengths, and
there are at most $24^4$ lists. The sum bound gives
$|v(x)|\le C_0s$ at both central endpoints, with $C_0$
independent of $\beta$.

Choose $\beta$ so small that $2C_0s<c_1L/4$. Thus
$t|(Q-Q_e)b|\ge c_1 L/2$ there. The sum bound rules out at
most $C\beta s^4$ translates of the edge in the inner quarter
by a residual larger than $c_1L/16$ at either end. There are
at least $cs^4$ potential translates by bounded covering radius.
Decrease $\beta$ once if necessary. With $tQ$ oscillation at
most one, $c's^4$ edges contribute $\ge c''L^2$ each to
the clipped sum. The costs used on disjoint balls are disjoint,
so the sum bound divided by $L$, together with the integral
in the first alternative, proves \eqref{eq:large}. This
four-dimensional calculation is where the change in
\eqref{eq:resource} pays for recording a whole cluster.

\subsection{Costs for rejection records}

\paragraph{Separation of the measurements.}
For each procedure separately, keep one realization of the
graph. In the physical procedure use a witness at the
geometric pins, before relaxing any restrictions on the
remaining positions. In the auxiliary procedure work on the
fixed graph with the occupations left by
Lemma~\ref{lem:weighted}. We use the following fact about
\emph{prefixes of the final record}. If $T_l$ is the set
of triggers at level $l$ in these prefixes, then
\[
                          T_l\subset T_{l+1}.
\]
Indeed deficiencies and surviving initial marks are fixed.
A surviving ordinary certificate is added after its own pass.
An inserted footprint is added at its prescribed activation
and is never subtracted. Overlap takes the union. A protected
band affects the permission to make a move and by itself
adds no trigger. This monotonicity would in general be false
along the forward sample path, where erasures occur.

For an earlier retained rejection take a core trigger $x$.
Its whole determining band, with an extra buffer of width
$c r_i$, lies within $C R_i$ of $x$ in the witnessing
placement, and is reached by bounded length steps on a full
chart from the inner annulus. For the auxiliary procedure
the trigger itself belongs to the chart. At a later retained
test of grade $l$, $x$ still triggers. It is at distance
at most $1.05 r_l$ from the new center or outside its clear
band through $.96 R_l$. In either case the earlier region
misses the measured regions of this test, with a gap
at least $c' r_l$, since $R_i/r_l\le C_R/B$. This applies
both to the windows and to the separate auxiliary band near
$2\mathcal K r_l$. At equal levels use separation of the
classes. For the fixed graph the same conclusion follows
in the developed neighborhoods, which contain every site
in the corresponding buffered physical bands by coverage.
In particular the distance between the measured sets in
the list graph has the same lower bound up to a fixed
factor, since each listed step has bounded length. The
argument concerns vertex sets, so the disjointness persists
when the free positions change. Between the two procedures
we shall allow intersections.
We use the exchange and failure tests of
\cite[Sections 13--14]{H24}. The next estimate separates the
control of rotations from the comparison of the radial increments.

\begin{lemma}[Displacements on an annulus]
Let $D$\label{lem:annular} be one of the buffered annuli of radius comparable to $r$,
and $u$ a vector field on its lattice sites. Put
\[
 E_D=\sum_{e\subset D}\psi(n_b\cdot D_bu),\qquad
 J_D=E_D+r^4\chi_1(B_D).
\]
Here $n_b=b/2$ and $B_D$ is the skew part of the affine
least-squares gradient on the measurement band inside $D$,
as in Section~\ref{sec:gauge}. With a proportional buffer,
\begin{equation}\label{eq:annular}
 J_D\le C\left(E_D+\sum_{e\subset D}\chi_1(D_bu)\right).
\end{equation}
The constant depends only on the shapes and buffers.
\end{lemma}
\begin{proof}
Take three nested annuli with proportional gaps inside the
clear band, using $D$ for the outermost. The innermost
contains the measurement band. Use the middle one for
the support of a cutoff $\gamma$ with gradient $O(1/r)$,
equal to one on all simplices meeting the innermost annulus.
Include in $D$ the fixed stencils of all simplices meeting
the support. Write
$v=u-\bar u-B_D(x-\bar x)$, with averages taken over the
measurement band. The kernel estimate in
Section~\ref{sec:gauge} applies on the middle annulus with
these same averages. Its row and column sums are $O(r)$.
Thus Jensen's inequality applied to $|x|^2/(1+|x|)$,
comparable to $\psi(x)$, gives $\sum\psi(v/r)\le C E_D$
there. By interpolation, the product rule and the local
contact identities, the compactly supported field $w=\gamma v$
satisfies
\[
             \int \psi(\operatorname{sym}Dw)\le CE_D .
\]
Use $\Delta w=2\operatorname{div}\operatorname{sym}Dw-
\nabla\operatorname{div}w$ and the clipped Riesz estimate
of Section~\ref{sec:bridge} at height one. The result is
$\int\chi_1(Dw)\le C E_D$. On the inner annulus $Dw$
is constant on each simplex and $D_bu-B_D b=Dw\,b$
on its contact edges. Each such simplex has volume bounded
below and is needed a bounded number of times. Hence
\[
          \sum_{e\ {\rm inner}}\chi_1(D_bu-B_D b)\le CE_D.
\]
There are at least $cr^4$ complete stars in this annulus.
Since the steps span, $\chi_1(B)\le C\sum_{b\in S}\chi_1(Bb)$
for every matrix $B$. Sum this estimate at these stars and
use $\chi_1(x+y)\le2\chi_1(x)+2\chi_1(y)$ to obtain
\eqref{eq:annular}.
\end{proof}

Apply the lemma to the thermal displacement of the mean
placement after subtracting the test map and annular mean.
As in the comparison of \cite[Section 8]{H24}, we claim
for disjoint enlarged bands that
\[
            \sum_D J_D\le C\widehat E+C\sum_D r_D^{4-200},
\]
allowing the squared rounding cost in $\Xi$.
In a physical comparison use $a=a_j$ and put
$q=t(Q_e^{\mathsf T}D_bY-ab)$, $p=s_e$. In an auxiliary
comparison with affine reference $A$ use the common axes
and put $q=t(D_bY-Ab)$, $p=\sigma_e$. In both cases the
caps and passage to the mean give $|q|\le CL$ on a clear
band. The length expansion and $A=I+O(1/t)$ give
\[
 |p-n_b\cdot q|\le C(|q|+|q|^2)/t,\qquad
 \psi(p-n_b\cdot q)\le C L^4 t^{-2}\chi_1(q).
\]
For the second inequality separate $|q|\le1$ and
$1<|q|\le CL$. Thus both terms of \eqref{eq:annular}
can use the same height one estimate. More precisely, if
$\Delta_e=D_bu-q$, then
\[
  \psi(n_b\cdot D_bu)+\chi_1(D_bu)
       \le C\big(\psi(p)+\chi_1(q)+|\Delta_e|^2\big).
\]
Sum using \eqref{eq:gauge} or \eqref{eq:affine}. At a
physical test the net rotation is the assigned frame and
has been charged in $\Xi$. The earlier dilation costs
\[
 \sum_{e\subset D}|\Delta_e|^2\le C(r_i^p)^4|s_i-s_j|^2
             \le C(r_i^p)^4 e^{-c m_{h(i)}^a}
             \le C(r_i^p)^{4-200}
\]
by \eqref{eq:drift} and \eqref{eq:clock}. On a clear
auxiliary band in a physical comparison the mask makes
the constant test rotation differ from the edge frames
by $O(r^{-1000})$ in thermal units. In an affine comparison
the test uses the axes of its own center. The current mask
bounds the thermal change from common axes by the same
$O(r^{-1000})$ throughout each earlier band. In both cases the
test gradient can be rounded with thermal error $O(r^{-100})$,
so the cost per band is at most $Cr^{4-200}$. This proves
the claim.

\begin{lemma}[Summing failures at one choice of the comparison map]
\label{lem:failcost}
Fix the discrete readings, comparison candidates, occupations
and a set $\mathcal F$ of clear failures, at either or both
types of test, before fixing the numerical records of failure.
Fix any constants $c_2>0$ and $C_2<\infty$. There are records
$\mathcal R$ covering all the failures, with a separated
sublist $I(\mathcal R)$ of short rows of widths $w_i$, such that
\begin{align}
 &\sum_{\mathcal R}\ \sup_\Pi
  \exp\left[-c_2 \widehat E(\Pi)-
   \sum_{i\in I(\mathcal R)}(\log(1/w_i)-C_2)\right]\notag\\
 &\hspace{35mm}\le
  \exp\left[-c_3\sum_{u\in\mathcal F}
     \min(\epsilon_{*u},\rho_{*u},1)m_u\right].
 \label{eq:failcost}
\end{align}
Here $P_0$ is sufficiently large, followed by $t$ sufficiently
large. The supremum may use any of the trial laws in
\eqref{eq:auxabs} or \eqref{eq:physabs} retaining the measured
patches, and may include additional pin values, subject to the
data of the record. Empty parts contribute zero.
\end{lemma}
\begin{proof}
Write $r$ and $m$ for the radius and mass of the test under
consideration. All radii used in one test are comparable to
$r$. The read positions, including their annular mean, are
preserved in law on passage to the trial. The formula for
$w_v$ is affine with the candidates fixed. Thus
$\mathbb E_\Pi w_v=w_v(\mathbb E_\Pi Y)$, and this holds
also after any one of the block projections. This elementary
fact is used \emph{after} recording the following data.

On a site failure specify a site, a component and a sign
at which $w_v$ exceeds $c r^{.04}$ in signed component.
This includes failure of the tighter smooth test. The signed
inequality persists at the mean. If $J_D\le m$ then
$r|B_D|\le C\sqrt m/r$ since $m=o(r^4)$. The pointwise
kernel bound in Section~\ref{sec:bridge} would imply
$|w_v|\le C(\sqrt m+m+\sqrt m/r)=o(r^{.04})$ by
\eqref{eq:blocks}. The number of records is polynomial in $r$.

On a block failure with the site bound valid specify the
partition and the signed block averages in boxes of side
$r^{-2}$. Their magnitudes are $O(r^{.04})$. This costs
$O((1+N_r^4)\log r)=o(m)$ in the logarithm. At most $Cr^4$
values are repeated, so the normalized Euclidean norm
$r^{-1}\|\Pi_l w\|_2$ varies by at most $C/r$ throughout this
record, including at the mean. Its square there is at least
$c\epsilon_*m$. The kernel bound gives, if $J_D\le m$,
\[
 c\epsilon_*m\le C\left(J_D+r^{-2}l^{-2}J_D^2\right)
               \le C'J_D,
\]
since $r^{-2}l^{-2}m=o(1)$. This explains why specifying
the partition alone would be insufficient.

For a failed window choose $q=\lceil m/\log r\rceil$ separated
layers out of the $\lfloor s^{.1}\rfloor$ candidates. This is
possible since $m=o(r^{.1})$ and a bond changes the integer
layer by a bounded number. Specify at each a crossing bond
and signed row with clearance between zero and $2s^{-P_0}$.
Every such row has both endpoints available on the comparison
side. Indeed a mark fixing an endpoint is an initial complementary
edge or a geometric pin. The former is absent on the clear
buffer and the latter is excluded by eligibility. On an earlier
physical observation its protection preserves this absence
and the positions. Later ordinary births cannot create new
complementary edges. The record costs $\le C q\log r$ in
the logarithm, with $C$ independent of $P_0$. The total
unthinned gain is $q(P_0\log s-O(1))$.

An outer gate failure costs a site violation or a single
clearance $\le16e^{-\rho_a m}$. Use here a \emph{separate}
band about the outer radius $h=2\mathcal K r$, for instance
$h-r/2\le |v|\le h+r/20$, with slightly enlarged buffers still
inside the clear region. Subtract the affine test map and the
mean on this band. This is a diagnostic for recording a failed
gate. No extra condition is imposed on a success. If a component
of the resulting field exceeds $r^{.04}$ in absolute value,
record that site and sign on this band and apply the same
kernel estimate to its mean. Otherwise a translated candidate
has thermal displacement $O(r^{.04})$ from the sample here.
All its clearances are at least a fixed $a_0>0$ throughout the
filling by the mask and the candidate box. If every sample
clearance on this band is at least $16e^{-\rho_a m}$,
interpolate to this candidate between radii $h-r/12$ and
$h-r/4$, leaving every crossing row unchanged near $h$.
With $\beta=e^{-\rho_a m}$
use a fraction $\theta$ such that $\theta+\beta$ grows
exponentially in depth between $\beta$ and $1+\beta$,
clipped at both ends. Its row error is
$O(r^{.04}(1+\rho_a m)/r)(\min_e\theta+\beta)$,
negligible compared with the convex combination
$16\beta(1-\min_e\theta)+a_0\min_e\theta$ of the two
margins. This gives a filling with margins $\ge4\beta$
and unit crossing factor. The short clearance in the failure
case pays $\rho_a m-O(\log r)$ after the choice of row.

The enlarged testing bands within each of the two families
are disjoint, by separation at a common scale and persistence
of an earlier trigger at a later scale. Consequently the sum
of all $J_D$ for site and block records is bounded by $C\widehat E$.
Here one can absorb their rounding remainders $C r^{4-200}$
into the corresponding lower bounds on $J_D$, uniformly in
the number of records. Thus $c_2 \widehat E$ dominates
$c_4\sum_u\min(1,\epsilon_{*u})m_u$ on these records.
A short row from a window or gate meets the fixed exclusion
neighborhoods of at most $d$ other short rows by bounded
degree and the same two-family property. Count coinciding
rows separately. In decreasing order of $\log(1/w_i)-C_2$
retain a row and discard all its remaining neighbors. Every
discarded gain is charged to a retained gain at least as
large, so a fraction $1/(d+1)$ of the sum is retained.
This works also when a single gate competes with several
window rows of a different scale. Take $P_0$ large compared
with $(d+1)C$ in the window count. The other record costs,
including the choice of the failure type, are $o(m)$ per
test. Subtracting the logarithms of these counts independently
at every test proves \eqref{eq:failcost}. No trial law has
been required to retain the failure of a quadratic test under
averaging without its record.
\end{proof}
A rejection floor already supplies $\rho_*m$. Thus after
summing records, with a fixed fraction of the strain cost,
the available loss per clear rejection is
$c\min(1,\epsilon_*,\rho_*)m$.

\subsection{Mass of a component}
For the physical procedure measure distances on a single witnessing
packing in physical space. For the auxiliary procedure use distance
in the graph of all listed steps. Let $\Gamma_*>1$ bound
the length of any one of these steps in the witness and in
a full development. In particular a path of $k$ steps
starting in a full ball stays within material distance
$\Gamma_* k$ while this neighborhood and the list buffer fit
in the ball. Conversely every vertex of a complete ball of
radius $R$ is reachable from its center in $C R$ steps, by
the bounded path estimate of Section~\ref{sec:bridge}.
Choose $C_5$ larger than $20$ and twice the largest search
constant, so that the entire test of a packet about a given
trigger, with all competitors, fits within $C_5 R_i/2$ in
the relevant metric.

Before choosing the auxiliary marks, form an exceptional set at scale
$i$ from the geometric defects and pins, protected sets from the time
of protection, and centers whose developed neighborhood is incomplete
or whose thermal frame oscillation exceeds $c r_i^{-1000}$. Use its
$CR_i$ enlargement as the set $A_i$ of unavailable addresses, with
$C$ large enough for the entire search of a class.
Separately let $A_{\rm v}$ consist of the possible centers
at which the radius-$L$ ball of \eqref{eq:large} lacks its
full stencil or has oscillation of $tQ$ greater than one.
These are the only exceptions to the initial grouping of
large vectors with two originally free endpoints. In a
complete search neighborhood the ball and its stencil fit
and $c r_0^{-1000}<1$. Hence $A_{\rm v}\subset A_0$.
We may use this inclusion to bound its size even when
there are no passes. The converse inclusion is unnecessary.
If on a given prefix
any possible reading fails discrete eligibility or fails to have unit
frame mask, discard that class's rejection bound. Every trigger of the
class is already in $A_i$ by the choice of the enlargement. We do not
enlarge again. Comparing along paths of length $CR_i$,
a failed oscillation test requires an edge with thermal frame
difference at least $c'R_i^{-1001}$. Each such edge occurs
in $O(R_i^4)$ balls, by packing. Hence
\begin{equation}\label{eq:unavail}
 |A_i|\le C R_i^{2006}\left(\#D+\sum_{e=vw}\chi_1(t(Q_v-Q_w))
                    +\#\{U:h_U\le i\}\right),
\end{equation}
where $U$ ranges over protected bands of diameter $O(R_{h_U})$.
In fact one needs only one enlargement. On expanding the
definition of $A_i$, any address due to a bad frame is
within $CR_i$ of a witnessing edge, so summing the ball
counts for these edges costs $R_i^4$ just once. The same
argument applies to a deficiency, to the fixed collar of
a geometric pin and to an entire protected band of earlier
or equal scale. A complete neighborhood away from these
geometric exceptions develops by the continuation argument
in Section~\ref{sec:packet}. Use only relevant interior
addresses in a slot. There is no charge for the common
clear interface. In a free box retain also any convention
at its outer boundary as a surface cost. In particular
the constants in the bulk estimate below will be independent
of the stopping level, as in the two lines of
\eqref{eq:twolimits}. There are two uses of the
unavailable addresses. They give possible roots in the count
\eqref{eq:ac} and possible omissions of regular factors in the
induction of Section~\ref{sec:closing}. Write $W_{\rm count}$
and $W_{\rm omit}$ for the respective upper bounds in log units.
Choose their sum $W$ with enlarged constants, so that
\begin{equation}\label{eq:wall}
 W=C|A_{\rm v}|e^{-cL}+C\sum_{i<J}|A_i|e^{-c m_i^a}
 \le \omega(t)(\#D+\widehat E)+C\sum_{U:h_U\le J}e^{-c'm_{h_U}^a}.
\end{equation}
Indeed, protections start after time zero. Use \eqref{eq:gauge}
at $H=1$ in \eqref{eq:unavail} and sum the tail from $h_U$ for
each $U$. By \eqref{eq:clock} we may take
\[
 \omega(t)=C\big((R_0^a)^{2006}e^{-cL}+e^{-c'm_0^a}\big)=o(1).
\]
The sets $A_i$ and the two bounds on the left are fixed before
choosing the auxiliary marks. The right side can be estimated
separately on each trial.

In the physical count give every deficient particle mass
$m_0^p$. In the auxiliary count give every shell edge with both
endpoints originally free mass $m_0^a$. Choose a maximal
disjoint family of the available large-edge balls and group
available large vectors with a ball intersecting theirs,
giving each group mass $m_0^a$. Unavailable ones attach to
$A_{\rm v}$ with their individual $cL$ cost. Marks incident to
geometric pins have $e^{O(\#D)}$ choices and are counted at
the wall, retaining their original flags. At a level $i$ join
objects within $C_5R_i$, keeping previous joins. Join a physical
object within $C_5R_i$ of the free boundary and an auxiliary object
meeting $A_i$ to a single extra vertex in their respective graphs.
Call this vertex the wall. In a free box it is used only in the
count. The new points stay in the box by convexity and the convex
hull property of the retained surface. Give each retained rejection
mass $\lambda_*m_i$,
with $0<\lambda_*<1/10$ and $1<\tau<1+\lambda_*$. Also allow
this mass for a vacant physical annulus when required below.
After the test introduce every surviving ordinary tag of order
$k\ge2$ at mass $.70k m_i$ and each replacement for a physical
index at $i=h(l)$ at mass $2m_i^a$. More explicitly, using only the surviving
prefix through terminal time $j$ and ordinary births $i<j$,
\begin{align*}
 \mathcal M_p&=m_0^p\#D+.70\sum_{\rm tags} k m_i^p
     +\lambda_p\sum_{\rm rej}m_i^p+
       \lambda_p\sum_{\rm vacant}m_i^p,\\
 \mathcal M_a&=m_0^a(n_L+|J_s|)+.70\sum_{\rm tags} k m_i^a
     +2\sum_{\rm replacements}m_i^a+
       \lambda_a\sum_{\rm rej}m_i^a .
\end{align*}
In these sums $J_s$ omits the edges incident to geometric
pins, which have a separate bound. Unavailable large edges
contribute no initial mass and keep their individual cost.
A replacement for physical birth $l$ uses $i=h(l)$ in the
sum. It appears in the prefix for tests starting at $i+1$,
including if $i+1=j$. Its original index and center determine
the enlarged occupied set, with no further shape choice.

Before the joins at $i$, each nonwall component has mass
$M\ge m_i$ and for $i>0$ diameter at most
$C_4R_{i-1}M/m_{i-1}$. Initially the diameter is $O(1+L)$.
For the induction a merger already has mass $2m_i$. An
isolated component still below $\tau m_i$ has diameter
$<r_i/(200\Gamma_*)$ if $B$ is sufficiently large. Indeed
at $i>0$ the ratio of the diameter bound to $r_i$ is at
most $C_4 C_R\tau^2/B$, and $L=o(r_0^a)$. On the fixed
graph center a complete ball at any of its triggers. The
component is within material radius $r_i/200$ and no other
trigger can be in the material annulus out to $R_i$.
The address is available since the component missed the
wall. This gives a retained rejection. In physical space
Section~\ref{sec:packet} gives a rejection or a vacant
annulus between $R_i$ and $2R_i$. Thus the next mass is
at least $(1+\lambda_*)m_i$. New tags have at
least $1.4m_i$. The diameter follows by adding the old
diameters and the links of a spanning tree. In units
$R_iM/m_i$ the cost is at most $C_4\tau/B+C_5+o(1)$.
Choose $C_4$ then $B$.

For an auxiliary slot at level $j$, the nonzero current
mask bounds the oscillation of $tQ$ through $3R_j/4$ by
$4r_j^{-1000}$. All the inner triggers lie within the core.
The earlier searches about them fit in the complete
neighborhood and miss fixed prohibitions, since the latter
increase with time. For $i<j$,
$4r_j^{-1000}\le 4B^{-1000}r_i^{-1000}<c r_i^{-1000}$.
Hence no such search is lost to $A_i$. The initial
$L$-balls always fit, with oscillation at most one.
At $j=0$ this last fact suffices. We need $A_{\rm v}$
empty at the possible centers in the slot and make no
assumption that the current mask equals one. In a physical
slot the clear buffers likewise contain the earlier searches.

For the physical vacant annuli use radii $[5R_i/4,7R_i/4]$.
Two at the same level are disjoint by the join rule. At a
later level $l$ the older center remains a trigger, hence is
either within $r_l/200$ of the new center or farther than
$C_5R_l$. In the first case $2R_i+r_l/200<R_l$, and in
the second case the two bands are separated externally.
Each of these smaller bands has clearance $>4$ in the
counting witness by the vacant alternative of
Section~\ref{sec:packet}. We verify that the \emph{same
points in space} still have this clearance in the
volume calculation. In two placements with the same
geometric pins and the same filled complex as a closed
set, the set of points at distance $<2$ from a particle
is identical. Indeed such a point is within two of a
common pin or belongs to the patch about a moving site.
In the latter case the common closed set covers it with
simplices in both placements, hence it lies within
$\sqrt2+O(\delta)<2$ of a site in both. At any point of
distance $d\ge2$, a nearest site is deficient. Otherwise a
step toward the point decreases squared distance by at least
$2d(\sqrt2-O(\delta))-4-O(\delta)>0$. Thus on this
complement even the distance itself is fixed, being the
distance to the deficient pins. Use the closed-set equality
of Lemma~\ref{lem:move}, without pinning any extra edges.

For a box the bands are away from its boundary by the wall
rule. In a slot apply this argument first up to the successful
witness of Section~\ref{sec:gauge}, with the physical trace
fixed. For a band from level $i<j$ and a point $z$ in that
band, let $x$ be the center of the vacancy test and $y$ a
nearest site to $z$ in the counting witness. The preceding
argument makes $y$ deficient. Since $x$ is itself a particle,
\[
       |z-y|\le |z-x|\le 7 R_i^p/4,\qquad
       |x-y|\le 7 R_i^p/2 .
\]
Thus $y$ is a pin in the same component as $x$, by the
join rule. In particular it remains inside the core of the
clear frame at $j$. As
$R_{j-1}^p\ll r_j^p$, the band lies well inside the
unchanged part when continuing to the comparison torus.
Use the same argument again between the continued witness
and the trial mean. It only requires the local covering
bound and the prescribed steps, so the relaxed initial
separation in the artificial continuation suffices.
Every point of the continued exterior lies in a regular
cell. Hence the bands with clearance $>4$ all belong to the
legal side of the volume calculation. We conclude
\[
 \sum_{\rm vacant}m_i^p\le
 C V_{\rm void}\sup_i m_i^p/(R_i^p)^4=o(1)V_{\rm void}.
\]
A nonempty shortened slot has no inner wall and hence
total mass at least $m_j$ at time $j$.

\begin{lemma}[Local mass at an observation]\label{lem:localmass}
After the descent of Section~\ref{sec:descent}, let $\mathcal O$
be any set of retained physical failures due to an occupied
site at the time of observation. In the auxiliary count,
\begin{equation}\label{eq:disjointmass}
     \mathcal M_a\ \ge\
     \sum_{u\in\mathcal O} m_{h_u}^a
                    \ \ge\ \zeta\sum_{u\in\mathcal O} m_{i_u}^p .
\end{equation}
This estimate holds before summing over records or integrating
the additional pins.
\end{lemma}
\begin{proof}
Distribute the mass on vertices. Put initial mass at the
representatives, rejection mass at the corresponding core
triggers and replacement mass at the center of the footprint.
For a tag place $.70m_i^a$ at \emph{each occurrence} of a
covering center. These are distinct contributions also for a
repeated center. Write $\mu_l$ for the sum of these point
masses through time $l$, counting rejections at passes $i<l$
and the births and activations entering $T_l$. Then
$\mu_l\le\mu_{l+1}$ and $\mu_J$ has total mass $\mathcal M_a$.

Set $s_0=CL$ and $s_l=C_7 R_{l-1}^a$ for $l>0$. Write
$B_s(x)$ here for a ball in the list graph. We prove
\[
 \mu_l(B_{s_l}(x))\ge m_l^a
 \quad\text{if } x\in T_l,\quad
 B_{2s_l}(x)\cap\bigcup_{i<l} A_i=\varnothing .
\]
At zero require avoidance also of $A_0$. The initial
grouping puts an available representative within $CL$.
Unavailable large edges and those counted at a geometric
pin are thereby excluded. A new tag at the step to $l+1$
has a covering center near $x$ and a neighboring occurrence
in its tree. Together they give $1.4m_l^a$. A new footprint
gives $2m_l^a$ at its center. Both suffice in $B_{s_{l+1}}(x)$,
choosing $C_7$ larger than twice the link and cover constants
and $2C_5$, then $B$ large.

It remains to treat $x\in T_l$. If $y\in T_l$ has distance
from $x$ between $3s_l$ and $C_5R_l^a$, the two $s_l$-balls
are disjoint and contained in $B_{s_{l+1}}(x)$. Their
$2s_l$-balls lie in $B_{2s_{l+1}}(x)$, so both induction
hypotheses apply. This gives $2m_l^a$. Otherwise the triggers
within $3s_l$ of $x$ have diameter at most $6s_l<r_l^a/(200\Gamma_*)$
and all others are at least $C_5R_l^a-3s_l$ away from them.
The address $x$ avoids $A_l$. The packet criterion therefore
supplies a retained rejection whose core trigger lies in
$B_{s_{l+1}}(x)$. Its mass is new at this step, giving at
least $(1+\lambda_a)m_l^a$ together with the mass already
in $B_{s_l}(x)$. This proves the induction.

For each $u\in\mathcal O$ choose one occupied vertex in
$D_u$ at time $h_u$. Earlier unavailable sets miss its
$2s_{h_u}$-ball. Indeed this ball and every further
enlargement of radius $CR_i^a$ for $i<h_u$ are inside
the complete constant-frame region $D_u^+$, since
$R_{h_u-1}^a= r_{i_u}^p/(C_*B)$. No earlier protection
meets that region, and the protection at $h_u$ is not
an earlier one. The smaller balls on which the mass was
found are disjoint by separation of the physical measurements.
Sum their masses using $\mu_J$. In particular a tag spanning
two observations can pay on both only through different
occurrences. This proves \eqref{eq:disjointmass}.
\end{proof}

\subsection{Entropy of the records}
By the location argument of \cite[Section 20.4]{H24},
for any fixed positive $d_p,d_a,c_0$, weights bounded by
$e^{-d_p\mathcal M_p}$ or $e^{-d_a\mathcal M_a-c_0L|J|}$
after the extra pin integration have sums at most
$e^{-.95d_*m_j}$ in a nonempty slot. Here remove from $J$
the edges already counted at the geometric collar. A fixed
polynomial in $R_j,t$ in the physical case, or $R_j,L,\log t$
in the auxiliary case, is allowed. In a box and on a general
fixed graph with $n$ sites the respective log sums are at most
\begin{align}
 &C|\Omega|\big(e^{-c m_j^p}+(R_j^p)^{-4+\nu}\big)
                      +C_t|\partial\Omega|,\label{eq:pc}\\
 &C\#D+C n e^{-c m_j^a}+W_{\rm count} .\label{eq:ac}
\end{align}
We detail the four-dimensional count, including the cost of
additional graph information. Choose a witnessing realization
for the physical graph at the geometric pins. Name small
grid bins of diameter less than two for the deficient sites
and tag carriers. Auxiliary addresses are ranks on the fixed
graph. Contract the earlier components at each join, retain
a spanning forest and the actual location pairs for its links.
First put the complementary edges incident to geometric pins
and the initial unavailable vectors directly on the wall.
Give each of them its own attachment at the outset. Record
once the types of all edges incident to geometric pins.
There are $O(\#D)$ of them and boundedly many types per edge.
They include the case of no mark. Do not count an edge
incident to a pin again as an unavailable vector.
For the remaining links at time $i$ there are at most
$\mathcal M/m_i$ by the component bound. In a slot join
the final components into one tree, using links at time $j$.
Removing the wall vertex leaves
branches with specified attachment links. Give each final interior
tree mass $m_j$, each physical boundary branch $m_0^p$ and each
auxiliary branch meeting $A_i$ directly mass $m_i^a$, except
initial unavailable vectors which keep their individual costs.
The sum of these assigned masses is at most $\mathcal M$, since
a component used at a wall attachment cannot be used again.
In detail, first contract the old wall and every old
nonwall component to single vertices. In the resulting
forest two edges directly to the wall must have distinct
old nonwall endpoints. In expanding the contracted wall
distinguish a direct link to a wall address from a link
to an object already on the wall. Only the first creates
a new root. Charge its pre-join component and never use
that component for another root. All the final components
off the wall are disjoint from these charges. A link into
an object already attached to a wall is kept at its actual
endpoints even if made at a much later time. In particular
the tree issuing from any one of the initially specified
edges at the pins stays a single tree. We may have many
branches attaching to different vertices of it. Each link
bringing in a new component uses a rank relative to its
actual parent in this tree. It requires no choice from the
whole set of pins.

Expand each tag into the tree of its covering centers. Place
links on actual occurrences in this tree, avoiding a separate
choice among $k$ possible attachments for each incident link.
Use a binary description with parentheses for ordered trees,
types of nodes and links, levels and orders in unary and fixed
length ranks and code indices for the resulting known lists.
For a physical link record the grid difference and for an
auxiliary link the rank in a graph ball. At either step of
level $i$ there are only $(C R_i)^C$ choices since both covering
centers are within $C R_i$ of the paired locations.
Repetitions are distinct occurrences. In a slot specify the
root relative to the trace. In a box use the bin of a root
occurrence as the external address for an interior tree.
For a physical boundary branch use the bin containing
a nearest boundary point of its attachment. Put the level
$i$ of attachment \emph{inside the word}, followed by the
grid displacement from that bin to the attached occurrence.
The distance is at most $C R_i$, so this costs $O(\log(2R_i))$
bits and is included in the count for the attachment link.
This uses a single boundary alphabet across all levels. On
the fixed graph use a root vertex for an interior tree, and
a level and a vertex in $A_i$ for a wall branch, distinguishing
also the initial unavailable attachments.

At fixed external address encode the ordered tree by a pair
of parentheses at each vertex, writing the finite fields
there immediately after the opening parenthesis. Each integer
in unary ends with a stop bit. Include counts for any lists
of variable length and use a fixed finite alphabet encoded by
equal length binary strings for types and delimiters. The
closing parenthesis matching the first ends the word, so
no word is a proper prefix of another. A rank on a named
physical graph is interpreted only
after choosing the graph. Give each such field the length
for the largest permitted list, allowing dummy entries, so
decoding bin addresses never requires having chosen a graph.
For a large-edge group append all its bonds by steps of length
$O(L)$ from the representative and designate the representative.
Initial unavailable attachments cost one such record each and
are counted in $|J|$, outside the bound on the later links.
With $k_i$ the number of tag occurrences and replacement
centers born at $i$,
the total length is bounded by
\[
 C\left(\mathbf1_{\rm slot}\log(2R_j)+\mathbf1_{\rm phys}\#D+
 |J|\log(2R_0)+\sum_{i\le j}
   (\mathcal M/m_i+k_i)\log(2R_i)\right)=o(\mathcal M+L|J|),
\]
using \eqref{eq:clock}--\eqref{eq:resource}. Indeed each
occurrence of a tag of birth $i$ costs $O(\log(2R_i))$ bits
and carries $.70m_i$ mass. Replacements satisfy the same
bound with mass $2m_i$. The link cost divided by total
mass is at most $C\sum_{i\le j}\log(2R_i)/m_i=o(1)$.
For this formula set $J$ empty in the physical sum.
Compulsory auxiliary choices incident to geometric pins
are kept separately at cost $O(\#D)$ in the logarithm.
They are allowed even when $\mathcal M_a=0$. Retained rejection
classes are reconstructed from the names, the graph and
the prefixes. The bounded number of readings and alternatives
per class costs $O(\mathcal M/(\lambda_*m_0))$ in the logarithm.
The Haar rotations are integrated against probability
measures. For an earlier physical rejection we retain the
failure at the one candidate specified by the comparison
map. There is no sum over candidates for that rejection.
Only the current success requires the union bound over the
net. Numerical records have been paid for separately.

Here are decoding details for the physical words. At a fixed
external address walk the rooted ordered tree, using each
link displacement to recover the bin at the new end.
Distinguish edges internal to a tag from connections to
other objects. The maximum step bound for a link is on
the distance of \emph{two covering centers}. It follows
by adding the two local cover radii to the joining distance,
and has no factor equal to the order of a tag. Mark the
carrier occurrence and store its code and initial reading
index there. Orientations of the internal tag edges relative
to this carrier can be recovered even if the tree is rooted
elsewhere. Repeated visits of the code are separate nodes.
A missing search rank decodes by the prescribed padding,
never by a choice of a new site.

Coalesce repeated bin names. There can be at most one
particle in each of these bins, including on a torus with
bins represented by a fixed half-open fundamental domain.
Once a compatible named graph is chosen, enumerate the
readings at each carrier in one fixed representative of
that graph. These are finite fields, of the same length
even for formal readings. Recover the flags by running
the codes on that graph in order of birth. Only the
deficiency and carrier names are needed by the graph count.
Internal occurrence displacements supply a witness to the
link distances. We can drop requirements on the corresponding
moving positions after using that witness. A contradiction
in the encoding of the record permits its omission. An
invalid term of the logarithm is still a valid tag if its
certificate was recorded according to the padding rule.
The tests for packets now use just the surviving flags
and the graph. In particular a component disconnected
from a cut need not be assigned to a surrounding packet
as additional data. The initial absence or presence
of tags subsequently erased is already integrated in
the coefficients. No one-to-one correspondence of words
with complete histories is used.

For given physical names count dyadic cubes of side $b$
within $Cb$ of a name, the boundary or the additional top
point. Up to $R_0$ there are $O(\mathcal M_p/m_0^p)$ away
from the boundary and top point. For $R_{i-1}<b\le R_i$
the total length of the preceding forest, including the internal
edges of tags and links to the boundary, is bounded by
\[
 C\mathcal M_p\sum_{l<i}R_l/m_l
          \le C'\mathcal M_p R_{i-1}/m_{i-1}.
\]
There are $O(\mathcal M_p/m_i)$ remaining components and later
names. Traversing the forest twice covers each tree of length
$s$ by $O(1+s/b)$ balls of radius $b$. For a tree attached
to the wall include the actual link ending on the boundary.
If $s<b$ the tree is in the boundary neighborhood. Otherwise
the initial one in this count costs at most $s/b$. Thus
no count of old wall attachments is needed. A radius-$b$
ball and its $Cb$ enlargement meet only a bounded number of
side-$b$ cubes. The count away from the boundary and top
point is therefore at most
\[
 C\mathcal M_p\left(\frac1{m_i}+
               \frac{R_{i-1}}{b m_{i-1}}\right)
                  \qquad (R_{i-1}<b\le R_i).
\]
Multiplying by $b^\nu$ and summing dyadically in this interval costs
at most $C_\nu\mathcal M_p(R_i^\nu/m_i+R_{i-1}^\nu/m_{i-1})$.
Thus the total up to $R_j$, including $b\le R_0$, is at most
$C_\nu\mathcal M_p R_0^\nu/m_0$, since $B^\nu<\tau$.
For the physical sequence this remains $o(\mathcal M_p)$ after
multiplication by any fixed power of $L$. Restoring the boundary,
the top point and the larger scales gives
\begin{equation}\label{eq:dy}
 L^{C_\nu}\sum_b b^\nu N_b
 \le o(1)\mathcal M_p+
 C_\nu L^{C_\nu}\big(|\partial\Omega|+
                     |\Omega|(R_j^p)^{-4+\nu}\big)
\end{equation}
in a free box $\Omega$, with just $o(1)\mathcal M_p$ in a
slot. We take expanding cubes for the free boundary pressure.
Apply \eqref{eq:clock} below the top scale and sum the bound
$C|\Omega|/b^4$ up to the diameter above it. A single extra point in a slot
costs $O(L^{C_\nu}R_j^\nu)=o(m_j)$. With just the geometric
deficiencies as names the same bound applies to $\mathcal B_\nu$
in \eqref{eq:physabs}. The physical graph count in
\eqref{eq:graphcount} costs $C\log(2+b)$ per cube, covered by
the corresponding weight. For the pressure error rotate
and translate the cubes along with the physical pins into
the comparison torus. A rotated side-$b$ cube projects to
intervals of length at most $2b$ on the coordinate axes.
Each lift thus meets at most $4^4$ cubes of the new grid.
Only boundedly many lifts matter. Indeed the period lattice
has shortest vector at least $c n$ and the chosen domain
has diameter at most $C n$. For $b\le C n$ all translates
meeting this domain, even after enlargement by $Cb$, are
therefore counted by packing in a ball of radius $C'n$.
Only the permanent pins are used for
this error. One can obtain the exponent $\nu$ in \eqref{eq:pc}
even with a prefactor $L^{C_\nu}$ in the cost by using
$\nu/2$ throughout \eqref{eq:dy} and the pressure estimate,
since $L^{C_{\nu/2}}\le(R_0^p)^{\nu/2}$ for large $t$.
The geometric pins lie within a
fixed number of listed steps of named deficiencies, so their
total thermal volume is at most $(Ct)^{C\#D}$. An extra origin
in a slot costs a polynomial. For clarity, fix the retained
labels and let $n'$ be the number of unordered inner points.
A graph with its names has $n'!/|\mathcal H|$ distinct
numberings, where $\mathcal H$ is its group of automorphisms
fixing the names and retained labels. The thermal integrals
are equal under relabeling, with the readings transported.
The original divisor $n'!$ thus leaves $1/|\mathcal H|\le1$.
This count applies even to several identical components.
The names of moving particles count possible graphs and
records. After choosing these data we may forget the bin
restrictions on the moving coordinates.

To justify the order of the majorizations, let $\mathcal W$
be a multiset of physical words, and $G(\mathcal W)$ the
number of named graphs compatible with at least one witness,
before specifying any pin coordinates. It is bounded by
\eqref{eq:graphcount} in logarithmic units with the names
just decoded. Use the bound on $\log G(\mathcal W)$ even if very few
of these graphs admit any particular pin values.
For a graph $g$ in the count, denote the charges for its
pin volumes by $P_g$ in multiplicative units. They can
be taken as the product of volumes of balls about named
bins enlarged by a fixed constant in physical coordinates,
in thermal measure, with the stated extra factor in a
slot. Write $\mu_g$ for thermal integration over just
these neighborhoods. For each geometric pin follow one fixed
bounded path in $g$ to a named deficiency. Its bin and the
length bound specify a ball containing that pin for every
compatible witness. Thus $P_g$ can be fixed before the
integration.
Write $b(\mathcal W,g,y)$ for the upper bound on the
weight at pin coordinates $y$ in the physical count, summed
over readings not specified in the word. This is a coefficient
in a bound on the integral, with common factors such as
$Z_0$ in a slot and the bulk pressure and box errors in a box
omitted. It requires no division by an integral. Write $x(T)$ for the binary and root weight
specified below, including the external address of $T$.
We use the estimate
\begin{equation}\label{eq:wordcharge}
    b(\mathcal W,g,y)
       \le \frac{\prod_{T\in\mathcal W}x(T)}
                      {G(\mathcal W)P_g}
\end{equation}
on each compatible part, with zero contribution elsewhere.
Omit words with no compatible graph. Since
$\mu_g(1)\le P_g$, for a \emph{fixed} multiset one has
\[
 \sum_g\int b(\mathcal W,g,y)\,d\mu_g(y)
       \le \frac{\prod_{T\in\mathcal W}x(T)}{G(\mathcal W)}
                   \sum_g\frac{\mu_g(1)}{P_g}
       \le \prod_{T\in\mathcal W}x(T).
\]
In particular different graphs can use disjoint sets of
admissible pin values. For a box the sum of the last products
over multisets is at most $\prod_T(1-x(T))^{-1}$ by monotone
convergence. In a slot there is just one tree. A finite search
at each configuration suffices to choose its forest and
record measurably. Alternatively one may sum the upper
bound over all compatible words.

To see \eqref{eq:wordcharge} and the corresponding bound
without graph and pin costs on a fixed graph, use the mass
allocation above for the root weights. The bounds on the
logarithms of the graph count and pin volumes, together with
\eqref{eq:clock} show that all costs, including the binary
lengths times $\log 2$, fit into $.05d_*\mathcal M$ and
$c_0 L|J|/2$, apart from the box terms and $O(\#D)$ patterns
already allowed in the auxiliary sum. Choices of readings
and alternatives determined only after naming the graph can
be summed at that stage, using the reserved allowance for
their number. In particular the tree words need not be parsed
using a graph selected by the pin coordinates.

For each present edge already specified at the pins use
one word at its known address, including the possibility of
the singleton tree. The initial type and position need not
be encoded again. The parentheses for these initial roots
cost $O(\#D)$ in total. The sum of the binary weights
$2^{-\ell}$ over the alternatives at that address is at
most one. Taking the product over these edges leaves only
the $e^{O(\#D)}$ allowance, including when the auxiliary
mass is zero. No multiplicity at a pin address has to be
summed over the levels.

For any remaining word $T$ at external address $a$ with bit length $\ell(T)$ set $x(T)=2^{-\ell(T)}z_a$.
The mass allocation above allows the following root weights,
with one row for each type of address.
\[
\begin{array}{l|l|l}
  &\text{number of addresses}& z_a\\ \hline
 \text{nonempty slot} &1&e^{-.95d_*m_j}\\
 \text{interior in a box or on a graph}& C|\Omega|\text{ or }n
                                      & e^{-.95d_*m_j}\\
 \text{physical boundary}&C|\partial\Omega|&e^{-.95d_pm_0^p}\\
 \text{auxiliary wall at }i<j&C|A_i|&e^{-.95d_a m_i^a}\\
 \text{initial unavailable vectors}&C|A_{\rm v}|&e^{-c_0L/2}
\end{array}
\]
The counts are upper bounds. The last line uses the remaining
half of the individual vector cost. At a fixed address the
words specify disjoint cylinders of infinite fair bits, so
$\sum_{T\text{ at }a}2^{-\ell(T)}\le1$. Thus one word in a
nonempty slot costs at most $e^{-.95d_*m_j}$ after summation.
Elsewhere sum over multisets. For large $t$ each $x(T)\le1/2$,
and the log of the product bound is at most
\[
             2\sum_T x(T)\le 2\sum_a z_a .
\]
In particular there is no factor $j$ lost at the physical
boundary. The last two lines are covered by $W_{\rm count}$
in \eqref{eq:wall}. This proves \eqref{eq:pc} and \eqref{eq:ac}.

\section{The upper bound on the pressure}\label{sec:closing}

\begin{proposition}[Uniform replacement and pressure]\label{prop:upper}
There are fixed $d_a,d_p>0$ such that for all sufficiently
large $t$, in both procedures, for every grade, admissible
trace and specified reading, the shortened integral satisfies
\[
                 Z_1^{\rm acc}\le e^{-.90d_*m}Z_0^G .
\]
This includes traces with $Z_0^G=0$. It holds also for
the local integrations defining the regular interactions.
For every physical stopping level $j\ge0$,
\begin{equation}\label{eq:freebound}
 P(t)\le p_j+C_\nu L^{C_\nu}(R_j^p)^{-4+\nu}
                  +C e^{-c m_j^p}+C e^{-c m_{h(j)}^a}.
\end{equation}
The constants and the threshold for $t$ are independent of $j$.
\end{proposition}

We prove the proposition by two inductions. Start physical
stage $j$ with the physical rules of grades $i<j$ and their
bounds, with an empty list at $j=0$.
\begin{enumerate}
\item Given this list, perform the auxiliary induction on
$l<h(j)$. A test at $l$ uses the affine candidates of
Section~\ref{sec:passes}. Its filling and its comparison
torus use smooth interactions of grades strictly below $l$.
First prove \eqref{eq:single} for this test, then form the
new interaction and prove its derivative bounds. This
induction allows fixed prohibitions and prescribed frames.
\item At time $h(j)$ activate the indices due then. In
particular the last physical birth $j-1$, when present,
has had no erasure pass after activation. The homogeneous
integral and \eqref{eq:cal} now determine $s_j,p_j$.
The drift estimate \eqref{eq:drift} compares this stop with
earlier ones, using only the terms already constructed.
\item With these values perform the comparison at physical
grade $j$. Its numerical test uses the auxiliary rules
just obtained. The result gives \eqref{eq:single} and hence
the physical interaction of grade $j$. In the box calculation
stop before this last physical pass.
\end{enumerate}
Throughout, an inverse integral at a previous level has
its original definition. The upper bounds obtained by
removing protections are used only to estimate masses and
do not change any of the rules.
We start with the use of Proposition~\ref{prop:swap} at fixed pins
and records. Given the successful cuts and a bin for the observed
translation, its conclusion in the notation of
\cite[Section 13]{H24} is
\begin{equation}\label{eq:exchange}
    \log(Z_{\rm part}/Z_{\rm id})
       \le \mathcal J(\Pi)-F_*+C\epsilon_* m+o(m).
\end{equation}
Here already extracted factors are omitted, the tested block
threshold is $\epsilon_*m$, and $Z_{\rm id}$ includes the true
fixed trace. The trial $\Pi$ on the comparison torus keeps the
old core marginal and has the prescribed regular exterior
marginal conditioned on a set of probability $1-O(r^{-80})$.
The estimate includes the implication that a positive numerator
gives a positive denominator.
This estimate holds at the given trace, even if that trace
is very unlikely under the regular measure.

\subsection{Which weights appear in the exchange}
Here is a more explicit application of Proposition~\ref{prop:swap}.
It is useful because a loss proportional even to the area of
one cut would exceed the entire saving. Fix a successful
sector after the comparisons of the preceding integrals, and
fix its pins. Divide the remaining sites into the core $C$,
the selected annulus $Q$ and its exterior $D$ up to the actual
trace. The ideal chart uses $C_0$ in place of $C$. Either list
of inner sites may have the larger cardinality. Write $D_*$ for
the exterior up to the periods of the regular reference torus.
The two sides of the first interpolation use the four lists
\[
\begin{array}{c|ccc|c}
 &\text{inner}&\text{annulus}&\text{outer}&\text{normalization}\\ \hline
 X   & C   & Q &D   & Z_{\rm part}\\
 Y   & C_0 & Q &D_* & F_* \text{ in log units}\\
 X'  & C_0 & Q &D   & Z_{\rm id}\\
 Y'  & C   & Q &D_* & \text{trial}
\end{array}
\]
The return step uses the last and second lists, without
exchanging the cores. At a physical insertion $D$ ends at
the \emph{inner} separating surface with $e$ fixed. This is
inside the outer physical cut. At an auxiliary insertion $D$ ends
at the actual auxiliary trace. On the first and third lists
keep the same $\log G$ in both energies with its weight sign
whenever the auxiliary gate is used. On the second and fourth
keep the same remote quadratic energy. Their arguments do
not change. In particular no lower bound is needed for the
probability of the exterior data $e$ under the regular law.

Here are the conventions for the first list. Extract the
bounds on exceptional singleton corrections, tag factors,
replaced indices and recorded floors. A remaining rejection
can be bounded by the indicator of its recorded failure.
Drop factors bounded by one on the pinned complementary
edges, retaining their hard tests and any shell restrictions.
Keep all site constants, including those for pinned sites,
and all regular interactions in $\Phi$ off the marked
contacts. Both endpoints of any marked contact are now
fixed. Retain smooth terms even when they use such a
contact as an argument. Apart from the retained crossing
factor $G$, put any remaining acceptance weights, the
conditions of the sector and the recorded tests into the
multiplier $f\le1$ of Section~\ref{sec:exchange}. This gives
an upper bound on the part before normalizing it. The
second list is restricted only as in that section.

The extracted terms do not remove any regular interaction
from the third list. All nonregular rows on the first list
are in $C$ with the necessary buffers. The strip between the
interpolation and the trace is wider than the reach of earlier
ordinary regular terms. Indeed for $j>0$ the two ratios at a
physical cut are $R_{j-1}^p/r_j^p=C_R/B$ and
$R_{h(j)-1}^a/r_j^p=1/(BC_*)$. On a clear patch the earlier
singleton corrections vanish and the corresponding regular
factor persists. At the physical separating surface a
regular factor centered in $e$ with an inner argument is
retained by the convention of \eqref{eq:extbound}. At an
auxiliary cut the frozen-trace multiplier restores precisely
the crossing products. Thus on the third list the variational
upper bound uses the full ideal integrand with its actual
trace, including any regular factor crossing from $D$ to that
trace. Neither the multiplier $f$ nor restrictions on the
regular input are imposed on this third list. They enter
through the two normalized input laws. In thermal units
changes to a common orthogonal frame and a fixed bin origin
have absolute Jacobian one on each free coordinate. Constants
per site cancel by counting each column of the table on its
two sides. The first and second outputs may be correlated
but their marginal entropy sum is controlled by
Lemma~\ref{lem:two}.

Finally the first-list interior measurements needed later
lie strictly inside the innermost cut. On passing to the
fourth list their joint law is unchanged. In particular a
recorded short row still has support in its specified interval.
A failure of a norm test need not pass to a barycenter.
It is the recorded component or the rounded vector of block
averages, as used in Section~\ref{sec:cost}, that passes to
the mean. These points justify the use of $\mathcal J$ in
\eqref{eq:exchange} and of its \emph{same} trial law in the
corresponding variational bound.

\subsection{The induction on the fixed graph}
Fix an earlier list of nonnegative physical terms $U_i^p$
with the support and size bounds of Section~\ref{sec:passes}.
They are functions of the local lists and relative positions,
independent of the prescribed auxiliary frames, invariant under
Euclidean isometries and equivariant under changes of numbering.
The empty list has these properties. At each physical integration
a common motion of the sample and the exterior preserves Lebesgue
measure, the distances and the continuation rules. It acts on the
frame net by left multiplication, preserving Haar measure. Changing
the reading permutes the $|P|$ terms in the average and the
corresponding rank lists. Consequently the new singleton term
has the same invariances. In particular, on a complete graph the
regular interactions are translation invariant in the labels.

At a shortened auxiliary slot of grade $l$ retain the true trace
and mask through $3R_l^a/4$. Where the gate vanishes the
accepted integral is zero. Otherwise the product box used in
the denominator bound supplies a positive $Z_0^G$. Remove
the inner temporary walls by \eqref{eq:descentall} with
the exact correction \eqref{eq:striprestore}. On the current
success choose one affine candidate,
a cut per window and a sample translation bin. There are
at most $\exp(C\log^2(2+r))$ choices. Indeed the clear band
is joined to the outside by a regular path of length $O(r)$
with thermal increments $O(L)$ after subtracting the candidate,
so the number of translation bins is polynomial in $r,L$.
Keep $G$ at the outer cut in both integrals.

Every surviving trigger in the old interior lies in the present
core, and its earlier tests fit inside every exchange cut. Split
the earlier rejections into floors and failures and record
them before normalizing each part. The chosen affine map
rounds to a fully admitted candidate for each of these tests.
Specify the types of marked edges, fix the new pins and use
\eqref{eq:exchange} with $Z_{\rm id}=Z_0^G$, followed by
\eqref{eq:auxabs}. There are no earlier unavailable addresses
inside, by the stronger frame mask and the buffers.

\paragraph{Summing the numerical records and integrating the pins.}
We give this step for both comparisons. Keep the discrete data
of Lemma~\ref{lem:failcost} fixed, as well as the types of the
marked edges. Let $z$ be the new pin coordinates, $\mathcal R$
a record of the clear failures and
\[
 B(\mathcal R)=\sum_{i\in I(\mathcal R)}(\log(1/w_i)-C_2),
 \qquad
 M_{\mathcal F}=\sum_{u\in\mathcal F}
               \min(1,\epsilon_{*u},\rho_{*u})m_u .
\]
Take $C_2$ at least the coefficient of $|I|$ in
Proposition~\ref{prop:variational}. For any fixed small $\beta>0$
we have the following bound. The suprema use only admissible
trials or placements with the indicated data, with value zero
for an empty class. We may take outer integrals.
\begin{align*}
 &\sum_{\mathcal R}\int dz\,
    \sup_{\Pi\ {\rm at}\ (\mathcal R,z)}
           e^{-3\beta\widehat E(\Pi)-B(\mathcal R)}\\
 &\quad\le
 e^{-c_\beta(L|J_v|+L^4 n_L)}
 \left(\sum_{\mathcal R}\sup_{z,\Pi}
         e^{-\beta\widehat E(\Pi)-B(\mathcal R)}\right)
 \left(\int dz\,\sup_{Y:\,tY_{\rm new}=z}e^{-\beta\widehat E(Y)}\right)\\
 &\quad\le
 \exp\left\{C_\beta |J|\log\log t
     -c'_\beta\big(M_{\mathcal F}+L|J_v|+L^4 n_L+|J_s|\log t\big)\right\}.
\end{align*}
Indeed, apply \eqref{eq:large} to one third of the exponent.
In the second third keep the record and allow any pin values,
as in \eqref{eq:failcost}. In the last third keep the pin values
and the shell restrictions, forgetting the failure record, and
use \eqref{eq:pincost}. Thus no choice of a trial law has to
work for two different records. Since
$\widehat E=1+E+\Xi+G$, the price of using these three parts
of the exponent from $-cE-G$ is at most $3\beta(1+\Xi)$.
We leave a fixed fraction of $E+G$ unused.

An ordinary
tag contributes at least $.86d_* k m_i$ in the negative log,
more than $1.1d_*\cdot.70 k m_i$. A physical replacement
after descent contributes at least $.84d_p m_i^p$, covering
$2.2d_a m_{h(i)}^a$ provided $2.2d_a\tau\zeta<.8d_p$.
Disjoint ball costs and shell savings cover
$1.1 d_a m_0^a(n_L+|J_s|)+c_0L|J|$, by
\eqref{eq:resource} and $\log\log t=o(L)$. An edge incident
to the original geometric pins retains its individual saving.
If $k_i$ counts occurrences, the error of missing singleton
terms at a given grade is at most
\[
 C e^{-.85d_* m_i}
 \left(|A_i|+R_i^4(\#D+|J|+\sum_{l<i}k_l)\right).
\]
Indeed exceptional terms are local within $CR_i$ of an older
obstruction or a wall. In a slot with no walls omit $A_i$.
In physical space use the strip at the free boundary instead,
and count the deficiencies but no $J$. On the auxiliary graph
the $|A_i|$ terms cost at most $W_{\rm omit}$. For the other
terms, interchange the sums over $l<i$ and use \eqref{eq:clock}.
Each occurrence at $l$ costs at most $Ce^{-c m_{l+1}}$, and each
deficiency or marked edge at most $Ce^{-c m_0}$. These costs fit
in the reserves above. We apply this estimate after descending
the temporary walls, so it does not charge the volume of an
earlier dormant footprint.

Each retained rejection costs at least
$c\min(\epsilon_a,\rho_a)m_i^a$ after summing records. Choose
$\lambda_a$ small enough to cover its mass with a factor
$1.1d_a$. The preceding count for a nonempty slot now bounds
the log ratio in \eqref{eq:single} by
$(-.95d_a+C\epsilon_a+o(1))m_l^a$. Take
$C\epsilon_a<.02d_a$. This proves the one-slot estimate,
and only now use it to control the derivatives of the new
auxiliary term. This induction starts with the empty list of
earlier auxiliary terms and is uniform in the supplied physical
list. It does not use the maximizing dilation.

\subsection{Variable particle number and the pressure bound}
At physical level $j$ take the list of earlier physical
interactions, initially empty. Run the preceding fixed-graph
calculation through time $H=h(j)$, including all activations
due then. Use the resulting homogeneous terms to compute
$p_j,a_j$ by \eqref{eq:cal}. For a current acceptance fix the
winning mesh candidate and translation bin by a union bound.
In a free box there is no current success condition. Specify the physical
graph, surviving physical tags, geometric pins, and earlier physical
rejection readings, Haar elements and floor alternatives.
Take the uniform bounds on the physical tag weights and
exceptional corrections. Drop the witness restrictions on
moving carrier positions as in Section~\ref{sec:cost}, keeping
the geometric pins and, for a success, its translation bin.
Choose the comparison map and the retained earlier candidates
before introducing auxiliary marks. By Lemma~\ref{lem:joint}
the simultaneous observations can be made in one integral
at cost $o(1)$ in log weight per observation. At this point
there is no test of a moving initial position left over from
the choice of the reference. Remove the inner temporary walls
by \eqref{eq:descentall} with the restrictions of
$\mathcal N$. In a box use the comparison on the whole graph.
In a slot use Lemma~\ref{lem:exterior} at the given physical
trace. The following estimates are on its regenerated side,
at fixed exterior $e$, with the outer physical data still
held fixed.

Specify surviving auxiliary marks, rejections, numerical
records and pin values. For a retained clear auxiliary failure
the rounded choice $S=s_j I,\ \Omega=0$ is fully admitted
because $s_j\to1$ uniformly. A physical failure can also
have an obstruction at the observation time. On a current
success all earlier inner triggers and their tests lie inside
every selected window, by persistence of the triggers in the
prefix and $R_{H-1}^a\ll r_j^p$. Use \eqref{eq:exchange}
with $Z_{\rm id}=I_0(e)$, then \eqref{eq:physabs}. The
additional pressure error $C_\nu L^{C_\nu}r^\nu$ is $o(m_j^p)$
by \eqref{eq:clock}. In a box use \eqref{eq:physabs} directly.

Retain $.05d_a\mathcal M_a$ of the excess auxiliary saving
for obstructed physical observations. By
Lemma~\ref{lem:localmass} this pays $.05d_a\zeta m_i^p$
for each of them simultaneously. A clear failure or
floor supplies $c\min(\epsilon_p,\rho_p)m_i^p$ using the
joint short-row estimate. The extra cost $C\Xi$ is at most
$C'\xi\sum_{\rm observed}m_i^p$ up to the absorbed dilation
drift. Take $\xi$ small relative to $\epsilon_p,\rho_p,d_a\zeta$,
then $\lambda_p$ small enough that the remaining saving per
rejection covers $2d_p\lambda_p m_i^p$.

Here the order of summation matters. Before optimizing over
trials, pay the full $W$ from \eqref{eq:wall}. The terms indexed
by $U$ use the gain at the corresponding observation. The term
$\omega(t)\widehat E$ uses a fixed fraction of $E+G$, the
preceding allowance for $\Xi$ and an $O(1)$ constant.
The omission cost has already used $W_{\rm omit}$, leaving
$-W_{\rm count}$ in the exponent. This term is common to all
extra pin values and auxiliary marks. Integrate the pins and
apply \eqref{eq:ac}. The remaining log cost is at most
$C\#D+Cn e^{-c m_H^a}+O(1)$. In a slot $n=O(r^4)$ and
$m_H^a\ge\zeta m_j^p$, so the middle term is
$O(e^{-c' m_j^p})$ uniformly by \eqref{eq:clock}.
More explicitly, in a slot call the resulting bound at the
fixed outer choices $C_{\rm part} I_0(e)$. Its coefficient
depends only on the costs just estimated, independently of
$e$. On $\{I_0=0\}$ every contributing part has zero mass by
Lemma~\ref{lem:extend}. Indeed if the
sum and pin integral were positive there would be a positive
part at some admissible record and pins, and a single sample
of that part would give $I_0(e)>0$. Thus $B(e)\le C_{\rm part} I_0(e)$
also on that set. In the notation of
Lemma~\ref{lem:exterior} we have proved the inequality of
exterior measures
\begin{equation}\label{eq:exteriordom}
 M(de)\ \le\ B(e)\lambda(de)\
        \le\ C_{\rm part}\, I_0(e)\lambda(de)
\end{equation}
at the prescribed physical trace. The last measure before
multiplication by $C_{\rm part}$ is the exterior marginal
of the restricted ideal integral. One may thus integrate
any common nonnegative exterior test by monotone convergence.
With test one, \eqref{eq:extbound} bounds the mass by
$C_{\rm part}Z_0$, even when $Z_0=0$. The outer choices are
summed only after this integration.

Apply \eqref{eq:dy} to the remaining error. The price
$ct\delta\#D$ covers $1.1 d_pm_0^p\#D$ and all fixed costs
per deficiency. Vacancies have already been paid for by the
void. Thus the physical sum has the full $d_p\mathcal M_p$
available, including the graph and pin count. In a slot the
result is $(-.95d_p+C\epsilon_p+o(1))m_j^p$ for the log
ratio. This includes the net, bins and selected windows at
cost $o(m_j^p)$ in the logarithm. Set $C\epsilon_p<.02d_p$
to obtain \eqref{eq:single}, defining the next physical
interaction.

For clarity we give the free box estimate before either limit.
In \eqref{eq:ac} use $n\le C|\Omega|$ by separation. The
$O(1)$ from the trial estimate is incurred once for the entire
fixed graph. The cost $C\#D$ has been absorbed above. The
estimate \eqref{eq:dy} leaves the boundary and the contribution of
scales above $R_j^p$. Finally \eqref{eq:pc} sums the physical
records. Since each pass preserves total mass, for all
sufficiently large cubes at fixed $t,j$ this gives
\begin{equation}\label{eq:twolimits}
\begin{aligned}
 \log Z_\Omega(t)-p_j|\Omega|/8
 &\le C_{t,j}(1+|\partial\Omega|)\\
 &\quad+|\Omega|\left(C_\nu L^{C_\nu}(R_j^p)^{-4+\nu}
            +C e^{-c m_j^p}+C e^{-c m_{h(j)}^a}\right).
\end{aligned}
\end{equation}
All constants in the second line are independent of $j$.
The universal shifts, including those at invalid codes, are
already in $H_j$. The physical factors $1+U_i^p$ enter the
initial auxiliary law with absence weight one. The regular
auxiliary single terms remain in the homogeneous integral.
The exceptions in either comparison have been charged to
obstructions or the boundary. Dividing by $|\Omega|/8$
and taking the volume limit proves \eqref{eq:freebound}.

\paragraph{Order of the choices.}
Fix the geometric conventions, including the basis and the
cut multipliers. Choose the decay powers needed for the
finite graph comparison as at the end of Section~\ref{sec:mass}.
This fixes a finite list of moment orders, including those
for the site restrictions, so that the radius for the fiber
estimates and the geometric pin collar can be fixed now.
For the exchange across a successful annulus take $n=1$
and $P=80$ in Section~\ref{sec:exchange}. Take $P_0$ large
enough also for Lemma~\ref{lem:failcost}, then fix the taper.
The separation of the short rows uses just bounded incidence
at a fixed distance. Their record length is at most $C\log r$ per row with $C$
independent of $P_0$, since only a layer, an edge and a row are named.
The larger powers in the mass estimate affect none of the
success thresholds.

Fix the strain coefficient in the variational estimate and reserve
a fixed fraction of the strain cost for each of the three
estimates on the pins and records. Take $d_a,d_p>0$ small,
then $\rho_a,\rho_p$ sufficiently small for \eqref{eq:inv}
and the derivative bound. In particular the latter requires
$404\rho_a<.001d_a$.
Choose $4.4d_a\zeta<.8d_p$, then the two $\epsilon_*$ for
the success costs and $\xi\ll\min(\epsilon_p,\rho_p,d_a\zeta)$
for rounding. Take $\lambda_*$ so
that $2d_a\lambda_a<c\min(\epsilon_a,\rho_a)$ and
$2d_p\lambda_p<c\min(\epsilon_p,\rho_p,d_a\zeta)$.
Choose $1<\tau<1+\min\{.1,\lambda_a,\lambda_p\}$ and take $B$ large for
the buffers and $\alpha<.005$. For the reach constants
use the order in Section~\ref{sec:passes}. In an individual
search the steps spent on the current level are bounded by
$C R_l$ independently of $B$. Reserve a small fixed part
of $r_l$ for a descent to smaller levels. Their accumulated
radii are bounded using
$\sum_{i<l} R_i=R_l(1-B^{-l})/(B-1)$.
For an ordinary tag include the full determining region
at every occurrence. Sum over its order by \eqref{eq:clock}. This gives fixed search constants
before the final increase of $B$.

Finally choose the small powers in
\eqref{eq:clock}--\eqref{eq:blocks} and then the thresholds on $t$ for
the required chart accuracies. The powers of $L$
in the pressure error can now be large. They occur on the
physical sequence, where \eqref{eq:clock} allows them.
The coefficient of the success cost in \eqref{eq:exchange}
depends only on the first choices, by the weighted sum
at the end of Section~\ref{sec:exchange}. All required
range moments of the weak terms are bounded for sufficiently
large $t$ by the first estimate of \eqref{eq:clock}.
Only now do we take $t$ large. This proves
Proposition~\ref{prop:upper}.

\section{Proof of Theorem~\ref{thm:finite}}\label{sec:finish}

We apply the two integrations on a torus. To recover the
positions before the integrations we will use the conditional
estimate \eqref{eq:undo} twice, first for the number of particles
replaced and then for the mean square displacement.

\begin{proof}
Fix $t$ and a scalar parameter $s$ in the local interval
about one. Put $a=1+s/t$. We may use this dilation of the
\emph{ambient torus} at any stopping level $j$. All earlier
rules, including their numerical tests at the already chosen
$s_i$, stay fixed. The replacement estimates are local and
the prescribed trace is arbitrary. For fixed $j$ take $n$
large enough that all individual searches fit in a lift.

Write $N=n^4$, $V=a^4 N$. Select at time $j$ of the
physical passes the part with no surviving tags and a complete
graph numbered by $\Lambda/n\Lambda$ with standard transport,
orientation and periods. The last condition means that along a path
with material period $nw$, the short physical lifts sum to $anw$.
There are exactly $N$ compatible numberings. A change of numbering
is an affine lattice isometry by overlap and continuation. Its
linear part fixes each period, hence is the identity. Choose a
compatible numbering uniformly. This selection depends only on the
graph with its lifts, orientation and surviving tags. It imposes no
further restriction on the coordinates in the fixed graph calculation.
Run the auxiliary passes through time $h(j)$ with the identity frame
in this numbering. Require that no mark, complementary bond or
occupied physical index survives. This includes the indices of
birth $j-1$ just activated at $h(j)$ when $j>0$. Call
this event $E_{n,j}$. Outside the physical selection we declare
failure without running the auxiliary procedure.

Denote the unnormalized mass of $E_{n,j}$ by $Z^{\rm ord}_{n,j}$.
In the terminal density every surviving prefix has no trigger.
Each absent code leaves just its universal activity shift and
there is no residual rejection probability. In particular absence in the
expansion $1+U_i^p$ has weight one. Thus in the chosen numbering the
density relative to $\prod_v t^4\,dY_v$, including the naming factor,
is
\[
  \frac1N\exp\left(NH_j-\sum_{l<h(j)}\sum_v W_l^a[v]\right)
                              \prod_e \varpi_e .
\]
There is no additional physical interaction in this formula. Write
\[
       Y_v=\theta+a v+t^{-1}u_v,\qquad \sum_v u_v=0 .
\]
The period condition makes integration of the short displacement
differences path independent. Conversely the caps imply that
the difference from the affine increments along any path of
$k$ steps is $O(kL/t)$. Using basis paths on the lift gives
the relative distance bound $O(L/t)$ on all pairs, so no extra
hard constraints or list failures are present on the regular
support. In particular the named charts do not restrict the
homogeneous integral. A tag capable of winding must visit the
retained collar in any proposed local erasure. Thus only
contractible certificates occur in an erased interior. The
constant subtractions use the whole code list even on this torus.

The integrand is positive on a neighborhood of $u=0$. In the
mean-zero space the optimal linear tilt vanishes, since the mean
of $u_v$ is independent of $v$ by translation of the labels.
The common translation $\theta$ is uniform on the whole torus
and independent of $u$. The determinant from this coordinate
and the mean-zero coordinates is $N^2t^{-4(N-1)}$. In the density above the sum over label
permutations has canceled the factorial, leaving $1/N$ for the
choice of numbering. Writing $F_{n,j}(s)$ for the centered
log integral without the site term gives
\begin{equation}\label{eq:torusmass}
     Z^{\rm ord}_{n,j}=8V N t^4\exp(NH_j+F_{n,j}(s)).
\end{equation}
Here $8V$ is the volume available to $\theta$. In
\eqref{eq:massmain} the single exceptional point for the top scale
gives $\mathcal B_\nu=O_\nu(n^\nu)$ by summing over dyadic scales.
Thus $F_{n,j}(s)/N\to f_j(s)$ at fixed $t,j,s$. In the notation
of \eqref{eq:drift} we have
\[
 \lim_{n\to\infty}\frac1{n^4}\log\frac1{\Pr(E_{n,j})}
     =a^4\big(P(t)-p^{(j)}(s)\big),\qquad
       p^{(j)}(s)=\frac{H_j+f_j(s)}{(1+s/t)^4}.
\]
In particular the right side is nonnegative. Taking $s=s_j$
gives $p_j\le P(t)$. At fixed $t$ all three errors in
\eqref{eq:freebound} vanish as $j\to\infty$, so $p_j\to P(t)$.

By \eqref{eq:drift} the numbers $s_j$ converge to some
$s_\infty$ and
\[
   0\le P(t)-p_j\le C e^{-c m_{h(j)}^a},\qquad
      |s_j-s_\infty|^2\le C e^{-c m_{h(j)}^a}.
\]
The derivatives of $p^{(j)}$ are uniformly Lipschitz by
Section~\ref{sec:master} and vanish at the respective $s_j$.
Consequently
\[
 0\le P(t)-p^{(j)}(s_\infty)
 \le P(t)-p_j+C|s_j-s_\infty|^2\longrightarrow0 .
\]
For the rest of the proof use $s=s_\infty$ and
$a=1+s_\infty/t$ for every $j,n$. By \eqref{eq:dilscale}
and \eqref{eq:cal}, $s_\infty=1+O(e^{-cL})$.

Conditional on the selected sector, the centered regular estimates
and the point estimate in the proof of \eqref{eq:dilscale}
give $\mathbb E|u_v|^2\le C$. Indeed all emerging weak terms
have summed row and column derivative bounds $o(L^{-7})$ by
their exponential bounds and the polynomial patch sizes.
We spell out the conditioning when undoing the passes.
Index the physical passes followed by the auxiliary passes
in chronological order. For a pass $l$ write $H_l$ for
its output before issuing new marks. Let $D_l$ count
the removals and additions in that pass, counting a moved
point once at each position. Set $D_l=0$ on a branch that
does not run this pass. Given $H_l$ the new marks and all
subsequent randomness use only this output and fresh
randomness. At the change of procedure this includes the
choice of numbering, which uses only the physical output
and its marks. Thus the terminal event uses no erased
information after $H_l$ is given. In particular
\[
 \mathbb E[D_l{\bf1}_{E_{n,j}}\mid H_l]
    =\mathbb E[D_l\mid H_l]\Pr(E_{n,j}\mid H_l).
\]
At an auxiliary pass include the selected graph and
numbering in $H_l$. At a physical pass use the unconditioned
physical kernel, before selection. There are at most $CV$
possible reverse slots and a slot at scale $i$ changes at
most $CR_i^4$ points. Lemma~\ref{lem:oldpositions} and
\eqref{eq:undo} therefore bound $\mathbb E[D_l\mid H_l]$
by $CV R_i^4 e^{-c m_i}$, independently of $H_l$.
Integrating the displayed identity and using $V\le16N$ gives
\begin{equation}\label{eq:moved}
 \mathbb E[D_l\mid E_{n,j}]\le C N R_i^4 e^{-c m_i}.
\end{equation}

Let $Y_v^0$ be the numbered centers after the physical passes,
$Y_v^i$ the same labels after $i$ auxiliary passes and
$Y_v^{h(j)}=Y_v$. Denote by $M$ the number of labels for
which $Y_v^0\notin X$, where $X$ is the original configuration.
By summing \eqref{eq:moved} over the physical passes we get
\[
 \mathbb E[M/N\mid E_{n,j}]
   \le C\sum_{i<j}(R_i^p)^4 e^{-c m_i^p}
   \le C e^{-c' m_0^p}=o(t^{-2})
\]
by \eqref{eq:clock} and \eqref{eq:scaleseparation}.

For an auxiliary change at scale $i$ use the complete material
ball about its address, with cut radius $h=2\mathcal K r_i^a$.
The two placements have the same labels, and agree in the
annulus from $2h$ to $3h$, also in a common lift. Other cuts
miss this annulus. On the ball of radius $4h$ both placements
satisfy the signed list tests by Lemma~\ref{lem:move} and the
regular caps. Each is therefore within $C\delta h$ of an
isometry by the proof of \eqref{eq:metric}. The two isometries
differ by at most $C'\delta h$ throughout the ball. Indeed
the interpolations coincide on a ball of radius $ch$ in
the retained annulus, and their affine fits can be compared
there. Thus, writing $d_T$ for torus distance, we have
\[
 d_T(Y_v^i,Y_v^{i+1})\le C\delta R_i^a
\]
at every label changed in that pass. The common translation
used to write $Y_v$ in terms of $u_v$ does not move any center.

Take the $L^2$ norm under the conditional law given $E_{n,j}$
and an additional uniform label $v$. By the triangle inequality
and \eqref{eq:moved},
\[
 \|d_T(Y_v^0,Y_v)\|_2
 \le \sum_{i<h(j)}\|d_T(Y_v^i,Y_v^{i+1})\|_2
 \le C\delta\sum_{i<h(j)}(R_i^a)^3 e^{-c m_i^a/2}
 \le C\delta e^{-c' m_0^a}=o(1/t).
\]
The last step uses the third comparison in
\eqref{eq:scaleseparation}. In particular we have made no
independence assumption about the different passes.

At each of the $N-M$ remaining labels use $Y_v^0$ as a point
of $X$. This gives
\[
 D_{a,n}(X,\theta)
   \le \frac{M}{N}+\frac{32}N\sum_v d_T(Y_v^0,Y_v)^2
                         +\frac{32}{Nt^2}\sum_v |u_v|^2.
\]
Put $d=b(t)/4$. The conditional expectation of this bound
is at most $C/t^2\le d/4$ for a sufficiently large constant
$C_0$ in Theorem~\ref{thm:finite}, uniformly in $j$ and
all sufficiently large $n$ for that $j$. On at least half
the selected mass the average is at most $d/2$.

It remains to fix the translate. The function $D_{a,n}(X,\cdot)$
is $8$-Lipschitz and $a\Lambda$-periodic. Whenever it is at most
$d/2$ somewhere it is at most $d$ throughout a ball of radius
$d/16$ in one period torus. Averaging over the translate and
using translation invariance of the original law gives
\[
 \pi_{a,n}(\mathcal A_{a,n}(d))
    \ge \frac{|B_{d/16}|}{16a^4}\Pr(E_{n,j}) .
\]
The left side is independent of $j$. For each fixed $j$ take
the upper limit in $n$ to obtain
\[
 0\le\limsup_{n\to\infty}\frac1{n^4}
       \log\frac1{\pi_{a,n}(\mathcal A_{a,n}(d))}
 \le a^4\big(P(t)-p^{(j)}(s_\infty)\big).
\]
Let $j\to\infty$. The right side vanishes, and
Lemma~\ref{lem:surface} proves \eqref{eq:probmass}.
\end{proof}

\subsection{The pressure and the mean density at high activity}

The dilation also has a consequence that can be checked without
undoing the integrations. We give it here to distinguish
the information about density from the long-range order
in Theorem~\ref{thm:target}.

For $N=n^4$ write $\mathcal C_n$ for the polytope in
mean-zero displacement coordinates on $\Lambda/n\Lambda$
given by
\[
           2+B_eu\ge0\qquad\text{on every contact}.
\]
Use Euclidean volume on this subspace. The origin is an
interior point. The polytope is bounded since in each
direction the rows $B_eu$ sum to zero, so their upper
bounds at fixed $n$ follow from their lower bounds, and
\eqref{eq:korn} controls all differences.

\begin{corollary}\label{cor:density}
The limit $f_\infty=\lim_{n\to\infty}N^{-1}\log|\mathcal C_n|$
exists and is finite. As $t\to\infty$,
\begin{align}
 P(t)&=t-4\log t+f_\infty-4+O(e^{-cL}),\label{eq:pressasym}\\
 \partial^\pm P(t)&=1-4/t+O(t^{-1}e^{-c'L}).\label{eq:densasym}
\end{align}
Here $\partial^\pm$ are the one-sided derivatives in $t$.
The estimate \eqref{eq:densasym} also holds for eight times
the intensity of every stationary Gibbs measure at activity
$e^t$. In particular this quantity agrees with $a(e^t)^{-4}$
up to $O(t^{-1}e^{-c''L})$.
\end{corollary}

\begin{proof}
At $s=1$ in Section~\ref{sec:master} omit all weak
interactions and write $g_n(t)$ for the regular log integral
per site, without the site constant. It contains just
$\phi((2+B_e u)/\varepsilon)$ and the caps at $b+D_eu$.
The optimizing tilt vanishes by translation of labels.
As $t$ increases these factors increase to the indicator
of the open polytope, so at fixed $n$ the limit is
$N^{-1}\log|\mathcal C_n|$.

We need uniformity in $n$ for this free volume calculation
\cite{SW}. On every sufficiently large torus,
\[
  0\le g_n'(t)\le C|\varepsilon'(t)|+C e^{-cL(t)}L'(t).
\]
Indeed the coefficient of $|\varepsilon'|$ per row is at most
$\mathbb E[|V'(g_e)|g_e/\varepsilon]\le C$ since the force
vanishes for $g_e\ge\varepsilon$. For each cap use the
expectation of $|z_i C_i'(z_i)|/L$ and \eqref{eq:jets}.
The constants are uniform by Proposition~\ref{prop:reg}
on the flat torus without weak terms. The derivatives
are justified as in \eqref{eq:virial}. Integrating to infinity gives
\[
 0\le N^{-1}\log|\mathcal C_n|-g_n(t)\le C e^{-c'L}.
\]
For fixed large $t$, Proposition~\ref{prop:mass} gives
$g_n(t)\to g(t)$, with $|g(t)|\le C$ as in
\eqref{eq:dilscale}. The last display proves existence
of $f_\infty$ by taking upper and lower limits first in
$n$, and gives $g(t)=f_\infty+O(e^{-c'L})$.

Restoring the weak interactions costs at most
$C e^{-cL^{7/2}}$ per site by \eqref{eq:clock}, uniformly
in the stopping level $j$. Moving from $s=1$ to $s=s_j$
costs $O(e^{-cL})$ by \eqref{eq:dilscale} and \eqref{eq:cal}.
Insert these estimates and the value of $H_j$ into
$p_j=(H_j+f_j(s_j))(1+s_j/t)^{-4}$. The linear term in
the last factor contributes $-4+O(e^{-c'L})$. Taking
$j\to\infty$ gives \eqref{eq:pressasym}.

For the two derivatives use convexity, taking secants from
$t$ to $t(1\pm u)$ with $u=e^{-cL(t)/3}$, decreasing $c$
in \eqref{eq:pressasym} if needed. On this interval
$L(t(1\pm u))=L(t)+o(1)$. The error in the secants from
the remainder is $O(e^{-cL}/(tu))$ and that from the second
derivative of $-4\log t$ is $O(u/t)$. This proves
\eqref{eq:densasym}. If $\rho$ is the stationary intensity,
condition on the exterior of a cube and apply Jensen's
inequality to the partition function ratio at $t+h$ and $t$.
Average over the exterior and take the volume limit as in
Section~\ref{sec:dlr}. This gives $P(t+h)\ge P(t)+8\rho h$
for either sign of $h$. The last assertion follows from
$s_\infty=1+O(e^{-cL})$.
\end{proof}

\subsection{Limits of stationary states}

The distinction between the two quantifiers in the following
consequence is useful. Local convergence to a crystal as
$t\to\infty$ applies to arbitrary stationary states.
Theorem~\ref{thm:target} gives a state with a specified
lattice of periods at each sufficiently large \emph{fixed} $t$.

\begin{corollary}\label{cor:stationary}
Every weak limit of stationary Gibbs measures as $t\to\infty$
is supported on translates and rotations of $\Lambda$.
For the orienting field of Section~\ref{sec:dlr},
\begin{equation}\label{eq:sharpfield}
 \partial_h^+ P_{\rm or}(t,0)
       =-\partial_h^- P_{\rm or}(t,0)=3/8+O(1/t).
\end{equation}
\end{corollary}
\begin{proof}
For a stationary law of intensity $\rho$ let $d$ be the
expectation of $\sum_{x\in X\cap[0,1)^4}d_x$, using either
pair of local inequalities in Section~\ref{sec:geom}.
Then
\[
                 8\rho+\kappa d\le1 .
\]
Indeed keep the points of a cube of side $m$, pad it by a
strip of width four and repeat periodically. Apply
\eqref{eq:angle} on the resulting torus, discard the
nonnegative void and use $A_4-24\kappa=8$. The deficits on the
strip of affected stars can also be dropped since each is
nonnegative. Take expectations, divide by $m^4$ and let
$m\to\infty$. Thus $d=O(1/t)$ for the Gibbs laws by
Corollary~\ref{cor:density}.

In a limiting law the intensity is $1/8$ and all deficits
vanish almost surely. For both assertions test the associated
point sums against continuous functions of compact support.
These are bounded continuous observables by separation and
the finite range and continuity of $w$. In a nonempty
configuration choose a center and apply Lemma~\ref{lem:star}
with arbitrarily small tolerance at radii tending to infinity.
Compactness of the orthogonal group gives a single isometry
identifying the whole configuration with $\Lambda$. Reflections
can be absorbed in a symmetry of $\Lambda$. On every such
configuration the count divided by cube volume tends to $1/8$,
so bounded convergence and the limiting intensity exclude
an empty component.

For a unit vector $v$, put $x_i=v_i^2$. The sum of the
sixth powers of the projections of the unit root directions is
\[
 H(v)=\sum_{i=1}^4(15x_i^2/2-6x_i^3),\qquad
                       3/2\le H(v)\le9/4 .
\]
Indeed sum over signs in each coordinate pair. At an extremum
on a simplex face the positive coordinates solve the same
quadratic $15x-18x^2=\lambda$. If unequal, the two values
sum to $5/6$ and the positive lists, up to permutation, are
$(2/3,1/6,1/6)$ and $(3/4,1/12,1/12,1/12)$. Substitution
and the four equal-coordinate cases give the bounds.

At a center $x$ the directed difference of the two bond
sums defining $B_p-B_q$ is therefore at most $3/4+C d_x$.
For small deficit use the matching of Lemma~\ref{lem:star}
and smoothness of the summand. No additional neighbor within
$5/2$ is possible. Its squared distance to some ideal neighbor
is at most $\max_{2\le r\le5/2}(r^2+4-2\sqrt2 r)<4$,
as in Section~\ref{sec:dlr}. For larger deficit use bounded
occupancy. By stationarity the right derivative is thus at
most $4(3\rho/4+Cd)\le3/8+O(1/t)$, using the maximum
formula there for each maximizing law.

For the lower bound take $\eta$ smooth in the definition of
$B_v$ and use the translated law $\bar\nu_z$ of
Section~\ref{sec:dlr}. Couple it to the corresponding translate
of $a\Lambda$ by the same uniform shift. Only a fixed bounded
region is needed. Enlarge it by four and match the sites
there to centers within $1/10$. With probability $1-O(t^{-2})$
all these matches exist by \eqref{eq:site}. They are distinct
and exhaust all relevant centers by the covering bound
$a\sqrt2+1/10<2$. The expected sum of the matching errors on
this event is $O(1/t)$ by Cauchy--Schwarz. The observables
are Lipschitz in these positions and bounded everywhere.
The ideal translated lattice gives
$4\mathbb E(B_q-B_p)=3/(8a^4)$ for large $t$.
Reflecting to interchange $p,q$ proves the reverse bound
in \eqref{eq:sharpfield}.
\end{proof}
\clearpage
\appendix
\section{A logarithmic Sobolev bound for the contact law}
\label{sec:adaptive}

There are two appeals to \eqref{eq:lsiinput} in
Section~\ref{sec:regular}, first for the convex law and then
for the Gaussian posterior in the metric $G_Y$. Here we
prove the bound needed in both places by a different
argument, using \cite{KLS} and the local structure of
the contact walls. The idea of making repeated observations
of independent copies and discarding one direction per
observation comes from \cite[Lemma 4.2]{LSI}.

We specify the logical order for this alternative proof.
First use the fiber and strip estimates and the covariance
bound for selected rows. The initial convex continuation
up to the uniform covariance bound uses just the provisional
covariance hypothesis. The optimizer calculation through
\eqref{eq:scorepair} needs only the estimates on one fixed
chamber. Apply the lemma below to obtain the initial $CL$
bound. During continuation of the weak interaction the
posterior given $Y$ already has the requisite good parts
on the selected rows by the definition of $B_e$. Its log
likelihood has bounded oscillation there and the added
quadratic pays for the possible negative Hessian. Take
$b=\kappa$ for that law and $b=0$, $\Pi=I$ at the convex
starting point. Apply the same lemma to this fixed posterior and use the transport
implication of the bound for \eqref{eq:posteriorT}. All
other steps of Section~\ref{sec:regular} are unchanged.

\begin{lemma}[Logarithmic Sobolev bound for selected contacts]\label{lem:adaptive}
Let the log-concave law of the covariance argument in Section~\ref{sec:regular}
have good fiber parts of probability at least $1-p/4$
on the selected contacts, with $p$ a sufficiently small
fixed constant. Take $\xi=Hy$, $H^2=G=bI_E+P_E\Pi|_E$ as
there, with $0\le b\le1$, $G\succ0$ on $E$ and $\Pi$ selecting
the $S$ block and those contacts. The Hessian of the potential after removing the convex
walls, caps and $S$ term is at least $bI$ in the $y$
coordinates. Suppose the moving directions and their
incidences have the bounds of the fiber proof and the
contact coordinates have ranges of length at most $CL$.
Then the logarithmic Sobolev constant in $\xi$ is at most
$C L$. Constants are uniform in the least eigenvalue of
$G$. This applies both with all rows selected at the convex
starting law and at the log-concave posteriors of
Section~\ref{sec:shortcut}.
\end{lemma}

\begin{proof}
We work on the bounded chambers with the regularity and
barrier hypotheses of Section~\ref{sec:regular}. Denote
the law in $\xi$ by $\mu$. Assume towards a contradiction
that $R=R(\mu)$ satisfies $R/L\to\infty$. By the
selected-row estimate the Poincar\'e constant is uniformly
bounded. At each fixed graph the optimizer proof above,
through \eqref{eq:optpost}, applies in the new coordinates
with curvature loss zero. Indeed the linear change is
invertible at fixed graph, leaves the singularities of
the walls of the same orders and preserves the strict
interior point. The argument uses only finiteness of $R$
and $R$ greater than the Poincar\'e constant. Finiteness
also follows by comparison with a small quadratic
on the bounded convex support. Explicitly, adding $|\xi|^2/2$
to the potential gives the strongly convex inequality,
and undoing it costs a bounded density ratio at this graph,
by the convexity and perturbation inequalities
\cite{BE,HS}. Thus for some tilted law
$\eta$ with relative score $w=\nabla\log(d\eta/d\mu)$,
\[
 D=\mathcal D(\eta\Vert\mu)>0,\qquad I=\eta|w|^2=2D/R,
 \qquad R(\eta)\le R,\qquad \eta|Dw|^2\le I/R .
\]
All estimates with an unrestricted constant depending on
one fixed graph will disappear by taking sufficiently many
independent copies before considering the next graph.

\paragraph{The observations.}
Use $k$ independent copies of either law. Write $X$ for
the full vector and $W$ for the list of scores. Denote
expectation with the two priors by $\mathbb E_0,\mathbb E_1$
respectively, with index one for $\eta^{\otimes k}$. Fix
$T=M/R$ for a large absolute constant $M$. Take $m$ steps,
with $m$ a power of two, $\delta=T/m$ and $s_i=i\delta$.
Given the retained history $\mathcal H_i$ after $i$ steps,
write $m_i^a$ for the conditional mean of $X$ under law
$a\in\{0,1\}$ and
$\Delta_i=m_i^1-m_i^0$. Let $P_i$ be orthogonal projection
on the span of $\Delta_i$, or zero for zero difference,
and $Q_i=I_{\rm op}-P_i$. At step $i+1$ retain only
\[
          Q_i Z_{i+1},\qquad
          Z_{i+1}=\sqrt\delta\,X+G_{i+1}
\]
with fresh independent standard Gaussian noises. We draw $X$
once, before the first observation. By the conditional integral
formulas, the two posterior means are Borel functions of the
same history. In particular the projections, including the
convention for a vanishing difference, are the same
functions of the data under either experiment. Write
$z_j^0=\sum_{i<j}\sqrt\delta\,Q_i Z_{i+1}$ and
$B_j=\delta\sum_{i<j}Q_i$. The two posteriors are their
input laws reweighted by the same likelihood, obtained
by multiplying the Gaussian densities on the successive
ranges of $Q_i$,
\[
           \exp(x\cdot z_j^0-x^*B_jx/2).
\]
In particular the posterior relative score is still $W$.

At fixed $k$ and graph the two laws of $\mathcal H_j$
have relative entropy $O_{k,\mu,T}(m\delta^2)$ uniformly
in $j$. For clarity, the conditional output means agree.
Subtract the common mean and compare either output to a
standard Gaussian on the observed space. For a centered
bounded signal $Z$ there, the squared $L^2$ distance of the
density ratio from one is
$\mathbb E\exp(\delta Z\cdot Z')-1=O_{k,\mu}(\delta^2)$
with an independent copy $Z'$. The base ratio is bounded
below by $\exp(-\delta\mathbb E|Z|^2/2)$ by Jensen.
Thus the relative entropy between the two outputs is
$O_{k,\mu}(\delta^2)$ by the chi-square bound, and the
chain rule proves the assertion. In particular expectations
of uniformly bounded histories can be transferred with
error $o_m(1)$ at fixed $k$ and graph. The average posterior
relative entropy under law one lies between
$kD-o_m(1)$ and $kD$.

\paragraph{A variance bound in the omitted directions.}
For either prior $a$ we claim
\begin{equation}\label{eq:omitrank}
 \sup_{i<m}\mathbb E_a|P_i(X-m_i^a)|^2\le C_{\mu,T}
\end{equation}
independently of both $k$ and $m$. Conditioning on the retained
observations can introduce dependence between copies. To prove
\eqref{eq:omitrank}, consider also the full observations $Z_{l+1}$.
Conditional on the
full observations through $i$, the posterior is a product,
since the retained history is itself a function of the full observations.
Its mean is a function $\Phi_i(z_i)$ of
$z_i=\sum_{l<i}\sqrt\delta\, Z_{l+1}$. The covariance is
block diagonal with operator norm at most $K$, the squared
diameter of the one-copy support. This covariance is also
$D\Phi_i$ at the given data. Thus $\Phi_i$ is $K$-Lipschitz
everywhere, with no copy factor.

Estimate $z_i$ using the retained statistic
$\widehat z_i=z_i^0+\delta\sum_{l<i}P_l m_l^a$.
If $c_i$ denotes the expectation in \eqref{eq:omitrank},
then
\[
 \mathbb E_a|z_i-\widehat z_i|^2
     \le 2T\delta\sum_{l<i} c_l+2T,\qquad
 c_i\le K+K^2\mathbb E_a|z_i-\widehat z_i|^2 .
\]
In the first inequality the omitted Gaussian sums have
orthogonal increments and each omitted rank is at most one.
For the second, use $P_i\Phi_i(\widehat z_i)$ as predictor
from the retained history, then condition on the full
history to bound the residual variance by $K$. Discrete
Gronwall proves \eqref{eq:omitrank}. For instance
$c_i\le(K+2TK^2)\exp(2T^2K^2)$ suffices. Throughout, $K$
is a one-copy bound. The possible large
size of this constant at a fixed graph is harmless.

\paragraph{Two estimates from the retained curvature.}
Conditionally at $j$ use quadratic optimal transport in
the full copy space between the two posteriors. Write
$U_j$ for target minus reference, where the target has
index one. Include the coupling in expectations. The
conditional mean of $U_j$ is $\Delta_j$. Write
$D_j$ for the conditional entropy. Displacement convexity
with the likelihood quadratic retained gives
\[
            \mathbb E_1[U_j^* B_j U_j\mid\mathcal H_j]
                                  \le 2D_j .
\]
Indeed use nonnegativity of entropy at a small fraction
towards the target from the reference and let that fraction
tend to zero. We deduce
\begin{align}
 s_j\mathbb E_1|U_j-\Delta_j|^2
           &\le 2kD+C_{\mu,T}+o_m(1),\label{eq:omitvar}\\
 s_i\mathbb E_1|\Delta_j-\Delta_i|^2
           &\le 2kD+C_{\mu,T}+o_m(1),\qquad i\le j .
                                                 \label{eq:omitinc}
\end{align}
For the first bound, the conditional variance on a past
rank-one projection $P_l$, $l<j$, costs at most twice the
sum of the two posterior variances there. Under the
respective histories these only decrease in expectation
from time $l$, so use \eqref{eq:omitrank} and transfer
bounded history functions. This restores the omitted
projections on the centered part at the stated cost.

For the second bound the conditional means are martingales
under their respective histories. Thus for $l\le i\le j$,
\[
 \mathbb E_1|\Delta_j-\Delta_i|^2
       \le\mathbb E_1|\Delta_j-\Delta_l|^2+o_m(1).
\]
To check this, the mixed product of the two successive
increments has zero expectation for the later increment
of $m^1$ and expectation $o_m(1)$ for that of $m^0$,
by the same transfer. Also
$\mathbb E_1|P_l(\Delta_j-\Delta_l)|^2\le
 C_{\mu,T}+o_m(1)$ by conditional Jensen and
\eqref{eq:omitrank}. For $l<i$ the complementary component
is $Q_l\Delta_j$. Multiply by $\delta$, sum and use
$\mathbb E_1\Delta_j^*B_j\Delta_j\le2kD$.
All transfer errors here are uniform in the indicated
indices since the support is bounded at fixed $k$.

\paragraph{Good rows at a given time.}
Return copies to $y$ coordinates for naming the rows, still
using the Euclidean metric in $\xi$. A selected contact
is read on a displacement $U$ as $(H^{-1}U)_e$. Here
and below these matrices act separately on each copy.
Declare the row good at time $s=s_j>0$ if the reference
posterior has probability at least $1-p$ in the initial
good parts where also the log likelihood gradient in the
finitely many moving directions is bounded by a sufficiently
large fixed constant. On the entire corresponding good
fiber portions the likelihood ratio has bounded oscillation
in log units. Indeed the diameter in moving variables is
bounded and the likelihood Hessian has norm at most $s$.
One point with the gradient bound suffices on each such
portion. Here the moving directions are the columns of $HJ$ for
the fiber in one copy. Their number and norms are bounded,
since $\|H\|\le\sqrt2$. There is no inverse metric in the
gradient test. Denote the bad history event by $A_{e,s}$.
For all small $s$,
\begin{equation}\label{eq:adaptbad}
                  \Pr_0(A_{e,s})\le C_p e^{-c_p/s}.
\end{equation}
At the true input the gradient of the log likelihood is
$\sum_{l<j}\sqrt\delta\,Q_lG_{l+1}$. Its projection on
any fixed moving direction has Gaussian tail bound with
variance parameter $Cs$, by conditional exponential moments. Indeed condition
successively on $X$ and the past noises and use
$\sum_{l<j}\delta |Q_l v|^2\le s|v|^2$ for each such
direction $v$. Use Markov's inequality on the posterior
mass of the excluded gradients, with threshold $p/2$.

For the other failure let $A$ be a history event on
which the posterior mass outside the initial good parts
exceeds $p/2$. Its occurrence changes the law of $X$
by at least $p/4$ in total variation upon conditioning.
But $q(x)=\Pr(A\mid X=x)$ satisfies
$|\nabla\log q|^2\le2s\log(1/q)$. Indeed the retained
history is a function of the full Gaussian observations.
Differentiate their likelihood and use the entropy
bound on a conditioned Gaussian mean. The product
Poincar\'e inequality of the prior gives
\[
 \operatorname{Var}_0\sqrt{q/\Pr_0(A)}
                   \le C s\log(1/\Pr_0(A)).
\]
Here one uses concavity of $q\log(1/q)$. To see the conversion
to total variation put $r=q/\Pr_0(A)$. By Cauchy--Schwarz,
\[
 \tfrac14(\mathbb E_0|r-1|)^2
 \le\tfrac14\mathbb E_0(\sqrt r-1)^2\mathbb E_0(\sqrt r+1)^2
 =1-(\mathbb E_0\sqrt r)^2 .
\]
This proves \eqref{eq:adaptbad}.

Write $\Pi_j$ for the $S$ entries and selected contacts
still good at $s_j$, using only the test at that time.
The absolute trace argument of \eqref{eq:bary} gives
\begin{align}
 \mathbb E_1\big[b|H^{-1}\Delta_j|^2+
              |\Pi_j H^{-1}\Delta_j|^2\big]
 &\le C_p L kD+C p\,\mathbb E_1|U_j-\Delta_j|^2 .
                                                    \label{eq:adaptmean}
\end{align}
We detail the change from that argument. On each retained
history, the optimal Jacobian cost, the convex wall and
cap remainders, and half the quadratic form of the $S$
block and $bI$ are bounded in sum by $D_j$ as in
\eqref{eq:basicot}. In the new coordinates the selected
row vectors are $H^{-1}P_E e$ and the moving columns are
$HJ_i$ in the notation of the trace proof. The first
family has sum of outer products bounded by the identity
and the second, with bounded patch repetitions, by
$C_p I_{\rm op}$. Thus the sum of squared pairings with
the small part of the transport derivative is bounded by
$C_p$ times its squared Hilbert--Schmidt norm. The sum of
absolute pairings with its positive large or singular
part is bounded by $C_p$ times its trace, using positivity
and the same outer product bounds. As in \eqref{eq:bary},
$|(H^{-1}U_j)_e|\le CL$ converts the good integrals into
a squared cost $C_p L D_j$ in sum. On the omitted portion
of probability at most $p$, first subtract the conditional
mean. Its constant part costs $p$ times the absolute
mean and is absorbed on the left before squaring. The
remaining contribution costs $Cp$ times the conditional
variance. Summing uses
$|\Pi H^{-1}v|\le|v|$. This is why the last term of
\eqref{eq:adaptmean} involves only the centered displacement.

\paragraph{The score on bad rows.}
For a selected contact put $w_e'=(H^{-1}W)_e$ and
$u_e=\mathbb E_1|w_e'|^2$, $v_e=\mathbb E_1|\nabla w_e'|^2$,
where derivatives are in $\xi$. We have
$\sum u_e\le kI$ and $\sum v_e\le kI/R$.
For any fixed positive dyadic fraction $s$ of $T$,
\begin{equation}\label{eq:adaptscore}
   \sum_e\mathbb E_1[|w_e'|^2{\bf1}_{A_{e,s}}]
              \le C_p s^2 R\, kI
\end{equation}
for all sufficiently fine meshes at fixed graph and $k$.
Indeed \eqref{eq:adaptbad} transfers to probability
$\le e^{-c'_p/s}$ under law one at each such time.
For $u_e>0$ change that input by density $|w_e'|^2/u_e$.
By tensorization of the optimizer bound, its entropy
is at most $2R v_e/u_e$. The entropy of the changed
history relative to history one is at most $s/2$ times
the squared input transport distance, hence at most
$2sR^2 v_e/u_e$. Use the full Gaussian channel and then
data processing, and the transport implication \cite{OV}
for the tilted prior. Entropy duality at
$(c'_p/(2s)){\bf1}_{A_{e,s}}$ therefore gives
\[
 \mathbb E_1[|w_e'|^2{\bf1}_{A_{e,s}}]
        \le C_p s^2R^2 v_e + C_p s e^{-c'_p/(2s)}u_e .
\]
This proves \eqref{eq:adaptscore}. We will use it only
at finitely many positive times before the mesh limit.

\paragraph{First bad time and conclusion.}
The entropy and score inequality \eqref{eq:scorepair}
applied in the $\xi$ metric gives
\[
               kD-o_m(1)\le\mathbb E_1[W\cdot U_m].
\]
Its proof uses convexity of the conditional reference and
the approximation on the bounded chamber. Each posterior
likelihood has finite positive upper and lower bounds at a
fixed history, and products of the optimizer have the same
form approximation. By \eqref{eq:omitvar} the centered
part of this pairing costs at most
$\sqrt{kI(2kD+C_{\mu,T}+o_m(1))/T}$. For the mean use
\[
 W\cdot\Delta_m
   = b\,H^{-1}W\cdot H^{-1}\Delta_m+
          (\Pi H^{-1}W)\cdot(\Pi H^{-1}\Delta_m).
\]
The first term and the entries counted by $\Pi_m$ are
bounded by Cauchy--Schwarz and \eqref{eq:adaptmean}.
Indeed $b|H^{-1}W|^2+|\Pi H^{-1}W|^2=|W|^2$. Their
total cost is at most
\[
       \sqrt{kI}\left(C_p L kD+
                  Cp(2kD+C_{\mu,T}+o_m(1))/T\right)^{1/2}.
\]

It remains to pair with the conditional means on contacts
bad at $T$. Fix $a=2^{-q}T$ and use all dyadic times
$a,2a,\ldots,T$. For each such contact assign its first
bad time on this grid. If the assigned time is $s>a$,
then the contact was good at $s/2$. The expected sum of squares
of the terminal mean components assigned to $s$ is bounded by
\[
      C_p L kD+C( kD+C_{\mu,T}+o_m(1))/s .
\]
Indeed estimate the earlier means by \eqref{eq:adaptmean}
and \eqref{eq:omitvar}, and their changes by
\eqref{eq:omitinc}. Both use the full family of rows at
the earlier time, since an upper bound on the
sum of squares only increases when all rows good then are
included. The assignment can depend on the later data. Multiplication of the square root of this display
by the square root of \eqref{eq:adaptscore} bounds the
pairing for this list. The remaining contacts were already
bad at $a$. By the coordinate bound, their contribution
in absolute expectation is at most
\[
             C L \sqrt{k n_0}\,(C_p a^2 R kI)^{1/2}
\]
where $n_0$ is the number of contacts on the single fixed
graph.

Divide by $k$, send $m$ to infinity at fixed $q,k$,
then $k$ to infinity and finally $q$ to infinity at the
fixed graph. The last display disappears. Since the
sums of $\sqrt s$ and of $s$ over this grid are bounded
by constants times $\sqrt T$ and $T$ respectively, we get
\[
 D\le C\sqrt{DI/T}+C_p\sqrt{LDI}
      + C_p\sqrt{DI}\left(T\sqrt{RL}+\sqrt{RT}\right).
\]
The first constant can also depend on the fixed fiber
probability. Now divide by $D$ and use $I=2D/R$ and
$T=M/R$. The four terms are bounded by
\[
 \frac{C}{\sqrt{M}}+C_p\sqrt{L/R}
              +C_p\frac{M\sqrt L}{R}+C_p\sqrt{M/R}.
\]
Choose $M$ large and fixed. The first term is then
less than $1/2$ and the rest tend to zero as $R/L\to\infty$. This contradiction proves the lemma.
\end{proof}

For either application of the lemma one can start the
good parts with the smaller exceptional probability required
there. For the observation in Section~\ref{sec:shortcut}
this means choosing the outer bad-row threshold sufficiently
small at the outset. All constants and chart radii still
involve only finitely many fixed choices. For the posterior
application, the earlier observation $Y$ defining the
reference law is held fixed throughout. In particular none
of the constants depending on the one-copy diameter or on
the number of contacts survives the limits.

\clearpage
\section{A polynomial check for the cell inequality}\label{app:scalar}

We give a short verification of the integral test for
\cite[(2.5)]{Jas}, one of the scalar inequalities used in
the proof of the first cell bound in Section~\ref{sec:geom}.
The running minimum below is Jaswal's. By integrating before
subdividing, we can use the exact value of the angular parameter
throughout the square. This also gives a lower bound for the margin.

Use the second polynomial of \cite[Appendices A.3 and A.5]{Jas},
with the indicated rounding to multiples of $10^{-22}$.
To specify the normalization, put
\[
 N=42,\quad x=\xi,\quad H=2+B+Bx,\quad F=H+Bx,\quad
 \theta=Bx/F,\quad K=10^{22}(2+B)^{44} H^N .
\]
In the notation of \cite{JasData}, if $(m,k,p)$ runs over
\textit{termsB 42}, counted with multiplicity, the cleared
polynomial is
\[
 V(\eta,x,B)=H^N\sum_{(m,k,p)}x^k p(B)
                    \sum_{\ell=0}^m\left(\eta\frac{2+B}{H}\right)^\ell .
\]
The factor $10^{22}(2+B)^{44}$ clearing the rounded
integrand before the substitution for $\eta$ is accounted
for in the list of polynomials $p$. For $0\le x,B\le1$ and any measurable function
$0\le\eta(w)\le1-\theta w^2$ on $[0,1]$ we have
\begin{equation}\label{eq:margin}
           \int_0^1 V(\eta(w),x,B)\,dw>K/25000 .
\end{equation}

Indeed write $V$ in the product bases of degrees $(42,86,130)$,
using $s^i(1-s)^{d-i}$ in degree $d$. For each pair of indices
in $x,B$ let $v_j$ be the coefficients in $\eta$ and set
\[
       b_j=\min_{0\le i\le j}\left(v_i\Big/\binom Ni\right).
\]
Let $b_j(x,B)$ be the polynomial with these coefficients in the
product basis for $x,B$. Replacing the coefficient of
$\eta^j(1-\eta)^{N-j}$ in $V$ by $\binom Nj b_j(x,B)$ can only
decrease $V$. The result is nonincreasing in $\eta$
since its derivative has coefficients proportional to
$b_{j+1}(x,B)-b_j(x,B)$. Substitute $1-\theta w^2$ and integrate.
After multiplication by $F^N$ the resulting lower bound is
\[
 P=\sum_{m=0}^N\binom Nm (Bx)^m H^{N-m}
       \sum_{i=0}^m\binom mi b_{N-i}(x,B)
          \int_0^1 w^{2i}(1-w^2)^{m-i}\,dw .
\]
This follows by expanding $F-Bxw^2=H+Bx(1-w^2)$.
Each moment is a sum of signed binomial coefficients divided
by odd integers at most $85$.

For completeness the finite check in
\textit{verify\_scalar.py} is as follows. Form $25000P-KF^N$
in bidegree $(128,172)$ and bisect first in $B$, then on
the upper half in $x$. For a bisection use
$2^{d-j}\sum_{i\le j}\binom{d-i}{j-i}v_i$ on the left
and reverse the input and output for the right. This includes
the factor $2^d$. All $129\cdot173$ coefficients are strictly
positive on each of the three rectangles. This proves
\eqref{eq:margin}. The computation uses integers after clearing
the denominators. It checks the integral in a second way by
expanding in $1-\eta$ and integrating each $w^{2m}$ directly.
\clearpage
\phantomsection

\end{document}